\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xcolor}
\newcommand{\versiondate}{December 29, 2026}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={When the Kernel Deficit Equals Twice the Hull Deficit: Equality Cases and Sharp Stability},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 3.2, \versiondate}
}
\usepackage[nameinlink,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\conv}{\operatorname{conv}}
\newcommand{\ext}{\operatorname{ext}}
\newcommand{\intr}{\operatorname{int}}

\newcommand{\area}[1]{\lvert #1\rvert}
\newcommand{\inner}[2]{\langle #1,#2\rangle}
\newcommand{\defeq}{\coloneqq}
\newcommand{\eps}{\varepsilon}
\newcommand{\dt}[2]{[#1,#2]}
\newcommand{\dtp}[2]{[#1,#2]_p}
\newcommand{\dH}{d_{\mathrm H}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\pr}{\operatorname{pr}}

\title{\bfseries When the Kernel Deficit Equals Twice the Hull Deficit:\\
  Equality Cases and Sharp Stability}
\author{Dakota Charles Baker\\
  \href{mailto:dcb@dakotacharlesbaker.com}{\texttt{dcb@dakotacharlesbaker.com}}}
\date{Version 3.2, \versiondate}

\begin{document}

\maketitle

\begin{abstract}
For a simple polygonal region $F$ in the plane with area $f$, visibility
kernel of area $k$ and convex hull of area $c$, the kernel--hull deficit
inequality $f^2+kf\geq 2kc$ strengthens Nakano's inequality between Sibley's
guard-point and exterior ratios by the optimal factor two.  We describe its
equality case and its stability.

A nonconvex polygon attains equality exactly when it is a \emph{fan}:
reversing the order of the boundary edges inside each pocket of the convex
hull produces a convex polygon homothetic to the kernel, so that all pocket
edges pass through notches $p+\frac{R}{1+R}(v+w-2p)$ determined by a centre
$p$, the ratio $R=k/f$ and consecutive hull vertices $v,w$.  From this normal
form we obtain three results on degenerations.  The closure of the set of
equality polygons in the Hausdorff topology on filled compact regions, with
no bound on the number of vertices, consists of compact convex sets,
countable fans accumulating only at their centre, and four kinds of
zero-area stars; in particular the equality locus is relatively closed in
the space of simple polygonal regions.  For marked equality polygons with a
normalized kernel frame, the sets of attainable degenerate limits form a
finite family described by a row--column table computable from the marked
type, and we determine the extremal sizes of these families: for consecutive
frames, $n$ for a convex $n$-gon with $n\geq4$, $3m-4$ for an all-flat type
with $m\geq6$ hull vertices, and a sharp maximum of order $3n/2$; for arbitrary frames, cubic
order, with leading coefficient $\frac79$ for the maximum.

For stability we introduce an explicit function $\Phi(f,k,c)$ of the three
areas and prove that every simple polygonal region lies within area distance
$C\Phi$ of an equality polygon, while on every fibre of prescribed areas some
polygon lies at area distance at least $c\Phi$ from all of them.  As
consequences, the optimal coefficient in a weighted square-root law away from
the convex corner, where $k\leq(1-\delta)f$, is of exact order $\delta^{-1}$, and
at the corner the best
uniform exponent of the normalized deficit is exactly $2/5$.
\end{abstract}

\section{Introduction}
\label{sec:intro}

\subsection{The inequality}

Let $F\subset\R^2$ be the compact region enclosed by a simple polygonal
Jordan curve.  Its \emph{visibility kernel} is
\[
  K(F)=\{z\in F:[z,y]\subseteq F\text{ for every }y\in F\},
\]
a compact convex set, and $C(F)=\conv F$ is its convex hull.  Write
\[
  f=\area{F},\qquad k=\area{K(F)},\qquad c=\area{C(F)}
\]
for the three areas, and call $(f,k,c)$ the \emph{area triple} of $F$.  In
\cite[Theorem~1.1]{Baker} the author proved the kernel--hull deficit inequality
\begin{equation}
  D(F)\defeq f^2+kf-2kc\;\geq\;0,
  \qquad\text{equivalently}\qquad
  f(f-k)\geq 2k(c-f),
  \tag{C1}\label{eq:C1}
\end{equation}
for every simple polygonal region, with empty and zero-area kernels
included.  In terms of Sibley's guard-point ratio $G=k/f$ and exterior ratio
$A=f/c$ \cite{Sibley} (written $E$ in \cite{Sibley,Nakano}), \eqref{eq:C1} reads $G\leq A/(2-A)$; it strengthens
Nakano's inequality $G\leq A$ \cite[Theorem~1(i)]{Nakano} whenever $A<1$, and the
coefficient $2$ is attained by a one-parameter family of nonconvex
quadrilaterals \cite[Proposition~6.1]{Baker}.

We call $D(F)$ the \emph{deficit} of $F$ and call $F$ an \emph{equality
polygon} if $D(F)=0$.  If $k=0$ then $D(F)=f^2>0$; so every equality polygon
has a kernel of positive area.  Every convex polygon is an equality polygon,
since then $f=k=c$.  This paper answers the two questions that
\eqref{eq:C1} raises: which polygons attain equality, and how far from an
equality polygon a polygon with small deficit can be.

Throughout, $[u,v]=u_1v_2-u_2v_1$ is the determinant of two plane vectors,
and $[u,v]_p=[u-p,v-p]$ for a point $p$.  Polygons are oriented
counterclockwise.  A boundary is \emph{reduced} if it has no zero edges and
no vertex at which the two incident edges are collinear; every simple
polygonal region has a unique reduced boundary, and we always use it.

\subsection{Equality polygons are fans}

The equality case has a rigid normal form.  Let $F$ be a nonconvex equality
polygon, let $v_0,\dots,v_{m-1}$ be the extreme points of $C=C(F)$ in
counterclockwise order (the \emph{hull tips}), and let the \emph{ratio} be
$R=k/f\in(0,1)$.  The boundary of $F$ is the concatenation of the chains from
$v_i$ to $v_{i+1}$ (indices modulo $m$); call such a chain a \emph{gap}.

\begin{theorem}[Fan normal form]
\label{thm:fan-intro}
Let $F$ be a nonconvex simple polygonal region with $D(F)=0$ and ratio
$R=k/f$.  Then $0<R<1$ and there is a unique point $p$, the \emph{centre},
with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item Every gap is either a \emph{single} gap, the segment $[v_i,v_{i+1}]$,
        whose line passes through $p$; or a \emph{double} gap, the path
        $v_i\to M_i\to v_{i+1}$ through the \emph{notch}
        \[
          M_i=p+\frac{R}{1+R}\,(v_i+v_{i+1}-2p).
        \]
  \item $p\in C$, and the number $s$ of single gaps is $0$ if
        $p\in\intr C$, $1$ if $p$ lies in the relative interior of an edge of
        $C$, and $2$ if $p$ is a vertex of $C$, the two single gaps then being
        consecutive and meeting at $p$.
  \item Let $D$ be the convex hull of the hull tips and,
        on each double gap, the point $S_i=p+\frac{1}{1+R}(v_i+v_{i+1}-2p)$.
        Then $K(F)=p+R(D-p)$.
  \item At every hull tip $v_i$ with two double gaps,
        \begin{equation}
          E_i\defeq R\bigl(\dtp{v_{i-1}}{v_i}+\dtp{v_i}{v_{i+1}}\bigr)
                 -\dtp{v_{i-1}}{v_{i+1}}\;\geq\;0 .
          \label{eq:Ei-intro}
        \end{equation}
\end{enumerate}
Conversely, a strictly convex cyclic list of points $v_i$, a point $p$ in its
convex hull, a number $0<R<1$, gaps declared single exactly when $p$ lies on
the line $v_iv_{i+1}$, and \eqref{eq:Ei-intro} at every tip with two double
gaps, define by \textup{(i)} a simple polygonal region $F$ with $D(F)=0$,
ratio $R$ and kernel as in \textup{(iii)}.
\end{theorem}

The proof (\Cref{sec:fans}) reverses the order of the edge vectors inside
every pocket of the hull, without reversing the vectors themselves.  This
operation changes the signed area from $f$ to $2c-f$, and a Minkowski-type
bound for walks with prescribed edge vectors then gives \eqref{eq:C1} and
forces the reversed walk to be a homothetic copy of the kernel at equality.
A tip with $E_i=0$ is called \emph{flat}: its contracted image
$U_i=p+R(v_i-p)$ is a straight point of the kernel boundary.

\subsection{The closure of the equality locus}

We identify a polygon with its filled compact region and use the Hausdorff
distance $\dH$ on compact sets.

\begin{theorem}[Hausdorff closure]
\label{thm:HC-intro}
The closure, in the Hausdorff topology on filled compact regions, of the set
of equality polygons, with no bound on the number of vertices, consists
exactly of the following compact sets:
\begin{enumerate}[label=\textup{(HC\arabic*)}]
  \item points, segments and compact convex sets with nonempty interior;
  \item finite or countable fans about a centre, accumulating only at the
        centre \textup{(\Cref{def:fan-region})};
  \item zero-area stars with positive-area convex hull: the union of the
        segments from a point $p$ to the three vertices of a triangle
        containing $p$ in its interior; or to one point on each of two pairs
        of opposite rays from $p$; or to the two ends of a segment containing
        $p$ in its relative interior and one further point off its line; or to
        one point on each of two noncollinear rays from $p$.
\end{enumerate}
In particular, the equality locus is relatively closed in the space of simple
polygonal regions with the Hausdorff distance on filled compact regions.
\end{theorem}

\subsection{Marked degenerations}

Equality polygons with a fixed combinatorial type and three marked kernel
vertices, normalized by an affine map to a reference triangle, form a
semialgebraic \emph{strict chart}.  A polygon of a larger type can degenerate
onto a polygon of a smaller type: hull tips may run into the centre or into
one another, edges may shrink to zero, and kernel vertices may become
straight.  For a fixed target type $a$, each such degeneration pattern (a
source type together with a combinatorial \emph{record} of how it reduces to
the target) has a \emph{closure image}: the set of target points that are
limits of normalized degenerating sources with that record.  The precise
definitions are in \Cref{sec:marked}; $n$ is the number of boundary vertices
of the target, $k_0$ the number of its kernel vertices, $S_a$ its strict
chart and $W_a=\overline{S_a}$.

\begin{theorem}[Finite exact classification of closure images]
\label{thm:SM-intro}
Fix a strict marked target type $a$.  There are a finite, effectively
constructible set $\mathcal R_a$ of \emph{rows}, a partition
$W_a=\coprod_{\rho\in\mathcal R_a}W_{a,\rho}$ into nonempty semialgebraic
sets, and a finite, effectively constructible set $\mathcal C_a$ of distinct
\emph{columns} $b\colon\mathcal R_a\to\{0,1\}$, such that:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item the nonempty closure images are exactly the sets
        $\bigcup_{\rho:\,b(\rho)=1}W_{a,\rho}$ with $b\in\mathcal C_a$;
  \item their number together with the empty image, when it occurs, is
        $N(a)=\lvert\mathcal C_a\rvert+\eps_a$, computed by a terminating
        algorithm from $a$ alone;
  \item there is an effectively computable bound $B_a$ such that every
        nonempty column is the column of a source with at most $B_a$ boundary
        vertices; for consecutive frames $B_a=n+2$ suffices;
  \item every accepted incidence is realized by actual equality polygons
        converging with bounded frame, and every rejected incidence precludes
        every such approach;
  \item every nonempty closure image is dense in $W_a$, contains $S_a$, and
        has dimension $k_0-3$ if $a$ is nonconvex and $2n-6$ if $a$ is
        convex; its boundary relative to $W_a$ is
        $\overline{W_a\setminus L}^{\,W_a}$.
\end{enumerate}
\end{theorem}

For frames formed by three consecutive kernel vertices the table is small
and explicit (\Cref{sec:dictionary}), and the counts can be determined.  A
marked type is \emph{inhabited} if it is the type of some equality polygon,
that is, if its strict chart $S_a$ is nonempty.

\begin{theorem}[Sharp counts]
\label{thm:CC-intro}
Count the nonempty closure images.  In \textup{(i)}--\textup{(iii)} the
source frames are consecutive (the consecutive problem of
\Cref{sec:marked}) and the target frame is consecutive; in \textup{(iv)}
every source frame is allowed (the complete indexed problem of
\Cref{sec:marked}).
\begin{enumerate}[label=\textup{(\roman*)}]
  \item A convex target with $n\geq4$ sides has exactly $n$ closure images;
        a triangle has one.
  \item A nonconvex target with interior centre all of whose $m\geq6$ hull
        tips are flat has exactly $3m-4$ closure images.
  \item The maximum of the number of closure images over inhabited marked
        types with $n$ boundary vertices is $3l-3$ if $n=2l$ with $l\geq6$,
        and $3h$ if $n=2h+1$ with $h\geq6$.
  \item For arbitrary ordered frames the number of closure images is at most
        $\binom{2n+2}{3}$ for a convex target and at most
        $\binom n3+4096\bigl(2\binom n2+3n+4\bigr)$ for a nonconvex one; a
        convex target with consecutive target frame has at least
        $\binom{n-3}{3}$; and the maximum over target types and target frames
        is $\frac79n^3+O(n^2)$.
\end{enumerate}
\end{theorem}

\subsection{Stability}

For a simple polygonal region $F$ write $R_F$ for the region itself when it
is regarded as a measurable set, and put
\[
  d^*(F)=\inf\bigl\{\area{R_F\triangle R_E}:E\text{ an equality polygon}\bigr\},
\]
the area distance to the equality locus.  An area triple $(f,k,c)$ is
\emph{admissible} if
\begin{equation}
  f>0,\ c=f,\ k=f,
  \qquad\text{or}\qquad
  f>0,\ c>f,\ 0\leq k\leq\frac{f^2}{2c-f};
  \label{eq:admissible-intro}
\end{equation}
these are exactly the area triples of simple polygonal regions
(\Cref{prop:fibres}).  Define the dimensionless parameters
\[
  z=\frac{f}{2c-f},\qquad a=1-z,\qquad e=\frac{\sqrt{D}}{f},
\]
so that $k/f=z(1-e^2)$ and $1-k/f=a+ze^2$, and for $a>0$ put
\[
  Q(a,e)=\max\bigl\{\sqrt a,\ \min\bigl(1,(e/a)^{1/3}\bigr)\bigr\},
  \qquad
  \Phi(f,k,c)=f\min\Bigl\{a,\ \frac{e+e^2/z}{Q(a,e)}\Bigr\},
\]
with $\Phi=0$ when $a=0$.  Let $B_0=10^{100}$, $B_{j+1}=B_j^{10000}$,
$C_*=B_{260}$ and $c_*=C_*^{-1}$.  These constants are deliberately not
optimized; none of them depends on a number of vertices.

\begin{theorem}[Sharp worst-fibre stability]
\label{thm:stab-intro}
\begin{enumerate}[label=\textup{(\roman*)}]
  \item For every simple polygonal region $F$ there is an equality polygon
        $E$ with
        \[
          \area{R_F\triangle R_E}\leq C_*\,\Phi(f,k,c).
        \]
  \item For every admissible triple $(f,k,c)$ there is a simple polygonal
        region $F$ with exactly these areas such that every equality polygon
        $E$ satisfies
        \[
          \area{R_F\triangle R_E}\geq c_*\,\Phi(f,k,c).
        \]
\end{enumerate}
Consequently, if $\mathcal M(f,k,c)$ and $\mathcal L(f,k,c)$ denote the
supremum and the infimum of $d^*$ over the simple polygonal regions with area
triple $(f,k,c)$, then $c_*\Phi\leq\mathcal M\leq C_*\Phi$ and
$\mathcal L=0$ on every admissible triple.
\end{theorem}

Thus $\Phi$ is the exact worst-case order of the distance to the equality
locus on each fibre of prescribed areas.  A pointwise two-sided law is
impossible, because $\mathcal L=0$ on every fibre while $d^*(F)>0$ whenever
$D(F)>0$ (\Cref{prop:fibres}).  A second proof of
\Cref{thm:stab-intro}, by a calculus of visibility ideals, is given in
\cite[Theorem~A, (S1) and (S2)]{VC}.

In part~\textup{(iii)} of the next corollary, ``bounded below'' means
$k/f\geq\kappa$ for a fixed $\kappa\in(0,1]$, and the letter $C$ there denotes
the constant $(B_{261}\kappa^{-2})^{1/5}$, not the convex hull.

\begin{corollary}[Sharp exponents]
\label{cor:exponents-intro}
\begin{enumerate}[label=\textup{(\roman*)}]
  \item For every simple polygonal region,
        $k(f-k)\,d^*(F)^2\leq B_{261}f^2D$ and
        $k^2d^*(F)^5\leq B_{261}f^3D^2$.
  \item For $0<\delta<1$ let $A_{\rm opt}(\delta)$ be the least $A$ such that
        $k\,d^*(F)^2\leq A\,fD$ for every simple polygonal region with
        $k\leq(1-\delta)f$.  Then
        $B_{262}^{-1}\delta^{-1}\leq A_{\rm opt}(\delta)\leq B_{262}\delta^{-1}$.
  \item Near the convex corner, where $k/f$ is bounded below,
        $d^*(F)/f\leq C\,(D/f^2)^{2/5}$, and no larger exponent than $2/5$ is
        possible, even at $f=1$ and $k/f\to1$.
  \item For $z\geq1/2$ the worst-case area fraction $\Phi/f$ is, within a
        factor $3$, equal to $e/\sqrt a$ for $0\leq e\leq a^{5/2}$, to
        $e^{2/3}a^{1/3}$ for $a^{5/2}\leq e\leq a$, and to $a$ for
        $a\leq e\leq1$.
\end{enumerate}
\end{corollary}

\subsection{Related work}

\Cref{thm:fan-intro} gives the explicit normal form of an equality polygon:
the centre, the notch formula, the count of single gaps, the kernel formula,
the tip inequality \eqref{eq:Ei-intro} and the converse construction.  Its
proof rests on the endpoint-preserving reversal of
\cite[Lemma~3.1]{Baker}.  \Cref{thm:stab-intro} measures the area distance to
the set of equality polygons and is sharp on every fibre of prescribed areas;
the exponent of the normalized deficit is $1/2$ away from the convex corner and
$2/5$ at it, each with a matching lower bound (\Cref{cor:exponents-intro}).

\subsection{Organization}

\Cref{sec:prelim} collects notation and an inequality for closed walks with
prescribed edge vectors.  \Cref{sec:fans} proves \Cref{thm:fan-intro} and the
existence of fans with prescribed flat tips.  \Cref{sec:HC} proves
\Cref{thm:HC-intro}.  \Cref{sec:marked} sets up marked degenerations,
\Cref{sec:weak} describes degenerate sources over a strict target, and
\Cref{sec:rows} proves \Cref{thm:SM-intro}.  \Cref{sec:dictionary} proves
\Cref{thm:CC-intro}.  \Cref{sec:stab} treats stability.

Version~2 of this paper appeared on December 19, 2026 (DOI
\href{https://doi.org/10.5281/zenodo.25432232}{10.5281/\allowbreak zenodo.25432232}).
Version~3 corrects \Cref{thm:CC-intro}.  In Version~2, parts (i)--(iii) were
stated for every source frame, and in that generality parts (i) and (iii) are
false: by part (iv), a convex $n$-gon with a consecutive target frame then has
at least $\binom{n-3}{3}$ closure images, more than the count in (i) for
$n\geq8$ and more than the maximum in (iii) for every $n$ that (iii) covers.
Parts (i)--(iii) are now stated for consecutive source frames and a consecutive
target frame, which is the setting of their proofs; part (iv) is unchanged.
Version~3 also corrects the wording of \Cref{thm:fan-intro}(iii),
\Cref{prop:converse,prop:feasibility,prop:convex-face} and
\Cref{lem:reduce-target}, and states in \Cref{prop:frame} the expansion that
its proof establishes.  It completes the proof of \Cref{thm:realization} in
the case where the gap after an innermost arm tip is single, which the proof in
Version~2 did not cover, and the proof of \Cref{lem:compression}, whose
description of the boundary of the compressed region the proof in Version~2 did
not establish; the theorem and the lemma are unchanged.  It also writes out
several other arguments in full and adds exact locators.  Results 8.2--8.6 and
9.27--9.32 of Version~2 are numbered 8.3--8.7 and 9.28--9.33 here.

Version~3 appeared on December 22, 2026 (DOI
\href{https://doi.org/10.5281/zenodo.25553724}{10.5281/\allowbreak zenodo.25553724}).
Version~3.1 appeared on December~26, 2026 (DOI
\href{https://doi.org/10.5281/zenodo.25676309}{10.5281/\allowbreak zenodo.25676309})
and corrected an inequality in the proof of \Cref{lem:shape}.  Version~3.2
attributes Step~1 of \Cref{lem:walk-bound} to \cite{BBMP,CharonPierron} and
removes an unsupported attribution to \cite{Sibley} for the extremal
quadrilaterals in Section~\ref{sec:intro}; no statement or proof changes.

\section{Preliminaries}
\label{sec:prelim}

\subsection{Walks, chains and signed area}

For an oriented polygonal chain $\gamma=(q_0,\dots,q_N)$ put
$I(\gamma)=\frac12\sum_{i<N}\dt{q_i}{q_{i+1}}$.  For a closed walk $Q$ we
write $A(Q)=I(Q)$ for its signed area; for the positively oriented boundary of
a simple polygonal region it is the area.  If $\gamma$ runs from $v$ to $w$
with edge vectors $e_1,\dots,e_j$, then $q_r=v+\sum_{i\leq r}e_i$, and
substitution gives
\begin{equation}
  I(\gamma)=\tfrac12\dt vw+\tfrac12\sum_{r<s}\dt{e_r}{e_s}.
  \label{eq:chain-correction}
\end{equation}
In particular, for a closed walk with edge list $e_1,\dots,e_N$,
$A=\frac12\sum_{r<s}\dt{e_r}{e_s}$, and interchanging two consecutive blocks
of the list with vector sums $u$ and $v$ changes the signed area by
$-\dt uv$.

The \emph{endpoint-preserving reversal} $\gamma^\dagger$ of $\gamma$ is the
chain from $v$ to $w$ with the same edge vectors in the reverse order; its
vertices are $v+w-q_{j-i}$ \cite[Lemma~3.1]{Baker}.
By \eqref{eq:chain-correction}, $I(\gamma^\dagger)-\frac12\dt vw
=-\bigl(I(\gamma)-\frac12\dt vw\bigr)$: reversal negates the area of a chain
relative to its chord.  An edge of $\gamma$ from $a$ to $b$ corresponds to the
edge of $\gamma^\dagger$ from $v+w-b$ to $v+w-a$, the image under the
half-turn about $\frac12(v+w)$.

For a nonzero vector $e$ let $n_e$ be its outward unit normal, the clockwise
rotation of $e/\lvert e\rvert$.  For a nonempty compact convex set $K$ let
$h_K(u)=\max_{y\in K}\inner yu$ be its support function.  For a closed walk
or polygon $Q$ with edge vectors $e$ put
\begin{equation}
  H_K(Q)=\sum_e\lvert e\rvert\,h_K(n_e),
  \label{eq:support-sum}
\end{equation}
the anisotropic perimeter of $Q$ with respect to $K$.  It depends only on the
multiset of edge vectors, and is unchanged when $K$ is translated, because
the edge vectors of a closed walk sum to zero.

\subsection{The hull order and the pocket-reversed walk}

Let $F$ be a simple polygonal region with positively oriented reduced
boundary, $C=\conv F$, and let $v_0,\dots,v_{m-1}$ be the extreme points of
$C$ in counterclockwise order.  Each $v_i$ is a vertex of $F$, and the
counterclockwise traversal of $\partial F$ meets $v_0,\dots,v_{m-1}$ in this
cyclic order \cite[Lemma~3.5]{Baker}.
Thus $\partial F$ is the concatenation of the \emph{gaps} $\gamma_i$ from $v_i$
to $v_{i+1}$, and
\[
  f=\sum_iI(\gamma_i),\qquad c=\sum_iI([v_i,v_{i+1}]).
\]
The \emph{pocket-reversed walk} $W(F)$ is the concatenation of the reversals
$\gamma_i^\dagger$.  It is a closed walk, in general not simple, with the same
multiset of edge vectors as $\partial F$, and by the reversal identity
\begin{equation}
  A(W(F))=\sum_i\bigl(2I([v_i,v_{i+1}])-I(\gamma_i)\bigr)=2c-f.
  \label{eq:reversed-area}
\end{equation}
This is the identity behind the factor two in \eqref{eq:C1}
\cite[proof of Lemma~3.6]{Baker}.

\subsection{The kernel and the edge half-planes}

\begin{lemma}
\label{lem:kernel-halfplanes}
Let $F$ be a simple polygonal region with positively oriented boundary, and
let $P$ be the intersection of the closed inward half-planes of its boundary
edges.  Then $K(F)\subseteq P$.  If $P$ has nonempty interior, then
$K(F)=P$.  Moreover, if $K(F)\neq\emptyset$, then
\begin{equation}
  H_{K(F)}(\partial F)\leq 2f .
  \label{eq:H-le-2f}
\end{equation}
\end{lemma}

\begin{proof}
Let $z\in K(F)$ and let $q$ be an interior point of an edge $e$.  A small disc
about $q$ is divided by $e$ into a half-disc in $\intr F$ and a half-disc
outside $F$.  If $z$ were strictly on the outer side of the line of $e$, the
points of $[z,q]$ near $q$ would lie in the outer half-disc, so
$[z,q]\not\subseteq F$; this contradicts $z\in K(F)$.  Hence
$K(F)\subseteq P$.

Suppose $\intr P\neq\emptyset$ and let $z\in\intr P$.  For $y\in\intr F$
outside the finitely many lines through $z$ and a vertex of $F$, the segment
$[y,z]$ meets $\partial F$ only at interior points of edges, transversally or
not at all.  If it left $F$, its first exit would cross an edge $e$ from the
left of $e$ to its right; since a line crosses the line of $e$ at most once,
$z$ would then lie strictly to the right of $e$, contradicting $z\in\intr P$.
Thus $[y,z]\subseteq F$ for a dense set of $y\in F$, hence for all $y\in F$
because $F$ is closed and $F=\cl(\intr F)$; in particular $z\in F$.  So
$\intr P\subseteq K(F)$, and $P=\cl(\intr P)\subseteq K(F)$ since $K(F)$ is
closed.

For \eqref{eq:H-le-2f}, let the edge $e$ run from $q_i$ to $q_{i+1}$.  The
inclusion $K(F)\subseteq P$ says
$\dt{q_{i+1}-q_i}{y-q_i}\geq0$, that is
$\lvert e\rvert\inner{y}{n_e}\leq\dt{q_i}{q_{i+1}}$, for $y\in K(F)$.  Taking
the maximum over $y$ and summing over the edges gives
$H_{K(F)}(\partial F)\leq\sum_i\dt{q_i}{q_{i+1}}=2f$.
\end{proof}

\subsection{An area bound for walks with prescribed edges}

\begin{lemma}
\label{lem:walk-bound}
Let $K$ be a compact convex set of area $k>0$, and let $e_1,\dots,e_N$ be
nonzero vectors with sum zero, not all parallel to one line.  Put
$H=\sum_i\lvert e_i\rvert h_K(n_{e_i})$.  Every closed walk whose edge vectors
are $e_1,\dots,e_N$ in some order satisfies
\begin{equation}
  A\leq\frac{H^2}{4k}.
  \label{eq:walk-bound}
\end{equation}
If equality holds, the walk traverses once, counterclockwise and possibly with
straight subdivisions, the boundary of a translate of $\frac{H}{2k}K$.
\end{lemma}

\begin{proof}
Translate $K$ so that $0\in\intr K$; this changes neither $H$ nor the walks.
Then $h_K(u)>0$ for every unit vector $u$.

\emph{Step 1.}  Among the finitely many orders of the edge list choose one
maximizing the signed area.  Interchanging two consecutive blocks with sums
$u,v$ changes the area by $-\dt uv$, so $\dt uv\geq0$ for every pair of
consecutive blocks.  For three vertices $P_a,P_b,P_c$ of the walk in cyclic
order the blocks from $P_a$ to $P_b$ and from $P_b$ to $P_c$ are consecutive,
so $\dt{P_b-P_a}{P_c-P_b}\geq0$: every cyclic triple of vertices is weakly
positively oriented.  Applied to the two ends of an edge and any third
vertex, this shows that every edge has the convex hull of the walk weakly on
its left.  The walk therefore runs counterclockwise along the boundary of its
convex hull, which has interior because the vectors span the plane.  It
cannot run around twice: three noncollinear extreme vertices met in the order
$P_a,P_b$ on one lap and $P_c$ on the next, where the hull order is
$P_a,P_c,P_b$, would form a negatively oriented cyclic triple.  Merging
consecutive codirected edges, the maximizing walk is the boundary of a convex
polygon $P_0$, and every walk has area at most $\area{P_0}$.

\emph{Step 2.}  Let $u_1,\dots,u_r$ be the outward normals of $P_0$ and
$h_j=h_K(u_j)>0$.  Among convex polygons whose outward normals lie in
$\{u_1,\dots,u_r\}$, with edge lengths $\ell_j\geq0$ satisfying
$\sum_j\ell_jh_j=H$, the lengths are bounded, so the area attains a maximum
at some polygon $P^*$, and $\area{P_0}\leq\area{P^*}$.  Discard the zero
lengths of $P^*$; its remaining outward normals have consecutive angles in
$(0,\pi)$.  Parametrize nearby polygons with these normals by their support
numbers $b$.  The edge lengths are $\ell=Lb$ for a symmetric matrix $L$, the
area is $\frac12b^{\mathsf T}Lb$, and the constraint is $h^{\mathsf T}Lb=H$.
Every small variation of $b$ is admissible, so at the maximum $Lb=\mu Lh$ for
a multiplier $\mu$.  Taking the inner product with $b$ gives
$2\area{P^*}=\mu H$.  The kernel of $L$ consists of the support numbers
$b_j=\inner{u_j}t$ of translations, so $P^*=t+\mu W$ with
$W=\bigcap_j\{y:\inner{u_j}{y}\leq h_j\}\supseteq K$.  Hence
\[
  \area{P^*}=\mu^2\area W\geq\mu^2k=\frac{4\area{P^*}^2k}{H^2},
\]
that is $\area{P^*}\leq H^2/(4k)$.  This proves \eqref{eq:walk-bound}.

If equality holds, the walk is area-maximizing, so it traverses
$\partial P_0$ once, and $P_0$ is itself a maximizer in Step~2 with positive
lengths.  The same multiplier argument applied to $P_0$ gives
$P_0=t+\mu W_0$ with $\mu=H/(2k)$ and $\area{W_0}=k$.  As $W_0\supseteq K$ are
convex bodies of equal area, $W_0=K$.
\end{proof}

Step~1 of the proof, together with its equality characterization for maximizing signed area among closed walks with prescribed edge vectors, is due to B\"or\"oczky, B\'ar\'any, Makai and Pach \cite[Theorem~2$''$, p.~118]{BBMP} and to Charon and Pierron \cite[Lemma~4.3 and Theorem~4.4]{CharonPierron}.

Applying \Cref{lem:walk-bound} to the pocket-reversed walk, whose edge
vectors are those of $\partial F$, together with \eqref{eq:reversed-area} and
\eqref{eq:H-le-2f}, gives for every simple polygonal region with $k>0$
\begin{equation}
  2c-f=A(W(F))\leq\frac{H_{K(F)}(\partial F)^2}{4k}\leq\frac{f^2}{k},
  \label{eq:C1-chain}
\end{equation}
which is \eqref{eq:C1}.  For $k=0$, \eqref{eq:C1} reads $f^2\geq0$.  The
proof of \cite[Theorem~1.1]{Baker} uses the same two ingredients, edge reversal and a
Minkowski-type bound, but applies them to the union of the caps
$\conv(K\cup\{v_i\})$ rather than to $F$ itself; the form
\eqref{eq:C1-chain} is the one whose equality case we analyse.

\section{Equality polygons are fans}
\label{sec:fans}

\subsection{Reversal rigidity}

\begin{theorem}
\label{thm:reversal}
Let $F$ be a simple polygonal region with $D(F)=0$.  Then $k>0$; every
boundary edge of $F$ lies on a supporting line of $K=K(F)$; and the
pocket-reversed walk $W(F)$ traverses once, counterclockwise, the boundary of
the convex polygon
\begin{equation}
  D_F\defeq p+\lambda(K-p),\qquad \lambda=\frac fk ,
  \label{eq:reversed-homothet}
\end{equation}
for some point $p$.  If $F$ is convex, then $F=K=C$.  If $F$ is not convex,
then $\lambda>1$ and $p$ is unique.
\end{theorem}

\begin{proof}
We saw $k>0$ in \Cref{sec:intro}.  At equality both inequalities in
\eqref{eq:C1-chain} are equalities.  The second forces equality in every edge
inequality of \Cref{lem:kernel-halfplanes}: the line of each edge meets $K$.
The first forces, by \Cref{lem:walk-bound}, the walk $W(F)$ to traverse the
boundary of a translate of $\frac{H}{2k}K=\frac fkK$ once.  If $F$ is convex
then $F=C$ and $k=f$ by $f^2+kf=2kc$, so $K=F$.  If $F$ is not convex then
$c>f$, and $f^2+kf=2kc>2kf$ gives $f>k$, so $\lambda>1$; a translate
$t+\lambda K$ equals $p+\lambda(K-p)$ exactly for $p=t/(1-\lambda)$.
\end{proof}

\subsection{The fan normal form}

From now on let $F$ be a nonconvex equality polygon, $R=k/f=1/\lambda\in(0,1)$,
and let $p$ be the centre of \Cref{thm:reversal}.  For hull tips $v_i$ put
\begin{equation}
  U_i=p+R(v_i-p),\qquad
  M_i=p+\frac R{1+R}(v_i+v_{i+1}-2p),\qquad
  S_i=p+\frac1{1+R}(v_i+v_{i+1}-2p),
  \label{eq:stations}
\end{equation}
and, in coordinates centred at $p$,
\begin{equation}
  s_i=\dtp{v_i}{v_{i+1}},\qquad
  E_i=R(s_{i-1}+s_i)-\dtp{v_{i-1}}{v_{i+1}}.
  \label{eq:Ei}
\end{equation}

\begin{proof}[Proof of \Cref{thm:fan-intro}, direct part]
Take $p=0$.  Let $\gamma$ be the gap from $v=v_i$ to $w=v_{i+1}$, and let an
edge of $\gamma$ from $a$ to $b$ have outward normal $n$.  By
\Cref{thm:reversal} its line is $\{y:\inner ny=h_K(n)\}$.  The corresponding
edge of $\gamma^\dagger$, from $v+w-b$ to $v+w-a$, is an edge of $W(F)$ with
the same direction, so it lies on the supporting line of $D_F=\lambda K$ with
outward normal $n$, namely $\{y:\inner ny=\lambda h_K(n)\}$.  It is also the
half-turn image of the original edge about $\frac12(v+w)$, so its line is
$\{y:\inner ny=\inner n{v+w}-h_K(n)\}$.  Therefore
\[
  \inner n{v+w}=(1+\lambda)h_K(n),
  \qquad\text{that is}\qquad
  \inner nM=h_K(n)\quad\text{for}\quad M=\frac{v+w}{1+\lambda}
                                      =\frac R{1+R}(v+w).
\]
Every edge line of $\gamma$ passes through the one point $M$.  Consecutive
edges of a reduced boundary lie on distinct lines, so their common vertex is
$M$; with three or more edges two consecutive vertices would both equal $M$,
which is impossible.  Hence $\gamma$ has one edge or two.

If $\gamma=[v,w]$, its line contains $M$ and $\frac12(v+w)$, which are
distinct multiples of $v+w$ unless $v+w=0$; in either case the line passes
through $0=p$.  If $\gamma$ has two edges, their common vertex is $M=M_i$, and
$M_i$ is not on the line $vw$ because the boundary is reduced.  This is
\textup{(i)}.  No other point has property \textup{(i)}: since $F$ is not
convex, some gap has two edges, and its middle vertex
$M_i=p+\frac R{1+R}(v_i+v_{i+1}-2p)$ determines
$p=\bigl((1+R)M_i-R(v_i+v_{i+1})\bigr)/(1-R)$.

For \textup{(ii)}, note $M_i=\frac{2R}{1+R}\cdot\frac{v_i+v_{i+1}}2$ lies on the
open segment from $p$ to the midpoint of the chord, with
$\frac{2R}{1+R}\in(0,1)$.  Since $M_i\in F\subseteq C$ is not on the chord's
line, it lies strictly on the inner side of the chord, and so does $p$.  For a
single gap $p$ is on the chord's line.  Hence $p\in C$, and the single gaps are
exactly the hull edges whose lines contain $p$.  If $p\in\intr C$ there are
none.  If $p$ is in the relative interior of a hull edge, no other hull edge
line contains $p$, since otherwise $p$ would lie in two faces of $C$ and be a
vertex.  If $p$ is a vertex of $C$, exactly its two incident hull edges
contain it.

For \textup{(iii)}: in the reversed walk the double gap $\gamma_i$ becomes the
path $v_i\to S_i\to v_{i+1}$ with $S_i=v_i+v_{i+1}-M_i$, and a single gap stays
$[v_i,v_{i+1}]$.  So $\partial D_F$ is the closed path through the hull tips
and the points $S_i$, and $D_F$ is their convex hull; a flat tip is a
straight point of this path rather than a vertex.  Hence
$K=R\,D_F$ by \eqref{eq:reversed-homothet}.

For \textup{(iv)}: $D_F$ is convex and passes through $S_{i-1},v_i,S_i$ in
order, so
\[
  0\leq\dt{v_i-S_{i-1}}{S_i-v_i}
   =\frac1{(1+R)^2}\dt{Rv_i-v_{i-1}}{v_{i+1}-Rv_i}
   =\frac{E_i}{(1+R)^2}. \qedhere
\]
\end{proof}

A hull tip with $E_i=0$ is \emph{flat}: the point $U_i$ is then a straight
point of $\partial K$ and not a vertex of $K$.  A tip incident to a single gap
is never flat, by the turn formulas of \Cref{lem:turns} below.  The kernel
vertices are therefore the $M_i$ of the double gaps and the $U_i$ of the
nonflat tips.  We call $p$ an \emph{interior}, \emph{edge} or \emph{vertex}
centre according to \Cref{thm:fan-intro}\textup{(ii)}.

\begin{lemma}[Turn formulas]
\label{lem:turns}
In the setting of \eqref{eq:stations}, with $p=0$:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item the turn of the path $v_i\to S_i\to v_{i+1}$ at $S_i$ is
        $\frac{1-R}{1+R}s_i$;
  \item at a tip with two double gaps, the turn of the reversed path is
        $E_i/(1+R)^2$ and the turn of the hull polygon is
        $\dt{v_i-v_{i-1}}{v_{i+1}-v_i}=E_i+(1-R)(s_{i-1}+s_i)$;
  \item at a tip $v_i$ whose incoming gap is single, with $v_{i-1}=-qv_i$ and
        $q\geq0$, and whose outgoing gap is double, the turn of the reversed
        path is $\frac{1+q}{1+R}s_i>0$; symmetrically for an outgoing single
        gap;
  \item at a vertex centre $v_j=p$ the turn of the reversed path is
        $-\dt{v_{j-1}}{v_{j+1}}>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $S_i-v_i=\frac{v_{i+1}-Rv_i}{1+R}$ and $v_{i+1}-S_i=\frac{Rv_{i+1}-v_i}{1+R}$,
and $\dt{v_{i+1}-Rv_i}{Rv_{i+1}-v_i}=(1-R^2)s_i$.  (b) The first identity was
computed above; for the second, expand
$\dt{v_i-v_{i-1}}{v_{i+1}-v_i}=s_{i-1}+s_i-\dtp{v_{i-1}}{v_{i+1}}$.
(c) $\dt{(1+q)v_i}{S_i-v_i}=\frac{1+q}{1+R}\dt{v_i}{v_{i+1}}$.
(d) is the strict convexity of the hull at the vertex $p$.
\end{proof}

\subsection{The converse}

\begin{proposition}
\label{prop:converse}
Let $v_0,\dots,v_{m-1}$ be a strictly convex counterclockwise cyclic list of
points, $p\in\conv\{v_i\}$, $0<R<1$, and declare the gap $(v_i,v_{i+1})$
single exactly when $p$ lies on the line $v_iv_{i+1}$.  Assume $E_i\geq0$ at
every tip with two double gaps.  Let $F$ be the region bounded by the closed
path through the $v_i$ and, on the double gaps, the notches $M_i$.  Then $F$
is a simple polygonal region with $C(F)=\conv\{v_i\}$,
\[
  K(F)=p+R(D-p),\qquad f=\frac{2R}{1+R}\,c,\qquad k=Rf,
\]
where $D$ is the convex hull of the $v_i$ and the $S_i$, and
$D(F)=0$.
\end{proposition}

\begin{proof}
Take $p=0$.  A double gap has $s_i>0$, because $p\in C$ and $p$ is not on its
line; a single gap has $s_i=0$.

\emph{The reversed path is convex.}  Its vertices are the $v_i$ and the
$S_i$, and every turn is nonnegative by \Cref{lem:turns}.  At an interior
centre, list these vertices as $w_0,\dots,w_{N-1}$; their polar angles
$\theta_s$ about $p$ increase, with lifted increments in $(0,\pi)$ and total
increase $2\pi$, because $S_i$ is a positive combination of $v_i$ and
$v_{i+1}$.  The direction $\psi_s$ of the edge $w_s\to w_{s+1}$, which has
$p$ strictly on its left, satisfies $\theta_{s+1}<\psi_s<\theta_s+\pi$ for a
suitable lift.  Hence $\psi_{s+1}-\psi_s\in(-\pi,\pi)$, and since the exterior
angle at $w_{s+1}$ lies in $[0,\pi)$ and is congruent to $\psi_{s+1}-\psi_s$
modulo $2\pi$, the two are equal.  The exterior angles therefore sum to
$\psi_N-\psi_0=2\pi$, and a closed polygon with exterior angles in $[0,\pi)$
summing to $2\pi$ bounds a convex polygon, traversed once.

At an edge centre the single gap $v_k\to v_{k+1}$ passes through $p$, so its
polar increment is exactly $\pi$ and its direction is
$\psi_k=\theta_{k+1}=\theta_k+\pi$.  Thus $\theta_{s+1}\leq\psi_s\leq\theta_s+\pi$
for every edge, with equality only at this one.  The increment of the
direction at $v_k$ lies in $(\theta_k-\theta(S_{k-1}),\pi)$ and at $v_{k+1}$ in
$(\theta(S_{k+1})-\theta_{k+1},\pi)$, $\theta(S)$ denoting the polar angle of the
path vertex $S$, both inside $(0,\pi)$, and the argument
above applies verbatim.

At a vertex centre $p=v_j$ the polar angle of $p$ itself is undefined.  List
the other vertices of the path as $w_0=v_{j+1},w_1,\dots,w_N=v_{j-1}$.  Their
polar angles increase, with increments in $(0,\pi)$, by a total equal to the
angle $\gamma\in(0,\pi)$ of $C$ at its vertex $p$.  The edge $p\to w_0$ has
direction $\theta(w_0)$, the edge $w_N\to p$ has direction $\theta(w_N)+\pi$,
and every edge $w_s\to w_{s+1}$ has $p$ strictly on its left, so that
$\theta(w_{s+1})<\psi_s<\theta(w_s)+\pi$.  Hence the increment of the direction
is $\psi_0-\theta(w_0)\in(\theta(w_1)-\theta(w_0),\pi)$ at $w_0$ and
$\theta(w_N)+\pi-\psi_{N-1}\in(\theta(w_N)-\theta(w_{N-1}),\pi)$ at $w_N$; at
the intermediate vertices it lies in $(-\pi,\pi)$, as before; and at $p$, where
the direction passes from $\theta(w_N)+\pi$ to $\theta(w_0)+2\pi$, it is
$\pi-\gamma\in(0,\pi)$, in accordance with the positive turn
$-\dt{v_{j-1}}{v_{j+1}}$ of \Cref{lem:turns}(d).  In each case the lifted
increment equals the exterior angle, and the increments sum to $2\pi$, since
the direction returns to the lift $\theta(w_0)+2\pi$ of the edge $p\to w_0$.  So
in all three cases the reversed path is $\partial D$.

\emph{$F$ is simple, with hull $\conv\{v_i\}$.}  The double gap
$v_i\to M_i\to v_{i+1}$ lies in the closed angular sector of $p$ spanned by
$v_i$ and $v_{i+1}$ and meets its bounding rays only at $v_i$ and $v_{i+1}$,
because $M_i$ is interior to the sector.  Distinct sectors have disjoint
interiors, and single gaps run along the lines through $p$ that bound the
sectors.  So the path is simple.  Each $M_i$ lies on the open segment from $p$
to the midpoint of $[v_i,v_{i+1}]$, inside $\conv\{v_i\}$, so
$C(F)=\conv\{v_i\}$.

\emph{The kernel.}  The edge $M_i\to v_{i+1}$ has vector
$\frac{v_{i+1}-Rv_i}{1+R}$, parallel to and codirected with the edge
$U_i\to M_i$ of $RD$, and passes through $M_i$; so the two lie on one
oriented line.  Likewise the edge $v_i\to M_i$ lies on the oriented line of
the edge $M_i\to U_{i+1}$, and a single gap $v_i\to v_{i+1}$ on the oriented
line of $U_i\to U_{i+1}$, which passes through $p$.  So the closed inward
half-planes of the edges of $F$ are exactly those of the edges of $RD$, and
their intersection is $RD$, which has nonempty interior.  By
\Cref{lem:kernel-halfplanes}, $K(F)=RD$.

\emph{The areas.}  The part of $F$ in the sector of a double gap is the union
of the triangles $\conv\{p,v_i,M_i\}$ and $\conv\{p,M_i,v_{i+1}\}$, of total
area $\frac12\bigl(\dt{v_i}{M_i}+\dt{M_i}{v_{i+1}}\bigr)=\frac{R}{1+R}s_i$,
while the hull sector has area $\frac12s_i$ and the sector of $D$ has area
$\frac1{1+R}s_i$.  Single gaps contribute nothing.  Summing,
$f=\frac{2R}{1+R}c$, $\area D=\frac{2}{1+R}c$ and $k=R^2\area D=Rf$.  Then
\[
  f^2+kf-2kc=\frac{4R^2c^2}{(1+R)^2}(1+R)-\frac{4R^2c^2}{1+R}=0.\qedhere
\]
\end{proof}

\Cref{thm:fan-intro} is the combination of the direct part and
\Cref{prop:converse}.  We record two consequences.

\begin{corollary}
\label{cor:fan-consequences}
Let $F$ be a nonconvex equality polygon with ratio $R$, $m$ hull tips, $s$
single gaps and $\phi$ flat tips.  Then $F$ has $n=2m-s$ boundary vertices
and $k_0=n-\phi$ kernel vertices; each kernel edge line carries one or two
boundary edges of $F$; and $f=\frac{2R}{1+R}c$, $k=Rf$.
\end{corollary}

\begin{proof}
The boundary vertices are the $m$ tips and the $m-s$ notches.  The kernel
vertices are the $m-s$ notches and the $m-\phi$ nonflat $U_i$.  By the proof
of \Cref{prop:converse}, the edge $v_i\to M_i$ lies on the line of the kernel
edge $M_i\to U_{i+1}$, the edge $M_i\to v_{i+1}$ on the line of $U_i\to M_i$,
and a single gap on the line of $U_i\to U_{i+1}$.  At a flat tip $v_i$ the
kernel edges $M_{i-1}\to U_i$ and $U_i\to M_i$ form one straight kernel side,
which therefore carries the two boundary edges $v_{i-1}\to M_{i-1}$ and
$M_i\to v_{i+1}$; every other kernel side carries one boundary edge.  The
area relations were proved in \Cref{prop:converse}, and they apply because
$F$ is the region of \Cref{prop:converse} built from its own data.
\end{proof}

\subsection{Existence with prescribed flat tips}

A \emph{strict type} of a nonconvex equality polygon is the cyclic word
recording, for each hull tip, whether it is flat, and for each gap, whether
it is single or double, together with the centre class.  The following
feasibility statement is used to produce targets in \Cref{sec:dictionary}.

\begin{proposition}
\label{prop:feasibility}
A tip incident to a single gap is nonflat.  Subject to this:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item for an interior centre with $m=3$ there is no flat tip; with $m=4$
        the flat tips form a subset of a pair of consecutive tips, and every
        such subset occurs; with $m\geq5$ every subset of tips occurs;
  \item for an edge centre with $h=m-1$ double gaps, if $h=2$ the internal
        tip is nonflat, and if $h\geq3$ every subset of the internal tips
        occurs;
  \item for a vertex centre with $h=m-2$ double gaps, every subset of the
        internal tips occurs.
\end{enumerate}
For every boundary-centre type every $R\in(0,1)$ occurs; for an edge centre
the distances $\lvert v_0-p\rvert$, $\lvert v_h-p\rvert$ of the two ends of the
single gap may have any ratio.
\end{proposition}

\begin{proof}
Write $v_i=r_iu_i$ about $p=0$ with unit vectors $u_i$, $d_i=1/r_i$, and
angular increments $\alpha_i$ from $u_i$ to $u_{i+1}$.  Since
$s_i=r_ir_{i+1}\sin\alpha_i$ and
$\dt{v_{i-1}}{v_{i+1}}=r_{i-1}r_{i+1}\sin(\alpha_{i-1}+\alpha_i)$,
\begin{equation}
  \frac{E_i}{r_{i-1}r_ir_{i+1}}
  =R\bigl(d_{i+1}\sin\alpha_{i-1}+d_{i-1}\sin\alpha_i\bigr)
   -d_i\sin(\alpha_{i-1}+\alpha_i).
  \label{eq:E-polar}
\end{equation}
A flat tip therefore has $\alpha_{i-1}+\alpha_i<\pi$.  For $m=3$ at an
interior centre every two consecutive increments sum to more than $\pi$.  For
$m=4$, two opposite flat tips would give total angle less than $2\pi$.  For an
edge centre with $h=2$, $\alpha_0+\alpha_1=\pi$.  Single-gap tips are nonflat
by \Cref{lem:turns}(c).  This proves the restrictions.

\emph{Boundary centres.}  Use the span $\gamma=\pi$ (edge centre) or
$\gamma=\pi/2$ (vertex centre) with equal increments $\alpha=\gamma/h$.  With
all internal tips flat, \eqref{eq:E-polar} becomes
$2\cos\alpha\,d_i=R(d_{i-1}+d_{i+1})$ for $0<i<h$, with prescribed endpoint
values $d_0,d_h>0$.  The nearest-neighbour operator $T$ on $h-1$ sites with
zero boundary values has spectral radius $2\cos(\pi/h)$, and
$2\cos\alpha>2R\cos(\pi/h)$ when $h\geq3$ in the edge case and for all $h$ in
the vertex case.  So $d=(2\cos\alpha-RT)^{-1}R\,b$, where $b$ carries the
endpoint values, is given by a Neumann series with nonnegative terms and is
strictly positive.  Prescribing small positive right-hand sides at the tips
that are to be nonflat changes $d$ continuously, so the other patterns occur
too.  The hull turns $E_i+(1-R)(s_{i-1}+s_i)$ at the internal tips are
positive; at an end tip, say $v_0$, whose other neighbour along the single gap
is $v_{-1}=-qv_0$ with $q\geq0$ ($q=0$ when $v_{-1}=p$), the hull turn is
$\dt{(1+q)v_0}{v_1-v_0}=(1+q)s_0>0$, and at a vertex centre the hull turn at
$p$ is $\dt{p-v_h}{v_0-p}=\dtp{v_0}{v_h}=r_0r_h\sin\gamma>0$.  So the list
is strictly convex, and \Cref{prop:converse} applies.  The values of $R$ and of
$d_0/d_h$ were arbitrary.  For an edge centre with $h=2$ the internal tip is
nonflat and nothing is solved: for any two increments with
$\alpha_0+\alpha_1=\pi$, any radii and any $R\in(0,1)$,
$E_1=R(s_0+s_1)-\dtp{v_0}{v_2}=R(s_0+s_1)>0$, since $v_0$ and $v_2$ lie on
opposite rays from $p$; the hull turns are positive by the formulas above, so
\Cref{prop:converse} applies; so here too every $R$ and every endpoint ratio
occur.

\emph{Interior centres, $m\geq5$.}  The regular $m$-gon about $p$ with
$R=\cos(2\pi/m)>0$ has every tip flat, since then
$E_i=2r^2\sin(2\pi/m)\bigl(R-\cos(2\pi/m)\bigr)=0$.  To make a proper subset
$S$ flat, replace $R$ by $R+t$ with small $t>0$; the right-hand side of
\eqref{eq:E-polar} becomes $t\,g_i$ with $g_i>0$.  Solve the equations on $S$
for $d+\delta d$, $\delta d=0$ off $S$.  Writing $\delta d_i=d_iq_i$, the
equations take the form
$q_i-\bigl(w_iq_{i+1}+(1-w_i)q_{i-1}\bigr)=t\,g_i/(d_i\sin(\alpha_{i-1}+\alpha_i))+O(t\lvert q\rvert)$
with weights $w_i\in(0,1)$ and $\alpha_{i-1}+\alpha_i<\pi$, so the discrete
maximum principle gives a unique small solution with $q>0$ on $S$.  Off $S$
the right-hand side changes by
$R\bigl(\delta d_{i+1}\sin\alpha_{i-1}+\delta d_{i-1}\sin\alpha_i\bigr)\geq0$
and stays at least $t g_i>0$.

\emph{Interior centres, $m=4$.}  Use increments
$\pi/2,\pi/3,\pi/2,2\pi/3$.  Tips $1$ and $2$ have
$\alpha_{i-1}+\alpha_i=5\pi/6<\pi$.  For small $R>0$, solve the two flat
equations for $d_1,d_2$ with $d_0,d_3$ fixed; the solution is positive and
$O(R)$.  At tips $0$ and $3$, $\sin(\alpha_{i-1}+\alpha_i)=\sin(7\pi/6)<0$, so
their residuals are positive.  Subsets of $\{1,2\}$ are obtained as before.
For $m=3$ any triangle with $p$ in its interior and any $R\in(0,1)$ works,
since then every $E_i>0$.
\end{proof}

\section{The Hausdorff closure of the equality locus}
\label{sec:HC}

\subsection{Fans and stars}

\begin{definition}[Fan region]
\label{def:fan-region}
The data are a compact convex set $C\subset\R^2$ with nonempty interior, a
point $p\in C$ and a number $0<R<1$, such that
\begin{enumerate}[label=\textup{(V)}]
  \item $V\defeq\ext C\setminus\{p\}$ has no accumulation point other than
        $p$.
\end{enumerate}
Order $V$ by the direction of $v-p$, counterclockwise; since $p\in C$ this is
also the order along $\partial C$.  If $p\in\intr C$, then $V$ is finite and
cyclically ordered.  If $p\in\partial C$, the directions of $C\setminus\{p\}$
form an arc of length at most $\pi$ and $V$ is linearly ordered along it;
each end of the order is either \emph{radial}, when $\partial C$ contains a
nondegenerate segment from $p$ in the bounding direction whose outer endpoint
is the first (respectively last) element of $V$, or \emph{curved}, when $V$
has no first (respectively last) element and accumulates at $p$ from that
side.  If $p$ is in the relative interior of an edge $[b,a]$ of $C$ (an
\emph{edge centre}), both ends are radial and $V$ is finite; otherwise
$p\in\ext C$ is a \emph{vertex centre}, and $V$ may be finite or have order
type $\omega$, $\omega^*$ or $\mathbb Z$.

Two points of $\ext C$ that are consecutive along $\partial C$ form a
\emph{radial pair} if $p$ lies on the line through them, and a
\emph{nonradial pair} otherwise.  The radial pairs are the pair $(a,b)$ at an
edge centre and, at a vertex centre, the pairs $(v_{\rm last},p)$ and
$(p,v_{\rm first})$ for each radial end.  For each nonradial pair $(v,w)$, in
this order, put
\[
  M(v,w)=p+\frac{R}{1+R}(v+w-2p),\qquad S(v,w)=p+\frac{1}{1+R}(v+w-2p).
\]
Impose, at every $v_i\in V$ whose two neighbours both exist and form
nonradial pairs with it,
\begin{equation}
  R\bigl(\dtp{v_{i-1}}{v_i}+\dtp{v_i}{v_{i+1}}\bigr)-\dtp{v_{i-1}}{v_{i+1}}\geq0 .
  \label{eq:fan-turn}
\end{equation}
The \emph{fan region} is the closure $F$ of the union, over all nonradial
pairs $(v,w)$, of the two triangles $\conv\{p,v,M(v,w)\}$ and
$\conv\{p,M(v,w),w\}$.
Every radial portion of $\partial C$, namely the segment $[b,a]$ at an edge
centre, and the segment $[p,v_{\rm first}]$ or $[v_{\rm last},p]$ at a radial
end of a vertex centre, is an edge of one of these triangles; at a curved end the closure
adds only the point $p$.  The fan is \emph{finite} if $V$ is finite.
\end{definition}

A finite fan region is exactly the equality polygon of
\Cref{prop:converse} built from the tips $V$ (and $p$ at a vertex centre):
its single gaps are the radial pairs and \eqref{eq:fan-turn} is
$E_i\geq0$.

\begin{definition}[Stars]
\label{def:stars}
A \emph{star} is a union of segments $[p,t_1]\cup\dots\cup[p,t_q]$ whose
convex hull has positive area, of one of the following four kinds: $q=3$ and
$t_1,t_2,t_3$ are the vertices of a triangle containing $p$ in its interior;
$q=4$ and the $t_i$ lie one on each of two pairs of opposite rays from $p$;
$q=3$, $t_1,t_3$ are the ends of a segment containing $p$ in its relative
interior, and $t_2$ is off its line; $q=2$ and $t_1,t_2$ lie on two
noncollinear rays from $p$.
\end{definition}

\begin{theorem}
\label{thm:HC}
Let $\mathcal E$ be the set of equality polygons, regarded as compact subsets
of the plane, and let $\overline{\mathcal E}$ be its closure for the
Hausdorff distance.  Then $\overline{\mathcal E}$ consists exactly of the
points, the segments, the compact convex sets with nonempty interior, the
fan regions of \Cref{def:fan-region}, and the stars of \Cref{def:stars}.
In particular, a simple polygonal region that is a Hausdorff limit of
equality polygons, with no bound on their numbers of vertices, is an equality
polygon.
\end{theorem}

The proof occupies \Cref{sec:HC-facts,sec:HC-limits,sec:HC-realization} and is assembled
at the end of \Cref{sec:HC-realization}.

\subsection{Two facts about convex polygons}
\label{sec:HC-facts}

For convex polygons $A,B$ with nonempty interior write $a=\area A$,
$b=\area B$ and
\[
  M(A,B)=\tfrac12H_B(\partial A)=\tfrac12\sum_{E\subset\partial A}\lvert E\rvert h_B(n_E),
\]
the mixed area $V(A,B)$ \cite[Lemma~2.1]{Baker}.  It is symmetric, monotone in
each argument and Minkowski bilinear, and $M(A,A)=a$ (see
\cite[\S5.1]{Schneider}); for polygons we include the short proof.  Let
$u_1,\dots,u_N$, $N\geq3$, be unit vectors in counterclockwise order, indices
mod $N$, containing the outer edge normals of the polygons concerned, with
consecutive angles $\theta_i\in(0,\pi)$ from $u_i$ to $u_{i+1}$.  Let $P$ be a
convex polygon, possibly a segment or a point, and $h_i=h_P(u_i)$ (a segment
counts as having the two edge normals of its line, both among the $u_i$, and we
use $M(P,Q)=\frac12\sum_i\ell_i(P)h_Q(u_i)$, with $\ell_i(P)$ as below, as the
definition of $M$ when $P$ has empty interior).  No edge
normal of $P$ lies strictly between $u_i$ and $u_{i+1}$, so one vertex of $P$
lies on both lines $\{\inner{u_i}x=h_i\}$ and $\{\inner{u_{i+1}}x=h_{i+1}\}$,
and it ends the face of $P$ with normal $u_i$; solving for the two ends of that
face, its length is
\[
  \ell_i(P)=\frac{h_{i-1}-h_i\cos\theta_{i-1}}{\sin\theta_{i-1}}
  +\frac{h_{i+1}-h_i\cos\theta_i}{\sin\theta_i}=(\mathsf Sh)_i,
\]
where $\mathsf S$ is the symmetric matrix with $\mathsf S_{i,i+1}=\mathsf S_{i+1,i}=
1/\sin\theta_i$, $\mathsf S_{ii}=-\cot\theta_{i-1}-\cot\theta_i$ and all other
entries $0$.  Faces of length $0$ contribute nothing, so
$M(P,Q)=\frac12\sum_i\ell_i(P)h_Q(u_i)=\frac12h_Q^{\mathsf T}\mathsf Sh_P$, and
summing the triangles from the origin over the faces gives
$\area P=\frac12h_P^{\mathsf T}\mathsf Sh_P$.  Hence $M$ is symmetric and
$M(P,P)=\area P$; it is linear in $h_Q$, and $h_{Q+Q'}=h_Q+h_{Q'}$,
$h_{\lambda Q}=\lambda h_Q$ for $\lambda\geq0$, so it is Minkowski bilinear; and
since $\ell_i\geq0$ and $Q\subseteq Q'$ gives $h_Q\leq h_{Q'}$, it is monotone in
$Q$, and by symmetry in $P$.  Along a path of polygons with these normals whose
support numbers are piecewise linear, the derivative of the area is
$\sum_i\ell_i\,\dot h_i$.
Let $r(A,B)=\sup\{q:x+qB\subseteq A\text{ for some }x\}$
and $R_{\rm out}(A,B)=\inf\{q:A\subseteq x+qB\text{ for some }x\}$.

\begin{lemma}[Relative inradius]
\label{lem:inradius}
With $M=M(A,B)$,
\[
  M^2\geq ab,\qquad
  r(A,B)\geq\frac{M-\sqrt{M^2-ab}}{b},\qquad
  R_{\rm out}(A,B)\leq\frac{M+\sqrt{M^2-ab}}{b}.
\]
\end{lemma}

\begin{proof}
For $0\leq q\leq r=r(A,B)$ let $A_q=\{x:x+qB\subseteq A\}$, the convex polygon
$\bigcap_E\{x:\inner{n_E}x\leq h_A(n_E)-q\,h_B(n_E)\}$.  Between the finitely
many values of $q$ at which its active sides change, its support numbers
decrease at rates $h_B(n_E)$, so $\frac{d}{dq}\area{A_q}=-2M(A_q,B)$.  Since
$A_q+qB\subseteq A$, monotonicity and bilinearity give
$M(A_q,B)+qb\leq M$.  Integrating from $0$ to $r$, and using
$\area{A_r}=0$, gives $a\leq2rM-r^2b$.  So the quadratic $bq^2-2Mq+a$ is
nonpositive at $q=r$; it has real roots, $M^2\geq ab$, and $r$ is at least
the smaller root.  Applying this to $(B,A)$ and using
$R_{\rm out}(A,B)=1/r(B,A)$ gives the last inequality.
\end{proof}

\begin{lemma}[Gauge]
\label{lem:gauge}
Let $F$ be an equality polygon whose hull has an inscribed triangle of
maximal area equal to the triangle with vertices $0,(1,0),(0,1)$.  Let $o$ be
the incentre of a maximal-area triangle inscribed in $K=K(F)$, $R=k/f$ and
$B=(K-o)/R$.  Then $\frac12\leq c\leq2$, $b\defeq\area B=f/R\in[\frac12,4]$,
$B$ contains the disc of radius $\rho=1/(24\sqrt2)$ about $0$,
$\operatorname{diam}B\leq8\sqrt2$, and $\partial F$ has length at most
$2b/\rho$.
\end{lemma}

\begin{proof}
A convex body lies in the triangle of area $4\cdot\frac12=2$ bounded by the
parallels to the sides of a maximal inscribed triangle through the opposite
vertices; so $c\leq2$, and its minimal width is at least $1/\sqrt2$.  By
\Cref{cor:fan-consequences} (or trivially if $F$ is convex),
$f=\frac{2R}{1+R}c$, so $b=\frac{2c}{1+R}\in[\frac12,4]$ and $k=R^2b$.  If
$[y_1,y_2]\subseteq K$ has length $d$ and direction $t$, translate so that
$y_1=0$: then $H_{[0,y_2]}(\partial F)=\sum_e\max(0,d\,\dt te)$ is at least
$d$ times the range of the projection of $\partial F$ on $t^\perp$, which is
at least $1/\sqrt2$; and it is at most $H_K(\partial F)=2f$.  So
$\operatorname{diam}K\leq2\sqrt2f$.  A maximal triangle in $K$ has area at
least $k/4$ and so inradius at least $\frac{2(k/4)}{3\operatorname{diam}K}\geq
\frac{k}{12\sqrt2f}$.  Dividing by $R$, $B$ contains the disc of radius
$\frac{k}{12\sqrt2Rf}=\frac1{12\sqrt2}\geq\rho$ about $0$, and
$\operatorname{diam}B\leq2\sqrt2f/R\leq8\sqrt2$.  Finally
$H_B(\partial F)=H_K(\partial F)/R=2b$, while $h_B\geq\rho$, so the length is
at most $2b/\rho$.
\end{proof}

\subsection{Limits of equality polygons}
\label{sec:HC-limits}

Let $P_j$ be equality polygons converging in Hausdorff distance to a compact
set $L$.

\emph{Degenerate hull.}  If $\conv L$ has zero area, $L$ is a compact
connected subset of a line (a Hausdorff limit of connected sets is
connected), so a point or a segment.

\emph{The gauge.}  Otherwise maximal-area triangles of $C(P_j)$ converge,
along a subsequence, to a nondegenerate triangle, and the affine maps $g_j$
sending them to the standard triangle converge to an invertible map $g$, with
$g_j(P_j)\to g(L)$.  The classes in \Cref{thm:HC} are invariant under
invertible affine maps: convexity, extreme points, $M(v,w)$ and $S(v,w)$, and
the four star patterns are affinely natural, and \eqref{eq:fan-turn} is
multiplied by the determinant of the linear part.  So we may assume that the
$P_j$ satisfy the normalization of \Cref{lem:gauge}.

\emph{Compactness.}  With the notation of \Cref{lem:gauge} for $P_j$, pass to
a subsequence with $R_j\to r\in[0,1]$, $b_j\to b_*\in[\frac12,4]$, and $C_j\to
C$, $o_j\to o$, $B_j\to B$ in Hausdorff distance (Blaschke selection), $B$
containing the disc of radius $\rho$.  If $P_j$ is not convex,
\Cref{thm:reversal} says that the pocket-reversed walk of $P_j$ traverses
$\partial D_j$ once, where $D_j=t_j+B_j$ for a translation $t_j$; for convex
$P_j$ put $D_j=P_j$.  Parametrize the original boundary $w_j$ and the
reversed walk $d_j$ by normalized arclength on $[0,1]$, starting at a common
hull tip; their Lipschitz constants are at most $2b_j/\rho$.  By the
Arzel\`a--Ascoli theorem pass to uniformly convergent subsequences
$w_j\to w$, $d_j\to d$, and to a Hausdorff limit $S\subseteq[0,1]$ of the
closed sets $S_j$ of parameters of hull tips.

Reversing a unit-speed chain is its reflected parametrization in reverse
time, so on each gap $(\alpha_j,\beta_j)$ of $S_j$,
$d_j(s)=d_j(\alpha_j)+d_j(\beta_j)-w_j(\alpha_j+\beta_j-s)$, while
$d_j=w_j$ on $S_j$.  For a complementary interval $(\alpha,\beta)$ of $S$, the
gaps of $S_j$ containing a fixed $s\in(\alpha,\beta)$ have endpoints
converging to $\alpha,\beta$.  Passing to the limit,
\begin{equation}
  d=w\ \text{on }S,\qquad
  d(s)=v+v'-w(\alpha+\beta-s)\ \text{on }(\alpha,\beta),\quad
  v=d(\alpha),\ v'=d(\beta).
  \label{eq:limit-relations}
\end{equation}
The image of $d$ is $\partial D$, where $D$ is the limit translate of $B$,
traversed once counterclockwise with possible pauses.  The contact set
$T=d(S)$ satisfies
\begin{equation}
  C=\conv T\subseteq D,\qquad T\subseteq\partial C\cap\partial D.
  \label{eq:contacts}
\end{equation}
The limit kernel is $K=o+rB$.

\emph{Ratio one.}  If $r=1$, then $f_j=\frac{2R_j}{1+R_j}c_j$ and $k_j=R_jf_j$
both tend to $\area C$; since $K_j\subseteq P_j\subseteq C_j$, the limits
satisfy $K\subseteq L\subseteq C$ with $\area K=\area C$, so $L=C$.

\emph{Ratio below one.}  If $r<1$, there is a unique $p$ with
\begin{equation}
  K=p+r(D-p),
  \label{eq:limit-homothety}
\end{equation}
($K=\{p\}$ if $r=0$), and $p\in D$ because $D$ contains its image under this
contraction.  The centres of $P_j$ converge to $p$.  Write $n_u$ for the
clockwise rotation of a vector $u$, keeping its length.  The curves $w,d$ are
Lipschitz, hence absolutely continuous, and the signed area of $w$ is
$\frac12\int n_{w'}\cdot w$, which is the limit of the signed areas because
$w_j'\to w'$ weakly-$*$ in $L^\infty$ under a common Lipschitz bound.  For
$x\in K$ choose $x_j\in K_j$ with $x_j\to x$; every edge of $P_j$ has $K_j$ on
its left, so $\int_I n_{w_j'}\cdot(w_j-x_j)\geq0$ for every parameter interval
$I$, and in the limit $\int_In_{w'}\cdot(w-x)\geq0$.  Differentiating, first
for $x$ in a countable dense subset of $K$ and then by continuity in $x$,
\begin{equation}
  n_{w'}\cdot w\geq h_K(n_{w'})\qquad\text{almost everywhere.}
  \label{eq:pointwise-support}
\end{equation}
By \eqref{eq:limit-relations} the velocities of $w$ and $d$ have the same
distribution: on each gap they differ by the reversal of the parameter, and on
$S$ two Lipschitz maps that agree have equal derivatives almost everywhere.
Hence $\int h_K(n_{w'})=\int h_K(n_{d'})=r\int h_D(n_{d'})=2r\area D=2rb_*$,
the translation term integrating to zero over the closed curve $d$.  The left
side of \eqref{eq:pointwise-support} integrates to $2\lim f_j=2rb_*$.  So
\eqref{eq:pointwise-support} is an equality almost everywhere.  In coordinates
centred at $p$, where $h_K=r\,h_D$ and $n_{d'}\cdot d=h_D(n_{d'})$ almost
everywhere, this says:
\begin{align}
  n_{d'}\cdot d&=0\quad\text{a.e.\ on }S,
  \label{eq:radial-on-S}\\
  n_{d'}\cdot\Bigl(d-\frac{v+v'}{1+r}\Bigr)&=0\quad\text{a.e.\ on a gap }(\alpha,\beta).
  \label{eq:gap-corner}
\end{align}
By \eqref{eq:gap-corner}, away from $S^*=(v+v')/(1+r)$ the direction of
$d-S^*$ has zero derivative almost everywhere, hence is locally constant.  As
$d$ moves monotonically along $\partial D$, the image of a gap is a straight
segment, or two straight segments meeting at $S^*$, or a point.  A straight
nonconstant gap lies on a line through $S^*$ and $\frac12(v+v')$, hence
through $p$.  On a gap with corner $S^*$, by \eqref{eq:limit-relations} the
original curve $w$ runs $v\to\frac{r}{1+r}(v+v')\to v'$, and $p$ lies on the
inner side of the chord $[v,v']$, because $S^*$ lies beyond the chord.

\emph{The centre lies in $C$.}  Otherwise a line strictly separating $p$ from
$C=\conv T$ cuts off a cap of $D$ containing $p$ and no contact point.  Its
boundary arc lies inside one complementary arc of the contact set, whose
chord has $p$ strictly on its outer side.  This contradicts the description
of gaps just obtained.

\begin{lemma}[Outermost radial position]
\label{lem:outermost}
Let $D$ be a compact convex set with nonempty interior, $p\in D$, and $u$ a
direction with $D\cap\{p+tu:t\geq0\}=[p,p+t^*u]$, $t^*>0$.  For directions
$u'$ in the cone of $D$ at $p$ let $\varrho(u')=\max\{t\geq0:p+tu'\in D\}$.
Then $\varrho(u')\to t^*$ as $u'\to u$ through that cone.
\end{lemma}

\begin{proof}
If $p+t_ku_k'\in D$ with $u_k'\to u$ and $t_k\to t$, then $p+tu\in D$, so
$t\leq t^*$.  Conversely, for $q\in\intr D$ the segment $[p+t^*u,q]$ lies in
$D$, and its points near $p+t^*u$ have directions from $p$ filling a one-sided
neighbourhood of $u$ in the cone, at distances tending to $t^*$.
\end{proof}

\emph{Local finiteness.}  Keep $r<1$ and $p=0$.  A contact $v\neq p$ at which
no supporting line of $D$ passes through $p$ is isolated in $T$.  Indeed, an
open arc of contacts without such a supporting line is impossible: by
\eqref{eq:radial-on-S} the curve would have zero velocity almost everywhere
there (a complementary interval with image in that arc is constant, since
$\partial D$ is traversed once), and an absolutely continuous curve cannot
traverse an arc with zero velocity.  If contacts accumulated at $v$, there
would be complementary arcs with distinct ends $v_j,w_j\to v$.  For large $j$
such an arc is not straight: a straight nonconstant arc lies on a line through
$p$, a segment of $\partial D$ on a line through $p$ lies on a supporting line
of $D$ through $p$ (if $p\in\intr D$ such a line meets $\partial D$ in two
points only), there are at most two such lines, and in the limit $v$ would lie
on one of them.  So the arcs have corners $S^*_j=(v_j+w_j)/(1+r)\in D$, which
tend to $\frac2{1+r}v$, a point of $D$ strictly beyond $v$ on its ray, and
every supporting line of $D$ at $v$ would pass through $p$.  At a nonzero point
$v^*$ of a bounding ray of the cone of $D$ at $p$, discard the at most two
contacts on the bounding rays themselves; the others lie on $\partial D$ in
interior directions $u_k\to u$, and by \Cref{lem:outermost} $v^*$ is the
outermost point of $D$ on the bounding ray.  A complementary arc between two of
the remaining contacts is not straight, since a segment of $\partial D$ on a
line through $p$ lies on a bounding ray and its ends would be discarded
contacts; so arcs between nearby contacts again produce corners tending to
$\frac2{1+r}v^*\in D$, beyond $v^*$, a contradiction.  Consequently
$V=\ext C\setminus\{p\}$ satisfies (V).  An intermediate contact on the open
chord of a nonradial pair is impossible: the chord's line would support $D$,
a complementary arc on it would by \eqref{eq:gap-corner} contain $p$, and an
interval of contacts on it would contradict \eqref{eq:radial-on-S}.  So
between consecutive extreme points of $C$ the walks are exactly the two
reversed pieces through $S(v,v')$ and the two original pieces through
$M(v,v')$, with $R=r$.

\emph{The region, $0<r<1$.}  Convexity of $D$ at a tip with two nonradial
neighbours is \eqref{eq:fan-turn}, by \Cref{lem:turns}(b).  Choose centres
$p_j\to p$ of $P_j$; each $P_j$ is the union of the segments from $p_j$ to its
boundary, so $L$ is the union of the segments from $p$ to the image of $w$,
which is the fan region of $(C,p,r)$.  This proves that every limit with
$0<r<1$ and nondegenerate hull is a fan region.

\emph{Ratio zero.}  If $r=0$, \eqref{eq:gap-corner} says that every
nonradial original piece passes through $p$, and convexity of $D$ at a tip
with two nonradial neighbours, whose reversed corners are $v_{i-1}+v_i$ and
$v_i+v_{i+1}$, reads
\begin{equation}
  \dtp{v_{i-1}}{v_{i+1}}\leq0 .
  \label{eq:ratio-zero}
\end{equation}
At an interior centre every two consecutive angular increments therefore sum
to at least $\pi$; with $q$ increments, summing over consecutive pairs gives
$q\pi\leq4\pi$, so $q\leq4$, with equality only for two pairs of opposite
rays, and $q=3$ gives a triangle containing $p$ in its interior.  At a
boundary centre the span is at most $\pi$; four positions would violate
\eqref{eq:ratio-zero} at the second or third, three positions force the outer
two to be antipodal, and two positions lie on noncollinear rays because $C$
has interior.  As $f_j=\frac{2R_j}{1+R_j}c_j\to0$, the limit $L$ is the union
of the segments from $p$ to these points: a star.

\subsection{Realization}
\label{sec:HC-realization}

\emph{Convex sets, points and segments} are Hausdorff limits of convex
polygons, which are equality polygons; points and segments are limits of thin
triangles.

\emph{Finite fan regions} are equality polygons by \Cref{prop:converse}.

\emph{Infinite fan regions.}  Then $p$ is a vertex centre and $V$ accumulates
at $p$.  Truncate $V$ to a finite interval of consecutive elements, keep $p$
as a tip, and close through $p$ by two single gaps; if an end of the list is
radial, keep its outer element.  The noncentral angular span of a truncation is
less than $\pi$, since two opposed extreme points would put $p$ in the
interior of an edge.  Condition \eqref{eq:fan-turn} persists at the internal
tips, and the new end tips have single gaps and need no condition.  By
\Cref{prop:converse} the truncations are equality polygons, and they converge
to the fan region, because the omitted parts lie in discs about $p$ with radii
tending to zero.

\emph{Stars.}  Take the four configurations of \Cref{def:stars} as hull tips
about $p$, with every gap double except the single gaps forced by the centre
class, and $R\to0$.  For the triangle the quantities
$-\dtp{v_{i-1}}{v_{i+1}}$ are positive, so $E_i>0$ for every $R>0$; for the
four opposite rays they vanish, so $E_i=R(s_{i-1}+s_i)>0$; for the
edge-centre triple the one bilateral tip has
$\dtp{v_{i-1}}{v_{i+1}}=0$; for two rays there is no bilateral tip.  By
\Cref{prop:converse} these are equality polygons, and as $R\to0$ the notches
tend to $p$, so the regions tend to the stars.

\begin{proof}[Proof of \Cref{thm:HC}]
The preceding subsections show that every limit is of the listed form and
that every listed set is a limit.  For the last assertion, let $L$ be a
simple polygonal region in $\overline{\mathcal E}$.  It has positive area, so
it is neither a point, a segment nor a star, and its hull has finitely many
extreme points, so it is not an infinite fan.  Hence $L$ is a convex polygon
or a finite fan region, and in both cases an equality polygon.
\end{proof}

\section{Marked degenerations}
\label{sec:marked}

\subsection{Marked types and strict charts}

\begin{definition}[Strict marked type]
\label{def:marked-type}
A \emph{strict nonconvex marked type} $a$ consists of: the number $m$ of hull
tips with a cyclic labelling; the set of flat tips; the single/double flag of
every gap, which by \Cref{thm:fan-intro}(ii) fixes the centre class and, at a
boundary centre, the \emph{radial ends} $A,B$ (the ends of the single gap
$A\to B$ at an edge centre, and the neighbours of the tip $c_p=p$ along the
single gaps $A\to c_p\to B$ at a vertex centre); the cyclic labelling of the
$n=2m-s$ boundary vertices and of the $k_0=n-\phi$ kernel vertices; and a
\emph{frame}, an ordered triple of distinct kernel vertex labels.  A
\emph{strict convex marked type} consists of a cyclically labelled convex
$n$-gon, whose kernel is itself, and a frame of three of its vertex labels.
The frame is \emph{consecutive} if its labels are three successive kernel
vertices in positive cyclic order.
\end{definition}

A \emph{core tip} of a nonconvex type is a tip other than $A$, $B$ and $c_p$;
at an interior centre every tip is a core tip.  Both gaps at a core tip are
double.

The \emph{readout} of an equality polygon $P$ of type $a$ is the vector
consisting of its labelled boundary vertices, its labelled kernel vertices,
its ratio $R=k/f$, and, for each flat tip $v_i$, the fraction
$\xi_i\in(0,1)$ in which $U_i$ divides the straight kernel side
$[M_{i-1},M_i]$.  Let $g_P$ be the orientation-preserving affine map sending
the three frame vertices of $K(P)$ to $(0,0)$, $(1,0)$, $(0,1)$; it exists
because any three distinct vertices of the strictly convex polygon $K(P)$, in
cyclic order, are positively oriented.  The \emph{strict chart} $S_a$ is the
set of readouts of the polygons $g_P(P)$, $P$ of type $a$; it is a
semialgebraic subset of a Euclidean space, and $W_a=\overline{S_a}$.  Ratios
and fractions are affine invariants.  On $S_a$ the kernel contains the
reference triangle, so $k\geq\frac12$.

\subsection{Sources, records and closure images}

A \emph{source} is a second strict marked type $\sigma$ (nonconvex or
convex), with its own frame.  A \emph{weak source} is a point $x\in W_\sigma$.
Its boundary and kernel lists may contain repeated points and straight
vertices.  Deleting zero edges and coalescing straight runs produces reduced
lists.

\begin{definition}[Records, branches and closure images]
\label{def:closure-image}
Let $x\in W_\sigma$ and $z\in S_a$.  We say that $x$ \emph{lies over} $z$ if
there is an orientation-preserving affine map $G$ such that the reduced
boundary and kernel lists of $G(x)$ are the boundary and kernel lists of $z$,
up to the cyclic shifts allowed by the labels; the source lists of $G(x)$ are
then ordered subdivisions of the target lists.  The \emph{record} of $(x,z)$
is the discrete data of this identification: the zero edges of both source
lists; the coalescing straight runs; the cyclic correspondences of the
reduced source lists with the target lists; all coincidences and
non-coincidences between source boundary marks, source kernel marks, target
vertices and open target sides; and the flags.  A \emph{branch} is a pair
$\nu=(\sigma,\text{record})$.  Its \emph{graph} is
\[
  \Gamma_\nu=\{(x,z)\in W_\sigma\times S_a:x\text{ lies over }z\text{ with
  this record}\},
\]
and its \emph{closure image} is $L_\nu=\pr_2\bigl(\overline{\Gamma_\nu}\bigr)
\subseteq W_a$, the closure being taken in $W_\sigma\times W_a$.
\end{definition}

The \emph{complete indexed problem} for the target type $a$ allows every
source type $\sigma$, with every frame, every cyclic identification
consistent with the labels, and every record; for the \emph{consecutive}
problem the source frame is required to be consecutive.  The family of
closure images is $\mathcal L(a)=\{L_\nu\}$, and $N(a)$ is the number of its
distinct members.  The empty set belongs to $\mathcal L(a)$ exactly when
branches with empty graph are admitted; we write $\eps_a\in\{0,1\}$ for this
convention.  A convention that selects only some records can only remove
members of $\mathcal L(a)$.

For $z\in\pr_2\Gamma_\nu$ let $\mathcal E_\nu(z)$ be the supremum, over the
weak sources $x$ with $(x,z)\in\Gamma_\nu$, of the doubled area of the
triangle $G(\text{source frame of }x)$ in the coordinates of $z$.

\begin{lemma}[Bounded frames]
\label{lem:bounded-frame}
For $\bar z\in W_a$, $\bar z\in L_\nu$ if and only if there are
$z_i\in\pr_2\Gamma_\nu$ with $z_i\to\bar z$ and
$\inf_i\mathcal E_\nu(z_i)>0$.
\end{lemma}

\begin{proof}
If $(x_i,z_i)\in\Gamma_\nu$ converges to $(\bar x,\bar z)$, the affine maps
$G_i$ have determinant $k(z_i)/k(x_i)$, which is the doubled area of the
image of the source frame.  Here $k(z_i)\geq\frac12$ and $k(x_i)$ is bounded
along the convergent sequence $x_i$, so $\inf_i\mathcal E_\nu(z_i)>0$.
Conversely, choose $x_i$ over $z_i$ whose frame area is at least half the
positive lower bound.  In target coordinates the source lists are ordered
subdivisions of the target lists, hence bounded; the frame map has
determinant bounded below, so its inverse has bounded coefficients and the
lists of $x_i$ are bounded in source coordinates.  The other coordinates are
bounded as well: $k(x_i)\geq\frac12$ and $f(x_i)$ is bounded, so
$R(x_i)=k/f$ is bounded below, and the fractions lie in $[0,1]$.  A
subsequence of $(x_i,z_i)$ converges in $W_\sigma\times W_a$.
\end{proof}

\section{Degenerate sources over a strict target}
\label{sec:weak}

\subsection{Decorations and the list N}

Let $a$ be a strict nonconvex marked type, $z\in S_a$ with centre $p$ and
ratio $R$, and let $x$ be a weak source of type $\sigma$ lying over $z$, read
in the coordinates of $z$.  Write $x=\lim x_k$ with $x_k$ strict polygons of
type $\sigma$ with centres $p_k$ and ratios $R_k$.  At a boundary centre put
$x_0=\lvert A-p\rvert$, $a=(A-p)/x_0$, $y_0=\lvert B-p\rvert$, $b=(B-p)/y_0$;
at an edge centre $b=-a$, and at a vertex centre $\dt ab<0$.

\begin{lemma}[Decoration form]
\label{lem:decoration-form}
The hull tips of $x_k$ converge to a cyclic list $t_s$ on $\partial C(z)$,
with repetitions, containing every extreme point of $C(z)$; $p_k\to p$ and
$R_k\to R$.  Moreover:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item no limit tip lies in the open chord of a target double gap, and no
        two consecutive limit tips coincide except at $p$;
  \item every further limit tip lies on one of the at most two radial rays
        $p+\R_{>0}a$, $p+\R_{>0}b$, or at $p$;
  \item along a ray, the distances $x_0>x_1>\dots>x_d>0$ of the successive
        limit tips from $p$ satisfy $x_{i+1}=Rb_ix_i$ with $b_i\in(0,1]$.
\end{enumerate}
\end{lemma}

\begin{proof}
The hull tips of $x_k$ are the extreme points of $C(x_k)$, whose limit is
$C(z)$; limits of supporting half-planes give the first assertion.  The
centres lie in the hulls, so a subsequence converges.  At a nonradial target
gap with ends $v,w$ and notch $M$, the source boundary is an ordered
subdivision of $v\to M\to w$, so no source tip lies in the open chord; and
the notch determines the centre by $p=\frac{(1+\lambda)M-v-w}{\lambda-1}$,
$\lambda=1/R$.  Such a gap exists, so the limiting centre is the target
centre, and $R_k\to R$ because the ratio is continuous on the readout.  A
repeated limit tip $t\neq p$ would be the endpoint of a single gap through
$t\neq p$, which is impossible, or of a double gap running from $t$ to
$p+\frac{2R}{1+R}(t-p)\neq t$ and back, which is not an ordered subdivision
of the reduced target.  A limit tip in the relative interior of a nonradial
hull edge would lie on $\partial D$, so that edge's line would support $D$;
but the reversed corner of any double subgap there has support height
$2h/(1+R)>h$.  This proves (1) and (2).  For (3), with $p=0$ and consecutive
positions $x>x'$ on a ray, the double gap's notch is at $R(x+x')/(1+R)$, and
the original boundary moves monotonically along the ray exactly when this is
at least $x'$, that is $x'\leq Rx$.
\end{proof}

A \emph{decoration} $\delta$ of $\sigma$ over $a$ records: the source
labelling and flags; the matching $\mu$, an injective cyclic-order-preserving
map from target tips to source tips with $t_{\mu(c)}=t_c$; at a boundary
centre, the \emph{inward arm} $\mu(A)=A_0,A_1,\dots,A_d$ at distances $x_i$
along $a$, the \emph{zero string} of $q\geq0$ tips at $p$, and the
\emph{outward arm} $B_e,\dots,B_0=\mu(B)$ along $b$; and the \emph{options}
$b_i=x_{i+1}/(Rx_i)$ and $b_i'=y_{i+1}/(Ry_i)$, each \emph{saturated} ($=1$)
or \emph{free} (in $(0,1)$).  The \emph{cell} of $\delta$ is
$S_a\times(0,1)^{\rm free}$, and $X_\delta(z,b)$ is the configuration at
$(z,b)$, all marks being given by \eqref{eq:stations}.

\begin{definition}[List N]
\label{def:N}
A decoration $\delta$ \emph{satisfies N} if:
\begin{enumerate}[label=\textup{N\arabic*.}]
  \item every source tip incident to a source single gap is source-nonflat;
  \item if $\mu(A)$ is source-flat then $d\geq1$ and $b_0=1$, and the mirror
        statement holds at $B$;
  \item if $\mu(A)$ is source-flat, the source tip after $\mu(A)$ is a
        positive arm tip (not a zero tip, not on the opposite ray, not
        $\mu(B)$), and the mirror statement holds at $B$;
  \item at a vertex centre with $q=1$, the zero tip is source-nonflat;
  \item for every core tip $c$, if $\mu(c)$ is source-flat then $c$ is
        target-flat;
  \item every source single gap has $p$ on the closed segment of its limit
        endpoints: none at an interior centre; at an edge centre it joins
        signed positions $\xi_s\geq0\geq\xi_{s+1}$ in the radial portion; at
        a vertex centre it has an endpoint in the zero string; two source
        single gaps share a zero tip;
  \item $\mu$ is onto the source tips outside the arms and the zero string;
        $q\geq1$ at a vertex centre, with $\mu(c_p)$ in the zero string;
        $d=q=e=0$ at an interior centre; and the arm positions are as in
        \Cref{lem:decoration-form}(3).
\end{enumerate}
\end{definition}

Every item reads only discrete data, so whether $\delta$ satisfies N does not
depend on the point of $S_a$.

\begin{proposition}[Necessity]
\label{prop:N-necessary}
The decoration of every weak source over a strict nonconvex target satisfies
N.
\end{proposition}

\begin{proof}
N1 is a property of the strict source type (\Cref{lem:turns}(c)); N6 holds
because each source single gap passes through $p_k$; N7 is
\Cref{lem:decoration-form}.  For N2 and N3, put $p=0$, let $W$ be the core
neighbour of $A_0=x_0a$ and $\xi$ the coordinate along $a$ of the next source
tip.  The Pl\"ucker identity $\dt QS P+\dt SP Q+\dt PQ S=0$ gives, at zero
opening of the arm,
\begin{equation}
  x_0E_{A_0}=(Rx_0-\xi)\,\dt W{A_0} ,
  \label{eq:outer-turn}
\end{equation}
in the limit, with $\dt W{A_0}>0$.  A flat $\mu(A)$ has $E=0$ along the
sequence, hence $\xi=Rx_0>0$: the next tip is a positive arm tip and $b_0=1$.
For N4, the limiting $E$ at a lone zero tip with neighbours $xa,yb$ is
$-xy\dt ab>0$ at a vertex centre.  For N5, the limit of $E$ at a matched core
tip is the target's $E$ there, by continuity.
\end{proof}

At an edge centre a lone zero tip may be flat: its limiting $E$ is
$-xy\dt a{-a}=0$.

\subsection{Realization}

\begin{theorem}[Realization]
\label{thm:realization}
Let $a$ be a strict nonconvex marked type, $\sigma$ a strict source type, and
$\delta$ a decoration of $\sigma$ over $a$ satisfying N.  For every $z\in S_a$
and every value $b$ of the free options, simultaneously on both arms, there
are strict equality polygons of type $\sigma$ whose hull tips converge to the
tips of $X_\delta(z,b)$, with centres $p$ and ratios tending to $R$.
\end{theorem}

\begin{proof}
The proof fixes the order of the small parameters:
$\exists t_*>0$, $\forall t\in(0,t_*)$, $\exists\eta_0(t)>0$,
$\forall\eta\in(0,\eta_0(t))$, a unique stage solution $v(t,\eta)$ near
$v(t,0)$, a strict polygon of type $\sigma$; $v(t,\eta)\to v(t,0)$ as
$\eta\to0$ and $v(t,0)\to X_\delta(z,b)$ as $t\to0$.  No uniform opening
radius is claimed.  Take $p=0$ and fix the target ratio $R$.  Write the source
tips in boundary order as the matched core tips, $A_0=\mu(A),A_1,\dots,A_d$,
the zero tips $Z_1,\dots,Z_q$, and $B_e,\dots,B_0=\mu(B)$.

\emph{Step 1 (connector).}  The zero tips not used as connector tips are
\emph{allocated}: those before the connector join the $A$ arm, those after it
the $B$ arm.  After allocation the arms are $A_0,\dots,A_{d'}$ and
$B_0,\dots,B_{e'}$, with innermost tips $X$ and $Y$.  The opening $\eta$
enters only through the connector and the seeds, as follows; in each case $X=xa$ and
$Y=yb$ unless stated.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
case & connector & conditions for small $\eta>0$\\
\midrule
edge, no single & $Y=-ya+\eta a^\perp$ & $\dt XY=x\eta>0$\\
edge, single $X\to Y$ & $Y=-ya$ & none (turns automatic)\\
edge, singles $X\to Z\to Y$ & $Z=0$, $Y=-ya-\eta a^\perp$ & turn at $Z$: $x\eta>0$\\
vertex, two singles & $Z=0$ & $-\dt XY=-xy\dt ab>0$\\
vertex, single $X\to Z$ & $Z=-\eta a$ & $\dt ZY=-\eta y\dt ab>0$\\
vertex, no single, $q=1$ & $Z=-\eta(X+Y)$ & $\dt XZ=\dt ZY>0$, $E_Z>0$\\
vertex, no single, $q\geq2$ & $Z_1,Z_2$ from \eqref{eq:connector-D} & three positive areas\\
\bottomrule
\end{tabular}
\end{center}
In the last case put $R_j=R$ at a prescribed flat tip and $R_j=R/2$
otherwise, and solve
\begin{equation}
  R_1Z_1=\eta X+(1-\eta)Z_2,\qquad R_2Z_2=(1-\eta)Z_1+\eta Y;
  \label{eq:connector-D}
\end{equation}
the determinant $D_0=R_1R_2-(1-\eta)^2$ is negative for small $\eta$, the
three successive areas are positive multiples of $\dt XY/D_0>0$, and the
residuals at $Z_1,Z_2$ are $(R-R_j)(s_{j-1}+s_j)$, zero or positive as
prescribed.  The \emph{seed} of the $A$ arm is the area $\dt X{\rm next}$ if the gap
after $X$ is double, and the chosen value $\eta$ if it is single; likewise
the seed of the $B$ arm is $\dt{\rm prev}Y$ or $\eta$.  In every row the
connector positions and the two seeds are rational in $\eta$, regular at
$\eta=0$ and vanish at $\eta=0$ (the connector tips then lie at $0$, and $X$
and $Y$ on their rays), and for $0<\eta<\eta_K(t)$ the seeds are positive
and the listed conditions hold.  Moreover, for
$\lvert\eta\rvert<\eta_K(t)$ the first coordinate along $a$ of the tip after
$X$ is less than $Rx$, and likewise at $Y$, as Step~2 requires: it is $-y$,
$0$, $-\eta$ or $O(\eta)$ in the rows above, and in the row with one single
$X\to Z$ the tip $Z=-\eta a$ before $Y$ has first coordinate
$-\eta\inner ab<Ry$ along $b$.

\emph{Step 2 (arm propagation).}  Fix first coordinates
$x_0>x_1>\dots>x_{d'}>0$ along $a$ with $x_{i+1}<Rx_i$ for $1\leq i<d'$, and
let $\xi<Rx_{d'}$ be the coordinate of the tip after $A_{d'}$.  Given the seed
$s_{d'}>0$ and the innermost height $h_{d'}$, define for $i=d',\dots,1$
\[
  s_{i-1}=c_i\,\frac{x_{i-1}-Rx_i}{Rx_i-x_{i+1}}\,s_i,\qquad
  h_{i-1}=\frac{x_{i-1}h_i-s_{i-1}}{x_i},
\]
with $x_{d'+1}=\xi$, $c_i=1$ at a flat tip and $c_i=2$ otherwise, and put
$A_i=(x_i,h_i)$.  If the gap after $A_{d'}$ is single, then $A_{d'}$ is a
single-gap tip, nonflat by N1 and \Cref{lem:turns}(c), and no condition is
imposed there: the seed is $s_{d'-1}>0$, the formula for $s_{i-1}$ is used for
$i=d'-1,\dots,1$ only, the formula for $h_{i-1}$ for $i=d',\dots,1$, and
$\xi$ is not needed; if moreover $d'=0$, the arm is $A_0$ alone and the seed
is not used.  Then $\dt{A_{i-1}}{A_i}=s_{i-1}$, and by the Pl\"ucker
identity $x_i\dt{A_{i-1}}{A_{i+1}}=x_{i+1}s_{i-1}+x_{i-1}s_i$, for
$1\leq i\leq d'$, or $1\leq i<d'$ when the gap after $A_{d'}$ is single,
\begin{equation}
  x_iE_i=(Rx_i-x_{i+1})s_{i-1}-(x_{i-1}-Rx_i)s_i=(c_i-1)(x_{i-1}-Rx_i)s_i .
  \label{eq:arm-E}
\end{equation}
So $E_i=0$ exactly at flat arm tips and $E_i>0$ at the others; every $s_i$ and
$h_i$ is linear in the seed and $h_{d'}$, with coefficients rational in the
$x_i$ and $\xi$, and $x_0$ enters only $s_0,h_0$.

\emph{Step 3 (profile).}  For $0<t<\frac12$ put $x_0(t)=x_0$;
$x_{i+1}(t)=Rb_i(t)x_i(t)$ with $b_i(t)=b_i$ for a free option, $b_i(t)=1-t$
for a saturated option with $i\geq1$ or with $\mu(A)$ nonflat, and $b_0(t)=1$
if $\mu(A)$ is flat; allocated tips at $x_i(t)=tRx_{i-1}(t)$; mirror on the
$B$ arm; and prescribe turn $\rho(t)=t$ at core tips that are target-flat and
source-nonflat.  In this recursion the outer coordinate is the target
value $x_0=\lvert A-p\rvert$, also when $\mu(A)$ is flat.  If $\mu(A)$ is
flat, then $b_0(t)=1$ and $x_1(t)=Rx_0$; only after the profile has been fixed
is the outer coordinate of $A_0$ freed as an unknown, with $x_1(t)$ and the
inner arm held fixed, and its base value is $\lvert A-p\rvert=x_1(t)/R$.  The
same holds at $B$.  Every internal ratio with $i\geq1$ is then strict, and so
is the ratio at $i=0$ when $\mu(A)$ is nonflat; as $t\to0$ the profile tends to
that of $X_\delta(z,b)$, the allocated coordinates tend to $0$ and
$\rho(t)\to0$.

\emph{Step 4 (core).}  Split the core tips into maximal strings of
target-flat tips, keep their directions, and solve \eqref{eq:E-polar} for the
reciprocal radii on each string: $E=0$ at source-flat tips and
$E/(r_-r_cr_+)=\rho(t)$ at source-nonflat ones.  At the target itself the
homogeneous perturbation $\delta d_c=d_cq_c$ satisfies
$q_c=w_cq_{c+1}+(1-w_c)q_{c-1}$ with $w_c\in(0,1)$ and $q=0$ at the string's
outer neighbours, so $q=0$ by the maximum principle; the system is invertible
at the target.  Its entries depend continuously on the outer-neighbour
positions, and at the base point below the outer ends are $A$ and $B$
themselves and $\rho(t)=t$.  So there is $t_1>0$ such that for $t<t_1$ the
system has a unique solution on a neighbourhood of that base point, rational
in the outer-neighbour positions and in $\rho(t)$ by Cramer's rule, with
$E=0$ or $E=\rho(t)r_-r_cr_+>0$ exactly at the string tips.

\emph{Step 5 (flat outer ends).}  Fix $t<t_1$.  Compose the connector of
Step~1 at opening $\eta$, the arm propagation of Step~2 on both arms at the
profile of Step~3, and the core solve of Step~4 with outer neighbours
$A_0$ and $B_0$.  Let $\xi$ be the vector of the one or two unknown outer
coordinates (that of $A_0$ if $\mu(A)$ is flat, that of $B_0$ if $\mu(B)$ is
flat), the other outer coordinates being fixed at $\lvert A-p\rvert$,
$\lvert B-p\rvert$, and let $\xi^*(t)$ be its base value.  This gives a tip
list $v_t(\xi,\eta)$, rational in $(\xi,\eta)$ near $(\xi^*(t),0)$.  Let $F_t$
be the vector of $E_{A_0}$ (if $\mu(A)$ is flat) and $E_{B_0}$ (if $\mu(B)$ is
flat) on $v_t(\xi,\eta)$, and write $x_0$, $y_0$ for the outer coordinates.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item At $\eta=0$ both seeds and the innermost heights vanish (Step~1), so
        by Step~2 every arm height vanishes for every $\xi$:
        $A_0=x_0a$, $A_1=x_1(t)a$ and $s_0=\dt{A_0}{A_1}=0$.  Identity
        \eqref{eq:arm-E} at $A_0$, with the core neighbour $W_A$ of $A_0$ in
        the role of $A_{-1}$, is the Pl\"ucker identity and holds for any three
        points with $x_0\neq0$; it reads
        \[
          x_0E_{A_0}(\xi,0)=\bigl(Rx_0-x_1(t)\bigr)s_{-1}(\xi),\qquad
          s_{-1}=\dt{W_A}{A_0},
        \]
        where $W_A$ depends on both coordinates of $\xi$ through the core
        solve.  The mirror formula holds at $B_0$, with $s'_{-1}=\dt{B_0}{W_B}$.
  \item At $\xi^*(t)$, $Rx_0-x_1(t)=0$ by Step~3, so $F_t(\xi^*(t),0)=0$.
  \item Differentiating (a) at $\xi^*(t)$,
        $\partial_{x_0}E_{A_0}=Rs_{-1}/x_0+(Rx_0-x_1(t))\,\partial_{x_0}(s_{-1}/x_0)
        =Rs_{-1}/x_0$ and
        $\partial_{y_0}E_{A_0}=(Rx_0-x_1(t))\,\partial_{y_0}(s_{-1}/x_0)=0$: the
        dependence of $W_A$ on $y_0$ through the core is multiplied by the
        vanishing factor.  So the Jacobian of $F_t$ in $\xi$ at
        $(\xi^*(t),0)$ is
        $\operatorname{diag}\bigl(Rs_{-1}/x_0,\ Rs'_{-1}/y_0\bigr)$.
  \item At $(\xi^*(t),0)$ the core is the solution of Step~4 with outer ends
        $A$ and $B$ and turn $\rho(t)$; as $t\to0$ it tends to the target
        core, so $s_{-1}$ and $s'_{-1}$ tend to the target sectors before $A$
        and after $B$, which are positive because these gaps are double.
        Hence there is $t_2\leq t_1$ such that for $t<t_2$ the diagonal
        entries are positive.  As $F_t$ is rational with nonvanishing
        denominators near the base point, the implicit function theorem
        \cite[Theorem~2]{deOliveira} gives $\eta_1(t)>0$ and a unique map
        $\xi(t,\cdot)$ on $(-\eta_1(t),\eta_1(t))$ with values near
        $\xi^*(t)$, with $F_t(\xi(t,\eta),\eta)=0$ and $\xi(t,0)=\xi^*(t)$; it
        is $C^1$ with
        $\partial_\eta\xi=-(\partial_\xi F_t)^{-1}\partial_\eta F_t$ at
        $(\xi(t,\eta),\eta)$, so by induction on $k$ it is $C^k$ for every
        $k$, that is, smooth.
\end{enumerate}
If neither outer end is flat there is nothing to solve; then $t_2=t_1$ and
$\eta_1(t)=\infty$.

\emph{Step 6 (signs and winding).}  Choose $t_3\leq t_2$ such that for
$t<t_3$ the base list $v(t,0)$ is close to $X_\delta(z,b)$, its matched part is
close to the target, and the base quantities used below carry the target's
strict signs with a margin; we also take $t_3$ so small that
\Cref{lem:winding} applies for $t<t_3$, and put $t_*=t_3$.  For such $t$ we show that there is
$\eta_0(t)\in\bigl(0,\min(\eta_K(t),\eta_1(t))\bigr)$ such that for
$0<\eta<\eta_0(t)$ the list $v(t,\eta)=v_t(\xi(t,\eta),\eta)$ has the following
properties; $\eta_0(t)$ is the least of the finitely many thresholds that occur.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Arm sectors.}  By Step~2 each arm sector is the seed times a
        product of the positive factors
        $c_i(x_{i-1}-Rx_i)/(Rx_i-x_{i+1})$, and the seed is positive for
        $0<\eta<\eta_K(t)$; so the arm sectors are positive.
  \item \emph{Arm tips.}  By \eqref{eq:arm-E}, $E=0$ at the flat arm tips,
        allocated ones included, and $E>0$ at the nonflat ones with two double
        gaps, exactly; a single-gap arm tip carries no condition (Step~2).
  \item \emph{Core.}  At the string tips $E$ is exact (Step~4).  At
        target-nonflat core tips $E$ tends to the positive target value, and
        every core sector to the positive target sector, continuously in
        $(t,\eta)$.
  \item \emph{Outer ends.}  A flat outer end has $E=0$ (Step~5).  A nonflat
        outer end with two double gaps has
        $x_0E_{A_0}=(Rx_0-x_1)s_{-1}-(x_{-1}-Rx_0)s_0$.  Here
        $Rx_0-x_1(t)=Rx_0\bigl(1-b_0(t)\bigr)>0$, since $b_0(t)<1$ at a
        nonflat outer end; when $d=0$ the coordinate $x_1$ is replaced by an
        allocated coordinate $tRx_0$ or by the coordinate of the next connector
        tip, which is less than $Rx_0$ by Step~1, and in every case the factor
        is positive at fixed $t$.  Moreover $s_{-1}>0$ as in (c), and
        $s_0=O(\eta)$ by Step~2.  So $E_{A_0}>0$ for small $\eta$.  An outer end
        incident to a single gap has reversed turn $(1+\kappa)s_{-1}/(1+R)>0$ by
        \Cref{lem:turns}(c), with no condition, where $\kappa\geq0$ is the
        ratio of that lemma; the same holds at $B_0$.
  \item \emph{Connector.}  The conditions of Step~1 hold, as $\eta<\eta_K(t)$.
  \item \emph{Hull turns.}  At a tip with two double gaps the hull turn is
        $E+(1-R)(s_-+s_+)>0$ by (a)--(e) and \Cref{lem:turns}(b); at a tip
        whose incoming gap is single, with $v_{i-1}=-\kappa v_i$, it is
        $\dt{(1+\kappa)v_i}{v_{i+1}-v_i}=(1+\kappa)s_i>0$, and symmetrically for an
        outgoing single; at a tip at $p$ in the cases with two single gaps it
        is $-\dt{v_-}{v_+}>0$ (Step~1).
  \item \emph{Winding.}  The tip list winds once about $p$, by
        \Cref{lem:winding} below.
\end{enumerate}
By (a), (c) and (e) every double gap has a positive sector, so by (g) the
polar angles of the tips increase through a total of $2\pi$; with the positive
turns of (f), the argument in the proof of \Cref{prop:converse} shows that the
tip list is strictly convex.  It contains $p$ in its hull,
its double gaps have positive sectors and its single gaps pass through $p$;
$E=0$ exactly at the source-flat tips and $E>0$ at the other tips with two
double gaps, while single-gap tips are nonflat.  By \Cref{prop:converse} the
stage is a strict equality polygon of type $\sigma$, with centre $p$ and
ratio $R$.

\emph{Step 7 (limit).}  As $\eta\to0$ at fixed $t$ the stage tends to
$v(t,0)$, since $\xi(t,\cdot)$ is continuous and every other position is
rational in $(\xi,\eta)$.  The list $v(t,0)$ has the arms on their rays at the
coordinates of Step~3, the allocated tips at $tRx_{i-1}(t)$, the connector tips
at $0$, the outer ends at $\lvert A-p\rvert$ and $\lvert B-p\rvert$, and the
core at the solution of Step~4 with $\rho=t$; as $t\to0$ it tends to
$X_\delta(z,b)$.  Choose $t_k\downarrow0$ and $\eta_k\in(0,\eta_0(t_k))$ with
$\lvert v(t_k,\eta_k)-v(t_k,0)\rvert<t_k$.  The stages $v(t_k,\eta_k)$ are
strict equality polygons of type $\sigma$ with centre $p$ and ratio $R$ whose
tips converge to those of $X_\delta(z,b)$.  The construction is simultaneous on
both arms: each arm is propagated from its own seed, the Jacobian of Step~5 is
diagonal, and the values of the free options enter only through the profile of
Step~3.  This proves the theorem at a boundary centre.

\emph{Interior centre.}  There are no arms.  If not every target tip is flat,
solve the strings as in Step 4; the stage is a small perturbation of the
strictly convex target tip list.  If every target tip is flat and $\sigma$ has
a nonflat tip, raise the ratio to $R+t$ and solve on the source-flat set as in
the proof of \Cref{prop:feasibility}; the ratio tends to $R$.  If $\sigma$ is
all flat, the target is its own approximant.
\end{proof}

\begin{lemma}[Winding]
\label{lem:winding}
In Step~6, for all small $t$ and admissible $\eta$, the polar sweep of the
tip list about $p$ (with increment $\pi$ across a single gap through $p$, and
the jump across a tip at $p$) is $2\pi$.
\end{lemma}

\begin{proof}
At an interior centre all gaps are double, the tips converge to the target's,
whose sectors are positive and sweep $2\pi$, and the sweep is a multiple of
$2\pi$ that tends to $2\pi$.  At a boundary centre let $\gamma\in(0,\pi]$ be
the angle from $b$ to $a$, and for $v$ with $\inner av>0$ let $\varphi_a(v)$
be the signed angle from $a$ to $v$; likewise $\varphi_b$.  On the arms,
consecutive tips have positive axial coordinates and positive sectors, so the
arm sweeps telescope to $\varphi_a(X)-\varphi_a(A_0)$ and
$\varphi_b(B_0)-\varphi_b(Y)$.  The total sweep splits as
$\Gamma_{\rm core}+\Gamma_{\rm conn}$ with
$\Gamma_{\rm core}=\Theta_{\rm core}-\varphi_a(A_0)+\varphi_b(B_0)\equiv\gamma$
and
$\Gamma_{\rm conn}=\varphi_a(X)+\Theta_{\rm conn}-\varphi_b(Y)\equiv-\gamma$
modulo $2\pi$.  Since $\lvert\varphi_a(X)\rvert,\lvert\varphi_b(Y)\rvert<\pi/2$,
$\Gamma_{\rm conn}$ lies in the open interval of length $2\pi$ centred at
$\Theta_{\rm conn}$.  The values $\equiv-\gamma$ are $\pi+2\pi j$ at an edge
centre ($\gamma=\pi$), and $-\gamma$, $2\pi-\gamma$, $4\pi-\gamma,\dots$ at a
vertex centre, where $\gamma\in(0,\pi)$.  An increment across a double gap lies
in $(0,\pi)$, across a single gap through $p$ it is $\pi$, and the jump across
a tip at $p$, where the hull turn $-\dt XY$ is positive, lies in
$(\pi,2\pi)$.  The connector cases of Step~1, with the mirror image of the case
with one single gap, give:
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
case & increments of $\Theta_{\rm conn}$ & interval for $\Gamma_{\rm conn}$ & value
$\equiv-\gamma$ in it\\
\midrule
edge, no single & one in $(0,\pi)$ & $(-\pi,2\pi)$ & $\pi$\\
edge, single $X\to Y$ & $\pi$ & $(0,2\pi)$ & $\pi$\\
edge, singles $X\to Z\to Y$ & jump in $(\pi,2\pi)$ & $(0,3\pi)$ & $\pi$\\
vertex, two singles & jump in $(\pi,2\pi)$ & $(0,3\pi)$ & $2\pi-\gamma$\\
vertex, single $X\to Z$ & $\pi$, then one in $(0,\pi)$ & $(0,3\pi)$ & $2\pi-\gamma$\\
vertex, single $Z\to Y$ & one in $(0,\pi)$, then $\pi$ & $(0,3\pi)$ & $2\pi-\gamma$\\
vertex, no single, $q=1$ & two in $(0,\pi)$ & $(0,2\pi)$ & $2\pi-\gamma$\\
vertex, no single, $q\geq2$ & three in $(0,\pi)$ & $(0,3\pi)$ & $2\pi-\gamma$\\
\bottomrule
\end{tabular}
\end{center}
In the last two rows $X=xa$ and $Y=yb$, so $\varphi_a(X)=\varphi_b(Y)=0$ and
$\Gamma_{\rm conn}=\Theta_{\rm conn}$; the value $4\pi-\gamma$ exceeds $3\pi$
because $\gamma<\pi$.  At an edge centre the open intervals exclude $-\pi$ and
$3\pi$; at a vertex centre they exclude $-\gamma<0$ and $4\pi-\gamma>3\pi$.  In
several rows the value can also be computed directly; for instance, with no
single gap at an edge centre,
$\varphi_a(X)=0$, $\Theta_{\rm conn}=\pi-\arctan(\eta/y)$ and
$\varphi_b(Y)=-\arctan(\eta/y)$.  These eight rows are the cases of Step~1,
and they are exhaustive under the list N.  The source has at most two single
gaps, and two are consecutive (\Cref{thm:fan-intro}(ii) for the strict source
type).  At an edge centre every source single gap
contains $p$ on the closed segment of its limit ends (N6); after allocation
there is no single near the centre, or one single joining the two opposite
rays, or two singles sharing a zero tip at $p$: the three edge rows.  At a
vertex centre $q\geq1$ (N7) and every single gap has an endpoint in the zero
string (N6); after allocation there are two singles sharing a zero tip, or one
single, from $X$ to the zero string or from the zero string to $Y$, or no
single, with $q=1$ or $q\geq2$: the five vertex rows.  So
$\Gamma_{\rm conn}=2\pi-\gamma$ in every case.  As the core and the outer ends converge to the target's,
$\Theta_{\rm core}\to\gamma$ and $\varphi_a(A_0),\varphi_b(B_0)\to0$; since
$\Gamma_{\rm core}-\gamma\in2\pi\mathbb Z$ and
$\lvert\Gamma_{\rm core}-\gamma\rvert<2\pi$ once
$\lvert\Theta_{\rm core}-\gamma\rvert<\pi$, $\Gamma_{\rm core}=\gamma$ for small
$t$.  The sweep is $2\pi$.
\end{proof}

\subsection{Convex limits}

At $R=1$ there is no centre formula.  At a strict convex target the limiting
tips of a nonconvex source form an ordered subdivision of the target, a
doubled slot has its notch at the midpoint, a lone flat tip cannot supply a
corner, and an all-flat cluster of two or more tips can.  At a flat tip,
in coordinates centred at $p$,
\begin{equation}
  Rv_i=(1-\xi_i)v_{i-1}+\xi_iv_{i+1},
  \label{eq:scale-identity}
\end{equation}
because $U_i-M_{i-1}=\frac R{1+R}(Rv_i-v_{i-1})$ and
$M_i-U_i=\frac R{1+R}(v_{i+1}-Rv_i)$.

\begin{proposition}[Convex face]
\label{prop:convex-face}
Let a weakly convex ordered list of limiting tips contain every extreme point
of its reduced convex polygon, with $M_i=\frac12(v_i+v_{i+1})$ on double gaps
and $U_i=v_i$, prescribed flat tips satisfying \eqref{eq:scale-identity} at
$R=1$ with given $\xi_i\in[0,1]$, and no flat tip alone at a corner (which \eqref{eq:scale-identity} at $R=1$ already forces).
Then it is a limit of strict equality polygons of the source type with these
limiting fractions.  For a nonconvex type approaching a convex datum, any
limiting centre in the hull may be chosen if there is no single gap, any
centre on the closed segment of the two limiting ends of a single gap, and
the common tip if there are two.
\end{proposition}

\begin{proof}
Let $P$ be the reduced convex polygon of the list $v_0,\dots,v_{m-1}$.  At a
corner $V$ of $P$ the tips at $V$ form a cyclic block, the \emph{cluster} of
$V$.  If a flat tip $v_i$ lies at $V$, then $V=(1-\xi_i)v_{i-1}+\xi_iv_{i+1}$
by \eqref{eq:scale-identity} at $R=1$, and since $V$ is extreme every neighbour
with positive weight lies at $V$.  Hence no flat tip is alone at a corner, and every
cluster contains a nonflat tip, its \emph{anchor}, or consists of $q\geq2$ flat
tips.  Call a flat tip a \emph{flat singleton} if it is not in an all-flat
corner cluster.  We first replace the list by a nearby regular one, then
open it at ratios $R<1$.

\emph{Regularization.}  Fix $\kappa>0$.  (1) At a corner with an anchor keep
one anchor at the corner and move the other members of its cluster, in their
order, to distinct points of the two incident sides within $\kappa$ of the
corner, those before the anchor onto the incoming side and those after it onto
the outgoing side.  (2) Keep each all-flat corner cluster at its corner.
(3) Move the tips of a repeated position in the relative interior of a side to
distinct points of that side within $\kappa$, in order.  In (1) and (3) the
spacing of a moved block of flat tips is prescribed as follows.  At $R=1$,
\eqref{eq:scale-identity} says that $v_i$ divides $[v_{i-1},v_{i+1}]$ in the
ratio $\xi_i:(1-\xi_i)$; so in a block of tips at one point with consecutive
gap lengths $d_i$, the ratios $d_i/d_{i-1}=(1-\xi^\kappa_i)/\xi^\kappa_i$
realize prescribed fractions $\xi^\kappa_i\in(0,1)$ at the interior members of
the block.  Choose $\xi^\kappa_i\in(0,1)$ within $\kappa$ of $\xi_i$ and then
multiply all the gaps of the block by a small common factor.  The first and
last members of a block whose neighbours outside the block lie at distance
bounded below then have fractions within $\kappa$ of $1$ and $0$, which are
the values \eqref{eq:scale-identity} forces at $R=1$ for these members of the
original list.  (4) Move every nonflat tip that lies at a straight point of
$P$ outward by at most $\kappa$, so that the nonflat tips and the all-flat
clusters, each cluster counted once, are the vertices of a strictly convex
polygon $P^\kappa$, the \emph{base}.  Each maximal string of flat singletons
then lies between two consecutive base vertices, and we place it on the open
base chord between them by solving
$v_i=(1-\xi^\kappa_i)v_{i-1}+\xi^\kappa_iv_{i+1}$ along the string with these
ends fixed, $\xi^\kappa_i$ being the fractions of the list after (1)--(3) (for
a flat singleton that was not moved, its own fraction, in $(0,1)$ because its
neighbours lie at distinct points).  This linear system has a unique solution,
by the discrete maximum principle for the weights $\xi^\kappa_i\in(0,1)$ with
fixed ends; each solution point is a convex combination of the two ends,
with coefficients in $(0,1)$, so the string lies at distinct points of the
open chord in order and moves by at most $\kappa$ when the ends do.  As
$\kappa\to0$ the regular list $v^\kappa$ tends to the given list and its
fractions tend to the given ones.

\emph{Choice of the centre.}  If the source type has no single gap, choose
$p$ in the interior of $P^\kappa$; if it has one, its two ends are nonflat
and consecutive, hence consecutive base vertices, and we choose $p$ in the
relative interior of the base edge joining them; if it has two, choose $p$ at
their common tip, a nonflat base vertex.  Then no double gap of the regular
list lies on a line through $p$, except the zero gaps inside all-flat clusters.

\emph{Opening.}  Put $\eps=1-R$.  Keep the nonflat tips fixed.  At each flat
singleton impose \eqref{eq:scale-identity} with the fixed fraction
$\xi^\kappa_i$,
\[
  R(v_i-p)=(1-\xi^\kappa_i)(v_{i-1}-p)+\xi^\kappa_i(v_{i+1}-p),
\]
and at each all-flat cluster the system below.  At $\eps=0$ the singleton
equations are the averaging relations of the base, and their derivative in
the positions of a string, with the ends fixed, is invertible by the maximum
principle.  To open an all-flat cluster of $q\geq2$ tips at
a corner $V$, put $A=V-v_{\rm prev}$, $B=v_{\rm next}-V$ and $W=V-p$.  Then
$\dt AB>0$ by convexity, and $\dt WA,\dt WB>0$ because $p$ lies on neither line
of the two sides at $V$: a single gap has a nonflat endpoint, so it is not
incident to an all-flat corner.  Hence $W=\alpha A-\beta B$ with
$\alpha=\dt WB/\dt AB>0$ and $\beta=\dt WA/\dt AB>0$.  Keep
$v_1=V$, set $v_{j+1}=v_j+\eps g_j$ for $1\leq j<q$, give the interior members
their fractions $\xi^\kappa_i$, and take end fractions
$\xi_1=1-\eps L$, $\xi_q=\eps T$ with unknowns $L,T$.  Expanding
\eqref{eq:scale-identity} at the tips $1$, $i$ and $q$ of the cluster to first
order in $\eps$ (for instance, at the first tip
$(1-\eps)W=\eps L(V-p-A)+(1-\eps L)(W+\eps g_1)$, so that
$-W=-LA+g_1+O(\eps)$) and dividing by $\eps$ gives the limiting system
\begin{equation}
  g_1=LA-W,\qquad(1-\xi_i)g_{i-1}-\xi_ig_i=W\ (2\leq i\leq q-1),\qquad
  g_{q-1}=W+TB .
  \label{eq:cluster-system}
\end{equation}
By induction $g_j=P_jLA-Q_jW$ with $P_1=Q_1=1$,
$P_j=\frac{1-\xi_j}{\xi_j}P_{j-1}>0$ and
$Q_j=\frac{(1-\xi_j)Q_{j-1}+1}{\xi_j}>0$.  Comparing the coefficients of the
independent vectors $A,B$ in the last equation,
$P_{q-1}LA-(Q_{q-1}+1)(\alpha A-\beta B)=TB$, gives
$L=(Q_{q-1}+1)\alpha/P_{q-1}>0$ and $T=(Q_{q-1}+1)\beta>0$; so the limiting
system is linear and nonsingular in $(g,L,T)$, and
$\dt W{g_j}=P_jL\dt WA>0$ at every new angular gap.  The full differential at
$\eps=0$ consists of the singleton blocks and the cluster blocks
\eqref{eq:cluster-system}; the singleton equations do not depend on the
cluster variables at $\eps=0$, because the cluster tips are then at $V$.  So it
is block triangular and invertible, and the implicit function theorem gives,
for small $\eps>0$, a solution depending smoothly on $\eps$ and tending to the
regular list as $\eps\to0$.

\emph{The opened list is a strict equality polygon.}  For small $\eps>0$:
$E=0$ exactly at every flat tip, by construction; at a nonflat tip with two
double gaps $E$ tends to the hull turn of the regular list there, which is
positive because the tip is a vertex of the strictly convex base and its
neighbours lie on the two incident base edges; single-gap tips are nonflat,
with positive turns by \Cref{lem:turns}(c).  Every double gap has a positive
sector about $p$: a gap on a base chord because $p$ is not on its line, and a
gap inside an opened cluster because its sector is
$\eps\dt W{g_j}+O(\eps^2)>0$.  So every hull turn
$E+(1-R)(s_{i-1}+s_i)$ at a flat tip is positive, and the turns at nonflat
tips are positive.  The polar sweep about $p$ is a multiple of $2\pi$ that
tends to that of the base, $2\pi$; with positive sectors and positive turns,
the argument in the proof of \Cref{prop:converse} shows that the tip list is
strictly convex.  By \Cref{prop:converse} it defines a strict equality polygon
with centre $p$ and ratio $R=1-\eps$, whose flat tips are exactly the
prescribed ones, whose flat fractions are $\xi^\kappa_i$ at the singletons and
at the interior members of the clusters, and $1-\eps L$, $\eps T$ at the ends
of the clusters.  Letting $\eps\to0$ and then $\kappa\to0$ along a diagonal
sequence proves the first assertion.

\emph{The centre.}  The construction keeps the chosen centre fixed.  With no
single gap, every point of the interior of $P$ lies in the interior of
$P^\kappa$ for small $\kappa$, and points of $\partial P$ are limits of interior
points; with one single gap, every point of the closed segment of its two
limiting ends is a limit of relative-interior points of the corresponding base
edge; with two, the centre is the common tip.  A diagonal sequence gives every
limiting centre listed.  Conversely, the centres of strict equality polygons
lie in their hulls, which converge to $P$; a single gap passes through the
centre, so in the limit the centre lies on the closed segment of its limiting
ends; and with two single gaps the centre is their common tip.
\end{proof}

\subsection{Records are constant on cells}

\begin{lemma}
\label{lem:cells}
The record of $X_\delta(z,b)$ is the same at every point of the cell of
$\delta$.  Every source kernel edge lies in one closed target kernel side with
the same orientation, and every target kernel vertex is a source kernel mark.
\end{lemma}

\begin{proof}
Take $p=0$.  By \eqref{eq:stations}, with the centre and ratio of $z$, the
marks of $X_\delta(z,b)$ are of three kinds.  \emph{Core marks}: a matched
core tip lies at its target tip $c$, its station is $U_c$, and the notch of a
source gap between two consecutive matched tips, or between the core tip
before $A$ and $\mu(A)$, or between $\mu(B)$ and the core tip after $B$, is
the target notch of the corresponding target gap.  \emph{Radial marks}: the
other tips, stations and notches lie on the radial ray or rays.  On the $A$ arm
the tips are at $x_ia$, their stations at $Rx_ia$, the notch of a same-arm gap
at $\frac R{1+R}(x_i+x_{i+1})a$, of an arm-to-zero gap at
$\frac R{1+R}x_da$, and of a crossing gap at an edge centre at
$\frac R{1+R}(x_d-y_e)a$; the $B$ arm is the mirror image; zero tips, their
stations and the notches between two zero tips are at $p$.  \emph{Target
marks}: the target tips, notches and stations, and the open target sides.

On a decreasing arm,
\[
  x_i>Rx_i\geq\tfrac R{1+R}(x_i+x_{i+1})\geq x_{i+1}>Rx_{i+1},
\]
because $\frac R{1+R}(x_i+x_{i+1})\leq Rx_i$ and
$\frac R{1+R}(x_i+x_{i+1})\geq x_{i+1}$ are both equivalent to
$x_{i+1}\leq Rx_i$; so both middle inequalities are equalities exactly when
$b_i=1$, and strict when $b_i\in(0,1)$.  Whether an option is saturated is
part of the decoration, so this order, with its equalities and strict
inequalities, is the same on the whole cell.  In particular $x_0a=A$ and
$Rx_0a=U_A$ hold on the cell, the first notch of the arm and, if $d\geq1$, the
tip $A_1$ equal $U_A$ exactly when $b_0=1$ and otherwise lie strictly between
$U_A$ and $p$, and all further arm marks lie strictly between $U_A$ and $p$.  A
crossing notch lies strictly between $-Ry_ea$ and $Rx_da$, since
$\frac R{1+R}(x_d-y_e)<Rx_d$ is equivalent to $-y_e<Rx_d$, and symmetrically;
a crossing occurs only when there is no zero tip, by the boundary order of the
decoration.  At a vertex centre the two rays meet only at $p$.

Core marks differ from radial marks: a core tip, its station and a notch
adjacent to a core tip lie off the radial lines, because the core tips lie in
the open half-plane bounded by the radial line (edge centre) or in the open
angle between the radial rays (vertex centre), and this open cone contains
$Rc$, $\frac R{1+R}(c+c')$ and $\frac R{1+R}(c+A)$, $\frac R{1+R}(B+c)$ for
core tips $c,c'$.
Distinct core marks are distinct target marks, whose coincidences and
incidences with the open target sides are those of the strict target $z$:
strict sectors and strictly turned notches separate them.  The radial marks
lie in the closed radial side or sides, the tips and notches strictly between
$A$ and $B$ (or $A$ and $p$, $p$ and $B$) lie in the open boundary side, and
the stations strictly between $U_A$ and $U_B$ (or $U_A$ and $p$, $p$ and
$U_B$) lie in the open radial kernel side.  These comparisons give every
equality and every inequality between source boundary marks, source kernel
marks, target vertices and open target sides; from them, the zero edges of
both source lists, the straight runs (consecutive edges on one radial line, or
at a flat source tip), the positively codirected classes (edges with the same
carrier side) and the cyclic correspondences of the reduced lists with the
target lists are determined.  None of them depends on $(z,b)$ in the cell, so
the record is constant there.

For the last sentence: consecutive source kernel marks are either core marks
on one target kernel side, or radial marks, which are ordered along the radial
side as above, from $U_A$ towards $p$ and, at an edge centre, on to $U_B$, or
a target notch and the adjacent $U_A$ or $U_B$, on the target kernel side
joining them; each source kernel edge therefore lies in one closed target kernel side with
the same orientation.  Every target kernel vertex is a source kernel mark: a
target notch is the notch of the corresponding source gap; a nonflat core
tip $c$ has $\mu(c)$ source-nonflat by N5, so $U_c$ is a source kernel vertex;
$U_A$ is the station of $\mu(A)$ if $\mu(A)$ is nonflat, and otherwise the
notch of the saturated first gap of the arm (N2); and at a vertex centre $p$ is
the station of a nonflat zero tip or the notch between two zero tips, one of
which occurs by N1, N4 and N7 (the ends of a single gap between zero tips are
nonflat by N1).
\end{proof}

A record may be a union of several cells, for example cells that differ only
in which arm a lone zero tip is allocated to.

\section{Rows, columns and the proof of Theorem~\ref{thm:SM-intro}}
\label{sec:rows}

\subsection{The target rows}

\begin{lemma}
\label{lem:reduce-target}
Every point of $W_a$ is obtained by applying N (if $R<1$) or the convex rule
of \Cref{prop:convex-face} (if $R=1$) to the word of $a$ over a
reduced strict type of boundary length at most $n$.  On $W_a$ the ratio is positive.
\end{lemma}

\begin{proof}
Let $\bar z\in W_a$, and let $z_k\to\bar z$ with $z_k\in S_a$ the readouts of
normalized strict equality polygons $P_k$ of type $a$, with centres $p_k$ and
ratios $R_k$.  The areas are continuous functions of the readout,
$k(P_k)\geq\frac12$ and $f(P_k)$ is bounded, so $R_k=k/f$ converges to some
$\bar R\in(0,1]$.  This is the last assertion.

If $\bar R=1$, then $k$, $f$ and $c=\frac{1+R}{2R}f$ (\Cref{cor:fan-consequences})
have the same limit, and $K(P_k)\subseteq P_k\subseteq C(P_k)$ gives in the
limit one convex polygon $\bar C$, the limit of all three.  The tips of $P_k$
converge to the tips of $\bar z$, an ordered list on $\partial\bar C$
containing its extreme points; in the limit $U_i=v_i$ and
$M_i=\frac12(v_i+v_{i+1})$, and \eqref{eq:scale-identity} passes to the limit
at every flat tip, with $\xi_i\in[0,1]$, so that no flat tip is alone at a
corner.  This is the convex rule of \Cref{prop:convex-face} for the word of $a$
over the strict convex type of $\bar C$, whose boundary length is at most $n$.

Let $\bar R<1$.  The type $a$ has a double gap, and the notch formula
$p_k=\frac{(1+\lambda_k)M-v-w}{\lambda_k-1}$, $\lambda_k=1/R_k$, at a fixed
double gap is continuous in the readout; so $p_k\to\bar p$, and $\bar p$ lies
in $\bar C=\lim C(P_k)$.  The reversed polygons
$D_k=p_k+R_k^{-1}(K(P_k)-p_k)\supseteq C(P_k)$ converge to a convex polygon
$\bar D\supseteq\bar C$, and the reversed walks converge to a traversal of
$\partial\bar D$ with possible pauses.  Since the reversed walk of $P_k$ traverses $\partial D_k$ once, the limit
walk runs along $\partial\bar D$ monotonically, with possible pauses but no
reversal; and the reversed corner of a double gap of $P_k$ from $v$ to $w$ is
$p_k+\frac1{1+R_k}(v+w-2p_k)$.  Hence no two consecutive tips of $\bar z$
coincide at a point $t\neq\bar p$: a single gap with both ends at $t$ would
contain $p_k\to\bar p$, and a double gap would make the limit walk run from
$t$ to $\bar p+\frac2{1+\bar R}(t-\bar p)\neq t$ and back.  On a hull edge of
$\bar C$ whose line contains $\bar p$ the tips lie on the rays from $\bar p$;
two consecutive ones on one ray, at distances $x>x'$, are joined by a double
gap, since a single gap would pass through $\bar p$, and the limit walk runs
$x\to\frac{x+x'}{1+\bar R}\to x'$, which is monotone exactly when
$x'\leq\bar Rx$.  Finally no tip of $\bar z$ lies in the relative interior of
a hull edge of $\bar C$ whose line misses $\bar p$: such a tip lies on
$\partial\bar D$, so that line would support $\bar D$, while the reversed
corner of the double gap from it to the next tip on that edge has support
height $2h/(1+\bar R)>h$.  Let $w_0,\dots,w_{m'-1}$ be the extreme points of $\bar C$,
and let $b$ be the type with these tips, centre $\bar p$ and ratio $\bar R$, a
gap being single exactly when its line contains $\bar p$.  Between consecutive
extreme points $w_j,w_{j+1}$ whose line misses $\bar p$ the limit boundary is
$w_j\to\bar M_j\to w_{j+1}$, since a single gap of $P_k$ passes through $p_k$,
and the reversed walk passes through
$\bar S_j=\bar p+\frac1{1+\bar R}(w_j+w_{j+1}-2\bar p)$.  The remaining
reversed corners lie on the radial lines, inside the closed radial sides, so
$\bar D$ is the convex hull of the $w_j$ and the $\bar S_j$.  As the reversed
walk traverses $\partial\bar D$ in order, its turn at a tip $w_j$ of $b$ with
two double gaps is nonnegative, and by \Cref{lem:turns}(b) this turn is
$E_j/(1+\bar R)^2$; so $E_j\geq0$.  By \Cref{prop:converse},
$(w_j,\bar p,\bar R)$ defines a strict equality polygon $P_b$ of type $b$,
of boundary length $2m'-s_b\leq n$: if $m'<m$ this is at most $2m-2\leq2m-s_a=n$, as $s_a\leq2$ (\Cref{thm:fan-intro}(ii)), and if
$m'=m$ every single gap of $a$ survives as an edge of $\bar C$ through $\bar p$,
so $s_b\geq s_a$.  Read in its coordinates, $\bar z$ lies over
$P_b$: on the nonradial gaps the limit boundary is that of $P_b$; on the radial
sides the tips and notches of $\bar z$ lie on the single gap, or on the two
single gaps, of $P_b$ and reduce to them; and the limit kernel
$\bar p+\bar R(\bar D-\bar p)$ is $K(P_b)$.  So $\bar z$ is a weak source of
type $a$ over $P_b$, and its decoration satisfies N by
\Cref{prop:N-necessary}.
\end{proof}

\emph{Construction of the rows.}  (1) Enumerate the reduced strict types of
boundary length at most $n$ allowed by \Cref{prop:feasibility}, convex types
included.  (2) For each, use the fixed target word of $a$ as a source and
enumerate the decorations allowed by N or the convex rule, with all station
placements, equality groups and matchings.  (3) Discard those with degenerate
frame, and record for each of the others the station order, the coincidences,
and the signs of all ordered cyclic determinants of the target kernel
stations, of the bank functions below, and of $1-R$.  (4) At $R=1$ with one
single gap of distinct ends, evaluate at the midpoint of that gap (by
\Cref{lem:R1-rows} any relative-interior point gives the same signs); at $R<1$ the centre is
$p=\frac{(1+\lambda)M-v-w}{\lambda-1}$ for any nonradial notch.  (5) Merge
identical sign tables.  A \emph{row} is the set of points of $W_a$, with the
centre of (4), at which the listed functions have a given sign table that
occurs in (3).

The sign table of a candidate in (3) is constant on its cell.  At $R<1$ the
listed determinants are vertex determinants of target kernel stations, which
lie in weak cyclic order on the convex kernel; such a determinant is zero
exactly when its three stations coincide in pairs or lie on one closed kernel
side, and positive otherwise, and these incidences are part of the record,
which is constant on the cell by \Cref{lem:cells}.  A bank function is a slot
length, positive exactly when its two stations are distinct, or one of
$u,v,(1-R)u,(1-R)v$, positive on the cell exactly when the radial end is not at
the centre, which the decoration fixes; and $1-R>0$.  At $R=1$ the same holds
on the cells of the convex rule, with the centre of (4) (\Cref{lem:R1-rows}).
Hence each candidate's cell maps into one row.  The listed functions are
polynomial or rational in the readout and in the centre, so each row is
semialgebraic; distinct sign tables give disjoint rows; by
\Cref{lem:reduce-target} every point of $W_a$ is the image of some candidate,
so the rows cover $W_a$; and every row is nonempty and contains a point
realized, by \Cref{thm:realization} and \Cref{prop:convex-face}, by an actual
sequence in the target frame, because a candidate with nondegenerate frame is
realized over every point of its cell.

\begin{lemma}[Rows at $R=1$]
\label{lem:R1-rows}
At a point of $W_a$ with $R=1$, every target kernel mark, every vertex
determinant, every nonradial slot length and the weighted bank entries
$(1-R)u$, $(1-R)v$ are independent of the admissible centre $p$; only
$u=\lvert A-p\rvert$ and $v=\lvert B-p\rvert$ depend on it, and only when
$s=1$ with $A\neq B$.  In that case every bank positivity that holds at some
$p\in[A,B]$ holds at any relative-interior point of $[A,B]$.
\end{lemma}

\begin{proof}
At $R=1$, $U_i=v_i$ and $M_i=\frac12(v_i+v_{i+1})$, and $(1-R)u=0$.  At an
interior centre there is no radial side; at a vertex centre $p$ is a visible
tip; for a collapsed single side $p=A=B$ is forced.  If $A\neq B$, every
admissible centre lies on $[A,B]$ by \Cref{prop:convex-face}, and at a
relative-interior point both $u,v>0$, so every support positive at some $p$
is positive there.
\end{proof}

\subsection{The bank and the frame comparison}
\label{sec:bank}

Let $L=n_\sigma+1$, $n_\sigma$ the source boundary length.  The \emph{bank}
of $a$ consists of the nonradial slot lengths, the four functions
$u,v,(1-R)u,(1-R)v$ on an edge-centre radial side, the two functions $u$,
$(1-R)u$ on each vertex-centre arm, and the full side lengths in the convex
case.  On a radial side divide all lengths by $R$, so that an edge-centre
side has length $u+v$ and a vertex-centre arm length $u$.  The source kernel
marks cut the target kernel into \emph{elementary intervals}, one between each
pair of consecutive marks of the augmented source kernel (the stations of all
source tips and all notches); there are $n_\sigma$ of them.  On the $A$ arm,
with distances $x_0=u>x_1>\dots>x_d>0$, $x_{i+1}=Rb_ix_i$, the elementary
lengths divided by $R$ are as follows; the $B$ arm is the mirror image, with
$v$ and $y_j$.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
elementary interval & length$/R$ & support $J_e$\\
\midrule
same-arm double, first half, free $b_i$ & $R(1-b_i)x_i/(1+R)$ & $\{u\}$\\
same-arm double, first half, $b_i=1$ & $0$ & $\emptyset$\\
same-arm double, second half, free $b_i$ & $(1-R^2b_i)x_i/(1+R)$ & $\{u\}$\\
same-arm double, second half, $b_i=1$ & $(1-R)x_i$ & $\{(1-R)u\}$\\
crossing double, the two halves & $(Rx_d+y_e)/(1+R)$, $(x_d+Ry_e)/(1+R)$ & $\{u,v\}$\\
crossing single & $x_d+y_e$ & $\{u,v\}$\\
arm-to-zero double, the two halves & $Rx_d/(1+R)$, $x_d/(1+R)$ & $\{u\}$\\
arm-to-zero single & $x_d$ & $\{u\}$\\
zero-to-zero & $0$ & $\emptyset$\\
\bottomrule
\end{tabular}
\end{center}
Undivided, the two halves of a same-arm double step are the lengths
\begin{equation}
  \frac{R^2(1-b)x}{1+R},\qquad\frac{R(1-R^2b)x}{1+R},
  \label{eq:arm-intervals}
\end{equation}
for a crossing double they are $\frac{R(Rx+y)}{1+R}$ and $\frac{R(x+Ry)}{1+R}$,
and a crossing single has length $R(x+y)$; these follow from
\eqref{eq:stations}.  A nonradial elementary interval has the slot as its
support and the slot length as its length, and on a convex side the support of
a nonzero interval is the side length.  The \emph{common assignment} is
$b=\frac12$ at free options and $b=1$ at saturated ones, with equally spaced
distinct positions in a convex subdivision.  Every radial elementary length
$\ell_e$ satisfies
\begin{equation}
  \ell_e/R\leq\sum_{h\in J_e}h\ \text{at every assignment},\qquad
  \ell_e/R\geq2^{-(L+2)}R^{L+1}\sum_{h\in J_e}h\ \text{at the common assignment}.
  \label{eq:bank-bounds}
\end{equation}
Indeed the distances decrease, so $x_i\leq x_0=u$, and the table gives the
upper bounds, using $1-R^2b\leq1+R$ and $(Rx+y)/(1+R)\leq x+y\leq u+v$.  At the
common assignment $x_{i+1}=Rb_ix_i\geq\frac R2x_i$, so $x_i\geq(R/2)^iu$, and
the depth of an arm is less than $L$.  Hence the free first half is at least
$\frac R4x_i\geq2^{-(i+2)}R^{i+1}u$, the free second half at least
$\frac14x_i\geq2^{-(i+2)}R^iu$ (as $1-R^2/2\geq\frac12$), the saturated second
half equals $(1-R)x_i\geq2^{-i}R^i(1-R)u$, a crossing interval is at least
$\frac R2(x_d+y_e)\geq(R/2)^{L}(u+v)$, and the arm-to-zero intervals are at
least $\frac R2x_d\geq(R/2)^{d+1}u$.  All these constants are at least
$2^{-(L+2)}R^{L+1}$, since the depths are at most $L-1$ and $R\leq1$.

For three frame marks, partition each carrier side by them into \emph{frame
intervals}, let $b_I$ be the sum of the distinct bank entries supported in the
elementary intervals of a frame interval $I$, $B=\sum_Ib_I$, and define the
\emph{synthetic length} of $I$ as $l\,b_I/B$, $l$ the side length.  The
synthetic lengths of the frame intervals of a side add up to its length, and
the \emph{synthetic marks} are the points of the side cut off by them.  On a
side of length zero the two ends coincide, and so do all marks and synthetic
marks on it: one mark gives equal terms at the two ends in the expansions of
\Cref{prop:frame} below, with combined coefficient $1$ in $D(Q)$ and in $H$,
and two marks give $D(Q)=H=0$; so no relative length on such a side is used, and the coefficients lose that
factor, which keeps \eqref{eq:frame-compare} since $8L\geq1$ and
$2^{-(L+4)}R^{L+1}\leq1$.
On an
edge-centre radial side
\begin{equation}
  u+v\leq B\leq8(u+v),
  \label{eq:B-bounds}
\end{equation}
and on a vertex-centre arm $u\leq B\leq8u$.  For the upper bound, there are at
most four frame intervals, and the distinct entries supported in one of them
are among $u,v,(1-R)u,(1-R)v$, so $b_I\leq2(u+v)$.  For the lower bound, the
innermost transition of each arm (to a zero tip, a crossing or a single) has a
support containing its outer distance bare, by the table; it lies in some frame
interval, so $u$ occurs in some $b_I$, and likewise $v$.  The arm bounds are the
same with $v$ omitted.

For an interval or a union of consecutive intervals with actual relative length
$\beta$ and synthetic relative length $\beta^*$ (the sum of the synthetic
relative lengths of its frame intervals),
\begin{equation}
  \beta\leq8L\,\beta^*\ \text{at every assignment},\qquad
  \beta\geq2^{-(L+4)}R^{L+1}\beta^*\ \text{at the common assignment}.
  \label{eq:beta-compare}
\end{equation}
On a radial side, let $I$ consist of the frame intervals $I_1,\dots,I_r$, with
actual length $\lambda_I$.  Each bank entry lies in the supports of at most
$n_\sigma<L$ elementary intervals, as there are $n_\sigma$ of them, so by
\eqref{eq:bank-bounds}
\[
  \lambda_I/R=\sum_{e\subseteq I}\ell_e/R\leq\sum_{e\subseteq I}\sum_{h\in J_e}h
  \leq L\sum_jb_{I_j},
\]
and dividing by $l/R=u+v\geq B/8$ gives the upper bound.  At the common
assignment every entry supported in $I_j$ lies in the support of some
elementary interval $e\subseteq I_j$, so
$\lambda_I/R\geq2^{-(L+2)}R^{L+1}\sum_jb_{I_j}$, and dividing by $l/R=u+v\leq B$
gives the lower bound with $2^{-(L+2)}$ in place of $2^{-(L+4)}$.  On a
vertex-centre arm replace $u+v$ by $u$.  On a nonradial side the bank entries
are the slot lengths, so $b_I=\lambda_I$, $B=l$ and $\beta=\beta^*$.  On a
convex side the bank is the side length on each nonzero frame interval, of
which there are at most four, so $\beta^*\geq\frac14$ for a nonzero interval
and $\beta\leq1\leq4\beta^*$; at the common assignment a nonzero interval
contains at least one of at most $L$ equal gaps, or half of one, so
$\beta\geq\frac1{2L}\geq\frac{\beta^*}{2L}$, and $2L\leq2^{L+4}$.

\begin{proposition}[Frame comparison]
\label{prop:frame}
Let $Q=(K_1,K_2,K_3)$ be a decorated source frame in target coordinates, let
$D(Q)$ be its determinant and $H$ the determinant of the corresponding
synthetic marks.  Let $\epsilon$ run over the choices of one end of the
carrier side of each mark, the two ends of a side carrying two marks being
taken in order, and let $G_\epsilon\geq0$ be the vertex determinant of the
target kernel at the chosen ends ($0$ if two of them coincide).  Then
\[
  D(Q)=\sum_\epsilon\alpha_\epsilon G_\epsilon,\qquad
  H=\sum_\epsilon\alpha^*_\epsilon G_\epsilon,
\]
where each $\alpha_\epsilon$ is a product of at most three actual relative
lengths $\beta$ of frame intervals or unions of consecutive frame intervals,
cut off on the carrier sides by the marks, and $\alpha^*_\epsilon$ is the
product of the corresponding synthetic relative lengths $\beta^*$; if three
marks lie on one side, both sums are empty and $D(Q)=H=0$.  Consequently
\begin{equation}
  D(Q)\leq(8L)^3H\ \text{at every assignment},\qquad
  D(Q)\geq2^{-3(L+4)}R^{3(L+1)}H\ \text{at the common assignment}.
  \label{eq:frame-compare}
\end{equation}
\end{proposition}

\begin{proof}
Each mark lies in a closed carrier side $[X_r,Y_r]$ of the target kernel, a
mark at a corner being assigned to the side that starts there, and
$K_r=(1-t_r)X_r+t_rY_r$, where $t_r$ and $1-t_r$ are the relative lengths of
the parts $[X_r,K_r]$ and $[K_r,Y_r]$ of the side, unions of consecutive frame
intervals.  The marks are in positive cyclic order on the target kernel, so
their carrier sides, and any choice of one end of each, occur in weak cyclic
order on the convex kernel; hence every vertex determinant $G_\epsilon$ is
nonnegative.

\emph{Three different carrier sides.}  The determinant is affine in each
point, so
\[
  D(Q)=\sum_{e_r\in\{X_r,Y_r\}}w_1(e_1)w_2(e_2)w_3(e_3)\,\Delta(e_1,e_2,e_3),
  \qquad w_r(X_r)=1-t_r,\quad w_r(Y_r)=t_r,
\]
a sum of eight terms, each a product of three relative lengths and a vertex
determinant.

\emph{Two marks on one side.}  After a cyclic relabelling of the frame, which
does not change $D(Q)$, let $K_1,K_2$ lie on $[X,Y]$ in this order and $K_3$
on another side $[X_3,Y_3]$.  As $K_1-X$ and $K_2-K_1$ are parallel to $Y-X$,
\[
  D(Q)=\dt{K_2-K_1}{K_3-K_1}=(t_2-t_1)\dt{Y-X}{K_3-X}
  =(t_2-t_1)\bigl((1-t_3)\Delta(X,Y,X_3)+t_3\Delta(X,Y,Y_3)\bigr),
\]
where $t_2-t_1$ is the relative length of the frame interval $[K_1,K_2]$; so
the two marks enter only through their separation, and each term is a product
of two relative lengths and a vertex determinant.

\emph{Three marks on one side.}  The marks are collinear and $D(Q)=0$.

The synthetic marks lie on the same carrier sides, in the same order, at the
synthetic relative lengths, so the same computation gives
$H=\sum_\epsilon\alpha^*_\epsilon G_\epsilon$ with the same $G_\epsilon$.  By
\eqref{eq:beta-compare} each factor satisfies $\beta\leq8L\beta^*$, and, at the
common assignment, $\beta\geq2^{-(L+4)}R^{L+1}\beta^*$; as $8L\geq1$ and
$2^{-(L+4)}R^{L+1}\leq1$, $\alpha_\epsilon\leq(8L)^3\alpha^*_\epsilon$ and
$\alpha_\epsilon\geq2^{-3(L+4)}R^{3(L+1)}\alpha^*_\epsilon$.  Summing against
$G_\epsilon\geq0$ gives \eqref{eq:frame-compare}.
\end{proof}

\begin{corollary}[Row test]
\label{cor:row-test}
A row $\rho$ lies in $L_\nu$ if and only if some decoration of the record of
$\nu$ has positive synthetic determinant on $\rho$ (at $R=1$, with the centre
of \Cref{lem:R1-rows}); otherwise $\rho\cap L_\nu=\emptyset$.
\end{corollary}

\begin{proof}
If $H>0$ on $\rho$, realize the decoration over targets approaching a point of
$\rho$ by \Cref{thm:realization} or \Cref{prop:convex-face}; the lower bound in
\eqref{eq:frame-compare}, with $R$ bounded below on bounded sets of $W_a$,
keeps the frame bounded below, and \Cref{lem:bounded-frame} applies.  If
$H=0$ at $\bar z\in\rho$ for every decoration of the record, then along any
$z_i\to\bar z$ the upper bound in \eqref{eq:frame-compare}, whose constant
depends only on the source length, and the continuity of $H$ on the lifted
closure give $\mathcal E_\nu(z_i)\to0$, so $\bar z\notin L_\nu$ by
\Cref{lem:bounded-frame}.  Positivity of $H$ depends only on the sign table of
the row.
\end{proof}

So each closure image is a union of rows, determined by the column
$b_\nu(\rho)=\mathbf 1\{\rho\subseteq L_\nu\}$.

\subsection{Columns from finite words}

Encode a decorated source by a word with one letter per source boundary
position.  The letter records the kind of the position (nonflat tip, flat
tip, notch, or convex vertex), the following gap type, the placement (at a
target tip or corner, on an open radial or convex side, at $p$, or at a core
notch), the role (core, $A$ arm, zero, $B$ arm, with free or saturated
transitions), and the flags (boundary start, kernel start, the three frame
marks).  All target data are constants of the fixed finite alphabet.  Stations
sit at tips ($U$) and notches ($M$), and a station is a kernel vertex if it
is a notch or a nonflat tip.

\begin{lemma}
\label{lem:regular}
The following languages are regular, with effectively constructed
deterministic automata: the well-formed words; the words satisfying N and the
feasibility conditions of \Cref{prop:feasibility}; the words whose frame is
nondegenerate on the strict source; for each row $\rho$, the words $T_\rho$
whose frame has positive synthetic determinant on $\rho$; the pairs of words
$E(w,w')$ of equal length describing the same source and the same record; and
for each row
\begin{equation}
  B_\rho(w)\iff\exists w'\bigl(P_a(w')\wedge E(w,w')\wedge T_\rho(w')\bigr),
  \label{eq:B-rho}
\end{equation}
where $P_a$ is the conjunction of the preceding conditions.
\end{lemma}

\begin{proof}
Number the positions $0,\dots,N-1$, the word starting at a hull tip of the
source.  A cyclic interval $(i,k)$ is $\{x:i<x<k\}$ if $i<k$ and
$\{x:x>i\}\cup\{x:x<k\}$ otherwise, so ``every position of the cyclic interval
$(i,k)$ has the letter property $\pi$'' is a first-order formula in the order
$<$; so are ``$y$ is the next position after $x$ with property $\pi$'' and
``$x$ is the first position with property $\pi$''.

\emph{The record by local and interval rules.}  By the proof of
\Cref{lem:cells}, at every point of the cell of a decorated word:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item the elementary interval from a station to the next one has length zero
        exactly when it is the first half of a saturated same-arm step on the
        $A$ arm (the second half on the $B$ arm), joins two zero positions, or
        joins two positions of one equality group of a convex subdivision;
        otherwise it is positive, and its support is the function of the two
        letters given by the table in \Cref{sec:bank};
  \item two stations coincide exactly when every elementary interval on one of
        the two cyclic arcs between them has length zero, because the stations
        lie in weak cyclic order on the convex kernel with total winding one;
  \item a source kernel edge is zero exactly when (b) holds for its two
        consecutive retained positions, and two nonzero kernel edges are
        positively codirected exactly when they have the same carrier side,
        read from the placements of their end stations, as the strictly convex
        target kernel has no two codirected sides;
  \item a source boundary step is zero exactly when it goes from a notch to the
        tip of a saturated transition on the $A$ arm (from that tip to the notch
        on the $B$ arm), joins two positions at $p$, or joins two positions of
        one convex group;
  \item the coincidences of boundary marks with stations and with target
        marks are: a notch with its own station; a tip at $p$ with every
        station at $p$; the tip of a saturated transition with the station and
        the notch before it (after it on the $B$ arm); their extensions along zero intervals by (b); and
        no others.
\end{enumerate}
Each rule refers only to the letters at one or two positions and to cyclic
intervals between them, so each relation of the record, and each of the cyclic
correspondences and straight runs built from them, is defined by a first-order
formula in $<$ and the letter predicates.

\emph{The formulas.}  Well-formedness is a conjunction of constraints at
single and adjacent positions: a notch follows a tip with a double gap, the
kinds alternate correctly, each flag occurs exactly once, and the boundary start
is at the first position.  The items of the list N are first-order conditions
on the role, kind, gap and placement tracks: N1 says that a tip next to a single
gap is not flat; N2 and N3 constrain the positions of $\mu(A)$, $\mu(B)$ and
their neighbours; N4 constrains the zero position when there is exactly one;
N5 compares the core positions with the fixed table of target-flat tips; N6
constrains the roles at a single gap; and N7 says that the cyclic role sequence
is core positions, then the $A$ arm, then zero positions, then the $B$ arm, a
Boolean combination of interval predicates.  The feasibility conditions of
\Cref{prop:feasibility} concern the source centre class and counts of tips and
flat tips up to a fixed bound, which are first-order.  The frame is
nondegenerate on the strict source exactly when the three frame flags sit on
distinct retained positions, since any three distinct kernel vertices of a
strict source in cyclic order have positive determinant.  For $T_\rho$, let
$x_1,x_2,x_3$ be the frame positions; their carrier sides are read from the
placements, and ``the entry $h$ lies in the support of the frame interval
between two marks'' is ``some elementary interval between them has $h$ in its
support'', a first-order formula.  By \Cref{prop:frame}, $H>0$ on $\rho$
exactly when some term $\alpha^*_\epsilon G_\epsilon$ is positive there, and a
factor $\beta^*$ is positive on $\rho$ exactly when its support contains an
entry positive on $\rho$; so $T_\rho$ is the finite disjunction, over the terms
$\epsilon$ with $G_\epsilon>0$ on $\rho$ (read from the sign table of $\rho$),
of the condition that every factor support of $\epsilon$ contains an entry
positive on $\rho$.  The predicate $E(w,w')$ over the product alphabet says that
the source-type tracks agree at every position and that each relation of the
record, defined by the formulas above, holds for $w$ at a tuple of positions
exactly when it holds for $w'$; it is first-order.  In \eqref{eq:B-rho} the
existential quantifier ranges over the placement and role tracks of a word
$w'$ of the same length, that is over one set of positions for each value of
these tracks, subject to the condition that they partition the positions; this
is a monadic second-order quantifier, a projection.  So every language is
definable in monadic second-order logic over finite words, and the theorem of
B\"uchi and Elgot \cite{Buchi,Elgot} (see also \cite[Theorem~2]{Trakhtenbrot},
stated there for infinite sequences; for the finite-word statement with its
constructive proof see \cite[Theorem~14]{MMMPR}) converts each formula
effectively into a deterministic automaton (products for conjunction,
complement for negation, projection for existential quantifiers).
\end{proof}

The comparison $E$ must not include the role track: a lone zero tip at an
edge centre may be allocated to either arm with the same record.

For a bit string $b$ on the rows, let $\mathcal A_{a,b}$ be a deterministic
automaton for
\begin{equation}
  P_a(w)\wedge\bigwedge_{b(\rho)=1}B_\rho(w)\wedge\bigwedge_{b(\rho)=0}\neg B_\rho(w),
  \label{eq:column-language}
\end{equation}
with $q_{a,b}$ states.  Its language is nonempty if and only if a final state
is reachable, and then it contains a word of length at most $q_{a,b}-1$.

\begin{proof}[Proof of \Cref{thm:SM-intro}]
Let $\mathcal R_a$ be the rows constructed above and let $\mathcal C_a$ be
the set of nonzero $b$ for which \eqref{eq:column-language} is nonempty.

\emph{(1) and (4).}  An actual branch with nonempty graph gives a word
satisfying $P_a$, by \Cref{prop:N-necessary} and the convex rule.  By
\Cref{cor:row-test} and \Cref{lem:bounded-frame}, the row $\rho$ lies in its
closure image exactly when $B_\rho$ holds, so the word is accepted by the
language of its column.  Conversely, an accepted word supplies a source and a
record; for each $1$-bit, \eqref{eq:B-rho} supplies a decoration of that record
with $H>0$ on $\rho$, which is realized by \Cref{thm:realization} or
\Cref{prop:convex-face} with bounded frame, and for each $0$-bit every
decoration has $H=0$ on $\rho$, so no approach exists.  The closure image of
that branch is $\bigcup_{b(\rho)=1}W_{a,\rho}$.  Since the rows are nonempty
and disjoint, distinct columns give distinct images.

\emph{(2).}  $N(a)=\lvert\mathcal C_a\rvert+\eps_a$, and $\mathcal C_a$ is
computed by deciding reachability in the finitely many automata
\eqref{eq:column-language}; no enumeration of sources is involved.

\emph{(3).}  Put $B_a=\max_bq_{a,b}$, which is effectively computable.  For
consecutive frames every nonempty image is a test of $\mathcal L_a$
(\Cref{prop:dictionary}, which uses (1)), and the explicit witnesses of
\Cref{sec:dictionary} have at most $n+2$ boundary vertices
(\Cref{prop:witnesses}).

\emph{(5).}  We first compute $\dim S_a$.  By \Cref{prop:converse} a
nonconvex equality polygon of type $a$ is determined by its tips $v_i$, its
centre $p$ and its ratio $R$, subject to the single incidences, the flat
equations $E_i=0$, and open conditions.  Translate $p$ to $0$ and use polar
coordinates $v_i=r_iu_i$ about $p$ at the tips other than a vertex centre, with
$d_i=1/r_i$; by \eqref{eq:E-polar} the flat equation at $v_i$ is
\[
  F_i\defeq R\bigl(d_{i+1}\sin\alpha_{i-1}+d_{i-1}\sin\alpha_i\bigr)
  -d_i\sin(\alpha_{i-1}+\alpha_i)=0 ,
\]
and $\alpha_{i-1}+\alpha_i<\pi$ at a flat tip.  At a solution, divide the
equation at $v_i$ by $d_i\sin(\alpha_{i-1}+\alpha_i)>0$ and write a variation
of the radii as $\delta d_j=d_jq_j$.  The derivative of $(F_i)$ in the $d$'s at
the flat tips then becomes $q_i-w_iq_{i+1}-(1-w_i)q_{i-1}$ plus terms in the
other $q$'s, with $w_i=Rd_{i+1}\sin\alpha_{i-1}/(d_i\sin(\alpha_{i-1}+\alpha_i))$;
here $w_i\in(0,1)$, because $F_i=0$ says that the two positive coefficients
add up to one.  If some tip is nonflat, the flat tips form maximal strings
whose outer neighbours are nonflat, and the derivative of the equations of a
string in the radii of that string, with $q=0$ at the outer neighbours, is
injective by the maximum principle: a solution of
$q_i=w_iq_{i+1}+(1-w_i)q_{i-1}$ with zero boundary values attains its maximum
and its minimum at the boundary.  So the flat equations have rank $\phi$ in the
radii of the flat tips.  If every tip is flat (an interior centre), the same
derivative on the whole cycle is $W-I$, where $W$ is the cyclic averaging
matrix with entries $w_i$ and $1-w_i$; its kernel consists of the constant
vectors, by the maximum principle on the cycle.  The transpose $W^{\mathsf T}$
has a fixed vector $\pi$ with positive entries: a limit point of the averages
$\frac1N\sum_{k<N}(W^{\mathsf T})^ke$ of a probability vector $e$ is a fixed
probability vector, and it is positive because every index has two neighbours
with positive weight.  So the range of $W-I$ is orthogonal to $\pi$.  The
derivative in $R$, after the same division, is the vector with positive entries
$(d_{i+1}\sin\alpha_{i-1}+d_{i-1}\sin\alpha_i)/(d_i\sin(\alpha_{i-1}+\alpha_i))$,
whose inner product with $\pi$ is positive; so it is not in the range, and the
flat equations have rank $m=\phi$ in the radii and $R$.  The single incidences
involve no radius: at an edge centre the incidence is $u_B=-u_A$, one equation
in the directions, and at a vertex centre it is $p=c_p$, two equations in the
coordinates of the tip $c_p$, which occurs in no flat equation because its two
neighbours are single-gap tips and so nonflat.  Hence the incidences and the
flat equations together have rank $s+\phi$, and by the implicit function
theorem the polygons of type $a$ form a smooth manifold of dimension
$2m+3-s-\phi$.  The positively oriented affine group, of dimension $6$, acts on
it, and freely, since an affine map fixing the three noncollinear frame
vertices is the identity; normalizing the frame selects one point of each
orbit.  So the polygons in the normalized position form a manifold of
dimension $2m+3-s-\phi-6=k_0-3$, by \Cref{cor:fan-consequences}.  For a strict
convex type there are $2n$ vertex coordinates and the same normalization, which
gives $2n-6$.  These manifolds are semialgebraic, and the semialgebraic
dimension of such a manifold $N\neq\emptyset$ is its dimension $d$ as a
manifold: by \cite[Theorem~2.3.6 and Corollary~2.8.9]{BCR}, $N$ is a finite
disjoint union of semialgebraic
sets homeomorphic to cubes $(0,1)^{d_i}$, and its dimension is $\max_id_i$;
invariance of domain gives $d_i\leq d$, and a piece with $d_i<d$ is a countable
union of compact sets, each with empty interior in $N$ by invariance of domain
again, so by Baire's theorem the pieces with $d_i<d$ do not cover $N$, and
$\max_id_i=d$.  The readout is the graph over these coordinates of a rational
map (the notches, the kernel vertices and the fractions are rational in the
tips, $p$ and $R$, and $p$ is rational in the readout), so $S_a$ has the same
dimension, and so has $W_a$, since a semialgebraic map does not raise the
dimension and closure does not raise semialgebraic dimension
\cite[Theorem~2.8.8 and Proposition~2.8.2]{BCR}.

Now let $\nu$ be a branch with $L_\nu\neq\emptyset$.  By \Cref{cor:row-test}
some decoration $\delta$ of its record and some row $\rho$ have $H>0$ on
$\rho$; so by \Cref{prop:frame} some term $\alpha^*_\epsilon G_\epsilon$ is
positive on $\rho$.  Its vertex determinant $G_\epsilon$ is then taken at three
target corners that are distinct as labels, and so it is positive at every
point of $S_a$, where the kernel is strictly convex.  Each factor of
$\alpha^*_\epsilon$ has a support containing an entry positive on $\rho$; the
bank entries are positive at every point of $S_a$ (the slots and sides have
positive length, and for a nonconvex type $R<1$ and the radial ends differ from
the centre), so
$\alpha^*_\epsilon>0$ on $S_a$, and $H>0$ on $S_a$.  The decoration $\delta$
satisfies N and is realized over every $z\in S_a$ by \Cref{thm:realization}
(by \Cref{prop:convex-face} for a convex target), with its record by
\Cref{lem:cells}; so $z\in\pr_2\Gamma_\nu$, and by the lower
bound in \eqref{eq:frame-compare} the envelope $\mathcal E_\nu(z)$ is positive.
The constant sequence $z_i=z$ and \Cref{lem:bounded-frame} give $z\in L_\nu$.
Hence $S_a\subseteq L_\nu\subseteq W_a=\overline{S_a}$: the image is dense in
$W_a$ and has the dimension of $S_a$.  Finally, since $L_\nu$ is dense in
$W_a$, its boundary relative to $W_a$ is $W_a$ minus its relative interior,
that is $\overline{W_a\setminus L_\nu}^{\,W_a}$.
\end{proof}

\subsection{Exact envelopes}

Fix $z$, with the centre of step (4) of the row construction when $R=1$, and
an accepted decoration $d$ of the record of $\nu$.  The weak sources over $z$
with this decoration are the configurations $X_d(z,b)$ for the values $b$ of
the free options (\Cref{lem:decoration-form}, \Cref{thm:realization},
\Cref{prop:convex-face}).  Normalize the arm variables by
$\zeta_i=x_i/(R^ix_0)$, so that $x_{i+1}=Rb_ix_i$ becomes
$\zeta_{i+1}=b_i\zeta_i$ and the freedom of an arm is the ordered simplex
$1=\zeta_0\geq\zeta_1\geq\dots\geq\zeta_d>0$, with $\zeta_{i+1}=\zeta_i$ at
saturated options and $\zeta_{i+1}<\zeta_i$ at free ones; likewise for the other
arm, and a convex subdivision of a side is an ordered simplex of positions.
Every mark is affine in the variables of its own side: a station
$Rx_ia=R^{i+1}x_0\zeta_ia$ and a notch $\frac R{1+R}(x_i+x_{i+1})a$ are linear in
the variables of its arm, a crossing notch is linear in the variables of the
two arms of an edge-centre radial side, which form one group, and the marks off
the radial sides are fixed.  By the expansion of \Cref{prop:frame}, the frame
determinant is affine in the position of a single mark on a side, depends on two
marks of one side only through their separation, which is affine in the
variables of that side, and vanishes for three; so it is separately affine in
the groups of variables of different sides.  For fixed values of the other
groups, its supremum over the cell of one group is its maximum over the closed
simplex, attained at a vertex; replacing the groups by vertices one at a time,
the supremum over the cell equals the maximum over choices of vertices of the
closed simplices, the cells being open only changes a maximum into a supremum
of the same value.  A vertex of a closed normalized simplex gives the value $1$
to a prefix of its coordinates and $0$ to the rest, consistently with the
forced equalities, and only the at most six tips entering the three frame
stations matter; these vertex choices are the \emph{endpoint choices} $q$, at
most $2^6$ per decoration.  Taking the maximum over the accepted decorations,
\begin{equation}
  \mathcal E_\nu(z)=\max_{\text{decorations }d,\ \text{endpoint choices }q}D_{d,q}(z,p).
  \label{eq:exact-envelope}
\end{equation}
Let $H_\nu$ be the maximum of the synthetic determinants of the accepted
decorations; a synthetic determinant does not depend on the free options.  The
upper bound of \eqref{eq:frame-compare} at every assignment, and its lower
bound at the common assignment of a decoration with $H=H_\nu$, give
\begin{equation}
  2^{-3(L+4)}R^{3(L+1)}H_\nu\leq\mathcal E_\nu\leq(8L)^3H_\nu .
  \label{eq:envelope-compare}
\end{equation}

The loss of a power of $R$ is one-sided and cannot be removed uniformly in the
source.  Let the target have a vertex centre, with radial ends $A$, $B$ at
distances $x_0$, $y_0$ on the rays of $a$, $b$.  Let the source insert $r\geq1$
tips $A_1,\dots,A_r$ on the ray of $a$ after $A$ and $s\geq1$ tips
$B_s,\dots,B_1$ on the ray of $b$ before $B$, all nonflat, with free ratios,
double gaps along each ray, and the terminal single gaps $A_r\to c_p\to B_s$;
this decoration satisfies N.  Frame it by the stations $U_{A_r}$, $p$,
$U_{B_s}$, which are consecutive source kernel marks.  By
\eqref{eq:consecutive-det} at the corner $p$, the frame determinant is
$\Delta_p(x_r/x_0)(y_s/y_0)=\Delta_pR^{r+s}\prod_ib_i\prod_jb_j'$, and by
\Cref{thm:realization} every value of the free options occurs, so
\[
  \mathcal E_{r,s}=\Delta_pR^{r+s}
\]
exactly.  On the side $[U_A,p]$ the two frame intervals $[U_A,U_{A_r}]$ and
$[U_{A_r},p]$ both have support $\{u\}$ (free same-arm halves, and an
arm-to-zero single), so $B=2u$ and the synthetic fraction of $[U_{A_r},p]$ is
$\frac12$; likewise on $[p,U_B]$.  So $H=\Delta_p/4$ and
$\mathcal E_{r,s}=4R^{r+s}H$, with $r+s$ unbounded in the source.  So
finiteness of the closure images does not extend to finiteness of their
quantitative orders.

\section{Consecutive frames and the counts}
\label{sec:dictionary}

\subsection{The consecutive dictionary}

For a target kernel corner $T_j$ (indices of the kernel vertices of $a$) put
\[
  \Delta_j=\dt{T_j-T_{j-1}}{T_{j+1}-T_j},\qquad G_j=\{\Delta_j>0\}\cap W_a .
\]
\emph{Frame conventions.}  In \Cref{thm:CC-intro}(i)--(iii) the source frames
and the target frame are consecutive, and we index the kernel corners so that
the middle frame vertex is $T_0$; then $G_0=W_a$.  In (iv) the source frames
are arbitrary, and so is the target frame except in the lower bound
$\binom{n-3}3$, where it is consecutive; the last statement of (iv) maximizes
over all target frames and types.  Statement (iii)
concerns $n\geq12$ for even $n$ and $n\geq13$ for odd $n$.

\begin{lemma}[Stations]
\label{lem:stations}
Let $x$ be a weak source over a strict target with source kernel marks
$K_0,K_1,\dots$ in order.  If $\dt{K_i-K_{i-1}}{K_{i+1}-K_i}>0$ in target
coordinates, then $K_i=T_j$ for a target corner, $K_{i-1}\in[T_{j-1},T_j)$
and $K_{i+1}\in(T_j,T_{j+1}]$, and with $a_\pm$ the distances of
$K_{i\pm1}$ from $T_j$ and $l_\pm$ the lengths of the incident sides,
\begin{equation}
  \dt{K_i-K_{i-1}}{K_{i+1}-K_i}=\Delta_j\,\frac{a_-}{l_-}\frac{a_+}{l_+}.
  \label{eq:consecutive-det}
\end{equation}
\end{lemma}

\begin{proof}
By \Cref{lem:cells}, $[K_{i-1},K_i]$ and $[K_i,K_{i+1}]$ lie in closed target
sides $s,s'$ with the same orientation.  The three marks are not collinear,
so $s\neq s'$, and two distinct sides of the strictly convex target kernel
meet only at a common corner; so $K_i=T_j$.  The orientation forces
$s=[T_{j-1},T_j]$ and $s'=[T_j,T_{j+1}]$.  Then
$K_{i\mp1}=T_j\mp\frac{a_\mp}{l_\mp}(T_j-T_{j\mp1})$ gives
\eqref{eq:consecutive-det}.
\end{proof}

For a boundary centre put $u=\lvert A-p\rvert$, $v=\lvert B-p\rvert$ and
$c_A=u/(u+v)$ (interpreted through determinant products on a collapsed side).
The \emph{local list} $\mathcal L_a$ consists of the following candidate
tests, attached to the possible middle stations of a consecutive source
frame:
\begin{center}
\small
\begin{tabular}{@{}lp{0.52\textwidth}@{}}
\toprule
middle station & candidate tests\\
\midrule
corner of a convex target; nonradial nonflat $U_i$ & $G_j$\\
notch $M_i$ & $G_j$, with the preceding neighbour optionally replaced by $U_i$ if $v_i$ is flat, and the following one by $U_{i+1}$ if $v_{i+1}$ is flat (positivity sets)\\
outer end $U_A$ of an edge-centre radial side & $G_A$, $G_A\cap\{c_A>0\}$, $G_A\cap\{(1-R)c_A>0\}$\\
outer end $U_B$ & the same with $A,B$ exchanged\\
outer end of a vertex-centre arm & $G_A$, $G_A\cap\{1-R>0\}$\\
vertex centre $p$ & $G_p$\\
\bottomrule
\end{tabular}
\end{center}
At a flat tip, \eqref{eq:scale-identity} gives
$U_i-M_{i-1}=\xi_i(M_i-M_{i-1})$ and $M_i-U_i=(1-\xi_i)(M_i-M_{i-1})$, so a
cut test is the full test times $1-\xi_i$ or $\xi_{i+1}$.  Write $G_i^-$ and
$G_i^+$ for the notch test at $M_i$ cut toward $U_i$ and toward $U_{i+1}$, and
$G_i^{\pm}$ for both cuts.

At a boundary centre we use the decoration of \Cref{sec:weak} for a weak source
$x$ over $z\in S_a$: the inward arm $\mu(A)=A_0,A_1,\dots,A_d$ at distances
$u=x_0>x_1>\dots>x_d>0$ from $p$ along $a$, the zero string, and the outward
arm $B_e,\dots,B_0=\mu(B)$ at distances $y_e<\dots<y_0=v$ along $b$, with
$x_{i+1}=Rb_ix_i$ and $y_{i+1}=Rb_i'y_i$ (\Cref{lem:decoration-form}(3)).  We say
that $B_j$ has \emph{depth} $j$; then
\[
  \frac{y_j}v=R^j\prod_{i<j}b_i'\in(0,R^j],
\]
with supremum $R^j$ over the free options.  By \eqref{eq:stations}, with the
centre $p$ and ratio $R$ of $z$ (\Cref{lem:decoration-form}), a source tip at
$p+\xi a$ has contracted station $p+R\xi a$, and a source double gap from
$p+\xi a$ to $p+\eta a$ has its notch at $p+\frac R{1+R}(\xi+\eta)a$; at an edge
centre $b=-a$, so a tip at distance $y$ on the outward arm has $\xi=-y$.

\begin{lemma}[Outer-end fractions]
\label{lem:outer-fractions}
Let $a$ be a strict nonconvex target type, $z\in S_a$, and $x$ a weak source
over $z$, with a consecutive source frame $(K_-,K_0,K_+)$ of positive
determinant.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Edge centre, $K_0$ at $U_A$.}  Let $M$ be the target notch
        preceding $U_A$.  Then $K_-=M$, the radial kernel side is
        $[U_A,U_B]$, of length $R(u+v)$, it contains $p$ at distance $Ru$ from
        $U_A$, and with $\varphi$ the distance of $K_+$ from $U_A$ divided by
        $R(u+v)$ and $c=c_A$,
        \[
          \dt{K_0-K_-}{K_+-K_0}=\Delta_A\,\varphi .
        \]
        If $\mu(A)$ is source-nonflat, then $K_0=U_{A_0}$ and, according to the
        first source gap from $A_0$,
        \begin{center}
        \small
        \begin{tabular}{@{}lll@{}}
        \toprule
        first gap from $A_0$ & $\varphi$ & supremum\\
        \midrule
        single to $B_j$ (depth $j$) & $c+\frac{y_j}v(1-c)$ & $c+R^j(1-c)$\\
        single to a zero tip & $c$ & $c$\\
        double to $A_1$, free $b_0$ & $\frac{R(1-b_0)c}{1+R}$ & $\frac{Rc}{1+R}$\\
        double to $B_j$ (depth $j$) & $\frac{Rc+(y_j/v)(1-c)}{1+R}$ & $\frac{Rc+R^j(1-c)}{1+R}$\\
        double to a zero tip & $\frac{Rc}{1+R}$ & $\frac{Rc}{1+R}$\\
        \bottomrule
        \end{tabular}
        \end{center}
        and a saturated double to $A_1$ puts the next kernel mark at $U_A$,
        which is excluded.  If $\mu(A)$ is source-flat, then $x_1=Rx_0$, $K_0$ is
        the notch of the gap $A_0\to A_1$, which lies at $U_A$, and
        $\varphi=(1-R)c+\psi$, where $\psi=0$ if $A_1$ is source-nonflat, and
        otherwise, according to the gap from $A_1$, which is double,
        \[
          \psi=\frac{R^2(1-b_1)c}{1+R}\ \text{(to $A_2$)},\quad
          \psi=\frac{R^2c}{1+R}\ \text{(to a zero tip)},\quad
          \psi=\frac{R^2c+(y_j/v)(1-c)}{1+R}\ \text{(to $B_j$)},
        \]
        with $b_1=1$ (so $\psi=0$) when the option is saturated.
  \item \emph{Edge centre, $K_0$ at $U_B$:} the mirror statement, with $A,B$,
        $u,v$, $c_A,c_B=1-c_A$ and the two arms exchanged.
  \item \emph{Vertex centre, $K_0$ at the outer end $U_A$ of an arm.}  The
        radial kernel side is $[U_A,p]$, of length $Ru$, the preceding mark is
        the target notch before $U_A$, and with $\varphi$ measured as a fraction of
        $Ru$, the values are those of \textup{(a)} with $c=1$ and without the
        rows and terms that involve $B_j$.
  \item \emph{Vertex centre, $K_0$ at $p$.}  If $q$ is the number of zero tips,
        $K_-$ is the last kernel mark of the $A$ arm and $K_+$ the first of the
        $B$ arm, and their distances from $p$, as fractions of the sides
        $[U_A,p]$ and $[p,U_B]$, are $x_d/u$ or $x_d/((1+R)u)$, and $y_e/v$ or
        $y_e/((1+R)v)$, according as the gap joining the arm to the zero string
        is single or double; their suprema are $R^d$ or $R^d/(1+R)$, and $R^e$ or
        $R^e/(1+R)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $p=0$ and measure positions on the line $\R a$ by the coordinate $\xi$ along
$a$.  Then $U_A$ is at $Ru$, the station of $p$ is at $0$, and at an edge centre
$U_B$ is at $-Rv$; so the radial side has length $R(u+v)$, $p$ is at distance
$Ru$ from $U_A$, at fraction $c=u/(u+v)$, and a point at coordinate $\xi$ has
fraction $(Ru-\xi)/(R(u+v))$.

\emph{The preceding mark.}  Let $v$ be the tip before $A$, so that $M$ is the
notch of the target double gap $v\to A$.  By \Cref{lem:decoration-form}(1) no
source tip lies in the open chord of that gap, and no two consecutive limit
tips coincide away from $p$; so the source gap over it runs from the source tip
at $v$ to $A_0$.  It is double, since a single gap would put $p$ on the line
$vA$, and its notch is $M$, by \eqref{eq:stations} with the limiting centre and
ratio.  In the cyclic list of source stations this notch is followed directly
by the station of $A_0$, which is at $U_A$.  So the kernel mark preceding $K_0$
is $M$: if $\mu(A)$ is nonflat, $K_0$ is the station of $A_0$; if $\mu(A)$ is
flat, that station is not a kernel vertex and $K_0$ is the next station, also at
$U_A$ (see below).  Hence $K_-=M$, $a_-=l_-$ in \eqref{eq:consecutive-det}, and
the determinant is $\Delta_A\varphi$ with $\varphi=a_+/l_+$.

\emph{$\mu(A)$ nonflat.}  Then $U_{A_0}=U_A$ is a source kernel vertex and is the
target corner, so $K_0=U_{A_0}$.  The source tip after $A_0$ is $A_1$, a zero tip
or the innermost outward tip $B_j$ ($j=e$), by the order of the decoration; a
single gap must have $p$ on the closed segment of its ends (N6), so a single
goes to a zero tip or to $B_j$.  The next source kernel mark $K_+$ is: for a
single gap, the station of its far end, which is source-nonflat by N1; for a
double gap, its notch.  In coordinates:
\begin{itemize}
  \item single to $B_j$: $K_+=U_{B_j}$ at $-Ry_j$; distance $R(u+y_j)$;
        $\varphi=\frac{u+y_j}{u+v}=c+\frac{y_j}v(1-c)$, as $\frac v{u+v}=1-c$;
  \item single to a zero tip: $K_+$ at $0$; distance $Ru$; $\varphi=c$;
  \item double to $A_1$, $x_1=Rb_0u$: by the first value in
        \eqref{eq:arm-intervals} the distance is $\frac{R^2(1-b_0)u}{1+R}$, so
        $\varphi=\frac{R(1-b_0)c}{1+R}$; for $b_0=1$ it is $0$, that is $K_+=U_A$;
  \item double to $B_j$: the first crossing value after \eqref{eq:arm-intervals},
        with $x=u$, $y=y_j$, gives the distance $\frac{R(Ru+y_j)}{1+R}$, so
        $\varphi=\frac{Ru+y_j}{(1+R)(u+v)}=\frac{Rc+(y_j/v)(1-c)}{1+R}$;
  \item double to a zero tip: the notch is at $\frac{Ru}{1+R}$, at distance
        $Ru-\frac{Ru}{1+R}=\frac{R^2u}{1+R}$; $\varphi=\frac{Rc}{1+R}$.
\end{itemize}
The suprema follow from $b_0\in(0,1)$ free and $y_j/v\in(0,R^j]$.

\emph{$\mu(A)$ flat.}  By N2, $d\geq1$ and $b_0=1$, so $x_1=Rx_0=Ru$; by N3 the
tip after $A_0$ is the positive arm tip $A_1$, so the gap $A_0\to A_1$ is double
(N6), with notch at $\frac R{1+R}(u+Ru)=Ru$, the position of $U_A$.  The source
kernel has no vertex at the flat $A_0$, so its marks on the two target sides at
$U_A$ are $M$, this notch, and then the next marks inward; so $K_0$ is the notch.
The station of $A_1$ is at $Rx_1=R^2u$, at distance $Ru-R^2u=R(1-R)u$ from $U_A$,
which is the second value in \eqref{eq:arm-intervals} at $b=1$; its fraction is
$(1-R)c$.  If $A_1$ is source-nonflat, $K_+$ is that station and $\psi=0$.  If
$A_1$ is source-flat, it is incident to no single gap (N1), the gap from $A_1$
is double, its notch is $K_+$, and $\psi$ is the distance from the station of
$A_1$ to that notch divided by $R(u+v)$.  By \eqref{eq:arm-intervals} with
$x=x_1=Ru$: to $A_2$, with $x_2=Rb_1x_1$, the distance is
$\frac{R^2(1-b_1)Ru}{1+R}$ and $\psi=\frac{R^2(1-b_1)c}{1+R}$; to a zero tip the
notch is at $\frac{R\cdot Ru}{1+R}$, the distance is $\frac{R^3u}{1+R}$ and
$\psi=\frac{R^2c}{1+R}$; to $B_j$ the distance is $\frac{R(R\cdot Ru+y_j)}{1+R}$
and $\psi=\frac{R^2u+y_j}{(1+R)(u+v)}=\frac{R^2c+(y_j/v)(1-c)}{1+R}$.

(b) is the same computation read from the other end.  (c) At a vertex centre the
single gap at $A$ runs from $A$ to $c_p=p$, so the radial kernel side is
$[U_A,p]$, of length $Ru$, and fractions of it are those above with $u+v$
replaced by $u$, that is $c=1$.  The source boundary passes from the last tip of
the $A$ arm to the zero string ($q\geq1$, N7) and never directly to the $B$ arm,
which lies on another ray; so the rows and terms with $B_j$ do not occur, and the
computations above apply verbatim to the others.  (d) The kernel marks at $p$
are the stations of the zero tips and the notches between them; a frame whose
middle mark is at $p$ and whose neighbours lie on the two sides at $p$
(\Cref{lem:stations}) has $K_-$ the last kernel mark on the $A$ arm.  The last
tip $A_d$ is joined to the first zero tip by a single gap, and then $A_d$ is
source-nonflat and $K_-=U_{A_d}$ at distance $Rx_d$ from $p$, or by a double
gap, and then $K_-$ is its notch, at $\frac{R(x_d+0)}{1+R}$; as fractions of $Ru$
these are $x_d/u$ and $x_d/((1+R)u)$, with $x_d/u=R^d\prod_{i<d}b_i\in(0,R^d]$.
The $B$ arm is the mirror image.
\end{proof}

\begin{proposition}[Consecutive dictionary]
\label{prop:dictionary}
For consecutive source frames, every closure image is one of the tests in
$\mathcal L_a$, every test in $\mathcal L_a$ occurs, and
\begin{equation}
  N_{\rm cons}(a)=\eps_a+\#\{\text{distinct sets among the tests of }\mathcal L_a\}.
  \label{eq:dictionary-count}
\end{equation}
\end{proposition}

\begin{proof}
By \Cref{lem:stations} the middle frame station is a target corner and its
neighbours lie on the two incident sides.  A nonradial kernel side has no
interior station except the station $U_i$ of a flat tip, so at a notch the
only alternatives are the two optional replacements, and at a nonradial $U$
the neighbouring notches are compulsory; every subset of the two
unflattenings is realized by retaining the desired $U$'s in the source type
(\Cref{thm:realization}).  At an outer end $U_A$ of an edge-centre radial side, \Cref{lem:outer-fractions}(a)
gives the frame determinant $\Delta_A\varphi$, with $\varphi$ one of the listed
values.  The free options take every value in $(0,1)$, simultaneously on both
arms (\Cref{thm:realization}), so along an approach the determinant can be kept
near $\Delta_A$ times the supremum of $\varphi$, and the test of a decoration is
the positivity of $\Delta_A$ times that supremum, by \Cref{lem:bounded-frame},
since $\varphi\leq1$ and the suprema are continuous in $(c,R)$ on $G_A$.  On $G_A$ the radial side has
positive length (otherwise $U_B=U_A$ and $\Delta_A=0$), $R>0$ by
\Cref{lem:reduce-target}, $R\leq1$, and $0\leq c\leq1$.  So the suprema
$c+R^j(1-c)$ and $\frac{Rc+R^j(1-c)}{1+R}$, and $(1-R)c+\frac{R^2c+R^j(1-c)}{1+R}$,
are positive on all of $G_A$; the values $c$, $\frac{Rc}{1+R}$,
$(1-R)c+\frac{R^2c}{1+R}$ are positive exactly where $c>0$; and $(1-R)c$, the
value when $\psi=0$, is positive exactly where $(1-R)c>0$.  (The saturated first
double gives $\varphi=0$ and no positive determinant.)  So every consecutive
frame centred at $U_A$ has one of the three nested tests $G_A$,
$G_A\cap\{c_A>0\}$, $G_A\cap\{(1-R)c_A>0\}$, and a record permitting several
alternatives gives their union, which is again the largest of them.  The end
$U_B$ is the mirror image, and on a vertex-centre arm
\Cref{lem:outer-fractions}(c) gives, in the same way, the tests $G_A$ and
$G_A\cap\{1-R>0\}$.  At a vertex centre the middle station $p$ has neighbours at
the positive fractions of \Cref{lem:outer-fractions}(d), with suprema $R^d$ or
$R^d/(1+R)$ and $R^e$ or $R^e/(1+R)$, and the free options of the two arms are
realized simultaneously by \Cref{thm:realization}; so by
\eqref{eq:consecutive-det} the only test is $\Delta_p>0$.  In a convex subdivision the neighbours of a surviving corner can
be placed at fixed positive fractions of the incident sides simultaneously,
and no determinant about a lost corner is positive.  Formula
\eqref{eq:dictionary-count} follows from \Cref{thm:SM-intro}(1).
\end{proof}

\begin{proposition}[Witnesses]
\label{prop:witnesses}
Every test of $\mathcal L_a$ is the closure image of a source with at most
$n+2$ boundary vertices.
\end{proposition}

\begin{proof}
In each case we name a source type and a decoration satisfying N.  By
\Cref{thm:realization} it is realized over every $z\in S_a$ with every value of
the free options, and its consecutive frame has determinant $\Delta\varphi$,
with $\Delta$ the test determinant at the middle station and the supremum of
$\varphi$ given by \Cref{lem:outer-fractions} or \eqref{eq:scale-identity}.
That supremum is continuous on $W_a$, so by \Cref{lem:bounded-frame} the
closure image is the positivity set of $\Delta$ times it, the stated test.

\emph{Full tests.}  For a corner $T_j$ of the target kernel the source is the
target type itself, decorated by the identity, with the consecutive frame
centred at $T_j$.  The frame neighbours are the adjacent target corners, at
fraction $1$ of the incident sides (at $U_A$ the next corner is $U_B$, the
single to $B$ at depth $0$ in \Cref{lem:outer-fractions}(a), which gives
$\varphi=1$), so the test is $G_j$.

\emph{Cuts.}  For the cut of the test at $M_i$ toward $U_i$, $v_i$ flat, the
source is the target type with $v_i$ made nonflat, decorated by the identity;
this satisfies N, since N5 restricts only source-flat tips.  In the source
kernel $U_i$ is a vertex between $M_{i-1}$ and $M_i$, so the frame centred at
$M_i$ with preceding neighbour $U_i$ has determinant $(1-\xi_i)\Delta_i$ by
\eqref{eq:scale-identity}: the test $G_i^-$.  The other cut and the double cut
are the same with $v_{i+1}$, or both tips, made nonflat.  The boundary length
is unchanged.

\emph{The test $G_A\cap\{c_A>0\}$.}  At an edge centre let the source replace
the single $A\to B$ by a double $A\to X$ and a single $X\to B$, where $X$ is a
new nonflat tip on the $A$ arm at distance $Rbx_A$ from $p$, with a free option
$b\in(0,1)$, and $\mu(A)$ is nonflat.  This satisfies N: $X$ and $B$ are
nonflat (N1), the single $X\to B$ joins the two opposite rays through $p$
(N6), and N2, N3 do not apply.  The frame centred at $U_A$ has following
neighbour the notch of $A\to X$, and by \Cref{lem:outer-fractions}(a) (double to
$A_1$, free) its fraction has supremum $Rc_A/(1+R)$, positive on $G_A$
exactly where $c_A>0$.

\emph{The test $G_A\cap\{(1-R)c_A>0\}$.}  Make the same replacement, with
$\mu(A)$ flat, the option of $A\to X$ saturated, so that $X$ is at distance
$Rx_A$, and $X$ nonflat.  N2 and N3 hold ($d=1$, $b_0=1$, and the tip after
$\mu(A)$ is the arm tip $X$), and N1, N6 as before.  The frame centred at the
notch of $A\to X$, which lies at $U_A$, with following neighbour $U_X$, has
fraction $(1-R)c_A$ by \Cref{lem:outer-fractions}(a) with $\psi=0$.

At a vertex centre the second construction, made before the single gap
$A\to c_p$ ($X$ on the ray of $A$, a double $A\to X$ and a single $X\to c_p$),
gives the fraction $1-R$ by \Cref{lem:outer-fractions}(c), that is the test
$G_A\cap\{1-R>0\}$.  The tests at $B$ are obtained in the same way, following
the cyclic order from $B$.  Each construction replaces one single gap by a
double gap and a single gap, adding one tip and one notch, so the source has
$n+2$ boundary vertices.

For a convex target the test $G_j$ is the closure image of the target type
itself with the consecutive frame centred at $T_j$: its graph consists of the
pairs of a point of $S_a$ and the same polygon normalized by the frame centred
at $T_j$, its frame determinant is $\Delta_j$, and
\Cref{lem:bounded-frame} gives $L_\nu=G_j$; here $n$ boundary vertices
suffice.
\end{proof}

\subsection{Coincidences of tests}

For a type $a$, list the tests $L_1,\dots,L_q$ of $\mathcal L_a$ with their
values $b_i(\rho)$ on the rows.  The number of distinct ones is
\begin{equation}
  \sum_{i=1}^q\prod_{j<i}\Bigl(1-\prod_{\rho\in\mathcal R_a}
  \mathbf 1\{b_i(\rho)=b_j(\rho)\}\Bigr),
  \label{eq:first-representatives}
\end{equation}
which counts the first representative of each distinct column.

\begin{lemma}
\label{lem:local-equivalences}
\textup{(a)} If both ends of the gap $i$ are flat, then
$G_i^-=G_i\cap G_{i+1}$ and $G_i^+=G_{i-1}\cap G_i$.
\textup{(b)} If the left end of gap $i$ is nonflat and the right end flat, then
$G_i\subseteq G_{i+1}$; symmetrically for a flat--nonflat gap.
\textup{(c)} Let $A$ be the start of the single gap of an edge centre, or an
outer end of a vertex-centre arm, let $M$ be the notch before $U_A$ and $v$
the tip before $A$, and put $x=U-p$.  At every point of $W_a$, with any lift
of the centre,
\begin{equation}
  \dt{U_A-M}{(p+Rx_A)-U_A}=\dt{M-U_v}{U_A-M}=\frac{1-R}{1+R}\dt{x_v}{x_A}.
  \label{eq:radial-duplicate}
\end{equation}
So the weighted test at $A$ equals the test of the notch $M$ cut toward
$U_v$ if $v$ is flat, and the full notch test if $v$ is nonflat; and the
mirror statement holds at $B$.
\end{lemma}

\begin{proof}
(a), (b).  Let $\bar z\in W_a$.  By \Cref{lem:reduce-target}, $\bar z$ is a weak
source of type $a$ over a strict polygon $P_b$ if $R<1$, or a convex datum if
$R=1$; in both cases consecutive kernel marks of $a$ lie in one closed side of
the limit kernel with the same orientation (\Cref{lem:cells}, and the ordered
subdivision of \Cref{prop:convex-face}).  Hence, as in \Cref{lem:stations}, the
test determinant $\Delta_T$ at a kernel vertex $T$ of $a$ is positive at
$\bar z$ exactly when $T$ lies at a corner of the limit kernel and its two
neighbouring kernel marks of $a$ differ from it.  If both ends of gap $i$ are
flat, the kernel neighbours of $M_i$ in $a$ are $M_{i-1}$ and $M_{i+1}$, and
by \eqref{eq:scale-identity} the cut determinants are $(1-\xi_i)\Delta_i$ and
$\xi_{i+1}\Delta_i$; so $G_i^-=G_i\cap\{U_i\neq M_i\}$ and
$G_i^+=G_i\cap\{U_{i+1}\neq M_i\}$.

\emph{The corners reached by a notch, $R<1$.}  Take $p=0$.  The tips of $a$ lie
at tips of $P_b$, on the radial rays, or at $p$, and the corners of $K(P_b)$
are its notches, the stations $U_c$ of its nonflat core tips, $U_A$, $U_B$, and
$p$ at a vertex centre.  We claim that the notch
$M_i=\frac R{1+R}(v_i+v_{i+1})$ lies at a corner only in the following cases:
($\alpha$) $v_i,v_{i+1}$ lie at two consecutive tips $c,c'$ of $P_b$ joined by
a double gap, and $M_i$ is its notch; ($\beta$) $v_i=\mu(A)$, $v_{i+1}$ is the
first arm tip with $x_1=Rx_0$, and $M_i=U_A$, or the mirror case $M_i=U_B$;
($\gamma$) at a vertex centre $v_i=v_{i+1}=p=M_i$.  Indeed, matched core tips
that are consecutive in $a$ lie at consecutive tips of $P_b$, since no tip of
$a$ lies in the open chord of a double gap of $P_b$; and by the boundary order
of the decoration the only consecutive pairs of $a$ with one tip matched and
one radial are the core tip before $A$ with $\mu(A)$ and $\mu(B)$ with the core
tip after $B$, which are again of type ($\alpha$).  If $P_b$ has a vertex
centre and no core tip, $\mu(B)$ and $\mu(A)$ are consecutive in $a$, over the
double gap $B\to A$ of $P_b$, again of type ($\alpha$).  Otherwise both tips lie on
the radial lines.  On a ray, consecutive distances $x>x'\geq0$ give
$\frac R{1+R}(x+x')\leq Rx\leq Rx_0$, with equality exactly when $x=x_0$ and
$x'=Rx_0$, which is ($\beta$); a crossing notch lies strictly inside the radial
side; and the notch is at $p$ exactly when $x=x'=0$, which is ($\gamma$).
Finally $M_i$ is never at a station $U_c$ of a core tip: $U_c$ is off the
radial lines, and in case ($\alpha$) $M_i$ is a notch of $P_b$, distinct from
its stations.

\emph{Proof of (a), $R<1$.}  Let $\bar z\in G_i$, so that $M_i$ is at a corner.
We show $U_i\neq M_i\iff\Delta_{i+1}>0$; the equivalence
$U_{i+1}\neq M_i\iff\Delta_{i-1}>0$ is the mirror image.  In case ($\alpha$),
$U_i=U_c\neq M_i$, and we show $\Delta_{i+1}>0$.  As $v_{i+1}$ is flat in $a$,
either $c'$ is a flat core tip of $P_b$ (N5) or $c'=A$ and $v_{i+1}=\mu(A)$;
the gap into $B$ is single, so $c'\neq B$.  In the first case $v_{i+2}$ lies at
the next tip $c''$ of $P_b$, the gap $c'\to c''$ is double, and $M_{i+1}$ is its
notch, a corner; its preceding neighbour in $a$ is $M_i$, the notch of
$c\to c'$, and its following neighbour is $U_{c''}$ or the notch of the next
gap of $a$, which is a notch of $P_b$ or $U_A$; both differ from $M_{i+1}$.  In
the second case the gap $\mu(A)\to A_1$ is saturated by N2, so $M_{i+1}=U_A$, a
corner, preceded by $M_i\neq U_A$ and followed by the station $R^2x_0a$ of
$A_1$ or by a notch $\frac R{1+R}(Rx_0+\xi)a$ with $\xi\leq R^2x_0$, both
different from $U_A$.  So $\Delta_{i+1}>0$.  In case ($\beta$) with
$M_i=U_A$, $U_i=U_A=M_i$, and $M_{i+1}=\frac R{1+R}(Rx_0+\xi)a$, with $\xi$ the
position of the tip after $A_1$, lies strictly inside the radial side, so
$\Delta_{i+1}=0$.  The case $M_i=U_B$ is the mirror image: there $U_i$ is the
station of the tip at $Ry_0b$, different from $U_B$, and $M_{i+1}$ is the
notch of the gap of $P_b$ after $B$, a corner preceded by $U_B$ and followed by
a different mark, so $\Delta_{i+1}>0$.  In case ($\gamma$), $U_i=p=M_i$, and
$M_{i+1}$ is $p$, equal to its preceding neighbour $M_i$, or a notch inside an
open radial side; so $\Delta_{i+1}=0$.

\emph{Proof of (b), $R<1$.}  Now $v_i$ is nonflat and $v_{i+1}$ flat, so the
kernel neighbours of $M_i$ in $a$ are $U_i$ and $M_{i+1}$.  Let $\bar z\in G_i$:
$M_i$ is at a corner and $U_i\neq M_i$.  This excludes ($\gamma$) and the case
$M_i=U_A$ of ($\beta$), where $U_i=M_i$.  In the case $M_i=U_B$ and in case
($\alpha$) the arguments just given show $\Delta_{i+1}>0$.  So
$G_i\subseteq G_{i+1}$, and the flat--nonflat case is the mirror image.

\emph{The case $R=1$.}  By \Cref{lem:reduce-target}, $U_t=v_t$ and
$M_t=\frac12(v_t+v_{t+1})$ on the limiting convex polygon, which is the limit
kernel.  A notch $M_i$ lies at a corner only if $v_i=v_{i+1}$ equals that
corner, and then $U_i=U_{i+1}=M_i$.  In (a) neither cut is positive, and
$\Delta_{i\pm1}=0$: the notch $M_{i+1}=\frac12(v_{i+1}+v_{i+2})$ is at a corner
only if $v_{i+2}=v_{i+1}$, and then it coincides with its preceding neighbour
$M_i$; likewise for $M_{i-1}$.  In (b), $\bar z\in G_i$ would need
$U_i\neq M_i$ with $M_i$ at a corner, which is impossible.

(c) With $x=U-p$, $M-p=\frac{x_v+x_A}{1+R}$, so
$U_A-M=\frac{Rx_A-x_v}{1+R}$, $(p+Rx_A)-U_A=-(1-R)x_A$ and
$M-U_v=\frac{x_A-Rx_v}{1+R}$; both determinants equal
$\frac{1-R}{1+R}\dt{x_v}{x_A}$.  The point $p+Rx_A$ is at fraction $(1-R)c_A$
of the radial side because $p$ lies on it.
\end{proof}

\begin{lemma}[Gauge coincidences]
\label{lem:satellite}
\textup{(a)} Let $a$ have an interior centre, one nonflat tip $v_0$ and flat
tips $v_1,\dots,v_{l-1}$, all gaps double, and the frame centred at $U_0$.
Then $U_1\neq M_0$ and $U_{l-1}\neq M_{l-1}$ on $W_a$, so $G_0^+=G_0$ and
$G_{l-1}^-=G_{l-1}$.
\textup{(b)} Let $a$ have an edge centre, tips $v_0=B$, flat
$v_1,\dots,v_{h-1}$, $v_h=A$, double gaps $0,\dots,h-1$ and the single
$A\to B$, with the frame centred at $U_A$.  Then $U_{h-1}\neq M_{h-1}$ on
$W_a$, so $G_{h-1}^-=G_{h-1}$ and the weighted test at $A$ equals $G_{h-1}$.
\end{lemma}

\begin{proof}
The frame determinant is a fixed positive constant on $W_a$, and the centre
lies in the kernel, so $\dt{Q'-Q}{p-Q}\geq0$ for consecutive kernel corners
$Q,Q'$, a closed condition.  (a) If $U_1=M_0$ then $x_0=Rx_1$, and
$U_0-M_{l-1}=\frac{R^2x_1-x_{l-1}}{1+R}$, $M_0-U_0=(1-R)x_1$, so the frame
determinant is $-\frac{1-R}{1+R}\dt{x_{l-1}}{x_1}$, while the kernel condition
on the side $(M_{l-1},U_0)$ reads $\frac R{1+R}\dt{x_{l-1}}{x_1}\geq0$; this
contradicts the frame, and the other end is the mirror image.  (b) If
$U_{h-1}=M_{h-1}$ then $x_h=Rx_{h-1}$, the frame determinant at $U_A$ is
$-(1-R)\dt{x_{h-1}}{x_0}$, and the kernel condition on the radial side reads
$R\dt{x_{h-1}}{x_0}\geq0$.  The last assertion is \eqref{eq:radial-duplicate}.
\end{proof}

\subsection{Upper bounds}

For a nonconvex type with $m$ tips, $s$ single gaps, $\phi$ flat tips and
$t=m-\phi$ nonflat tips, let $u_j$ be the number of cyclic strings of $j$
consecutive flat tips and $r_2$ the number of maximal flat strings of length
at least two (when the type is not all flat).

\begin{proposition}
\label{prop:upper}
The number of distinct tests is at most
$k_0+2\phi+u_2-u_3+4\cdot\mathbf 1_{s=1}+2\cdot\mathbf 1_{s=2}$, and, for a
type with both flat and nonflat tips (or with $\phi=0$, taking $r_2=0$), at
most
\begin{equation}
  3m-t-s-r_2+2\cdot\mathbf 1_{s=1}.
  \label{eq:upper-10}
\end{equation}
\end{proposition}

\begin{proof}
\emph{The raw list.}  By the table of $\mathcal L_a$, there is one full test
$G_T$ for each of the $k_0$ kernel vertices $T$.  A flat tip $v_i$ is not
incident to a single gap, so both of its gaps are double, and it contributes the
two single cuts $G_{i-1}^+$ and $G_i^-$, toward $U_i$, at the notches on either
side of it.  Each gap $i$ with both ends flat contributes the double cut
$G_i^\pm$; their number is $u_2$.  At an edge centre the radial ends add the
four tests $G_A\cap\{c_A>0\}$, $G_A\cap\{(1-R)c_A>0\}$ and the two at $B$; at a
vertex centre they add $G_A\cap\{1-R>0\}$ and $G_B\cap\{1-R>0\}$.  So the raw
list has $k_0+2\phi+u_2+4\cdot\mathbf 1_{s=1}+2\cdot\mathbf 1_{s=2}$ members,
and the number of distinct sets is at most this number minus the number of
edges of any forest of identifications between members.  We give
identifications in each of which one member occurs in no other identification;
a graph in which every edge has an end of degree one has no cycle.

\emph{(a)} For each flat tip $v_i$ whose two neighbours $v_{i-1},v_{i+1}$ are
also flat, the gaps $i-1$ and $i$ have both ends flat, and
\Cref{lem:local-equivalences}(a) gives
$G_{i-1}^-=G_{i-1}\cap G_i=G_i^+$.  Distinct middle tips give pairs of distinct
cuts, and the cut $G_{i-1}^-$ occurs in the pair of the middle tip $v_i$ only;
these are $u_3$ identifications.

\emph{(b)} Let $v_\alpha,\dots,v_\beta$, $\beta>\alpha$, be a maximal run of
flat tips, in a type with a nonflat tip, so that $v_{\alpha-1}$ and
$v_{\beta+1}$ are nonflat.  The gap $\alpha-1$ is nonflat--flat, so
$G_{\alpha-1}\subseteq G_\alpha$ by \Cref{lem:local-equivalences}(b), and the
gap $\alpha$ is flat--flat, so $G_\alpha^+=G_{\alpha-1}\cap G_\alpha=G_{\alpha-1}$.
Symmetrically $G_\beta\subseteq G_{\beta-1}$ and
$G_{\beta-1}^-=G_{\beta-1}\cap G_\beta=G_\beta$.  These are two
identifications for each of the $r_2$ runs, each between a single cut and a
full test.  The cut $G_\alpha^+$ is not in an identification of (a), because
$v_{\alpha-1}$ is not flat, and $G_{\beta-1}^-$ is not, because $v_{\beta+1}$
is not; the full tests $G_{\alpha-1}$ and $G_\beta$ belong to a nonflat--flat
and a flat--nonflat gap, so each belongs to one run only.

\emph{(c)} If $s>0$, \Cref{lem:local-equivalences}(c) identifies the weighted
test at $A$ with the cut of the notch $M$ before $U_A$ toward its left tip $v$,
if $v$ is flat, or with the full test of $M$, if $v$ is nonflat; and the
mirror at $B$.  These are two identifications, and the weighted tests occur in
no other.  The cuts used in (a) and (b) are at flat--flat gaps, while the cut
of $M$ toward $v$ is at the flat--nonflat gap $v\to A$; and the cut $G_{i-1}^-$
of (a) is not one of the cuts $G_{\beta-1}^-$ of (b), since $v_{i+1}$ is flat.
So each identification of (a), (b) and (c) has an end that occurs in no other,
the graph of identifications has no cycle, and the number of distinct tests is
at most
\[
  k_0+2\phi+u_2-u_3-2r_2+4\cdot\mathbf 1_{s=1}+2\cdot\mathbf 1_{s=2}
  -2\cdot\mathbf 1_{s>0}.
\]
Dropping (b) and (c) gives the first bound.  If the type has a nonflat tip,
each maximal flat run of length $\ell$ contains $\ell-1$ windows of two
consecutive flat tips and $\max(\ell-2,0)$ windows of three, so
$u_2-u_3=r_2$; with $k_0=2m-s-\phi$ and $\phi=m-t$ the bound becomes
$2m-s+\phi-r_2+2\cdot\mathbf 1_{s=1}=3m-t-s-r_2+2\cdot\mathbf 1_{s=1}$, which is
\eqref{eq:upper-10}; for $\phi=0$ all of $u_2,u_3,r_2$ vanish and the same
computation applies.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:CC-intro}}

\emph{(i) Convex targets.}  By \Cref{prop:dictionary} the closure images are
the tests $G_j$, one per corner, and $G_0=W_a$.  Let $n\geq4$ and $j\neq0$.
Take a strictly convex $(n-1)$-gon with the vertices $T_i$, $i\neq j$, put
$T_j$ at the midpoint of $[T_{j-1},T_{j+1}]$, and push it outward by $\eps$
along the outer normal of that side: for small $\eps>0$ these are strictly
convex $n$-gons of type $a$.  The frame $T_{-1},T_0,T_1$ stays nondegenerate as
$\eps\to0$: if $j\neq\pm1$ its vertices are three distinct vertices of the
$(n-1)$-gon, and if $j=1$, say, then $T_{-1},T_0,T_2$ are distinct vertices of
the $(n-1)$-gon, as $n\geq4$, and $T_1$ is an interior point of $[T_0,T_2]$, so
$\Delta(T_{-1},T_0,T_1)$ is a positive multiple of $\Delta(T_{-1},T_0,T_2)>0$.
So the normalized polygons converge to a point $z_j\in W_a$.  At $z_j$,
$\Delta_j=0$, because $T_j$ lies on the segment between its neighbours, and
$\Delta_i>0$ for $i\neq j$: for $i\neq j\pm1$ the turn at $T_i$ is a turn of
the strictly convex $(n-1)$-gon, and at $T_{j+1}$ the incoming direction is
that of $T_{j+1}-T_{j-1}$, so the turn is a positive multiple of the turn of
the $(n-1)$-gon there; likewise at $T_{j-1}$.  So $z_j\in G_i$ for all
$i\neq j$ and $z_j\notin G_j$.  Hence for $i\neq j$, both nonzero, $z_j$
separates $G_i$ from $G_j$, and $z_j\in G_0\setminus G_j$: the $n$ tests are
distinct.  For $n=3$ every consecutive test is the same determinant, twice the
area of the triangle, so there is one image.

\emph{(ii) All-flat interior types.}  The stations are the $m$ notches, and by
\Cref{lem:local-equivalences}(a) the tests are the sets $G_I=\bigcap_{t\in I}G_t$
over the cyclic intervals $I$ of one, two or three consecutive indices; as
$G_0=W_a$, $G_I=G_{I\setminus\{0\}}$.  We show that every index $j\neq0$ can be
made the only failure: there is $z_j\in W_a$ with $z_j\notin G_j$ and
$z_j\in G_t$ for all $t\neq j$.  Let $h=m-3\geq3$ and let $P_b$ be a strict
equality polygon with an edge centre $p=0$, tips $w_0=B,w_1,\dots,w_h=A$,
double gaps $w_t\to w_{t+1}$, all internal tips flat, and the single $A\to B$;
it exists by \Cref{prop:feasibility}(b), as $h\geq3$.  Write $A=x_0a$ and
$B=-y_0a$.  Decorate the type $a$ over $P_b$ as follows: $m-2$ consecutive
tips of $a$ are matched to $w_0,\dots,w_h$, the next one, $A_1$, lies on the
$A$ arm at $Rx_0a$, and the following one, $B_1$, on the $B$ arm at $-Ry_0a$,
before $\mu(B)=w_0$; the gaps $\mu(A)\to A_1$ and $B_1\to\mu(B)$ are saturated,
and $A_1\to B_1$ is a crossing double.  The matching is chosen so that the
crossing notch receives the index $j$.  This decoration satisfies N: there are
no source single gaps (N1, N6); $\mu(A)$ and $\mu(B)$ are flat, with $d=e=1$,
saturated first options and positive arm tips next to them (N2, N3); the
matched core tips are target-flat (N5); $q=0$ is allowed at an edge centre and
the arm positions are as in \Cref{lem:decoration-form}(3) (N7); N4 does not
apply.  By \Cref{thm:realization} it is realized by strict equality polygons of
type $a$.  The notches of $a$ at the limit are: the $h$ notches of $P_b$, which
are corners of $K(P_b)$; the notch of $\mu(A)\to A_1$, at
$\frac R{1+R}(x_0+Rx_0)a=U_A$, a corner; the notch of $B_1\to\mu(B)$, at $U_B$,
a corner; and the crossing notch $\frac{R^2}{1+R}(x_0-y_0)a$, which lies
strictly inside the radial side $[U_A,U_B]$.  These $m$ points are distinct.
So the test at the crossing notch vanishes, and every other notch is a corner
of $K(P_b)$ whose two neighbouring notches differ from it, so that its test is
positive.  As $j\neq0$, the frame, centred at the notch of index $0$, is
nondegenerate in the limit, and the normalized polygons converge to a point
$z_j\in W_a$ with the stated signs.  Consequently $G_I(z_j)>0$ exactly when
$j\notin I$, so the signs of $G_I$ on the points $z_j$ determine
$I\setminus\{0\}$, and two tests are equal exactly when they have the same
$I\setminus\{0\}$.  These sets are the $m$ singletons (index $0$ giving the
whole set), the $m-2$ adjacent pairs avoiding $0$, the $m-3$ triples avoiding
$0$, and the pair $\{m-1,1\}$ given by the triple centred at $0$; the pairs and
triples containing $0$ give no other new set.  In total $3m-4$.

\emph{(iii) Upper bound.}  Let $n=2l$, $l\geq6$; nonconvex types have $s=0$ or
$s=2$.  For $s=0$ all flat, (ii) gives $3m-4<3l-3$.  In a mixed word
\eqref{eq:upper-10} gives $3l-t-r_2$, at most $3l-3$ if $t\geq3$, and also if
$t=2$ because then at least four flats lie in at most two strings, so
$r_2\geq1$.  If $t=1$ the type is that of \Cref{lem:satellite}(a), and its
reduced list consists of the $3l-2$ sets $G_U$; $G_0,\dots,G_{l-1}$;
$G_0^+,G_{l-1}^-$; $G_i\cap G_{i+1}$ ($1\leq i\leq l-3$); and
$G_{i-1}\cap G_i\cap G_{i+1}$ ($1\leq i\leq l-2$).  For every consecutive
frame two disjoint pairs of these coincide: for the frame centred at $U_0$,
$G_0^+=G_0$ and $G_{l-1}^-=G_{l-1}$ by \Cref{lem:satellite}(a); centred at
$M_0$, $G_1=G_0=W_a$ by \Cref{lem:local-equivalences}(b) and then
$G_0\cap G_1\cap G_2=G_2$; centred at $M_1$, $G_1\cap G_2=G_2$ and
$G_1\cap G_2\cap G_3=G_2\cap G_3$; centred at $M_g$ with $2\leq g\leq l-3$,
$G_g\cap G_{g+1}=G_{g+1}$ and $G_{g-1}\cap G_g=G_{g-1}$; the remaining frames
are mirror images.  So this type has at most $3l-4$ images.  For $s=2$,
$m=l+1$, the three tips at and next to the centre are nonflat, so $t\geq3$; if
$t=3$ the remaining flat run has length $l-2\geq4$ and $r_2=1$.  In all cases
the bound is $3l-3$; convex types give $n$.

Let $n=2h+1$, $h\geq6$; nonconvex types have $s=1$, $m=h+1$, and
\eqref{eq:upper-10} is $3h+4-t-r_2$.  If $t\geq4$ this is at most $3h$; if
$t=3$ the $h-2\geq4$ flats lie in at most two strings, so $r_2\geq1$.  If $t=2$
the type is that of \Cref{lem:satellite}(b) with its frame free, with the
$3h+1$ sets $G_A$, $G_A\cap\{c_A>0\}$, $W_A$, $G_B$, $G_B\cap\{c_B>0\}$, $W_B$;
$G_0,\dots,G_{h-1}$; $G_i\cap G_{i+1}$ ($1\leq i\leq h-3$);
$G_{i-1}\cap G_i\cap G_{i+1}$ ($1\leq i\leq h-2$), where $W_A=G_{h-1}^-$ and
$W_B=G_0^+$ by \eqref{eq:radial-duplicate}.  For the frame centred at $U_A$,
\Cref{lem:satellite}(b) gives one further coincidence, and $U_B$ is the
mirror; for a notch frame the coincidences listed for even $n$ apply verbatim
and give at most $3h-1$.  So the bound is $3h$.

\emph{(iii) Attainment.}  Take $h$ nonradial double gaps
$M_0,\dots,M_{h-1}$ from $v_0=B$ to $v_h=A$, all internal tips flat and the
ends nonflat.  The \emph{even family} adjoins the vertex-centre tip $p$ and the
single gaps $A\to p\to B$, with frame centred at $p$ ($n=2h+2$); the \emph{odd
family} closes by the single gap $A\to B$ at an edge centre, with frame centred
at $U_A$ ($n=2h+1$).  Both exist by \Cref{prop:feasibility}.

The bounds above concern $h\geq5$ for the even family and $h\geq6$ for the odd
one; the argument below uses only $h\geq5$.  Let $a$ be the type of either
family.  A \emph{row} is a point of $W_a$.  We construct rows, compute the
signs of the tests on them, and separate the tests.

\emph{Rows at $R<1$.}  Let $0\leq i<j\leq h$, and let $z$ be a strict equality
polygon with centre $p=0$ at a vertex or on an edge, whose double gaps are the
$j-i$ gaps between its consecutive tips $v_i,\dots,v_j$ and whose internal tips
$v_{i+1},\dots,v_{j-1}$ are all flat.  By \Cref{prop:feasibility}(b),(c) such a
$z$ exists for a vertex centre, and for an edge centre if $j-i\geq3$.  We let
$v_i,\dots,v_j$ be the core of a decoration of $a$ over $z$, and place the
remaining tips of $a$ on the rays through $v_i$ and $v_j$ and at $p$, with every
option saturated: the distances from $p$ along an arm are $1,R,R^2,\dots$
times that of its outer end.  The rows used are as follows.
\begin{center}
\small
\begin{tabular}{@{}llllll@{}}
\toprule
row & centre & range & arm of $v_j$ & tips at $p$ & arm of $v_i$\\
\midrule
odd, $\mathrm F_1(i,j)$ & vertex & $0\leq i<j\leq h-2$ & $v_{j+1},\dots,v_{h-1}$ & $v_h=A$ & $v_0,\dots,v_{i-1}$\\
odd, $\mathrm F_2(i)$, $j=h$ & vertex & $2\leq i\leq h-1$ & none & $v_0=B$ & $v_1,\dots,v_{i-1}$\\
odd, $\mathrm F_3(i)$, $j=h$ & edge & $i\in\{0,1\}$ & none & none & $v_0$ if $i=1$\\
even, $\mathrm E(i,j)$ & vertex & $0\leq i<j\leq h$ & $v_{j+1},\dots,v_h$ & $c_p$ & $v_0,\dots,v_{i-1}$\\
\bottomrule
\end{tabular}
\end{center}
These decorations satisfy N.  The tips of $a$ at its single gaps are $A$, $B$
and, in the even family, $c_p$; they are nonflat, which gives N1 and N4.  If
$v_j$ is flat then $j\leq h-1$, and in every row of the table the arm of $v_j$
is then nonempty; likewise the arm of $v_i$ is nonempty whenever $v_i$ is flat.
All options are saturated, so N2 and N3 hold.  The internal tips of the core
are flat in $z$, which is N5.  Each single gap of $a$ has an endpoint at $p$ at
a vertex centre, and in $\mathrm F_3$ the single gap $A\to B$ joins the two
opposite rays, which is N6; N7 holds by construction.  By
\Cref{thm:realization} each row is a limit of strict equality polygons of type
$a$.  Its frame determinant is positive, as computed below, so the affine
normalizations converge and the row defines a point of $W_a$.

\emph{Signs at $R<1$.}  Put $S_t=\frac{v_t+v_{t+1}}{1+R}$ for $0\leq t\leq h-1$,
$S_{-1}=v_0$ and $S_h=v_h$; then $M_t=RS_t$ and $U_t=Rv_t$.  Let $D$ be the
convex polygon attached to $z$ by \Cref{prop:converse}.  By \Cref{lem:turns} its
corners are $v_i,S_i,S_{i+1},\dots,S_{j-1},v_j$, together with $p$ at a vertex
centre, while each flat tip $v_t$, $i<t<j$, is a straight point of the side
$[S_{t-1},S_t]$.  Saturation gives $v_{i-1}=Rv_i$, hence $S_{i-1}=v_i$, if $i\geq1$, and
$v_{j+1}=Rv_j$, hence $S_j=v_j$, if $j\leq h-1$.  The tips $v_t$ with $t<i$ and
the points $S_t$ with $t<i-1$ lie on $[p,v_i)$, and the tips $v_t$ and points
$S_t$ with $j<t\leq h$ lie on $[p,v_j)$.  Put
\[
  J=[\max(i-1,0),\min(j,h-1)].
\]
We claim that, for $0\leq t\leq h-1$,
\begin{equation}
  G_t>0\ \text{on the row}\iff t\in J ,
  \label{eq:notch-interval}
\end{equation}
where we write $G>0$ on a row if the row belongs to the set $G$.  The test
$G_t$ is $R^2$ times the determinant of $S_{t-1},S_t,S_{t+1}$.  If $t\in J$,
then $S_t$ is one of the corners $v_i,S_i,\dots,S_{j-1},v_j$ of $D$, and
$S_{t-1}$, $S_{t+1}$ lie on its two incident sides and differ from it; the
determinant is positive.  If $t<i-1$, the three points lie on $[p,v_i]$, and if
$t>j$ they lie on $[p,v_j]$; the determinant vanishes.  This proves
\eqref{eq:notch-interval}.

The remaining tests of the odd family have the following signs.
\begin{itemize}
  \item $G_A>0$ on every row.  Its points are $S_{h-1},v_h,v_0$.  In
        $\mathrm F_1$ they lie on $(p,v_j]$, at $p$ and on $(p,v_i]$.  In
        $\mathrm F_2$ they are $S_{h-1}$, the corner $v_h$ and $p$.  In
        $\mathrm F_3$ the points $v_h$ and $v_0$ lie on opposite rays from $p$
        and $S_{h-1}$ is off their line.  So the frame determinant is positive.
  \item $G_A\cap\{c_A>0\}$ is positive exactly when $A\neq p$, that is, on
        $\mathrm F_2$ and $\mathrm F_3$ and not on $\mathrm F_1$.
  \item $G_B$ has the points $v_h,v_0,S_0$.  On $\mathrm F_2$ they lie on the
        ray of $v_j$, at $p$ and on $(p,v_i]$, and $G_B>0$.  On $\mathrm F_1$
        and $\mathrm F_3$, if $i=0$ then $v_0$ is a corner of $D$, $S_0$ is the
        next corner and $v_h$ lies on the preceding side, so $G_B>0$; if
        $i\geq1$ then $v_0$, $S_0$ and the point $v_h$ lie on one line through
        $p$ in $\mathrm F_3$, and in $\mathrm F_1$ one has $v_h=p$ and
        $v_0,S_0\in(p,v_i]$, so $G_B=0$.
  \item $G_B\cap\{c_B>0\}$ and $G_B\cap\{(1-R)c_B>0\}$ agree on these rows.
        They are positive exactly when $G_B>0$ and $B\neq p$, that is, on
        $\mathrm F_1$ and $\mathrm F_3$ with $i=0$.
\end{itemize}
In the even family $G_p$ has the points $v_h,p,v_0$, which lie on the ray of
$v_j$, at $p$ and on the ray of $v_i$; it is the frame determinant, and it is
positive on every row.  The points of $G_A$ are $S_{h-1},v_h,p$.  If $j=h$ then
$S_{h-1}$ is a corner of $D$ off the ray of $v_h$, and $G_A>0$; if $j<h$ all
three lie on $[p,v_j]$, and $G_A=0$.  Since $R<1$, $W_A$ has the same sign as
$G_A$.  Symmetrically, $G_B$ and $W_B$ are positive exactly when $i=0$.

\emph{A row at $R=1$.}  For the odd family let $A=(-1,0)$, $B=(1,0)$,
$V=(0,2)$, and choose an integer $r$ with $2\leq r\leq h-3$.  Put $v_0=B$, then
$v_1,\dots,v_{r-1}$ in order in the open segment from $B$ to $V$, then
$v_r=v_{r+1}=V$, then $v_{r+2},\dots,v_{h-1}$ in order in the open segment from
$V$ to $A$, and $v_h=A$.  The third corner is supplied by a cluster of two flat
tips, so \Cref{prop:convex-face} applies, with the centre at the midpoint of
$[A,B]$.  For the even family let $B=(-1,0)$, $A=(1,0)$, $c_p=(0,2)$, and put
$v_1,\dots,v_{h-1}$ in order in the open segment from $B$ to $A$; the centre is
$c_p$, and \Cref{prop:convex-face} applies again.  We call this row
$\mathrm Q$ in either family.  Here $U_t=v_t$ and $M_t=\frac12(v_t+v_{t+1})$.

In the odd family $M_{h-1}$ lies on the open segment from $V$ to $A$ and $M_0$
on that from $B$ to $V$, so $G_A>0$, which is the frame determinant, and
$G_B>0$; since $c_A,c_B>0$, also $G_A\cap\{c_A>0\}$ and $G_B\cap\{c_B>0\}$ are
positive, while $G_B\cap\{(1-R)c_B>0\}$ is not.  Moreover $G_{h-1}=0$, because
$M_{h-2}$, $M_{h-1}$ and $U_A$ all lie on $[V,A]$, as $r+1\leq h-2$.  In the
even family $M_0$ and $M_{h-1}$ lie on the open segment from $B$ to $A$, so
$G_p,G_A,G_B>0$, while $W_A=W_B=0$.

\emph{The notch tests are distinct.}  For an interval $I=[\alpha',\beta']$ of at
most three consecutive indices let $G_I=\bigcap_{t\in I}G_t$.  The notch
tests are the $G_t$ and their cuts.  In a gap $t$ with $1\leq t\leq h-2$ both
ends are flat, and by \Cref{lem:local-equivalences}(a) the cuts are
$G_{[t,t+1]}$, $G_{[t-1,t]}$ and $G_{[t-1,t+1]}$; the cuts in the two end gaps
are the weighted tests, treated below.  By \Cref{lem:local-equivalences}(b),
$G_{[0,1]}=G_0$ and $G_{[h-2,h-1]}=G_{h-1}$.  There remain
the $h$ singletons, the $h-3$ pairs $[t,t+1]$ with $1\leq t\leq h-3$ and the
$h-2$ triples, together $3h-5$ intervals.  On a row at $R<1$, $G_I>0$ exactly
when $I\subseteq J$, by \eqref{eq:notch-interval}.  The sets $J$ that occur are
\[
  [\alpha,\beta]\subseteq[0,h-1]\ \text{with}\ \beta-\alpha\geq2,\qquad[0,1],
  \qquad[h-2,h-1] .
\]
Indeed, in the even family $[\alpha,\beta]$ is the set $J$ of
$\mathrm E(\alpha+1,\beta)$ if $\beta\leq h-2$ and of $\mathrm E(\alpha+1,h)$ if
$\beta=h-1$, while $[0,1]$ and $[h-2,h-1]$ belong to $\mathrm E(0,1)$ and
$\mathrm E(h-1,h)$.  In the odd family $[\alpha,\beta]$ belongs to
$\mathrm F_1(\alpha+1,\beta)$ if $\beta\leq h-2$, to $\mathrm F_2(\alpha+1)$ if
$\beta=h-1$ and $\alpha\geq1$, and to $\mathrm F_3(0)$ if it is $[0,h-1]$, while
$[0,1]$ and $[h-2,h-1]$ belong to $\mathrm F_1(0,1)$ and $\mathrm F_2(h-1)$.

Among the sets $J$ containing $I=[\alpha',\beta']$, the largest left end is
$\min(\alpha',h-2)$, attained by $[\alpha',h-1]$ or, if $\alpha'=h-1$, by
$[h-2,h-1]$; the smallest right end is $\max(\beta',1)$, attained by
$[0,\beta']$ or, if $\beta'=0$, by $[0,1]$.  So the signs of $G_I$ on the rows
determine these two numbers.  They determine $I$ within the list.  If two
intervals of the list have different left ends and the same value of
$\min(\alpha',h-2)$, the left ends are $h-2$ and $h-1$, both right ends are
then at least $h-2>1$ and hence equal to each other, so equal to $h-1$, and one
of the intervals is $[h-2,h-1]$, which is not in the list.  If the left ends
agree and the right ends differ, the right ends are $0$ and $1$ and one of the
intervals is $[0,1]$, which is not in the list.  Hence the $3h-5$ tests $G_I$
are distinct.

\emph{The five further tests.}  In the odd family these are $G_A$,
$G_A\cap\{c_A>0\}$, $G_B$, $G_B\cap\{c_B>0\}$ and $G_B\cap\{(1-R)c_B>0\}$.  In
the even family they are $G_p$, $G_A$, $G_B$, $W_A=G_{h-1}^-$ and $W_B=G_0^+$.
In both families the frame test, $G_A$ or $G_p$, is positive on every row,
whereas every $G_I$ vanishes on a row with $J=[0,1]$ or on one with
$J=[h-2,h-1]$, because these two sets are disjoint.

\emph{Odd family.}  On $\mathrm F_3(1)$ we have $J=[0,h-1]$, so every $G_I$ is
positive there, and so is $G_A\cap\{c_A>0\}$, while the three tests at $B$
vanish; hence those three differ from all the others.  Among themselves, $G_B$
differs from the other two on $\mathrm F_2(2)$, and these two differ on
$\mathrm Q$.  The test $G_A\cap\{c_A>0\}$ vanishes on $\mathrm F_1(0,1)$, so it
differs from $G_A$.  It also differs from each $G_I$: if $I\subseteq[0,h-2]$,
then $G_I>0$ on $\mathrm F_1(1,h-2)$, where $G_A\cap\{c_A>0\}$ vanishes; and if
$h-1\in I$, then $G_I\subseteq G_{h-1}$ vanishes on $\mathrm Q$, where
$G_A\cap\{c_A>0\}$ is positive.

\emph{Even family.}  On $\mathrm E(1,h-1)$ we have $J=[0,h-1]$, so every $G_I$
is positive there, and so is $G_p$, while $G_A,W_A,G_B,W_B$ vanish; hence these
four differ from all the others.  On $\mathrm E(1,h)$ the tests $G_A,W_A$ are
positive and $G_B,W_B$ vanish.  Finally $G_A$ differs from $W_A$, and $G_B$ from
$W_B$, on $\mathrm Q$.

This gives $3h$ distinct tests in each family, that is $3l-3$ for $n=2l$ with
$l=h+1$, and $3h$ for $n=2h+1$.  With the upper bounds above, this proves (iii).

\emph{(iv) Arbitrary frames.}  For a convex target, a frame mark lies at a
corner $[\alpha,\alpha]$ or inside a side $[\alpha,\alpha+1]$, its \emph{slot},
and by \Cref{lem:slot-form}(a) below the closure image of a branch $\nu$ is the
slot test $T(s(\nu))$ of the multiset $s(\nu)$ of the slots of its three frame
marks.  So the number of closure images is at most the number of multisets of
three of the $2n$ slots, $\binom{2n+2}3$.

For a nonconvex target, let $\nu$ be a branch.  By \Cref{cor:row-test} and
\Cref{prop:frame}, $L_\nu$ is the union of the rows $\rho$ on which some
decoration of its record has a positive term $\alpha^*_\epsilon G_\epsilon$.
Each frame mark lies at one of the $n$ \emph{augmented stations} of the target
(the $m$ stations $U_i$ and the $m-s$ notches $M_i$) or in the interior of a
radial side, because a nonradial kernel side contains no other station
(\Cref{lem:decoration-form}, \Cref{lem:cells}).  The vertex determinants
$G_\epsilon$ are determined by the carrier sides,
hence by the placements of the marks.  On a row on which a carrier side has
positive length, a factor of $\alpha^*_\epsilon$ from that side is positive on
$\rho$ exactly when the support of its interval contains an entry positive on
$\rho$; on a nonradial side these supports are determined by the placements.
On a row on which a carrier side has length zero its two ends coincide: one
mark on it gives equal terms at the two ends, with combined coefficient $1$,
and two marks on it give $H=0$; in both cases positivity on that row does not
depend on the factors from that side.  On a radial
side the support of a frame interval is a subset of the bank entries of that
side, $u,v,(1-R)u,(1-R)v$ at an edge centre and $u,(1-R)u$ on a vertex-centre
arm.  The frame intervals of a side that enter the expansion are, for one mark
on the side, the parts before and after it, and for two marks, the part
between them; three marks on one side give $D=H=0$.

We claim that $L_\nu$ is determined by the placements and by the unions, over
the decorations of the record, of the supports of the radial frame intervals.
At an edge centre there is one radial side, and each term of the expansion has
at most one factor from it: a single mark on the side enters affinely, with
the factors of the parts before and after it as its two endpoint
coefficients, and two marks enter only through their separation.  So a term is
positive on $\rho$ for some decoration exactly when its vertex determinant and
its nonradial factors are positive on $\rho$ and the support of its radial
factor contains, for some decoration, an entry positive on $\rho$; this is the
same condition for the united support.  At a vertex centre the supports of the
radial frame intervals do not depend on the decoration of the record: the
record determines, for every source mark, whether it lies on the ray of $a$, on
the ray of $b$ or at $p$, and which transitions are saturated, and the two rays
meet only at $p$; so it determines the elementary intervals in each frame
interval and their supports.  This proves the claim.  The united radial
support data consist of at most two subsets of four entries at an edge centre,
or at most four subsets of two entries at a vertex centre, so there are at most
$2^8\leq2^{12}=4096$ of them.  The placements are: with no mark inside a radial
side, a set of three of the $n$ augmented stations, at most $\binom n3$; with
one, a choice among at most two radial sides and of the two other stations, at
most $2\binom n2$; with two, their distribution over the radial sides (both on
one of at most two sides, or one on each) and the third station, at most $3n$;
with three, a distribution over the two sides of a vertex centre with at most
two marks on each, at most $4$.  So a nonconvex target has at most
$\binom n3+4096\bigl(2\binom n2+3n+4\bigr)$ closure images.

For the lower bound take a convex target with the consecutive frame at the
corners $0,1,2$, and for three corners $i<j<k$ of the remaining block
$3,\dots,n-1$ let $\nu_{ijk}$ be the branch whose source is the target type
itself with the frame $(T_i,T_j,T_k)$.  Its graph consists of the pairs of a
point of $S_a$ and the same polygon normalized in the new frame, its frame
determinant in target coordinates is $\Delta(T_i,T_j,T_k)$, a continuous
function on $W_a$, and \Cref{lem:bounded-frame} gives
$L_{\nu_{ijk}}=\{\Delta(T_i,T_j,T_k)>0\}\cap W_a$.  For an interval $I$ of at
least two consecutive indices of the block, \Cref{lem:probes}(a) below gives a
point $z_I\in W_a$ at which the points $T_t$, $t\in I$, coincide and all the
other points are distinct and lie on one circle.  Three distinct points of a
circle are not collinear, and $T_i,T_j,T_k$ lie on it in positive cyclic
order, so $z_I\notin L_{\nu_{ijk}}$ exactly when two of
$i,j,k$ lie in $I$.  An interval of the block that contains $i$ and $k$
contains $j$, so the minimal such intervals are $[i,j]$ and $[j,k]$, and the set
of intervals $I$ with $z_I\notin L_{\nu_{ijk}}$ determines the triple.  This
gives $\binom{n-3}3$ distinct images.

For the last assertion of (iv), let $N^*(n)$ be the maximum, over target types
with $n$ boundary vertices and their target frames, of the number of nonempty
closure images.  A nonconvex target has at most
$\binom n3+4096\bigl(2\binom n2+3n+4\bigr)\leq\frac16n^3+2^{15}n^2$ of them, by
the nonconvex bound proved above (as $2\binom n2\leq n^2$ and $3n+4\leq7n^2$).  By
\Cref{prop:leading} below, a convex target has at most $\frac79n^3+63n^2$ for
every frame, and a convex $n$-gon with a suitable frame has at least
$\frac79n^3-29n^2$.  Hence
\[
  \tfrac79n^3-29n^2\;\leq\;N^*(n)\;\leq\;\tfrac79n^3+2^{15}n^2 ,
\]
that is, $N^*(n)=\frac79n^3+O(n^2)$, and the nonconvex bound has the smaller
leading term $\frac16n^3$.
This proves (iv), and \Cref{thm:CC-intro}.
\qed

\subsection{The leading constant for arbitrary frames}
\label{sec:leading}

In this subsection $a$ is a strict convex marked type: a cyclically labelled
convex $n$-gon, $n\geq3$, with frame $(f_1,f_2,f_3)$ in positive cyclic order.
Its readout is its vertex list $T_0,\dots,T_{n-1}$ (the ratio is $1$, the
kernel is the polygon, and there are no flat tips), so $S_a$ is the set of
vertex lists of strictly convex $n$-gons with
\[
  T_{f_1}=F_1=(0,0),\qquad T_{f_2}=F_2=(1,0),\qquad T_{f_3}=F_3=(0,1),
\]
and $W_a=\overline{S_a}$.  Indices are read modulo $n$.  For indices $i,j$ the
\emph{arc} $[i,j]$ is $\{i,i+1,\dots,j\}$, read forward from $i$ to $j$, and
$(i,j)=[i,j]\setminus\{i,j\}$; the arc $[i,i-1]$ is the whole cycle, and every
other arc is \emph{proper}.  The frame vertices cut the remaining indices into
the three arcs $\Lambda_1=(f_1,f_2)$, $\Lambda_2=(f_2,f_3)$, $\Lambda_3=(f_3,f_1)$, with
$n_1,n_2,n_3$ elements, $n_1+n_2+n_3=n-3$.  For points $P,Q,Z$ write
$\Delta(P,Q,Z)=\dt{Q-P}{Z-P}$, twice the signed area of the triangle $PQZ$.

A \emph{slot} is a \emph{corner slot} $[\alpha,\alpha]$ or a \emph{side slot}
$[\alpha,\alpha+1]$; its \emph{ends} are $\alpha$, respectively $\alpha$ and
$\alpha+1$.  The $2n$ slots are cyclically ordered by putting the corner slot
$\alpha$ before the side slot $\alpha$ and the side slot $\alpha$ before the
corner slot $\alpha+1$.  Let $s=\{s_1,s_2,s_3\}$ be a multiset of three slots,
listed in this cyclic order.  An \emph{endpoint choice} for $s$ is a triple
$e=(e_1,e_2,e_3)$ with $e_k$ an end of $s_k$, the $e_k$ pairwise distinct and
in positive cyclic order.  Put
\[
  M_s(z)=\max_e\Delta(T_{e_1},T_{e_2},T_{e_3})\ \ (\text{$0$ if there is no
  endpoint choice}),\qquad
  T(s)=\{z\in W_a:M_s(z)>0\},
\]
the \emph{slot test} of $s$.  It is a union of rows, because the rows record
the signs of all ordered cyclic determinants of the target stations, which
for a convex target are its vertices.

\begin{lemma}[Slot form]
\label{lem:slot-form}
\textup{(a)} For every branch $\nu$ over $a$ with nonempty graph there is a
multiset $s(\nu)$ of three slots with $L_\nu=T(s(\nu))$.
\textup{(b)} For every multiset $s$ of three slots that has an endpoint choice
there is a branch $\nu$, with a convex source, such that $s(\nu)=s$; so every
nonempty slot test is a closure image.  A multiset without endpoint choice has
$T(s)=\emptyset$.
\end{lemma}

\begin{proof}
(a) Let $(x,z)\in\Gamma_\nu$ and read $x$ in the coordinates of $z$.  The
source kernel list is an ordered subdivision of the kernel list of $z$, which is
the vertex list of $z$; so every source kernel mark is a vertex $T_\alpha$ of
$z$ or lies in an open side $(T_\alpha,T_{\alpha+1})$.  Which of the two, and
for which $\alpha$, is part of the record of $\nu$ (\Cref{def:closure-image}:
the coincidences and non-coincidences of source kernel marks with target
vertices and open target sides).  For the three source frame marks this gives
three slots, the multiset $s(\nu)$; the frame is in positive cyclic order on
the source kernel, so its marks follow the cyclic order of their slots.  Write
the frame marks as $K_k=(1-t_k)T_{l_k}+t_kT_{r_k}$, with $s_k=[l_k,r_k]$, $t_k=0$
for a corner slot, $t_k\in(0,1)$ for a side slot, and $t_k<t_{k+1}$ when $K_k$
and $K_{k+1}$ lie in one side.  The doubled frame area $\Delta(K_1,K_2,K_3)$ is
affine in each $K_k$ when the other two are fixed.  Group the marks by side.
For a single mark in a side, $\Delta$ is affine in $t_k\in[0,1]$, so it is at
most its larger value at $t_k\in\{0,1\}$.  For two marks $t<t'$ in one side
$[l,r]$, for fixed $t'$ the function is affine in $t\in[0,t']$ and so at most
its value at $t=0$ or at $t=t'$; at $t=t'$ the two marks coincide and
$\Delta=0$; at $t=0$ it is affine in $t'\in[0,1]$, with value $0$ at $t'=0$.
So it is at most $\max(0,\text{its value with the two marks at }T_l,T_r)$.
Treating the groups one after the other, $\Delta(K_1,K_2,K_3)$ is at most the
maximum of $0$ and of its values with every mark at an end of its slot, two
marks of one side at $T_l,T_r$ in this order.  Such a configuration either
repeats an index, and then $\Delta=0$, or is an endpoint choice (distinct ends
of slots listed in cyclic order are in positive cyclic order, the two ends of
one side being taken in the order $T_l,T_r$).  Hence
\begin{equation}
  \mathcal E_\nu(z)\leq\max\bigl(0,M_{s(\nu)}(z)\bigr)=M_{s(\nu)}(z)
  \qquad\text{on }\pr_2\Gamma_\nu ,
  \label{eq:slot-upper}
\end{equation}
since $M_s\geq0$ on $W_a$ by \Cref{lem:weak-convex}(a) below.  If
$\bar z\in L_\nu$, \Cref{lem:bounded-frame} gives $z_i\to\bar z$ with
$\inf_i\mathcal E_\nu(z_i)>0$, and $M_{s(\nu)}$ is continuous on $W_a$, so
$M_{s(\nu)}(\bar z)>0$.  Thus $L_\nu\subseteq T(s(\nu))$.

The reverse inclusion is the convex case of \Cref{cor:row-test}.  In the
expansion of \Cref{prop:frame}, $H=\sum_\epsilon\alpha^*_\epsilon
G_\epsilon$, where for a convex target $G_\epsilon$ is the value
$\Delta(T_{e_1},T_{e_2},T_{e_3})$ at a triple $e$ of ends of the slots of
$s(\nu)$ ($0$ if an index repeats), and $\alpha^*_\epsilon$ is the product of
the synthetic relative lengths of the parts of the carrier sides cut off by the
marks: for a mark in an open side, the parts before and after it; for two marks
in one side, also the part between them.  Each of these parts has positive
length at every point of $\Gamma_\nu$, because the record puts the marks in the
open side and the frame of a weak source is nondegenerate.  So it contains an
elementary interval of positive length, whose support is not empty, and its
synthetic relative length is positive on every row on which that side has
positive length.  Hence $\alpha^*_e>0$ for every endpoint choice $e$ of
$s(\nu)$.  On a row on which a side carrying marks has length zero, its two ends
coincide and the terms of the two ends are equal.  In both cases, by
\Cref{lem:weak-convex}(a), $H>0$ on a row exactly when $M_{s(\nu)}>0$ there.
The rows record the signs of all ordered cyclic determinants of the target
stations, which for a convex target are its vertices, so $T(s(\nu))$ is a union
of rows, and \Cref{cor:row-test} gives $T(s(\nu))\subseteq L_\nu$.  For the
convex sources of (b) the reverse inclusion is proved directly below.

(b) If $s$ has no endpoint choice then $M_s\equiv0$ and $T(s)=\emptyset$.
Otherwise no corner slot is repeated and no side carries three marks.  Let
$\sigma$ be the convex type obtained from $a$ by inserting one new vertex in
every side that carries one mark of $s$, and two in a side that carries two,
with frame the three marked vertices (target vertices for corner slots,
inserted vertices for side slots), and let $\nu$ be the branch whose record
says that the inserted vertices lie in the open sides.  Then $s(\nu)=s$.  Let
$\bar z\in T(s)$, choose an endpoint choice $e$ with
$\Delta(\bar T_{e_1},\bar T_{e_2},\bar T_{e_3})>0$, and choose $z_i\in S_a$ with
$z_i\to\bar z$.  Fix $0<\delta<\frac14$ and put each inserted mark at fraction
$\delta$ or $1-\delta$ of its side, nearer to the end chosen by $e$; two marks
in one side go to the fractions $\delta$ and $1-\delta$, since $e$ uses both
ends there.  Expand $\Delta(K_1,K_2,K_3)$ multi-affinely in the marks.  For two
marks in one side $[l,r]$ the four terms are
$(1-\delta)^2\Delta(T_l,T_r,\cdot)+\delta^2\Delta(T_r,T_l,\cdot)$ and two terms
with a repeated point, so they give $(1-2\delta)\Delta(T_l,T_r,\cdot)$.  Every
other term is a nonnegative weight times a value at three ends of the slots,
which is $0$ if an index repeats and is otherwise a value at an endpoint
choice, nonnegative by \Cref{lem:weak-convex}(a).  Keeping only the term of $e$,
\[
  \Delta(K_1,K_2,K_3)\geq(1-2\delta)(1-\delta)^3\,
  \Delta(T_{e_1},T_{e_2},T_{e_3})\quad\text{at }z_i ,
\]
which is bounded below for large $i$.  Let $x_i$ be $z_i$ with the inserted
points.  It lies in $W_\sigma$ after normalization by its frame: let
$n_\alpha$ be the outer unit normal of the side $[T_\alpha,T_{\alpha+1}]$
of $z_i$, and move every inserted point $P$ of that side to $P+\eps n_\alpha$.
At a single inserted point the turn becomes
$\Delta(T_\alpha,P+\eps n_\alpha,T_{\alpha+1})=\eps\dt{n_\alpha}{T_{\alpha+1}-T_\alpha}>0$;
at two, $P$ before $P'$, both turns become $\eps\dt{n_\alpha}{P'-P}>0$; and
the turn at a vertex $T_\alpha$ tends to $ab\,\Delta(T_{\alpha-1},T_\alpha,T_{\alpha+1})>0$,
where $a,b\in(0,1]$ are the fractions of its two neighbouring marks along the two
sides.  So for small $\eps>0$ all turns are positive and the total turning is
$2\pi$: the moved list is a strictly convex polygon in the same cyclic order,
and it converges to $x_i$ as $\eps\to0$; normalization by the frame is
continuous because the frame of $x_i$ is nondegenerate.  So
$(x_i,z_i)\in\Gamma_\nu$ with frame areas bounded below, and $\bar z\in L_\nu$
by \Cref{lem:bounded-frame}.  With (a), $L_\nu=T(s)$.
\end{proof}

\begin{lemma}[The weak convex chart]
\label{lem:weak-convex}
Let $z\in W_a$, with vertex list $T_0,\dots,T_{n-1}$, and let
$P=\conv\{T_0,\dots,T_{n-1}\}$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item If $e_1,e_2,e_3$ are distinct indices in positive cyclic order, then
        $\Delta(T_{e_1},T_{e_2},T_{e_3})\geq0$.
  \item $P$ contains the reference triangle $\Delta_0=\conv\{F_1,F_2,F_3\}$,
        and every $T_t$ lies on $\partial P$.
  \item For every closed connected set $X\subsetneq\partial P$ (a point or a
        closed arc of $\partial P$), the set $\{t:T_t\in X\}$ is empty or an
        arc.  In particular the indices of a repeated point form an arc, and
        so do the indices of the points on a closed edge of $P$.
  \item The points of an arc containing two frame vertices are not all equal,
        and the points of an arc containing the three frame vertices are not
        all on one line.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $z=\lim_kz^{(k)}$ with $z^{(k)}\in S_a$, vertex lists $T^{(k)}_t$ and
polygons $P_k$.  (a) For the strictly convex polygon $z^{(k)}$ the value is
positive; pass to the limit.  (b) The frame vertices are $F_1,F_2,F_3$ for
every $k$, so $\Delta_0\subseteq P_k$ and $\Delta_0\subseteq P$.  Each
$T^{(k)}_t$ is a vertex of $P_k$, so there is a unit vector $\nu_k$ with
$\inner{\nu_k}{T^{(k)}_{t'}-T^{(k)}_t}\leq0$ for all $t'$; along a subsequence
$\nu_k\to\nu$, and $\inner\nu{T_{t'}-T_t}\leq0$ for all $t'$, so $T_t\in\partial
P$.  (c) Let $o=(\frac13,\frac13)\in\intr\Delta_0$ and
$r_0=\operatorname{dist}(o,\partial\Delta_0)>0$.  A vertex of $P_k$ is not in
$\intr\Delta_0\subseteq\intr P_k$, so $\lvert T^{(k)}_t-o\rvert\geq r_0$ and
$\lvert T_t-o\rvert\geq r_0$.  The vertices of the strictly convex polygon $P_k$,
which contains $o$ in its interior, have polar angles about $o$ that increase
strictly in counterclockwise order with total increase $2\pi$: there are lifts
$\theta^{(k)}_0\in[0,2\pi)$ and
$\theta^{(k)}_0<\theta^{(k)}_1<\dots<\theta^{(k)}_{n-1}<\theta^{(k)}_0+2\pi$.
Along a subsequence $\theta^{(k)}_t\to\theta_t$, with
$\theta_0\leq\theta_1\leq\dots\leq\theta_{n-1}\leq\theta_0+2\pi$, and $\theta_t$
is a polar angle of $T_t-o$.  Let $\gamma(\theta)$ be the point of $\partial P$
on the ray from $o$ in direction $\theta$; since $o\in\intr P$, $\gamma$ is
continuous, $2\pi$-periodic and injective on every half-open interval of length
$2\pi$, and $T_t=\gamma(\theta_t)$ by (b).  Now $X=\gamma(I)$ for a closed
interval $I$ of length less than $2\pi$.  The translates $I+2\pi j$ are
disjoint closed intervals separated by gaps of length $2\pi-\lvert I\rvert>0$,
and $[\theta_0,\theta_0+2\pi]$ has length $2\pi$; so it meets at most two of
them, and if it meets two, it meets one in an initial interval containing
$\theta_0$ and the other in a final interval containing $\theta_0+2\pi$.  As
$t\mapsto\theta_t$ is nondecreasing, $\{t:T_t\in X\}$ is a set of consecutive
indices, or the union of an initial and a final segment of $0,\dots,n-1$; in
both cases it is empty or an arc.  A point of $\partial P$, and a closed edge
of $P$ (a segment, $P$ having interior), are such sets $X$.  (d) The frame
points are distinct and not collinear.
\end{proof}

\begin{lemma}[Probes]
\label{lem:probes}
Let $I$ be a proper arc with at least two indices containing at most one frame
vertex, and $J$ a proper arc with at least three indices containing at most two
frame vertices.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item There is $z\in W_a$ whose points $T_t$, $t\in I$, are equal to one point
        $Q$, while $Q$ and the points $T_t$, $t\notin I$, are pairwise distinct
        and lie on one circle.  At such $z$, for an arc $K$ with at least two
        indices: its points are all equal if and only if $K\subseteq I$; and
        they are collinear if and only if they take at most two values, that
        is, if and only if $K\cap I\neq\emptyset$ and
        $\lvert K\setminus I\rvert\leq1$, or $\lvert K\rvert=2$.
  \item There is $z\in W_a$ whose points are pairwise distinct, with $T_t$,
        $t\in J$, on one line, and such that three of its points are collinear
        only if all three are indexed by $J$.  At such $z$ the points of an arc
        with at least two indices are never all equal, and the points of an arc
        $K$ with at least three indices are collinear if and only if
        $K\subseteq J$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\Gamma_0$ be the circle through $F_1,F_2,F_3$ (centre
$(\frac12,\frac12)$); these points occur on it in counterclockwise order
$F_1,F_2,F_3$.  We use three facts.  First, finitely many distinct points on
the boundary of a convex body whose boundary contains no segment, listed in
counterclockwise order, are the vertices of a strictly convex polygon in that
order, and no three of them are collinear.  Second, the orientation-preserving
affine map $g(x,y)=(1-x-y,x)$ permutes $F_1\mapsto F_2\mapsto F_3\mapsto F_1$,
so it suffices to make a construction for $f_1$ (or for the pair $f_1,f_2$):
for another frame vertex (or pair), make it for the cyclically relabelled frame
and apply $g$ or $g^2$, which preserves strict convexity, cyclic order,
coincidences and collinearity, and maps $\Gamma_0$ to an ellipse through
$F_1,F_2,F_3$.  Third,
an arc containing at most two frame vertices misses some frame vertex, and an
arc containing exactly two frame vertices contains two that are consecutive in
the cyclic order $f_1,f_2,f_3$; an arc containing no frame vertex lies in one
of $\Lambda_1,\Lambda_2,\Lambda_3$.

(a) If $I$ contains a frame vertex $f_j$, let $Q=F_j$; otherwise $I\subseteq \Lambda_j$
for some $j$, and let $Q$ be a point of the open arc of $\Gamma_0$ from $F_j$ to
$F_{j+1}$.  Place $Q$ and the points $T_t$, $t\notin I$, at distinct points of $\Gamma_0$
in the cyclic order of the indices, $Q$ taking the place of the arc $I$ and the
frame vertices placed at $F_1,F_2,F_3$, and put $T_t=Q$ for $t\in I$; there is
room, since every open arc of a circle is infinite.  Spreading the points of $I$ over distinct points
of $\Gamma_0$ within distance $\eps$ of $Q$, in order and keeping a frame vertex
of $I$ at $Q$, gives strictly convex polygons in $S_a$ (first fact) converging
to $z$ as $\eps\to0$.  No three distinct points of a circle are collinear, so
the points of an arc $K$ are collinear exactly when they take at most two
values; they take the value $Q$ once if $K\cap I\neq\emptyset$ and one value
for each index of $K\setminus I$.

(b) We build a convex body $\Omega$ whose boundary is a closed segment $\sigma$
followed by an arc $\Gamma$ of a circle or an ellipse, with the frame vertices
of $J$ in the open segment and the other frame vertices on the open arc.
\emph{No frame vertex in $J$}: $J\subseteq \Lambda_j$; choose $Q$ before $Q'$ on the
open arc of $\Gamma_0$ from $F_j$ to $F_{j+1}$ and let $\Omega$ be the part of
the disc bounded by $\Gamma_0$ cut off by the chord $\sigma=[Q,Q']$ that contains
the frame vertices.  \emph{One frame vertex}, by the second fact $f_1$: let
$\Omega=\{x+y\geq0\}\cap D_1$ with $D_1$ the closed disc of centre
$(\frac14,\frac14)$ and radius $\sqrt{5/8}$, whose boundary passes through
$F_2,F_3,(\frac12,-\frac12),(-\frac12,\frac12)$; then
$\sigma=[(-\frac12,\frac12),(\frac12,-\frac12)]\ni F_1$, and the arc of $\partial
D_1$ from $(\frac12,-\frac12)$ counterclockwise to $(-\frac12,\frac12)$ passes
through $F_2$ and then $F_3$.  \emph{Two frame vertices}, by the second fact
$f_1,f_2$: let $\Omega=\{y\geq0\}\cap E$ with
$E=\{(\frac{x-1/2}{3/2})^2+\frac{y^2}{9/8}\leq1\}$; then
$\sigma=[-1,2]\times\{0\}\ni F_1,F_2$ and the upper half of $\partial E$ passes
through $F_3$.  In each case let $(u,w)$ be orthonormal, positively oriented
coordinates with $\sigma$ on the axis $w=0$, $\Omega\subseteq\{w\geq0\}$, and
$\sigma$ traversed counterclockwise in the direction of increasing $u$, with
$u=0$ at $F_1$ in the second case and $u=0,1$ at $F_1,F_2$ in the third.
Place the points $T_t$, $t\in J$, at distinct points of the open segment in
the order of their indices, and the points $T_t$, $t\notin J$, at distinct
points of the open arc $\Gamma$ in the order of their indices, with the frame
vertices at their positions.  This is the configuration of (b): a line through
two points of the open strictly convex arc $\Gamma$ is not a supporting line of
$\Omega$, so it meets $\partial\Omega$ in exactly those two points; and the
line of $\sigma$ meets $\overline\Gamma$ only at the ends of $\sigma$, which
carry no point.  To see $z\in W_a$, let $\varphi(u)=u^2$ in the first two cases
and $\varphi(u)=u(u-1)$ in the third, let $\Omega^{\rm big}$ be the full disc or
ellipse, and for small $\eps>0$ put
$\Omega_\eps=\Omega^{\rm big}\cap\{w\geq\eps\varphi(u)\}$, a convex body with no
segment in its boundary.  Move each $T_t$, $t\in J$, from $(u_t,0)$ to
$(u_t,\eps\varphi(u_t))$; this fixes the frame vertices of $J$, where
$\varphi=0$.  For small $\eps$ the moved points lie on the lower boundary arc of
$\Omega_\eps$, because $(u_t,0)$ is interior to $\Omega^{\rm big}$, and the
points of $\Gamma$ used, which have $w$ bounded below, lie on its upper
boundary arc; their counterclockwise order is unchanged.  By the first fact
these lists are in $S_a$, and they converge to $z$.  The last assertions follow
because the points are distinct and every three points of $K$ include one
outside $J$ unless $K\subseteq J$.
\end{proof}

\begin{lemma}[Transversals]
\label{lem:transversal}
Let $S_1,S_2,S_3$ be sets of one or two points in the plane such that
$P_1,P_2,P_3$ are collinear for every choice $P_k\in S_k$.  Then
$S_1\cup S_2\cup S_3$ is contained in a line, or $S_i=S_j=\{Q\}$ for some
$i\neq j$ and some point $Q$.
\end{lemma}

\begin{proof}
Suppose that no two of the sets are the same singleton.  If $P\in S_i$ and
$P'\in S_j$ with $i\neq j$ and $P\neq P'$, the third set $S_k$ lies on the line
$PP'$.  Suppose $\lvert S_3\rvert=2$.  For $P_1\in S_1$ with $S_2\neq\{P_1\}$
there is $P_2\in S_2\setminus\{P_1\}$, and the line $P_1P_2$ contains $S_3$, so
it is the line $\ell$ of $S_3$ and $P_1\in\ell$.  If $S_2=\{P_1\}$, then either
$P_1\in S_3\subseteq\ell$, or each of the two points $P_3\in S_3$ differs from
$P_1$ and $S_1$ lies on both lines $P_1P_3$; these lines are distinct unless
$P_1\in\ell$, and if they are distinct then $S_1=\{P_1\}=S_2$, which was
excluded.  So $S_1\subseteq\ell$, symmetrically $S_2\subseteq\ell$, and the union
lies on $\ell$.  By symmetry the same holds whenever some $S_k$ has two points.
If all three are singletons, their union is the one triple, which is
collinear.
\end{proof}

A slot triple $s=\{s_1,s_2,s_3\}$ is \emph{separated} if its slots
$s_k=[l_k,r_k]$, listed in cyclic order, are pairwise at index distance at
least $2$ (the index distance of two slots is the least cyclic distance between
an index of one and an index of the other) and contain no frame vertex.  Then the \emph{gaps}
$g_k=(r_k,l_{k+1})$ are nonempty, every choice of one end of each slot is an
endpoint choice, and we put
\[
  \mathsf C_k=[l_k,r_{k+1}]=s_k\cup g_k\cup s_{k+1},\qquad
  \mathsf L_k=[l_{k+1},r_k]=\text{the complement of }g_k ,
\]
so that $\mathsf C_k$ covers two slots and $\mathsf L_k$ covers all three.  Let $\phi_k$ be
the number of frame vertices in $g_k$, so $\phi_1+\phi_2+\phi_3=3$; then $\mathsf C_k$
contains $\phi_k$ frame vertices and $\mathsf L_k$ contains $3-\phi_k$.  The
\emph{observable data} of $s$ is the set of labelled arcs
\[
  O(s)=\{(\mathrm{coll},\mathsf C_k):\phi_k\leq1\}\cup\{(\mathrm{flat},\mathsf L_k):\phi_k\geq1\}.
\]
For $z\in W_a$ and an arc $K$, say that $K$ \emph{collapses} at $z$ if all
$T_t$, $t\in K$, are equal, and that $K$ is \emph{flat} at $z$ if they lie on
one line.  By \Cref{lem:weak-convex}(d), $\mathsf C_k$ never collapses when
$\phi_k\geq2$, and $\mathsf L_k$ is never flat when $\phi_k=0$.

\begin{lemma}[Failure of a slot test]
\label{lem:failure}
Let $s$ be separated and $z\in W_a$.  Then $z\notin T(s)$ if and only if some
$\mathsf C_k$ collapses at $z$ or some $\mathsf L_k$ is flat at $z$.  Consequently
$W_a\setminus T(s)$ is the union, over the members $(\mathrm{coll},K)$ and
$(\mathrm{flat},K)$ of $O(s)$, of the sets where $K$ collapses, respectively is
flat; in particular $T(s)$ depends only on $O(s)$.
\end{lemma}

\begin{proof}
Put $S_k=\{T_{l_k},T_{r_k}\}$.  If $\mathsf C_k$ collapses, every endpoint choice
repeats a point; if $\mathsf L_k$ is flat, all six ends are collinear.  In both cases
$M_s(z)=0$.  Conversely let $M_s(z)=0$.  Every choice of one end of each slot is
an endpoint choice, so by \Cref{lem:transversal} either two of the sets, say
$S_i,S_j$, are the same singleton $\{Q\}$, or $S_1\cup S_2\cup S_3$ lies on a
line $\ell$.  We use \Cref{lem:weak-convex}(b),(c) throughout, with
$P=\conv\{T_t\}$.

\emph{First case.}  Label so that $j=i+1$ (any two of three cyclically ordered
slots are consecutive one way round).  The set $\{t:T_t=Q\}$ is an arc
containing $l_i,r_i,l_{i+1},r_{i+1}$, not the whole cycle by
\Cref{lem:weak-convex}(d).  Its complement is an arc containing none of these
four indices, so it lies in $g_i$ or in $g_{i+1}\cup s_{i+2}\cup g_{i+2}$; open
slots contain no index.  In the first event $\{t:T_t=Q\}\supseteq
s_{i+1}\cup g_{i+1}\cup s_{i+2}\cup g_{i+2}\cup s_i=\mathsf L_i$, so $\mathsf L_i$
collapses and is flat; in the second it contains $\mathsf C_i$, which collapses.

\emph{Second case.}  If $\ell$ is a supporting line of $P$, the six ends lie in
the closed edge or point $X=\ell\cap P\subseteq\partial P$, and $X\neq\partial P$.
So $\{t:T_t\in X\}$ is an arc containing the six ends, and not the whole cycle
by \Cref{lem:weak-convex}(d); its complement is an arc containing no end, hence
contained in one gap $g_k$; therefore $\mathsf L_k$ is flat.
Otherwise $\ell$ meets $\intr P$ and $\ell\cap\partial P$ consists of two points
$E\neq E'$; each end is at $E$ or at $E'$.  The sets $J_E=\{t:T_t=E\}$ and
$J_{E'}$ are disjoint arcs, so the ends at $E$ form a cyclic block of
consecutive terms of the sequence $l_1,r_1,l_2,r_2,l_3,r_3$, and so do the ends
at $E'$.  If all six ends are at one point, the arc $J_E$ contains them and, as
above, contains some $\mathsf L_k$, which collapses and so is flat.  Otherwise there
are exactly two places in the cyclic sequence where it passes from one point to
the other, each between consecutive terms: inside a side slot ($l_k,r_k$ with
$r_k=l_k+1$, no index between them), or across a gap ($r_k,l_{k+1}$).  A gap
without such a passage has both ends in, say, $J_E$, and lies in $J_E$: the
other route between its ends contains ends at $E'$, which are not in $J_E$.  So
every index outside $J_E\cup J_{E'}$ lies in a gap with a passage.  If both
passages are inside slots, all points are at $E$ or $E'$ and are collinear,
contrary to \Cref{lem:weak-convex}(d).  If one passage is inside a slot and the
other crosses $g_k$, then every index of $\mathsf L_k$ lies in $J_E\cup J_{E'}$, and
$\mathsf L_k$ is flat.  If both cross gaps, the blocks consist of whole slots, one of
them of two consecutive slots $s_i,s_{i+1}$ with no passage across $g_i$; then
$\mathsf C_i=s_i\cup g_i\cup s_{i+1}$ lies in $J_E$ or in $J_{E'}$ and collapses.

The second sentence follows, because a $\mathsf C_k$ with $\phi_k\geq2$ never
collapses and a $\mathsf L_k$ with $\phi_k=0$ is never flat.
\end{proof}

For a separated $s$ call the left end $l_k$ of $s_k$ \emph{observable} if it is
the left end of an arc of $O(s)$, and the right end $r_k$ observable if it is
the right end of one.  Ends are labelled; for a corner slot $l_k=r_k$ gives two
labelled ends.  Since $\mathsf C_k$ has ends $l_k,r_{k+1}$ and $\mathsf L_k$ has ends
$l_{k+1},r_k$,
\begin{equation}
  l_k\ \text{is unobservable}\iff\phi_k\geq2\ \text{and}\ \phi_{k-1}=0,\qquad
  r_k\ \text{is unobservable}\iff\phi_{k-1}\geq2\ \text{and}\ \phi_k=0 .
  \label{eq:unobservable}
\end{equation}
The two ends of one slot are never both unobservable ($\phi_k\geq2$ and
$\phi_k=0$ cannot both hold).  If the three slots lie in three different arcs
$\Lambda_j$, then $(\phi_k)=(1,1,1)$ and every end is observable; if two lie in one
arc and the third in another, $(\phi_k)$ is a cyclic arrangement of $0,1,2$ and
exactly one end is unobservable; if all three lie in one arc, $(\phi_k)$ is a
cyclic arrangement of $0,0,3$ and exactly two ends are unobservable, the right
end of the first slot and the left end of the last, in the order inside that
arc.  Write $u(s)\in\{0,1,2\}$ for the number of unobservable ends, and
$\mathrm{Orb}(s)$ for the set of $2^{u(s)}$ triples obtained from $s$ by
replacing each unobservable end $r_k$ by $l_k$ or $l_k+1$, and each
unobservable end $l_k$ by $r_k-1$ or $r_k$.

\begin{lemma}[Separation]
\label{lem:separation}
For separated $s,s'$ the following are equivalent: $T(s)=T(s')$;
$O(s)=O(s')$.  If they hold, then $s'\in\mathrm{Orb}(s)$.
\end{lemma}

\begin{proof}
$O(s)=O(s')$ gives $T(s)=T(s')$ by \Cref{lem:failure}.  Conversely let
$T(s)=T(s')$.  Two facts about a separated triple are used.  (i) The arcs
$\mathsf L_1,\mathsf L_2,\mathsf L_3$ are pairwise incomparable under inclusion, being the
complements of the disjoint nonempty gaps; the arcs $\mathsf C_1,\mathsf C_2,\mathsf C_3$ are pairwise
incomparable, since $\mathsf C_k$ contains the gap $g_k$, which meets no other $\mathsf C_j$.
(ii) For all $k,i$, $\lvert\mathsf L_k\setminus \mathsf C_i\rvert\geq2$, since
$\mathsf L_k\setminus \mathsf C_i$ contains the slot $s_{i+2}$ and at least one of the
nonempty gaps $g_{i+1},g_{i+2}$.

\emph{Flat arcs.}  Let $(\mathrm{flat},\mathsf L_k)\in O(s)$.  The arc $\mathsf L_k$ is
proper, has at least three indices and contains $3-\phi_k\leq2$ frame
vertices, so \Cref{lem:probes}(b) gives $z$ at which exactly the arcs inside
$\mathsf L_k$ with at least three indices are flat and no arc of two or more indices
collapses.  By \Cref{lem:failure}, $z\notin T(s)=T(s')$, so some
$(\mathrm{flat},\mathsf L'_j)\in O(s')$ has $\mathsf L'_j\subseteq\mathsf L_k$.  Exchanging the
roles, some $(\mathrm{flat},\mathsf L_{k'})\in O(s)$ has
$\mathsf L_{k'}\subseteq\mathsf L'_j\subseteq\mathsf L_k$, so $k'=k$ by (i) and
$\mathsf L'_j=\mathsf L_k$.  Hence the flat members of $O(s)$ and $O(s')$ coincide.

\emph{Collapse arcs.}  Let $(\mathrm{coll},\mathsf C_k)\in O(s)$.  The arc $\mathsf C_k$ is
proper, has at least two indices and contains $\phi_k\leq1$ frame vertices, so
\Cref{lem:probes}(a) gives $z$ at which exactly the arcs inside $\mathsf C_k$ collapse
and an arc $K$ meeting $\mathsf C_k$ is flat only if $\lvert K\setminus \mathsf C_k\rvert\leq1$.
Again $z\notin T(s')$.  A flat member of $O(s')$ is some $\mathsf L_i$ by the
previous step; it meets $\mathsf C_k$ and $\lvert\mathsf L_i\setminus \mathsf C_k\rvert\geq2$ by
(ii), so it is not flat at $z$.  So
some $(\mathrm{coll},\mathsf C'_j)\in O(s')$ has $\mathsf C'_j\subseteq \mathsf C_k$, and as before (i)
gives $\mathsf C'_j=\mathsf C_k$.  Hence $O(s)=O(s')$.

\emph{The orbit.}  From $O(s)$ one reads the observable ends of $s$, each
labelled left or right: they are the left and right ends of its arcs.  So $s$
and $s'$ have the same labelled observable ends.  Every slot $s_k$ has an
observable end; say $l_k$ (the other case is symmetric).  It is the left end of
a slot $s'_j=[l_k,r'_j]$ of $s'$.  If $r_k$ is observable as well, it is the
right end of a slot of $s'$ containing $r_k\in\{l_k,l_k+1\}$; as the slots of
$s'$ are disjoint and at distance at least $2$, that slot is $s'_j$, so
$s'_j=s_k$.  Distinct slots of $s$ are at distance at least $2$, so a slot of
$s'$, which has at most two consecutive indices, contains ends of at most one
slot of $s$; hence $s_k\mapsto s'_j$ is a bijection, and $s'$ differs from $s$
only at unobservable ends of $s$, each of which moves by at most one index
within the form of a slot.  That is, $s'\in\mathrm{Orb}(s)$.
\end{proof}

\begin{proposition}[The convex count for arbitrary frames]
\label{prop:leading}
Let $a$ be a strict convex marked type whose frame vertices cut the other
vertices into arcs of $n_1,n_2,n_3$ elements, and let $\lvert\mathcal C_a\rvert$ be
its number of nonempty closure images in the complete indexed problem.  With
\[
  \Psi(n_1,n_2,n_3)=8n_1n_2n_3+2\sum_{i\neq j}n_i^2n_j+\frac13\sum_in_i^3 ,
\]
one has $\Psi-21n^2\leq \lvert\mathcal C_a\rvert\leq\Psi+63n^2$.  Moreover
$\Psi\leq\frac79(n-3)^3$, and $\Psi\geq\frac79(n-3)^3-\frac43(n-3)-1$ when the
$n_i$ differ pairwise by at most one.  Consequently $\lvert\mathcal C_a\rvert\leq\frac79n^3+63n^2$
for every frame, and $\lvert\mathcal C_a\rvert\geq\frac79n^3-29n^2$ for a frame whose arcs
differ by at most one.
\end{proposition}

\begin{proof}
By \Cref{lem:slot-form}, $\lvert\mathcal C_a\rvert$ is the number of distinct nonempty sets
$T(s)$, $s$ a multiset of three slots.  Call $s$ \emph{bad} if it is not
separated.

\emph{Bad multisets.}  A slot has at most $8$ other slots within index
distance $1$ (a corner slot has $6$, a side slot $8$).  A multiset in which two
members are at distance at most $1$, equal members included, is obtained by
choosing a member ($2n$ ways), a second member within distance $1$ ($9$ ways)
and a third ($2n$ ways): at most $36n^2$.  A multiset with a member containing
a frame vertex is obtained by choosing one of the $9$ slots that contain a frame
vertex and a multiset of two further slots, at most $9\binom{2n+1}2\leq27n^2$
ways.  So there are at most $63n^2$ bad multisets.  Among $3$-sets of distinct
slots containing no frame vertex, those with two members at distance at most
$1$ number at most $\frac12\cdot2n\cdot8\cdot2n=16n^2$.

\emph{Upper bound.}  By \Cref{lem:separation}, the separated $s$ contribute at
most as many sets $T(s)$ as there are values of $O(s)$, and $O(s)$ is
determined by the \emph{partial datum} of $s$: which arcs $\Lambda_j$ contain its
slots, in cyclic order, together with its observable ends, labelled.  Each slot
of a separated triple lies in one arc $\Lambda_j$, which contains
$m_j=\max(2n_j-1,0)\leq2n_j$ slots.  Count the partial data.  One slot in each
arc: at most $m_1m_2m_3\leq8n_1n_2n_3$.  Two slots in $\Lambda_i$ and one in $\Lambda_j$,
$j\neq i$: by \eqref{eq:unobservable} one end of one of the two slots in $\Lambda_i$
is unobservable (the right end of the first if $j=i+1$, the left end of the
second if $j=i+2$), so the datum consists of two distinct indices of $\Lambda_i$ in
order, a choice of two for the other end of one of them, and a slot of $\Lambda_j$:
at most $2\binom{n_i}2\cdot2n_j\leq2n_i^2n_j$.  Three slots in $\Lambda_i$: the datum
consists of three distinct indices of $\Lambda_i$ in order and the other end of the
middle slot: at most $2\binom{n_i}3\leq\frac13n_i^3$.  Summing over the
patterns, at most $\Psi$ values.  The bad multisets add at most $63n^2$ sets.

\emph{Lower bound.}  By \Cref{lem:separation}, a separated $s$ shares its set
$T(s)$ with at most $\lvert\mathrm{Orb}(s)\rvert=2^{u(s)}$ separated triples, so
the separated triples give at least $\sum_s2^{-u(s)}$ distinct sets, all
nonempty ($S_a\subseteq T(s)$).  Summing first over all $3$-sets of distinct slots
containing no frame vertex, with the weight $2^{-u}$ fixed by the pattern of
arcs, gives
\[
  \Psi'=m_1m_2m_3+\frac12\sum_{i\neq j}\binom{m_i}2m_j+\frac14\sum_i\binom{m_i}3 ,
\]
and the non-separated among them, each of weight at most $1$, number at most
$16n^2$.  With $m_i=2n_i-1$ when $n_i\geq1$ (all terms involving an empty arc
vanish on both sides) one computes
\[
  8n_1n_2n_3-m_1m_2m_3\leq4e_2+1,\quad
  2n_i^2n_j-\tfrac12\tbinom{m_i}2m_j\leq n_i^2+3n_in_j+\tfrac12,\quad
  \tfrac13n_i^3-\tfrac14\tbinom{m_i}3\leq n_i^2+\tfrac14,
\]
where $e_2=n_1n_2+n_2n_3+n_3n_1$ (the middle bound is
$n_i^2+3n_in_j-\frac32n_i-n_j+\frac12$ exactly, the last
$n_i^2-\frac{11}{12}n_i+\frac14$).  Summing, with $\sum n_i^2+2e_2=(n-3)^2$,
$\Psi-\Psi'\leq3\sum_in_i^2+10e_2+5\leq\frac{13}3(n-3)^2+5\leq5n^2$.  So
$\lvert\mathcal C_a\rvert\geq\Psi'-16n^2\geq\Psi-21n^2$.

\emph{The cubic part.}  Write $N'=n_1+n_2+n_3=n-3$ and $e_3=n_1n_2n_3$.
Expanding $N'^3$ and $N'e_2$,
\[
  \Psi=\tfrac13N'^3+N'e_2+3e_3 .
\]
Since $e_2\leq\frac13N'^2$ and $e_3\leq\frac1{27}N'^3$, $\Psi\leq\frac79N'^3$.  If
$n_i=\frac13N'+\delta_i$ with $\sum\delta_i=0$ and $\lvert\delta_i\rvert\leq\frac23$,
then $\sum\delta_i^2\leq\frac43$,
$e_2=\frac13N'^2-\frac12\sum\delta_i^2\geq\frac13N'^2-\frac23$ and
$e_3=\frac1{27}N'^3-\frac16N'\sum\delta_i^2+\delta_1\delta_2\delta_3
\geq\frac1{27}N'^3-\frac29N'-\frac8{27}$, so
$\Psi\geq\frac79N'^3-\frac43N'-1$.  Finally
$\frac79n^3-7n^2\leq\frac79(n-3)^3\leq\frac79n^3$ for $n\geq1$, and
$\frac43n+1\leq n^2$ for $n\geq3$.
\end{proof}

At the evenly separated frame $n_1=n_2=n_3=\frac n3-1$ the count is
$\frac79n^3+O(n^2)$, with the three contributions $\frac8{27}n^3$ (one slot per
arc, all six ends observable), $\frac{12}{27}n^3$ (two slots in one arc, one end
unobservable) and $\frac1{27}n^3$ (three slots in one arc, two ends
unobservable).

\section{Stability}
\label{sec:stab}

\subsection{Area fibres}

Recall $d^*(F)=\inf_E\area{R_F\triangle R_E}$ over equality polygons $E$ of
any number of vertices, with their actual visibility kernels.

\begin{lemma}[Kernel cut]
\label{lem:kernel-cut}
Let $G$ be a nonconvex simple polygonal region with $\area{K(G)}>0$, a hull
vertex $V$ outside $K(G)$, and an open edge portion strictly inside its hull.
For every $0\leq k'<\area{K(G)}$ there are simple polygonal regions $G_j$ with
$\area{G_j}=\area G$, $\conv G_j=\conv G$, $\area{K(G_j)}=k'$ and
$\area{G_j\triangle G}\to0$.
\end{lemma}

\begin{proof}
Take an open subsegment of the outgoing edge at $V$ with initial point $X$
close to $V$, keep the original line as an edge line on both sides of it, and
put on it a small inward triangular indentation whose first new edge makes an
angle $\theta$ with the original direction.  Choose a final angle
$\theta_1<\pi$ larger than the interior angle at $V$; since $K(G)$ lies in the
wedge at $V$ at positive distance from $V$, for $X$ close to $V$ the left
half-plane of the ray from $X$ at angle $\theta_1$ misses $K(G)$.  Taking the
first new edge much shorter than $\lvert X-V\rvert$ and the subsegment, the
indentation is admissible for all $\theta\in[0,\theta_1]$ and its new edges
lie inside the old region.  On a second open edge portion at positive
distance from the hull, add a shallow outward triangular bump on a fixed base
whose area equals the removed area.  The hull and the area are unchanged.
Since the old edge lines are kept, the new kernel is the old kernel cut by
finitely many continuously moving closed half-planes, and its area is
continuous in $\theta$ by bounded convergence; it equals $\area{K(G)}$ at
$\theta=0$ and $0$ at $\theta_1$, where the last indentation excludes the
whole kernel.  The intermediate value theorem gives $k'$, and the modified
triangles have diameters, hence areas, tending to zero.
\end{proof}

\begin{proposition}
\label{prop:fibres}
\textup{(a)} The area triples of simple polygonal regions are exactly the
admissible triples \eqref{eq:admissible-intro}.
\textup{(b)} $\mathcal L(f,k,c)=0$ for every admissible triple.
\textup{(c)} For a simple polygonal region, $d^*(F)=0$ if and only if
$D(F)=0$.
\end{proposition}

\begin{proof}
(a) Since $2c-f\geq c>0$, \eqref{eq:C1} reads $k\leq f^2/(2c-f)$, and $c=f$
forces $F=C$ and $k=f$.  Conversely, if $c>f>0$, take a triangle of area $c$
with an interior centre and the three-tip fan with ratio $R=f/(2c-f)\in(0,1)$;
by \Cref{prop:converse} it has area $\frac{2R}{1+R}c=f$ and kernel area
$Rf=f^2/(2c-f)$, and every $E_i>0$.  For smaller kernel areas apply
\Cref{lem:kernel-cut}.  (b) follows from the same construction, since the cut
polygons converge in area to the equality fan; for $c=f$ the polygon is convex
and $d^*=0$.

(c) Let equality polygons $E_j$ satisfy $\area{E_j\triangle F}\to0$.  Their
hulls are bounded: a convex body of area $c'$ and width $W$ in some direction
has sections of length at most $2c'/W$ across that direction, so, if $E_j$ is
convex, a ball of radius $L$ contains at most a fraction $4L/W$ of its area,
its section lengths across that direction being a concave function; if $E_j$
is a fan, the sectors with both tips in the strip of width $W/8$ about the centre carry at
most a quarter of the hull area; the fan fills the same fraction of every
sector; so at least $3/8$ of the area of $E_j$ lies in triangles of width at
least $W/16$, of which at most a fraction $64L/W$ lies in any ball of radius
$L$, and $W\to\infty$ is excluded.  Then $k_j=f_j^2/(2c_j-f_j)$ is bounded
below, the kernels contain discs of radius bounded below, and a subsequence
of kernels converges to a convex body $K_\infty$ with interior, and the
$E_j$ converge, along a further subsequence, in Hausdorff distance to a
compact set $L$.  We show $L=F$.  If
$y\in L$, choose $y_j\in E_j$ with $y_j\to y$; the cones
$\conv(K(E_j)\cup\{y_j\})$ lie in $E_j$, and as the kernels contain discs of
radius bounded below at bounded distance, these cones meet every disc
$B(y,\delta)$ in area at least $c_\delta>0$ for large $j$; since
$\area{E_j\triangle F}\to0$, $F$ meets every $B(y,\delta)$ in positive area,
and $y\in F$ because $F$ is closed.  If $y\in F\setminus L$, a disc
$B(y,r)$ misses $L$, and since $F$ is the closure of its interior, $B(y,r/2)$
contains a disc $B'\subseteq\intr F$; for large $j$ the set $E_j$ lies within
$r/4$ of $L$ and misses $B'$, which contradicts $\area{E_j\triangle F}\to0$.
So $L=F$; the hulls converge to $C(F)$, and limits of visibility segments
give $K(F)\supseteq K_\infty$.  Hence
$k\geq\lim k_j=f^2/(2c-f)$, that is $D(F)\leq0$, and $D(F)=0$ by
\eqref{eq:C1}.  The converse is trivial.
\end{proof}

\subsection{The theorem}

We restate \Cref{thm:stab-intro} with the properties of the comparator.

\begin{theorem}
\label{thm:stab}
\textup{(i)} For every simple polygonal region $F$ there is an equality
polygon $E$ with
\[
  d\defeq\area{R_F\triangle R_E}\leq C_*\Phi(f,k,c),\qquad d\leq f,\qquad
  d\leq c-f,
\]
and, if $k>0$, also $d\leq f-k$.
\textup{(ii)} For every admissible triple $(f,k,c)$ there is a simple polygonal
region $F$ with exactly these areas such that every equality polygon $E$, of
any number of vertices, satisfies $\area{R_F\triangle R_E}\geq c_*\Phi(f,k,c)$.
\end{theorem}

The additional bounds in (i) cost nothing.  The hull $C$ is a convex
equality polygon at distance $c-f$; for $k>0$ the kernel $K(F)$ is a convex
equality polygon at distance $f-k$; and a small triangle inside $F$ is at
distance less than $f$.  Taking the nearest of these and of the comparator
given by the main construction only decreases $d$.  The main construction
for (i) occupies \Cref{sec:caps,sec:upper,sec:prepared,sec:thin,sec:corner};
the proof of (i) from \Cref{prop:cap-estimates} is in \Cref{sec:upper}, and the
proof of (ii) occupies \Cref{sec:lower,sec:corner-targets,sec:linear-accuracy,sec:arc-tips,sec:proof-ii}
and is assembled in \Cref{sec:proof-ii}.

\subsection{Consequences}

\begin{lemma}
\label{lem:shape}
Write $r=k/f=z(1-e^2)$.  For every admissible triple,
\[
  (1-r)\,r\,(\Phi/f)^2\leq5e^2,\qquad r^2(\Phi/f)^5\leq32e^4 .
\]
\end{lemma}

\begin{proof}
If $a=0$ then $\Phi=0$ and both inequalities are trivial; let $a>0$.
We use $\Phi/f\leq\min\{a,(e+e^2/z)/Q\}$, $Q\geq\sqrt a$, $Q\geq(e/a)^{1/3}$
when $e<a$, $a\leq1$, $e\leq1$ (since $e^2=1-r/z$) and $1-r=a+ze^2$.  For the
first inequality, $ze^2\cdot r(\Phi/f)^2\leq e^2$, and it remains to bound
$az(\Phi/f)^2$.  If $z\geq e$ then $e+e^2/z\leq2e$ and
$az(\Phi/f)^2\leq az\cdot4e^2/a\leq4e^2$; if $e^2\leq z<e$ then
$az(\Phi/f)^2\leq z(e+e^2/z)^2=ze^2+2e^3+e^4/z\leq e^2+2e^2+e^2=4e^2$, by
$z\leq1$, $e\leq1$ and $z\geq e^2$; if $z<e^2$ then
$az(\Phi/f)^2\leq z\leq e^2$.  For the second, if $e\geq a$ then
$\Phi/f\leq a\leq e$ and $r^2(\Phi/f)^5\leq e^4$.  Let $e<a$.  If $z\geq e$
then $\Phi/f\leq2e/Q$; for $e\leq a^{5/2}$ use $Q\geq\sqrt a$ to get
$(\Phi/f)^5\leq32e^4\cdot e/a^{5/2}\leq32e^4$, and for $e\geq a^{5/2}$ use
$Q\geq(e/a)^{1/3}$ to get
$(\Phi/f)^5\leq32e^{10/3}a^{5/3}=32e^4(a^{5/2}/e)^{2/3}\leq32e^4$.  If $z<e<a$
then $a>\frac12$ (otherwise $e>z\geq\frac12\geq a$), $e+e^2/z\leq2e^2/z$, and
$r^2(\Phi/f)^5\leq z^2(\Phi/f)^2\leq z^2\cdot4e^4/(z^2a)\leq8e^4$.
\end{proof}

\begin{proof}[Proof of \Cref{cor:exponents-intro}]
(i) With the comparator of \Cref{thm:stab}(i), $d\leq C_*f\,(\Phi/f)$, so by
\Cref{lem:shape}
$(f-k)kd^2\leq C_*^2f^4(1-r)r(\Phi/f)^2\leq5C_*^2f^4e^2=5C_*^2f^2D$ and
$k^2d^5\leq C_*^5f^7r^2(\Phi/f)^5\leq32C_*^5f^7e^4=32C_*^5f^3D^2$; both
constants are below $B_{261}$, and $d^*\leq d$.

(ii) The upper bound follows from (i) and $f-k\geq\delta f$.  For the lower
bound, if $\delta\leq B_{40}^{-2}$ take $f=1$, $a=\delta$, $e=a^{5/2}$; then
$z=1-\delta\geq\frac12$, $k/f=(1-\delta)(1-\delta^5)\in[\frac12,1-\delta]$,
$Q=\sqrt a$, and $\Phi/f\geq\min\{a,e/\sqrt a\}=a^2$.  By
\Cref{thm:stab}(ii) every equality polygon has $d\geq c_*a^2$, so
$\delta kd^2/(fD)\geq\delta\cdot\frac12c_*^2a^4/a^5=\frac12c_*^2$.  If
$\delta>B_{40}^{-2}$ take $z=\frac12\min\{B_{18}^{-1},1-\delta\}$ and
$e=\sqrt z$; then $k/f=z(1-z)\leq1-\delta$, $\Phi/f\geq\min\{1-z,1\}\geq\frac12$,
and $\delta kd^2/(fD)\geq\delta\,z(1-z)\frac14c_*^2/z\geq B_{40}^{-2}c_*^2/8$.
In both cases the triple is admissible, and the constants exceed
$B_{262}^{-1}$.

(iii) If $k/f\geq\kappa>0$, the second inequality of (i) gives
$(d^*/f)^5\leq B_{261}\kappa^{-2}(D/f^2)^2$, so the constant in (iii) is
$C=(B_{261}\kappa^{-2})^{1/5}$, which depends only on the lower bound $\kappa$
of $k/f$.  For $0<a\leq B_{40}^{-2}$ the
admissible triple $f=1$, $c=\frac{2-a}{2(1-a)}$, $k=(1-a)(1-a^5)$ has $z=1-a$,
$e^2=a^5$, $D=a^5$ and $k/f\to1$; as in (ii), every equality polygon is at
distance at least $c_*a^2=c_*D^{2/5}$ from the polygon of
\Cref{thm:stab}(ii).  So no exponent larger than $2/5$ is possible.

(iv) For $z\geq\frac12$ and $e\leq1$, $e\leq e+e^2/z\leq3e$.  If $e\leq a^{5/2}$
then $(e/a)^{1/3}\leq\sqrt a$, $Q=\sqrt a$ and $e/\sqrt a\leq a$; if
$a^{5/2}\leq e\leq a$ then $Q=(e/a)^{1/3}$ and $e/Q=e^{2/3}a^{1/3}\leq a$; if
$e\geq a$ then $Q=1$ and $e\geq a$.
\end{proof}

\subsection{Caps over a convex core}
\label{sec:caps}

The proof of \Cref{thm:stab}(i) compares a polygon with the union of the
cones from its kernel to its hull vertices, as in the proof of
\cite[Theorem~1.1]{Baker}, and then
modifies that union into an equality polygon.  This subsection collects the
exact identities for such unions.

Throughout \Cref{sec:caps,sec:upper}, $K$ is a convex polygon with nonempty
interior and area $k$, and $C\supseteq K$ is a convex polygon with extreme
points $v_0,\dots,v_{m-1}$ in counterclockwise order.  A pair
$(v_i,v_{i+1})$ is a \emph{lid}.  The \emph{cap union} and its \emph{cap
deficit} are
\[
  U=\bigcup_i\conv\bigl(K\cup\{v_i\}\bigr),\qquad u=\area U,\qquad
  s=u^2+ku-2kc,\qquad c=\area C .
\]
If $F$ is a simple polygonal region with $\area{K(F)}>0$, $K=K(F)$ and
$C=C(F)$, then $U\subseteq F$, since every point of the kernel sees every hull
vertex.  Fix $p\in\intr K$.  For a lid $ab$ let
$\Sigma(a,b)=\{p+\mu(a-p)+\nu(b-p):\mu,\nu\geq0\}$; the sectors of the lids
have disjoint interiors and cover the plane.  For a convex polygon $L$ and a
closed polygonal walk $Q$ we use the anisotropic perimeter
$H_L(Q)=\sum_e\lvert e\rvert h_L(n_e)$ of \eqref{eq:support-sum}; recall
$\lvert e\rvert h_L(n_e)=\max_{y\in L}\dt ye$.  For convex polygons $P,L$ the
mixed area is $V(P,L)=\frac12H_L(\partial P)$; it is symmetric, Minkowski
additive and monotone in each argument, and $V(P,P)=\area P$
(\Cref{sec:HC-facts}); and $V(P,L)^2\geq\area P\area L$ (Minkowski's
inequality): if $P$ and $L$ have nonempty interior this is the first
inequality of \Cref{lem:inradius}, and otherwise the right side is $0$.  See
also \cite[Lemma~2.3]{Baker} and \cite[\S7.2]{Schneider}.

\begin{lemma}[Pockets]
\label{lem:pockets}
Let $ab$ be a lid.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $U\cap\Sigma(a,b)=\bigl(\conv(K\cup\{a\})\cup\conv(K\cup\{b\})\bigr)
        \cap\Sigma(a,b)$.
  \item If $K\cap[a,b]=\emptyset$, the two lines through $a$ and $b$ that
        support $K$ from the inner side of the lid meet at a point $q$, the
        \emph{notch}, with $q\in\conv\{p,a,b\}\setminus[a,b]$, and
        $U\cap\Sigma(a,b)=\conv\{p,a,q\}\cup\conv\{p,q,b\}$.
  \item If $K\cap[a,b]\neq\emptyset$, let $q$ be a point of $K\cap[a,b]$;
        then $U\cap\Sigma(a,b)=\conv\{p,a,b\}$.
\end{enumerate}
Write $q-p=\alpha(a-p)+\nu(b-p)$.  Then $\alpha,\nu\geq0$ and
$\alpha+\nu\leq1$, with $\alpha,\nu>0$ and $\alpha+\nu<1$ in case
\textup{(b)} and $\alpha+\nu=1$ in case \textup{(c)}.  Consequently $U$ is
the simple polygonal region bounded by the closed path
$v_0\to q_0\to v_1\to q_1\to\cdots$, where $q_i$ is the notch of the lid
$(v_i,v_{i+1})$; every edge of this path lies on a supporting line of $K$
with $K$ on its left; and $C\setminus U$ is, up to boundaries, the union of
the \emph{pockets} $P_i=\conv\{v_i,q_i,v_{i+1}\}$.
\end{lemma}

\begin{proof}
(a) The inclusion $\supseteq$ is clear.  Since the lid line supports $C$,
$C\cap\Sigma(a,b)=\conv\{p,a,b\}$, whose extreme points other than the
interior point $p$ are $a,b$; so no other tip lies in $\Sigma(a,b)$.  Let
$z\in\Sigma(a,b)$ lie on a segment $[v,y]$ with $v$ another tip and $y\in K$,
and let $e$ be the first point of $[v,z]$ in $\Sigma(a,b)$.  It lies on a
bounding ray and in $C$, hence on $[p,a]$ or on $[p,b]$, and then
$z\in[e,y]$ lies in $\conv(K\cup\{a\})$ or in $\conv(K\cup\{b\})$.

(b) Take coordinates with $a=(0,0)$, $b=(l,0)$; the lid line supports $C$
and misses $K$, so $K\subset\{z_2>0\}$.  For $v\in\{a,b\}$ let
$m_v\leq M_v$ be the minimum and the maximum of $(z_1-v_1)/z_2$ over
$z\in K$.  The points of $\conv(K\cup\{v\})\setminus\{v\}$ have $z_2>0$ and
slope $(z_1-v_1)/z_2\in[m_v,M_v]$.  Evaluating at $z=p$ gives
$M_a\geq p_1/p_2>(p_1-l)/p_2\geq m_b$.  The line through $a$ of direction
$(M_a,1)$ and the line through $b$ of direction $(m_b,1)$ support $K$ and
meet at $q=(M_aq_2,q_2)$, $q_2=l/(M_a-m_b)>0$.  If $\kappa\in K$ lies on the
first line, then $(\kappa_1-l)/\kappa_2\geq m_b$ gives $\kappa_2\geq q_2$, so
$q\in[a,\kappa]\subseteq\conv(K\cup\{a\})$; likewise
$q\in\conv(K\cup\{b\})$.  The slopes of $q$ from $a$ and $b$ are $M_a\geq
p_1/p_2$ and $m_b\leq(p_1-l)/p_2$, so $q\in\conv\{p,a,b\}$.  Hence
$\conv\{p,a,q\}\cup\conv\{p,q,b\}\subseteq U\cap\Sigma(a,b)$.  Conversely,
$\conv(K\cup\{a\})$ lies in $\{z_1\leq M_az_2\}$ and $\conv(K\cup\{b\})$ in
$\{z_1-l\geq m_bz_2\}$, so neither meets the open triangle $aqb$, and their
only points on the lid are $a$ and $b$.  Since
$\conv\{p,a,b\}=\conv\{p,a,q\}\cup\conv\{p,q,b\}\cup\conv\{a,q,b\}$, (a)
gives the equality.  If $\alpha=0$, then $q\in[p,b]$; but the line $qb$
supports $K$ and $p\in\intr K$, so this line meets $[p,b]$ only at $b$, while
$q_2>0$.  So $\alpha>0$, and likewise $\nu>0$.

(c) The lid line supports $K$ at $q$.  Since $p,q\in K$, the triangles
$\conv\{p,a,q\}$ and $\conv\{p,q,b\}$ lie in the two cones, and their union
is $\conv\{p,a,b\}=C\cap\Sigma(a,b)\supseteq U\cap\Sigma(a,b)$.

The remaining assertions follow by taking the union over the sectors.  The
edges in (b) lie on the two supporting lines; in (c) the lid line supports
$C\supseteq K$ and meets $K$.
\end{proof}

\begin{lemma}[Reflection and rearrangement]
\label{lem:rearrangement}
Let $w_i=v_i+v_{i+1}-q_i$, let $Z$ be the region bounded by
$v_0\to w_0\to v_1\to w_1\to\cdots$, and let $Y$ be the convex polygon whose
edge vectors are the edge vectors of $\partial U$ sorted by angle.  Put
\[
  h=\area Y,\qquad x=u^2-kh,\qquad g=h+u-2c .
\]
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $Z$ is a simple polygonal region containing $C$, $\partial Z$ has the
        same edge vectors as $\partial U$, and $\area Z=2c-u$.
  \item A translate of $Y$ contains $Z$.  Fix such a translate.  For an edge
        $e$ of $\partial Z$ with initial point $z$ put
        $d_e=\lvert e\rvert h_Y(n_e)-\dt ze$, the \emph{slack} of $e$.  Then
        $d_e\geq0$ and $\sum_ed_e=2g$; in particular $g\geq0$ and
        $\area{Y\setminus Z}=g$.
  \item $u=V(K,Y)$, $x\geq0$, and $s=x+kg$.  In particular $s\geq0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The closed path $\partial Z$ is the pocket-reversed walk $W(U)$ of
\Cref{sec:prelim}: the gap $v_i\to q_i\to v_{i+1}$ is replaced by its
endpoint-preserving reversal.  By \Cref{lem:pockets},
$w_i-p=(1-\alpha)(v_i-p)+(1-\nu)(v_{i+1}-p)$ with nonnegative coefficients,
so the reflected pocket $\conv\{v_i,w_i,v_{i+1}\}$, the image of $P_i$ under
the half-turn about the midpoint of the lid, lies in $\Sigma(v_i,v_{i+1})$
on the outer side of the lid.  The sectors have disjoint interiors, so $Z$ is
$C$ with the reflected pockets attached, a simple region, and
$\area Z=c+\sum\area{P_i}=2c-u$; this is also \eqref{eq:reversed-area}
applied to $U$.

(b) Let $L$ be a convex polygon.  The function $e\mapsto\lvert e\rvert
h_L(n_e)=\max_{y\in L}\dt ye$ is sublinear.  The vertices of $H=\conv Z$ occur
in order along $\partial Z$, and each edge of $H$ is the sum of the edges of
$\partial Z$ between its endpoints; hence $H_L(\partial H)\leq H_L(\partial
Z)=H_L(\partial Y)$, that is, $V(H,L)\leq V(Y,L)$.  Minimize over
translations $t$ the largest failure
$\phi(t)=\max_j\bigl(h_H(u_j)-h_Y(u_j)-\inner t{u_j}\bigr)$ over the outer unit
normals $u_j$ of $Y$; the minimum exists because the $u_j$ positively span
the plane.  At a minimizer the active normals satisfy
$\sum_jc_ju_j=0$ with $c_j\geq0$, $\sum c_j=1$, for otherwise a common
improving direction exists.  If the active normals are not all parallel to one
line, the vectors $c_ju_j$ rotated by a quarter turn are the edges of a
convex polygon $L$ with outer normals $u_j$, and $V(H,L)\leq V(Y,L)$ reads
$\sum_jc_j(h_H(u_j)-h_Y(u_j))\leq0$; if they are $\pm u$, the same follows
from the width of $H$ in direction $u$ being at most that of $Y$.  As the
active failures are equal and $\sum c_ju_j=0$, $\phi\leq0$ at the minimizer,
so a translate of $Y$ contains $H\supseteq Z$.  Then $d_e\geq0$ because
$z\in Y$.  Summing, $\sum_e\lvert e\rvert h_Y(n_e)=H_Y(\partial Y)=2h$ and
$\sum_e\dt ze=2\area Z$, so $\sum d_e=2h-2(2c-u)=2g$; and
$\area{Y\setminus Z}=h-(2c-u)=g$.

(c) Every edge $e$ of $\partial U$, with initial point $z$, lies on a
supporting line of $K$ with $K$ on its left, so $\dt ze=\lvert e\rvert
h_K(n_e)$.  Summing, $2u=H_K(\partial U)=H_K(\partial Y)=2V(K,Y)$.
Minkowski's inequality gives $x\geq0$, and
$s=u^2+ku-2kc=x+k(h+u-2c)=x+kg$.
\end{proof}

\begin{lemma}[Mixed-area window]
\label{lem:window}
There are translations $t_\pm$ with
\[
  t_-+\frac{u-\sqrt x}{h}\,Y\subseteq K\subseteq t_++\frac{u+\sqrt x}{h}\,Y .
\]
If $a+\rho Y\subseteq b+\rho'Y$ with $\rho\leq\rho'$, then
$a-b\in(\rho'-\rho)Y$.
\end{lemma}

\begin{proof}
For $\tau\geq0$ let $K_\tau=\{z:z+\tau Y\subseteq K\}$.  If $n_j$ are the
outer normals of $K$, then $K_\tau$ is the polygon
$\bigcap_j\{z:\inner z{n_j}\leq h_K(n_j)-\tau h_Y(n_j)\}$.  The area of a
polygon with fixed normals is a $C^1$ function of its support numbers whose
partial derivatives are the edge lengths, so
$\frac{d}{d\tau}\area{K_\tau}=-H_Y(\partial K_\tau)=-2V(K_\tau,Y)$ while
$K_\tau$ has interior.  Let $\rho$ be the largest $\tau$ with
$K_\tau\neq\emptyset$; then $\area{K_\rho}=0$ and
$k=\int_0^\rho2V(K_\tau,Y)\,d\tau$.  Since $K_\tau+\tau Y\subseteq K$,
additivity and monotonicity give $V(K_\tau,Y)+\tau h\leq u$, so
$k\leq2u\rho-h\rho^2$.  Hence $\rho\geq(u-\sqrt x)/h$, and a translate of
$\rho Y$, so also of $\frac{u-\sqrt x}{h}Y$, lies in $K$.  Exchanging $K$ and
$Y$ (the number $x=u^2-kh$ is symmetric) gives a translate of
$\frac{u-\sqrt x}{k}K$ inside $Y$, and
$\frac{k}{u-\sqrt x}=\frac{u+\sqrt x}{h}$ because $u^2-x=kh>0$.  The last
assertion is the support-function inequality
$\inner{a-b}n\leq(\rho'-\rho)h_Y(n)$ for all $n$.
\end{proof}

\begin{lemma}[Support equations]
\label{lem:support-equations}
Let $z$ be a point, $0<R<1$, and $ab$ a lid with notch $q$.  Put
$w=a+b-q$ and $q^*=z+\frac R{1+R}(a+b-2z)$.  For $e\in\{q-a,\,b-q\}$ let
$d_e$ be the slack of the edge of $\partial Z$ with vector $e$ and
$\xi_e=\lvert e\rvert\bigl(h_{K-z}-Rh_{Y-z}\bigr)(n_e)$.  Then
\begin{equation}
  (1+R)\dt{q-q^*}e=Rd_e+\xi_e .
  \label{eq:fan-shift}
\end{equation}
If $D=\dt ab_z>0$ and $q-z=\alpha(a-z)+\nu(b-z)$, then with $L=1-\alpha$,
$J=1-\nu$ and the \emph{relative depth} $H=1-\alpha-\nu$ (so that
$2\area{\conv\{a,q,b\}}=HD$),
\begin{equation}
  D\bigl((1-R)L-H\bigr)=Rd_a+\xi_a,\qquad
  D\bigl((1-R)J-H\bigr)=Rd_b+\xi_b,
  \label{eq:support-eq}
\end{equation}
where the subscripts $a,b$ refer to $e=q-a$ and $e=b-q$.  The point $z$
need not lie in $K$.
\end{lemma}

\begin{proof}
Take $z=0$.  The edge $e$ of $\partial U$ starts at $a$ or at $q$ and supports
$K$, so $\dt qe=\lvert e\rvert h_K(n_e)$.  Its parallel edge in $\partial Z$
starts at $w$ (for $e=q-a$) or ends at $w$ (for $e=b-q$), so
$\dt we=\lvert e\rvert h_Y(n_e)-d_e$.  Since $(1+R)(q-q^*)=q-Rw$,
\eqref{eq:fan-shift} follows.  With $q=\alpha a+\nu b$ one computes
$(1+R)\dt{q-q^*}{q-a}=D(\nu-R(1-\alpha))=D((1-R)L-H)$ and
$(1+R)\dt{q-q^*}{b-q}=D(\alpha-R(1-\nu))=D((1-R)J-H)$.
\end{proof}

We next record the facts about fans that the construction uses.  For a
convex polygon $C'$ with extreme points $a_i$, a point $z\in C'$ and
$0<R<1$, the \emph{fan} with centre $z$ and ratio $R$ on $C'$ is the region
bounded by the closed path through the $a_i$ and, on every lid whose line
does not contain $z$, the point $q_i^*=z+\frac R{1+R}(a_i+a_{i+1}-2z)$.  By
the simplicity part of the proof of \Cref{prop:converse}, which does not use
the walls, it is a simple polygonal region, and the part of it in a sector of
determinant $D$ has area $\frac R{1+R}D$.  A tip $a\neq z$ with neighbours
$a_-,a_+$ satisfies the \emph{wall} if
\begin{equation}
  \dt{a_-}{a_+}_z\leq R\bigl(\dt{a_-}a_z+\dt a{a_+}_z\bigr);
  \label{eq:wall}
\end{equation}
this is $E_i\geq0$ of \eqref{eq:Ei}.  A \emph{certificate} for $a$ is a
nonzero vector $n$ with
\begin{equation}
  \inner n{z+R(a-z)}\geq\max\bigl(\{\inner n{a'}:a'\text{ a tip},\ a'\neq a\}
  \cup\{\inner nz\}\bigr).
  \label{eq:certificate}
\end{equation}

\begin{lemma}[Fans and certificates]
\label{lem:certificates}
\begin{enumerate}[label=\textup{(\alph*)}]
  \item A tip $a\neq z$ satisfies \eqref{eq:wall} if and only if it has a
        certificate.  A certificate remains a certificate when other tips
        are removed.  A tip on a hull edge whose line contains $z$ has a
        certificate.
  \item If every tip other than $z$ has a certificate, the fan is an equality
        polygon with area $\frac{2R}{1+R}\area{C'}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Take $z=0$ and let $n$ be the outer unit normal of the chord $a_-a_+$,
pointing towards $a$.  Every other tip lies weakly inside this chord, $a$
maximizes $\inner n\cdot$ over $C'$, and
$\lvert a_+-a_-\rvert\bigl(\inner n{Ra}-\inner n{a_-}\bigr)
=R(\dt{a_-}a+\dt a{a_+})-\dt{a_-}{a_+}$, while
$\lvert a_+-a_-\rvert\inner n{a_-}=\dt{a_-}{a_+}$.  If $\dt{a_-}{a_+}\leq0$,
the wall holds, $\inner n{a_-}\leq0=\inner nz$ and
$\inner n{Ra}\geq0$, so $n$ is a certificate.  If $\dt{a_-}{a_+}>0$, then
$\inner nz\leq\inner n{a_-}$, and the wall makes $n$ a certificate.  If
the wall fails (so $\dt{a_-}{a_+}>0$), then
$Ra=R\frac{\dt a{a_+}}{\dt{a_-}{a_+}}a_-+R\frac{\dt{a_-}a}{\dt{a_-}{a_+}}a_+$
with positive coefficients of sum less than one, so $Ra$ is interior to the
triangle $\conv\{0,a_-,a_+\}$ and no linear functional is maximized there
over $\{0,a_-,a_+,Ra\}$.  Removing other tips only shrinks the maximum in
\eqref{eq:certificate}.  If $z$ lies on the line of a hull edge through $a$,
its outer normal $n$ has $\inner na=\inner nz=h_{C'}(n)$, so
$\inner n{z+R(a-z)}=h_{C'}(n)$.

(b) The walls hold at every tip with two lids whose lines miss $z$, so
\Cref{prop:converse} applies.
\end{proof}

\begin{lemma}[Comparison of fans]
\label{lem:fan-compare}
\begin{enumerate}[label=\textup{(\alph*)}]
  \item Let $z\in C$, $0<R<1$, and let $E_z$ be the fan with centre $z$ and
        ratio $R$ on $C$, legal or not.  Then
        \[
          \area{U\triangle E_z}\leq Rg+\tfrac12\operatorname{perim}(U)
          \max_{\lvert n\rvert=1}\bigl\lvert h_{K-z}(n)-Rh_{Y-z}(n)\bigr\rvert .
        \]
  \item Let $z\notin C$ lie on no line of a hull edge, let
        $C^z=\conv(C\cup\{z\})$, and let $E^z$ be the fan with centre $z$ and
        ratio $R$ on $C^z$.  Let $\chi$ be the signed sum, over the lids
        $ab$ of $C$, of the oriented triangles $\langle z\,a\,q^*\rangle+\langle
        z\,q^*\,b\rangle$.  Then
        $\lVert\chi-\mathbf 1_{E^z}\rVert_{L^1}\leq\frac R{1+R}
        \sum\lvert\dt ab_z\rvert$, the sum over the lids with $\dt ab_z<0$,
        and this is at most $R\lvert z-p'\rvert\operatorname{perim}(C)$ for
        every $p'\in C$.  With $\chi$ in place of $\mathbf 1_{E_z}$, the
        bound of \textup{(a)} holds for $\lVert\mathbf 1_U-\chi\rVert_{L^1}$.
  \item Let $C''\subseteq C'$ be convex polygons containing $z$ whose
        boundaries coincide outside a union $\Omega$ of sectors of each about
        $z$, and let $E',E''$ be the fans with the same centre $z$ and ratio
        $R$.  Then $\area{E'\triangle E''}\leq\frac{2R}{1+R}D_\Omega$, where
        $D_\Omega$ is the sum of the determinants of the sectors of $C'$ in
        $\Omega$; and also
        $\area{E'\triangle E''}\leq\area{C'\setminus C''}+\frac{1-R}{1+R}D_\Omega$.
        In particular, removing one tip $a$ with neighbours $a_\pm$,
        $S=\dt{a_-}a_z+\dt a{a_+}_z$ and $\dt{a_-}{a_+}_z>(1-\mu)S$, costs at
        most $3\mu S$ when $1-R\leq\mu$.
\end{enumerate}
\end{lemma}

\begin{proof}
For oriented triangles $\langle xyw\rangle$ (indicators with the sign of the
orientation) the identity $\langle zxy\rangle+\langle zyw\rangle+\langle
zwx\rangle=\langle xyw\rangle$ holds almost everywhere for every $z$; it
follows by counting signed crossings of a ray.  Hence, for any points
$z,a,b,q,q^*$,
\[
  \bigl(\langle zaq\rangle+\langle zqb\rangle\bigr)
  -\bigl(\langle zaq^*\rangle+\langle zq^*b\rangle\bigr)
  =\langle aqq^*\rangle+\langle qbq^*\rangle .
\]
The oriented filling of a positively oriented simple closed polygon is the sum
of the triangles $\langle z\,x\,y\rangle$ over its edges $x\to y$, for any
$z$, and equals the indicator of its region.

(a) Summing the identity over the lids gives
$\mathbf 1_U-\mathbf 1_{E_z}=\sum\bigl(\langle aqq^*\rangle+\langle
qbq^*\rangle\bigr)$, whose $L^1$ norm is at most
$\frac12\sum\bigl(\lvert\dt{q-q^*}{q-a}\rvert+\lvert\dt{q-q^*}{b-q}\rvert\bigr)$.
By \eqref{eq:fan-shift} each term is at most $(Rd_e+\lvert\xi_e\rvert)/(1+R)$,
and $\sum d_e=2g$, $\sum\lvert e\rvert=\operatorname{perim}(U)$.

(b) The lids of $C$ with $\dt ab_z<0$ are those visible from $z$; they form one
consecutive arc whose interior tips are not extreme in $C^z$.  The fan $E^z$
consists of the triangles of the lids with $\dt ab_z\geq0$, and the two hull
edges at $z$ contribute nothing.  On a visible lid
$\dt a{q^*}_z=\dt{q^*}b_z=\frac R{1+R}\dt ab_z$, so the two triangles there
have the same sign and total area $\frac R{1+R}\lvert\dt ab_z\rvert$.
Finally $\dt ab_z=\dt ab_{p'}-\dt{z-p'}{b-a}\geq-\lvert z-p'\rvert\lvert
b-a\rvert$.  The last sentence is (a) with $\chi$ in place of the filling of
$E_z$.

(c) On $\Omega$ both fans lie in the corresponding hull sectors and have
areas $\frac R{1+R}D_\Omega$ and $\frac R{1+R}D''_\Omega$, with
$D''_\Omega=2\area{C''\cap\Omega}\leq D_\Omega$.  Alternatively, $E'$ and
$E''$ are the hulls minus their missing triangles, and in a sector of
determinant $D$ the missing triangle has area $\frac{1-R}{2(1+R)}D$.  For
one tip, $\area{C'\setminus C''}=\frac12(S-\dt{a_-}{a_+}_z)<\frac12\mu S$
and $D_\Omega=S$.
\end{proof}

\subsection{The normalized cap estimates and the proof of Theorem~\ref{thm:stab}(i)}
\label{sec:upper}

An orientation-preserving affine map multiplies all areas by its determinant
and commutes with the constructions of \Cref{sec:caps}: cap unions, notches,
reflection, the sorted rearrangement (up to the cyclic starting index),
slacks and mixed areas.  We normalize so that
\[
  h=\area Y=1,\qquad\operatorname{diam}Y\leq4 :
\]
map a triangle $\Delta$ of maximal area in $Y$ to an equilateral triangle.
By maximality $Y$ lies in the image of $\Delta$ under the homothety of ratio
$-2$ about its centroid, an equilateral triangle of area
$4\area\Delta\leq4$ and diameter less than $4$.  In this normalization put
\[
  r=u,\qquad\lambda=1-r,\qquad\sigma=\sqrt{s/k}.
\]
Since $x=r^2-k$ and $s=x+kg$,
\begin{equation}
  k=\frac{r^2}{1+\sigma^2-g},\qquad g+\frac xk=\sigma^2,\qquad
  c=\frac{1+r-g}2 ,
  \label{eq:normalized}
\end{equation}
and $0\leq g\leq\sigma^2$, $x\leq k\sigma^2\leq r^2\sigma^2$.  We use the
constants $B_j$ of \Cref{sec:intro}; $B_iB_j\leq B_{\max(i,j)+1}$, and none
of the constants below depends on a number of vertices.  The two \emph{bands}
are:
\begin{itemize}
  \item the \emph{thin band}: $\lambda\geq B_2^{-1}$, $T=r\sigma+\sigma^2$,
        $b=T/r$, and $0<b\leq B_{150}^{-1}$;
  \item the \emph{corner band}: $0<\lambda<B_2^{-1}$, $T=\sigma$, $b=T/r$,
        $0<\sigma/\lambda\leq B_{150}^{-1}$, and
        \[
          q=\max\bigl\{\sqrt\lambda,(\sigma/\lambda)^{1/3}\bigr\},\qquad
          d_0'=\sigma/q,\qquad t=d_0'/\lambda .
        \]
\end{itemize}
In both bands $k\in[r^2/2,r^2]$, $r\sigma\leq T\leq2\sigma$, $b\geq\sigma$ and
$T^2\leq4r\sigma^2$ (in the thin band $\sigma^2/r\leq b$ forces
$\sigma\leq\sqrt r$).  In the corner band $r\geq\frac12$, $t\leq q^2$,
$t\leq(\sigma/\lambda)^{2/3}\leq B_{150}^{-2/3}$, $q\leq B_2^{-1/2}$, and
$d_0'=\lambda q^2$ when $q>\sqrt\lambda$.

\begin{proposition}[Normalized cap estimates]
\label{prop:cap-estimates}
In the normalization above:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item in the thin band there is an equality polygon $E$ with
        $\area{U\triangle E}\leq B_{100}T$;
  \item in the corner band there is an equality polygon $E$ with
        $\area{U\triangle E}\leq B_{100}d_0'$.
\end{enumerate}
\end{proposition}

The proof occupies \Cref{sec:prepared,sec:thin,sec:corner}.  We first deduce
\Cref{thm:stab}(i).

\begin{proof}[Proof of \Cref{thm:stab}\textup{(i)} from \Cref{prop:cap-estimates}]
Let $F$ have area triple $(f,k,c)$ and parameters $z,a,e$.  If $D=0$ take
$E=F$; if $c=f$, then $F$ is convex and $D=0$.  So let $D>0$ and $c>f$.  The
hull costs $c-f=fa/(2z)$, the kernel costs $f-k$ when $k>0$, and a small
triangle inside $F$ costs less than $f$; if $z<\frac12$ then $a>\frac12$.
Hence
\begin{equation}
  d^*(F)\leq2fa .
  \label{eq:trivial-comparators}
\end{equation}

If $k=0$, then $e=1$, $Q(a,1)=1$ and $\Phi=fa$, so \eqref{eq:trivial-comparators}
suffices.  If $k>0$ and $e\geq B_{170}^{-1}a$, then, as $Q\leq1$,
$\Phi\geq f\min\{a,e\}\geq B_{170}^{-1}fa$, and
\eqref{eq:trivial-comparators} suffices again.

Let $k>0$ and $e<B_{170}^{-1}a$.  Take $K=K(F)$ and $C=C(F)$, so that
$U\subseteq F$ and $k\leq u\leq f\leq c$.  Then
$D-s=(f-u)(f+u+k)\geq f(f-u)$, and $s\geq0$ gives $f-u\leq e^2f$.  In
normalized units, $e_u^2\defeq s/u^2=\sigma^2/(1+\sigma^2-g)$ and
$z_u\defeq u/(2c-u)=r/(1-g)$.  From $s\leq D$ and $u\geq(1-e^2)f$,
$e_u^2\leq e^2/(1-e^2)^2$, hence $\sigma\leq2e$.  The function
$y\mapsto y/(2c-y)$ has derivative $2c/(2c-y)^2\leq2c/(2c-f)^2$ on $[u,f]$,
so $0\leq z-z_u\leq2ce^2f/(2c-f)^2\leq2ze^2$.  With $0\leq g\leq\sigma^2$,
\[
  z(1-6e^2)\leq r\leq z,\qquad a\leq\lambda\leq2a,\qquad z/2\leq r .
\]
The normalizing factor is $h=(2c-u)/(1-g)\leq3f/z$, since
$2c-u\leq f/z+e^2f$.

If $s=0$, then $U$ is an equality polygon: $K\subseteq K(U)$, $C(U)=C$, and
$y\mapsto u^2-y(2c-u)$ is decreasing, so
$0\leq D(U)\leq s=0$ by \eqref{eq:C1}.  Then $d^*(F)\leq f-u\leq e^2f\leq\Phi$,
because $e^2\leq a$ and $e^2\leq e\leq(e+e^2/z)/Q$.  Let $s>0$.

\emph{Thin band, $\lambda\geq B_2^{-1}$.}  Since $\sigma\leq2e$ and
$r\geq z/2$, $b=\sigma+\sigma^2/r\leq8(e+e^2/z)$.  If $b>B_{150}^{-1}$, then
$\Phi\geq B_{151}^{-1}fa$ and \eqref{eq:trivial-comparators} suffices.
Otherwise \Cref{prop:cap-estimates}(a) gives $E$ with
$\area{F\triangle E}\leq(f-u)+B_{100}Th$.  In original units
$Th=u\sigma+s/k\leq2fe+2fe^2/z$, using $k\geq fz/2$.  If
$\Phi=f(e+e^2/z)/Q$, this is at most $B_{101}\Phi$.  If $\Phi=fa$, use
instead $Th\leq B_{150}^{-1}u\leq2B_2B_{150}^{-1}fa$, since
$a\geq\lambda/2$.

\emph{Corner band, $\lambda<B_2^{-1}$.}  Here $\sigma/\lambda\leq2e/a\leq
B_{150}^{-1}$ and $z\geq r\geq\frac12$, so $h\leq6f$, and
\Cref{prop:cap-estimates}(b) gives $E$ with
$\area{F\triangle E}\leq e^2f+6B_{100}fd_0'$.  The function
$\varphi(\sigma,\lambda)=\sigma/\max\{\sqrt\lambda,(\sigma/\lambda)^{1/3}\}
=\min\{\sigma/\sqrt\lambda,\sigma^{2/3}\lambda^{1/3}\}$ is increasing in
$\sigma$, satisfies $\varphi(2\sigma,\lambda)\leq2\varphi(\sigma,\lambda)$, and
changes by at most the factor $2^{1/3}$ when $\lambda$ is replaced by $a\in
[\lambda/2,\lambda]$.  Hence $d_0'=\varphi(\sigma,\lambda)\leq3\varphi(e,a)$.
As $e<a$, $Q(a,e)=\max\{\sqrt a,(e/a)^{1/3}\}$ and $\varphi(e,a)=e/Q$; and
$e/Q\leq e^{2/3}a^{1/3}\leq a$, so $\Phi\geq fe/Q$.  Thus
$\area{F\triangle E}\leq B_{101}\Phi$.

In every case $d^*(F)\leq B_{171}\Phi\leq C_*\Phi$.
\end{proof}

\subsection{Preparing the real pockets}
\label{sec:prepared}

We work in either band.  This subsection replaces lids whose pockets are too
shallow by single exterior points, without paying a first-order price in the
deficit, and fixes the position of the rearrangement relative to $K$.

\begin{lemma}[Basic geometry]
\label{lem:basic}
There are points $o\in C$, $p\in\intr K$, $P\in K$ and a number $\gamma$ with
\begin{gather*}
  B(o,10^{-5})\subseteq C,\qquad p+\gamma(Y-p)\subseteq K,\qquad
  0\leq r-\gamma\leq4r\sigma,\\
  B(P,10^{-6}r)\subseteq K,\qquad\lvert P-p\rvert\leq5r,\qquad
  \operatorname{diam}K\leq10r,\qquad
  \lVert h_K-h_{p+r(Y-p)}\rVert_\infty\leq100r\sigma,
\end{gather*}
the norm being over unit vectors, and for every unit vector $n$
\begin{equation}
  h_{C-p}(n)-h_{K-p}(n)\geq\tfrac12\lambda h_{C-p}(n)-10^4r\sigma .
  \label{eq:clearance}
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:normalized}, $c\geq\frac12(1-\sigma^2)\geq\frac13$.  A triangle of
maximal area in $C$ has area at least $c/4\geq\frac1{12}$ and perimeter at
most $3\operatorname{diam}C\leq12$, since $C\subseteq Z\subseteq Y$; its
inradius is at least $\frac1{72}$, which gives $o$.  By
\Cref{lem:window} and $x\leq r^2\sigma^2$, a translate of $\rho_-Y$ with
$\rho_-=r-\sqrt x\geq r(1-\sigma)$ lies in $K$.  Compose the map
$y\mapsto t_-+\rho_-y$, which sends $Y$ into $K\subseteq C\subseteq Y$, with
the contraction by $1-\sigma$ about a point of $\intr K$.  The composite is a
homothety of ratio $\gamma=(1-\sigma)\rho_-\geq r(1-2\sigma)$ mapping $Y$ into
$\intr K$; its fixed point $p$ lies in $\intr K$, and the image of $Y$ is
$p+\gamma(Y-p)$.  The image of $B(o,10^{-5})$ is $B(P,10^{-5}\gamma)$ with
$P=p+\gamma(o-p)$, and $\gamma\geq r/2$.  By \Cref{lem:window}, $K$ lies in a
translate of $\rho_+Y$, $\rho_+=r+\sqrt x\leq r(1+\sigma)$, which gives
$\operatorname{diam}K\leq10r$; and since $p+\gamma(Y-p)$ also lies in that
translate, the last part of \Cref{lem:window} gives
$h_{K}\leq h_{p+\gamma(Y-p)}+4(\rho_+-\gamma)$, while
$h_K\geq h_{p+\gamma(Y-p)}$.  As $0\leq h_{Y-p}\leq4$ and
$\rho_+-\gamma\leq3r\sigma$, this gives the support estimate.

For \eqref{eq:clearance}, apply \eqref{eq:support-eq} at the centre $p$ and
ratio $\gamma$: there $\xi_e\geq0$, so $\nu\geq\gamma(1-\alpha)$ and
$\alpha\geq\gamma(1-\nu)$, that is, every notch lies in
$\conv\{a,b,\frac{\gamma}{1+\gamma}(a+b)\}$ in coordinates at $p$, and
every reflected notch $w$ in $\conv\{a,b,\frac1{1+\gamma}(a+b)\}$.  Hence
$h_{Z-p}\leq\frac2{1+\gamma}h_{C-p}$.  A point of $Y$ at distance $d$ from $Z$
is the apex of the homothet $y+\frac d4(Y-y)\subseteq Y\setminus Z$, so
$d^2/16\leq g\leq\sigma^2$ and $h_{Y-p}\leq h_{Z-p}+4\sigma$.  Therefore
$h_{K-p}\leq rh_{Y-p}+12r\sigma\leq\frac{2r}{1+\gamma}h_{C-p}+16r\sigma$, and
$\frac{2r}{1+\gamma}\leq\frac{2r}{1+r}+4r\sigma=1-\frac{\lambda}{1+r}+4r\sigma$
with $h_{C-p}\leq4$.
\end{proof}

From now on $p$ is the point of \Cref{lem:basic}.  For a lid
$(v_i,v_{i+1})$ with outer unit normal $n_i$ write
\[
  h_i=h_{C-p}(n_i),\qquad l_i=\lvert v_{i+1}-v_i\rvert,\qquad
  D_i=\dt{v_i}{v_{i+1}}_p=h_il_i,
\]
and $H_i$ for the relative depth of its pocket at $p$
(\Cref{lem:support-equations}).  In this section $D$ with an index is a
determinant, not a deficit.

\begin{lemma}[Slopes]
\label{lem:slopes}
Let $[A,B]$ be a segment of length $l$ with $K$ strictly on its left, and
take coordinates with $A=(0,0)$, $B=(l,0)$, $K\subset\{z_2>0\}$.  Let $h$ be
the height of $p$, $a_A=\lvert A-p\rvert$, let $m_V\leq M_V$ be the extreme
values of $(z_1-V_1)/z_2$ over $z\in K$ for $V\in\{A,B\}$, and $W=M_A-m_B$.
Then
\[
  W\geq10^{-10}\frac r{h+r}\Bigl(1+\frac{a_A}h\Bigr),\qquad
  1+\lvert M_A\rvert+\lvert m_B\rvert\leq10^{10}W\frac{h+r}r,
\]
and the lines through $A$ and $B$ with directions $(M_A,1)$ and $(m_B,1)$
meet at height $l/W$, at total distance at most $10^{11}l(1+h/r)$ from $A$
and $B$.
\end{lemma}

\begin{proof}
Let $(x_0,y_0)=P$ and $\delta=\frac12\cdot10^{-6}r$; the four points
$(x_0\pm\delta,y_0)$, $(x_0,y_0\pm\delta)$ lie in $K$, and $y_0\leq h+5r$.
For every $z\in K$ the two slopes differ by $l/z_2>0$, so
$[m_A,M_A]$ and $[m_B,M_B]$ lie in $[m_B,M_A]$, an interval of length $W$.
The horizontal displacements give $W\geq2\delta/y_0\geq2\cdot10^{-7}r/(h+r)$.
For $V\in\{A,B\}$ the centre slope $S_V=(x_0-V_1)/y_0$ and the slope at
$(x_0,y_0-\delta)$ differ by $\lvert S_V\rvert\delta/(y_0-\delta)\leq W$, so
$\lvert S_V\rvert\leq10^7W(h+r)/r$; the extremes and the slope $p_1/h$ of $p$
from $A$ differ from these by at most $W$.  This gives the second
inequality, and with $1+a_A/h\leq2+\lvert p_1\rvert/h$ the first.  The two
lines meet at height $l/W$, and the two legs have total length at most
$(l/W)(2+\lvert M_A\rvert+\lvert m_B\rvert)$.
\end{proof}

\emph{Low, high and shallow lids.}  Let $L_0\in[B_{10},2B_{10}]$,
$\mu_l=L_0T/\lambda$ and $p_l=p+\mu_l(p-o)$, with $L_0$ chosen so that
$p_l$ lies on no lid line.  A lid is \emph{low} if $p_l$ lies strictly
outside its line, and \emph{high} otherwise.  The height of the lid line above
$p_l$ is $(1+\mu_l)h_i-\mu_lh_{C-o}(n_i)$, and $10^{-5}\leq h_{C-o}\leq4$,
$\mu_l\leq1$.  Hence low lids have $h_i\leq20B_{10}T/\lambda$ and form one
consecutive arc (possibly empty), and high lids have
$h_i\geq10^{-6}B_{10}T/\lambda$; by \eqref{eq:clearance}, the line of a high
lid is at distance at least $\lambda h_i/4$ from $K$.  A high lid with
$H_i<\lambda/8$ is \emph{shallow}.

\begin{lemma}[Shallow budget]
\label{lem:shallow}
\[
  \sum_{\textup{shallow}}D_i\leq\frac{4r\sigma^2}{\lambda},\qquad
  \sum_{\textup{shallow}}l_i\leq\frac{10^8r\sigma^2}{B_{10}T}
  \leq\frac{10^8\min(r,\sigma)}{B_{10}},\qquad
  \sum_{\textup{low}}D_i\leq\frac{400B_{10}T}{\lambda} .
\]
In particular not every high lid is shallow.
\end{lemma}

\begin{proof}
Adding the two equations \eqref{eq:support-eq} at the centre $p$ and ratio
$r$, and using $L+J=1+H$,
$D_i\bigl(\lambda-(1+r)H_i\bigr)=r(d_a+d_b)+\xi_a+\xi_b$.  On a shallow lid
the left side is at least $\frac34\lambda D_i$.  By \Cref{lem:basic} and
\Cref{lem:slopes},
$\lvert\xi_a+\xi_b\rvert\leq100r\sigma\cdot10^{11}l_i(1+h_i/r)$, and this is
at most $10^{13}(\sigma/\lambda+r\sigma/(\lambda h_i))\lambda D_i<\frac18\lambda
D_i$ by the band conditions and $h_i\geq10^{-6}B_{10}T/\lambda\geq
10^{-6}B_{10}r\sigma/\lambda$.  So $r(d_a+d_b)\geq\frac58\lambda D_i$, and
summing over the shallow lids with \Cref{lem:rearrangement}(b) gives the
first bound, as $g\leq\sigma^2$.  The second follows from $l_i=D_i/h_i$ and
$r\sigma^2/T\leq\min(r,\sigma)$.  The third is the low height bound times
$\operatorname{perim}C\leq16$.  The total $\sum D_i=2c\geq\frac23$ exceeds the
sum of the first and third bounds.
\end{proof}

In the corner band \emph{mark} every shallow lid; in the thin band mark a
shallow lid only if both its endpoints have distance at least $B_{10}b$ from
$p$.  A \emph{run} is a maximal sequence of consecutive marked lids.

\begin{lemma}[Runs]
\label{lem:runs}
Let a run have first tip $A$, last tip $B$, total length $l$, determinant
sum $S$, chord length $l'=\lvert B-A\rvert$, and $a_A=\lvert A-p\rvert$.  Then
$\dt AB_p\geq0.99S$, the chord has height $h\geq10^{-7}B_{10}T/\lambda$ above
$p$, and $K$ lies at distance at least $\lambda h/4$ from the chord's line.
The two lines through $A$ and $B$ that support $K$ from outside the run meet
at a point $v$ beyond the chord, with
\[
  \lvert v-A\rvert+\lvert v-B\rvert\leq10^{23}\Bigl(l+\frac Sr\Bigr),\qquad
  \operatorname{dist}(v,[A,B])\leq\frac{10^{25}}{\lambda}\,l'h
  \Bigl(\frac1{a_A}+\frac1r\Bigr),
\]
and in the corner band $\lvert v-A\rvert+\lvert v-B\rvert\leq10^{14}l$.
\end{lemma}

\begin{proof}
\emph{Corner band.}  The region between the run and its chord has area at
most $l^2$, so $S-\dt AB_p\leq2l^2$, and the support of $C-p$ in the chord
normal exceeds $h$ by at most $l$.  Since $S\geq l\min_{\text{run}}h_i$ and,
by \Cref{lem:shallow}, $l\leq10^8\sigma/B_{10}$ while
$\lambda h_i\geq10^{-6}B_{10}\sigma$, we get $\dt AB_p\geq0.99S$ and
$l\leq\lambda h/100$.

\emph{Thin band.}  Use coordinates $(x,y)$ about $p$ with the $x$-axis
through $A$.  All run tips $v_j$ have $x_j\in[a_A-l,a_A+l]$, and
$l/a_A\leq10^8\sigma/(B_{10}\cdot B_{10}b)\leq10^8/B_{10}^2$.  Since
$y_{j+1}/x_{j+1}-y_j/x_j=D_j/(x_jx_{j+1})>0$ and $y=0$ at $A$,
$0\leq y_j\leq(a_A+l)S/(a_A-l)^2\leq2S/a_A$.  Hence
$S-\dt AB_p\leq4lS/a_A$, and determinants of the chord vector with the
displacements of the run tips give a support excess at most $4lS/(a_Al')$
over the chord.

In both bands this gives $\dt AB_p\geq0.99S$, the height bound (as $S/l'$ is
at least the least height in the run), and a support excess at most
$\lambda h/100$; subtracting it from \eqref{eq:clearance} in the chord normal
gives the clearance $d_{\min}\geq\lambda h/4$.

In coordinates along the chord, the slopes $m_A,M_B$ of the two outer
supporting lines satisfy $W'=M_B-m_A\geq W-2l'/d_{\min}$, because each slope
function changes by $l'/z_2\leq l'/d_{\min}$ between $A$ and $B$.  By
\Cref{lem:slopes},
$2l'/(d_{\min}W)\leq10^{12}l'(h+r)/(\lambda r(h+a_A))$, which is less than
$\frac12$: in the corner band use $r\geq\frac12$, $h\leq4$ and
$l/(\lambda h)\leq10^{15}/B_{10}^2$; in the thin band use
$(h+r)/(r(h+a_A))\leq1/r+1/a_A$, $l/r\leq10^8/B_{10}$ and
$\lambda\geq B_2^{-1}$.  So the two lines meet at depth
$\eta=l'/W'\leq2\cdot10^{10}l'h(h+r)/(r(h+a_A))$ below the chord.  Since
both slope intervals lie in $[m_B,M_A]$, \Cref{lem:slopes} bounds
$\lvert v-A\rvert+\lvert v-B\rvert$ by $\eta(2+\lvert m_A\rvert+\lvert
M_B\rvert)\leq10^{11}l'(1+h/r)$, which is at most $10^{23}(l+S/r)$ because
$l'h\leq S$, and at most $10^{14}l$ in the corner band.  If the foot of $v$
lies on the chord, its distance is $\eta$.  If it projects beyond $A$, then
$m_A>0$ and the distance is at most $\eta(1+m_A)$; $m_A$ is at most the slope
of the disk centre from $A$, whose height is at least
$d_{\min}+10^{-6}r\geq10^{-6}\lambda(h+r)$, so
$m_A\leq10^7(a_A+r)/(\lambda(h+r))$; beyond $B$ argue symmetrically.  In all
cases the distance is at most $(10^{25}/\lambda)l'h(1/a_A+1/r)$.
\end{proof}

\begin{lemma}[Sums over runs]
\label{lem:run-sums}
Summing over all runs,
\[
  \sum\bigl(\lvert v-A\rvert+\lvert v-B\rvert+l\bigr)\leq B_5\sigma,\qquad
  \max\operatorname{dist}(v,C)\leq B_5T,\qquad
  \sum\area{\conv\{v,A,B\}}\leq B_5r\sigma^2 .
\]
In the thin band every end tip $A$ of a run satisfies
$A-p=\mu(v-p)+w$ with $\lvert\mu-1\rvert\leq\lambda/1000$ and
$\lvert w\rvert\leq B_6T$.
\end{lemma}

\begin{proof}
By \Cref{lem:runs,lem:shallow} the first sum is at most
$10^{24}(\sum l+\sum S/r)\leq10^{24}(10^8\sigma/B_{10}+4\sigma^2/\lambda)$.  In
the corner band the distance to $C$ is at most $\lvert v-A\rvert\leq10^{14}l$
and the triangle areas are at most $10^{28}l^2$.  In the thin band, with
$l'h\leq S$, $a_A\geq B_{10}b$ and $\sum S\leq4r\sigma^2/\lambda$, the
distance is at most $4\cdot10^{25}\lambda^{-2}(r\sigma^2/(B_{10}b)+\sigma^2)
\leq B_3T$, and each triangle has area at most
$\frac12l'\operatorname{dist}(v,[A,B])\leq(10^{25}/(2\lambda))lS(1/a_A+1/r)\leq
S$.  For the representation, in the coordinates of the proof of
\Cref{lem:runs}, $\lvert y_v\rvert\leq2S/a_A+\operatorname{dist}(v,[A,B])\leq
B_4T$ and $\lvert x_v-a_A\rvert/a_A\leq B_5\sigma/(B_{10}b)<\lambda/4000$; take
$\mu=a_A/x_v$ and $w=-\mu y_v$ times the unit normal.
\end{proof}

\emph{The compressed datum.}  Let $\mathcal W$ consist of the tips of $C$
that lie on no marked lid, together with the points $v$ of all runs.  Put
\[
  U^+=\bigcup_{w\in\mathcal W}\conv(K\cup\{w\}),\qquad C_2=\conv U^+,
\]
and let $U_2,Z_2,Y_2$ and $u_2,c_2,h_2,g_2,x_2,s_2$ be the cap data of $K$
over $C_2$, with $Y_2$ placed to contain $Z_2$.

\begin{lemma}[Compression]
\label{lem:compression}
The extreme points of $C_2$ lie in $\mathcal W$, no point of $\mathcal W$
lies in $\intr C$, and
\[
  U\cup U_2\subseteq U^+,\qquad C\subseteq C_2,\qquad
  \area{U^+}-r\leq B_6r\sigma^2,\qquad\dH(C_2,C)\leq B_6T .
\]
Moreover
\begin{gather*}
  \lvert u_2-r\rvert+\area{U_2\triangle U}\leq B_7r\sigma^2,\qquad
  0\leq c_2-c\leq B_7\sigma^2,\qquad s_2\leq B_7k\sigma^2,\\
  g_2+\lvert h_2-1\rvert\leq B_8\sigma^2 .
\end{gather*}
The closed path $C^{\mathrm w}$ through the points of $\mathcal W$ in angular
order about $p$, with the notch of each unmarked lid inserted, bounds the
region $U^+$; the path through $\mathcal W$ alone bounds a simple region, also
denoted $C^{\mathrm w}$, with $C\subseteq C^{\mathrm w}\subseteq C_2$.  Each
pocket of $U^+$ contains the pocket of $U$ with the same notch.
\end{lemma}

\begin{proof}
Let a run have end tips $A,B$ and point $v$.  The outer supporting line at
$A$ is the line of the leg $q'A$ of the unmarked lid preceding the run, so
$v=A+s(A-q')$ with $s>0$; writing $q'=\alpha'a'+\nu'A$ about $p$ with
$\alpha'>0$ (\Cref{lem:pockets}; in case~\textup{(c)} because $q'\neq A$, as
$A\notin K$), $\dt Av_p=s\alpha'\dt{a'}A_p>0$, and
likewise $\dt vB_p>0$, so $v$ lies in the sector of the run.  The old run
lies on the outer side of the chord $AB$ and, by extremality of $A$ and $B$,
on the $K$-side of both outer supporting lines; so it lies in
$\conv\{v,A,B\}$, and $A\in[v,\kappa_A]$ for a contact point
$\kappa_A\in K$, likewise $B$.  Slicing at the chord line gives
$\conv(K\cup\{v\})=\conv\{v,A,B\}\cup\conv(K\cup\{A,B\})$.  The proof of
\Cref{lem:pockets}(b) applies verbatim to the chord $[A,B]$, which has $K$
strictly on one side, and gives
$\conv(K\cup\{A,B\})=\conv(K\cup\{A\})\cup\conv(K\cup\{B\})\cup
\conv\{A,q_{AB},B\}$ with $q_{AB}\in\conv\{p,A,B\}$.  The last triangle lies in
the part of $C$ in the run's sector, which by \Cref{lem:pockets} is the part
of $U$ there together with the marked pockets.  Hence every old tip lies in
$U^+$, so $U\subseteq U^+$ and $C\subseteq C_2$, and
\[
  \area{U^+}-r\leq\sum_{\text{runs}}\area{\conv\{v,A,B\}}
  +\sum_{\text{marked}}\area{P_i}\leq B_5r\sigma^2+\frac\lambda{16}\cdot
  \frac{4r\sigma^2}\lambda
\]
by \Cref{lem:run-sums,lem:shallow}, since $2\area{P_i}=H_iD_i$.  Every point
of $U^+$ lies within $B_5T$ of $C$, so $\dH(C_2,C)\leq B_6T$.

An extreme point of $C_2=\conv(K\cup\mathcal W)$ outside $\mathcal W$ would lie
in $K\subseteq C$ and be an old tip of a run; but end tips of runs lie in the
relative interior of a segment $[v,\kappa]$, interior tips of runs in
$\conv\{v,A,B\}$ minus its vertices, and run tips are not in $K$.  So the
extreme points of $C_2$ lie in $\mathcal W$, and $U_2\subseteq U^+$.

For an unmarked lid $ab$ with notch $q=\alpha a+\nu b$ about $p$, its new
endpoints are $a'=a+s(a-q)$ and $b'=b+s'(b-q)$ with $s,s'\geq0$, and
\[
  \dt{a'}{b'}_p=\dt ab_p\bigl(1+s(1-\alpha)+s'(1-\nu)+ss'(1-\alpha-\nu)\bigr)>0 .
\]
So consecutive points of $\mathcal W$ have positive determinants about $p$,
the walk is radial and simple, and the new pocket $\conv\{a',q,b'\}$ contains
the old one.  No point of $\mathcal W$ lies in $\intr C$: an unmarked old tip
lies on $\partial C$, and a point $v$ lies beyond the chord of its run, with
the run inside $\conv\{v,A,B\}$, so $v\in C$ only if $v$ is itself an old tip
of the run, and then $v\in\partial C$.  The line of $[a',q]$ passes through
$a$ and supports $K$, with $q$ between $a'$ and its contact point
(\Cref{lem:pockets}(b); in case~\textup{(c)} $q\in K$), so $\conv\{p,a',q\}\subseteq\conv(K\cup\{a'\})$, and
likewise at $b'$.  The cone of any other point of $\mathcal W$ meets the rays
from $p$ through $a'$ and $b'$ only in $[p,a']$ and $[p,b']$: for an unmarked
tip it lies in $C$, for a point $v$ it lies in $C\cup\conv\{v,A,B\}$ with
$\conv\{v,A,B\}$ in the sector of its run, and $C$ meets these rays inside
$[p,a']$ and $[p,b']$ because no point of $\mathcal W$ lies in $\intr C$.  So
the proof of \Cref{lem:pockets}(a)--(c) gives
$U^+\cap\Sigma(a',b')=\conv\{p,a',q\}\cup\conv\{p,q,b'\}$, and $U^+$ is
bounded by the path through $\mathcal W$ with the notches inserted.  Solving
$a-p=x(a'-p)+y(b'-p)$ gives $x,y\geq0$ and
$1-x-y=s(1+s')(1-\alpha-\nu)\dt ab_p/\dt{a'}{b'}_p\geq0$, and likewise for
$b$, so $\conv\{p,a,b\}\subseteq\conv\{p,a',b'\}$.  As
$C\cap\Sigma_{\text{run}}\subseteq\conv(K\cup\{v\})$, we get
$C\subseteq C^{\mathrm w}\subseteq C_2$.

For the scalars, if $u_2<r$ then $s_2\geq0$ and $c_2\geq c$ give
$(r-u_2)(r+u_2+k)\leq s=k\sigma^2\leq r^2\sigma^2$, so $r-u_2\leq r\sigma^2$;
and $u_2-r\leq\area{U^+}-r$.  Also
$\area{U_2\triangle U}\leq(\area{U^+}-u_2)+(\area{U^+}-r)$.  The identity
\[
  s_2=s+(u_2-r)(u_2+r+k)-2k(c_2-c),
\]
with $k\geq r^2/2$, $u_2\leq2r$ and $s_2\geq0$, bounds $s_2$ and $c_2-c$.
Finally $g_2\leq s_2/k$ by \Cref{lem:rearrangement}(c), and
$h_2-1=2(c_2-c)-(u_2-r)+g_2-g$.
\end{proof}

\begin{lemma}[Placement]
\label{lem:placement}
With $Y_2$ placed to contain $Z_2$,
\[
  \lVert h_K-h_{p+r(Y_2-p)}\rVert_\infty\leq B_{16}T .
\]
\end{lemma}

\begin{proof}
Each edge of $\partial U_2$ lies on a supporting line of $K$, at distance at
least $10^{-6}r$ from $P$, so $10^{-6}r\operatorname{perim}(U_2)\leq2u_2$ and
$\operatorname{perim}(Y_2)=\operatorname{perim}(U_2)\leq4\cdot10^6$.  All the
placed bodies lie within $10^7$ of $o$.  Write $M(S)=\int_Sy\,dy$ with origin
$o$.  A triangle and its reflection in the midpoint of the side $AB$ have
moments adding to $\lvert\text{triangle}\rvert(A+B)$, so for any cap datum
\begin{equation}
  M(Z)=M(U)+\sum_i\area{P_i}(v_i+v_{i+1}) .
  \label{eq:moment}
\end{equation}

\emph{Old to fine.}  Compare the pocket sum in \eqref{eq:moment} for $U$ with
the same sum over the pockets of $U^+$ (the fine pockets).  The marked pockets
have total area at most $r\sigma^2/4$.  Each unmarked pocket lies in the fine
pocket with the same notch, and the total increase is at most
$(\area{C_2}-c)+(\area{U^+}-u)+r\sigma^2/4\leq(B_7+1)\sigma^2$.  The endpoint
changes sum to at most $B_5\sigma$ (\Cref{lem:run-sums}) and the pocket areas
are at most $2$.  So the two sums differ by at most $B_9\sigma$.

\emph{Fine to coarse.}  Order the fine and the coarse tips by angle about
$P$; for a fine pocket the determinant about $P$ is the sum of the two leg
determinants and the pocket's double area, so it is positive, and the order
agrees with the order about $p$.  Fix a coarse lid $AB$ of $C_2$ with pocket
$\conv\{A,q,B\}$ of area $Q>0$, and let $y$ be an endpoint of a positive-area
fine pocket in its arc.  Then $y$ is a vertex of $\partial U^+$, not in
$\intr U_2$, so it lies in the closed coarse pocket.  By
\Cref{lem:compression}, $y\notin\intr C$, so it lies within $B_6T$ of a
supporting line of $C_2$.  Let $d_y=\operatorname{dist}(y,U_2)$ and
$D_y=\lvert y-P\rvert\in[10^{-6}r,10]$.  The triangle from $y$ to the
diameter of $B(P,10^{-6}r)$ perpendicular to $y-P$, contracted towards $y$ by
the factor $d_y/(4D_y)$, lies in $\conv(K\cup\{y\})\subseteq U^+$, misses
$U_2$, and has area at least $10^{-9}rd_y^2$; as $\area{U^+\setminus
U_2}\leq B_8r\sigma^2$, $d_y\leq B_9\sigma$.  Write
$y=(1-\alpha)\bigl((1-\eta)A+\eta B\bigr)+\alpha P$ in the triangle $PAB$.
Then $C_2$ contains a disk of radius $10^{-6}r\alpha$ about $y$, so
$\alpha\leq10^6B_6b$.  A shortest segment from $y$ to $U_2$ leaves the coarse
pocket through a leg, say $[A,q]$, and a determinant with that leg gives
$2(1-\alpha)\eta Q\leq(d_y+5\alpha)\lvert q-A\rvert$; similarly for the other
leg with $1-\eta$.  So the fine endpoints lie in the two end intervals
$\eta\leq\tau$ and $\eta\geq1-\tau$, $\tau=B_{11}b(\lvert q-A\rvert+\lvert
q-B\rvert)/Q$.

If $\tau\geq\frac12$, the weighted endpoint error of the fine pockets in this
coarse pocket, $\sum\area{P'}\lvert y+y'-A-B\rvert$, is at most
$20Q\leq40\tau Q$.  Otherwise, a fine pocket with endpoints in opposite end
intervals has $\lvert y+y'-A-B\rvert\leq20(\tau+B_{10}b)$.  The coarse
pocket lies in the layer of $\conv\{P,A,B\}$ where the barycentric coordinate
at $P$ is at most $\alpha_*=Q/\area{\conv\{P,A,B\}}$; the part of this layer
in the end sector of relative width $\tau$ has area
$\tau\area{\conv\{P,A,B\}}(1-(1-\alpha_*)^2)\leq2\tau Q$, and a fine pocket
with both endpoints in one end interval lies there, because its notch lies
between the rays of its endpoints.  So the error in this coarse pocket is at
most $B_{12}b(\lvert q-A\rvert+\lvert q-B\rvert)$.  Summing with the perimeter
bound, and using that the total area of the coarse pockets exceeds that of
the fine pockets by $(c_2-\area{C^{\mathrm w}})+(\area{U^+}-u_2)\leq
B_8\sigma^2$, the pocket sums of the fine and the coarse data differ by at
most $B_{13}b$.

By \eqref{eq:moment}, the two comparisons and $\area{U_2\triangle U}\leq
B_7r\sigma^2$, $\lvert M(Z_2)-M(Z)\rvert\leq2B_{13}b$.  Since $\area{Y\setminus
Z}=g$, $\area{Y_2\setminus Z_2}=g_2$ and $\lvert h_2-1\rvert\leq B_8\sigma^2$,
the centroids satisfy $\lvert\bar Y_2-\bar Y\rvert\leq B_{14}b$.

Finally, by \Cref{lem:window} for $K$ and $Y_2$, with
$\lvert u_2/h_2-r\rvert\leq B_9r\sigma^2$ and $\sqrt{x_2}\leq\sqrt{s_2}\leq
B_7r\sigma$, there is a translation $\theta$ with
$\lVert h_K-h_{\theta+rY_2}\rVert_\infty\leq B_{11}r\sigma$, and the
centroid of $K$ is within $B_{12}r\sigma$ of $\theta+r\bar Y_2$.  Indeed,
$Y_2$ has area at least $\frac12$ and perimeter at most $4\cdot10^6$, so it
contains a disk $y_0+\rho_YB$ with $\rho_Y\geq10^{-7}$, a convex body
containing a disk of radius at least its area divided by its perimeter, and
$\operatorname{diam}Y_2\leq2\cdot10^6$.  With $\varepsilon=B_{11}r\sigma$ and
$s=\varepsilon/\rho_Y$, which is at most $r/10$ as $\sigma\leq B_{150}^{-1}$
in both bands, the support bound gives $I\subseteq K\subseteq O$ for the
homothets $I=\theta+sy_0+(r-s)Y_2$ and $O=\theta-sy_0+(r+s)Y_2$, because
$(r-s)Y_2+sy_0+\varepsilon B\subseteq rY_2$ and
$rY_2+\varepsilon B\subseteq(r+s)Y_2-sy_0$.  Writing the centroid of $K$ as the
weighted average of those of $I$ and $K\setminus I$, both of which lie in $K$,
\[
  \lvert c(K)-c(I)\rvert\leq\operatorname{diam}K\,
  \frac{\area O-\area I}{\area I}\leq(r+s)\operatorname{diam}Y_2\,
  \frac{4rs}{(r-s)^2}\leq6s\operatorname{diam}Y_2 ,
\]
while $\lvert c(I)-(\theta+r\bar Y_2)\rvert=s\lvert y_0-\bar Y_2\rvert\leq
s\operatorname{diam}Y_2$; and $7s\operatorname{diam}Y_2\leq B_{12}r\sigma$.  The
same argument for $Y$ (\Cref{lem:basic}) puts the centroid of
$K$ within $B_{12}r\sigma$ of $p+r(\bar Y-p)$.  Hence
$\lvert\theta-(1-r)p\rvert\leq r\lvert\bar Y-\bar Y_2\rvert+B_{13}r\sigma\leq
B_{15}T$, because $rb=T$ and $r\sigma\leq T$, so
$\lVert h_K-h_{p+r(Y_2-p)}\rVert_\infty\leq B_{11}r\sigma+B_{15}T\leq B_{16}T$.
\end{proof}

Let $M_0\in[B_{25},2B_{25}]$, $\mu_0=M_0T/\lambda$ and
$p_0=p+\mu_0(p-o)$, chosen on no line of a hull edge, and let
$\widehat C_0=\conv(C_2\cup\{p_0\})$.

\begin{lemma}[Surviving depth]
\label{lem:surviving-depth}
Let $AB$ be an edge of $\widehat C_0$ not incident to $p_0$; in the thin band
assume moreover that $A$ or $B$ has distance greater than $B_{18}b$ from $p$.
Then $AB$ is an edge of $C_2$, and its pocket $\conv\{A,q,B\}$ in $U_2$
satisfies
\[
  \frac{2\area{\conv\{A,q,B\}}}{\dt AB_p}\geq\frac\lambda{32},\qquad
  \frac{2\area{\conv\{A,q,B\}}}{\dt AB_{p_0}}\geq\frac\lambda{64} .
\]
Every edge of $C_2$ at height at least $B_{27}T/\lambda$ above $p$ is an edge
of $\widehat C_0$ not incident to $p_0$.
\end{lemma}

\begin{proof}
Let $n$ be the outer normal of $AB$ and $h'=h_{C_2-p}(n)$.  The height of
its line above $p_0$ is $(1+\mu_0)h'-\mu_0h_{C_2-o}(n)$; it is positive,
which gives $h'\geq10^{-6}M_0T/\lambda$, and it is at most $2h'$, which
gives $\dt AB_{p_0}\leq2\dt AB_p$.  The same formula gives the last
assertion.

Let $a$ and $b'$ be the last and the first old tips of the runs giving $A$
and $B$ (or $a=A$, $b'=B$ if these are old unmarked tips).  We claim that the
old arc from $a$ to $b'$ contains a high lid that is not shallow.  In the
corner band every unmarked high lid is of this kind, and the first old lid of
the arc is unmarked, by maximality of runs, so it is low or high and not
shallow.  In the thin band start
at the endpoint at distance greater than $B_{18}b$; the first old lid of the
arc is unmarked, by maximality of runs.  Its first endpoint has distance at
least $B_{18}b-B_5\sigma$ from $p$ (\Cref{lem:run-sums}).  If it were high
and shallow, its length would be at most $10^8\sigma/B_{10}$
(\Cref{lem:shallow}), both its endpoints would have distance at least
$B_{10}b$ from $p$, and it would be marked.  So it is low or high and not
shallow.  In both bands, if it is low, consider the arc of low lids.  A tip interior to it has both incident
lid lines violated by $p_0$ and is not on a marked lid, so it is not extreme
in $\widehat C_0$.  For a low normal $n_l$ one has
$\inner{n_l}{p-o}\geq10^{-6}$ and
$\inner{n_l}{p_0}-h_C(n_l)\geq10^{-6}(\mu_0-\mu_l)>B_6T$, so $p_0\notin C_2$.
The ray from $p$ through $p_0$ crosses the low arc, and each point $v$ lies
angularly between the ends of its run; an edge spanning the whole low arc
would have $p_0$ in its sector beyond its line, and could not be an edge of
$\widehat C_0$.  This proves the claim.

In the normal $n$ the old tips $a,b'$ have projection at least
$(1-\lambda/64)h'$: in the corner band by \Cref{lem:run-sums}, since
$\lambda h'\gg B_5\sigma$; in the thin band by the representation in
\Cref{lem:run-sums}, which loses at most $\lambda/1000+B_6T/h'$.  The core
has projection at most $(1-\lambda/4)h'$, by \eqref{eq:clearance} and
$h'\geq10^{-6}B_{25}T/\lambda$.  Let $\xi=\lambda/64$ and contract the cones
$\conv(K\cup\{A\})$ and $\conv(K\cup\{B\})$ about $p$ by $1-\xi$.  The
contracted endpoints lie on or outside the end rays of the sector
$\Sigma(a,b')$, and a segment from one of them to the contracted core enters
that sector at a point of an end ray with projection at most $(1-\xi)h'$,
hence on $[p,a]$ or $[p,b']$; so the parts of the contracted cones in
$\Sigma(a,b')$ lie in $U$.  Let $H'$ be the relative depth of the new pocket at
$p$, and $q_i$ the notch of the nonshallow high lid of the arc.  On the ray
from $p$ through $q_i$, the contracted legs have projection at least
$(1-\xi)(1-H')h'$ and lie in $U$, hence radially inside $q_i$, while
$q_i$ has projection at most $(1-H_i)h'$ by its nonnegative coefficients.
Therefore $(1-\xi)(1-H')\leq1-H_i\leq1-\lambda/8$, so $H'\geq7\lambda/64$,
and the bound at $p_0$ follows from $\dt AB_{p_0}\leq2\dt AB_p$.  That $AB$
is an edge of $C_2$: its line supports $\widehat C_0\supseteq C_2$ and meets
$C_2$ in $[A,B]$, since $p_0$ lies strictly inside.
\end{proof}

\subsection{The thin band}
\label{sec:thin}

In this subsection $\lambda\geq B_2^{-1}$.  Besides $p_0$ take
$p_1=p+\mu_1(p-o)$, $\mu_1=M_1T/\lambda$, $M_1\in[B_{44},2B_{44}]$, and put
$R_j=(r+\mu_j)/(1+\mu_j)$.  For every point $y$,
\begin{equation}
  p_j+R_j(y-p_j)=p+r(y-p)+(R_j-r)(y-o),\qquad R_j-r=\frac{M_jT}{1+\mu_j}.
  \label{eq:outer-homothety}
\end{equation}
Hence $R_j\leq2r$, $1-R_j\in[\lambda/2,\lambda]$ and $R_1-R_0\geq B_{44}T/4$.
By \Cref{lem:placement} and $h_{Y_2-o}\geq10^{-5}$, the homothet
$p_0+R_0(Y_2-p_0)$ contains $K$, with support discrepancy at most
$B_{26}T$.  Let $\widehat C_1=\conv(C_2\cup\{p_1\})$; since $\mu_0,\mu_1$ are
tiny, the heights above $p_0$ of the edges at the tips $A$ below are between
$\frac12$ and $2$ times those above $p$, and every sector determinant about
$p_1$ is at most twice the one about $p_0$.

Call a tip $A\neq p_1$ of $\widehat C_1$ \emph{illegal} if it fails the wall
\eqref{eq:wall} at centre $p_1$ and ratio $R_1$.  By
\Cref{lem:certificates}(a), $p_1$ is not on an edge at $A$; so the two edges
of $\widehat C_1$ at $A$ avoid $p_1$, their lines support $C_2$ and have
$p_0=(1-\theta')p+\theta'p_1$, $p\in\intr C_2$, strictly inside.  Thus the
neighbours $X,B$ of $A$ in $\widehat C_1$ are its neighbours in $C_2$ and in
$\widehat C_0$, different from $p_0$.  In coordinates at $p_0$ put
\begin{gather*}
  D_1=\dt XA,\quad D_2=\dt AB,\quad S=D_1+D_2,\quad l=\lvert B-X\rvert,\\
  H=S/l,\quad\tau=\dt XB/S,\quad d_0=1-\tau,\quad\eta=\tau-R_0 .
\end{gather*}
The outer unit normal $n$ of the chord $XB$ has $\inner nA=H$,
$\inner nX=\tau H$, and $\inner n{A-o}\geq10^{-5}$ because $A$ is a support
point of $C_2\supseteq B(o,10^{-5})$.  Since the wall fails at
$(p_1,R_1)$, \Cref{lem:certificates} and \eqref{eq:outer-homothety} give
$\inner n{p_0+R_0(A-p_0)}+(R_1-R_0)\inner n{A-o}<\inner nX$, so
\begin{equation}
  \eta H\geq B_{42}T,\qquad0<d_0<1-R_0 .
  \label{eq:illegal-margin}
\end{equation}
Let $G$ be the sum of the slacks of the four edges of $\partial Z_2$ at the two
pockets at $A$, and $L_{\mathrm{leg}}$ the sum of their four leg lengths; each
slack is counted for at most two tips, so $\sum_AG\leq4g_2$.

\begin{lemma}[Smaller-sector bound]
\label{lem:smaller-sector}
Let $A$ be illegal with $\lvert A-p\rvert>B_{18}b$ and
$S>B_{30}(G+TL_{\mathrm{leg}})$.  Write the reflected vectors from $A$ to the
two reflected notches, in coordinates at $p_0$, as $P'=L(X-A)+H_1A$ and
$Q'=J(B-A)+H_2A$, with $H_1,H_2$ the relative depths at $p_0$.  Then
\[
  d_0,\,L,\,J\geq B_4^{-1},\qquad
  \eta\leq\frac{d_P}{SLJ}+R_0\Bigl(\frac{D_2d_P}{SD_1L}+\frac{D_1d_Q}{SD_2J}\Bigr)
  \leq B_8\Bigl(\frac GS+\frac{rG}{\min(D_1,D_2)}\Bigr),
\]
where $d_P,d_Q$ are the slacks of the edges of $\partial Z_2$ with vectors
$-P'$ and $Q'$.
\end{lemma}

\begin{proof}
By \Cref{lem:surviving-depth}, $H_1,H_2\geq\lambda/64$.  With
$\omega=1-R_0$, \eqref{eq:support-eq} at the centre $p_0$ and ratio $R_0$,
where $\xi\leq0$ by the outer containment, gives
\begin{equation}
  D_1(\omega L-H_1)\leq R_0d_P,\qquad D_2(\omega J-H_2)\leq R_0d_Q .
  \label{eq:outer-tests}
\end{equation}
Since $Y_2\supseteq Z_2$, testing the slack inequalities $\dt{y-A}{-P'}\leq
d_P$ and $\dt{y-A}{Q'}\leq d_Q$ at $y=B$, $y=X$ and $y=A+Q'$ gives, by the
expansions $\dt{X-A}{B-A}=-d_0S$, $\dt{X-A}A=D_1$ and $\dt A{B-A}=D_2$,
\begin{equation}
  d_P\geq D_2H_1-d_0SL,\qquad d_Q\geq D_1H_2-d_0SJ,\qquad
  d_P\geq\dt{P'}{Q'}=D_2JH_1+D_1LH_2-d_0SLJ .
  \label{eq:three-tests}
\end{equation}
On the larger sector, the two equations \eqref{eq:support-eq} and
$L+J=1+H$ put its coefficient within $3(G+B_{26}TL_{\mathrm{leg}})/(\omega
D_i)<\frac1{10}$ of $1/(1+R_0)$.  If $D_1\leq D_2$, the first test gives
$d_0L\geq\lambda/128-G/S\geq\lambda/256$, and $d_0<\omega\leq\lambda$ gives
$L\geq\frac1{256}$.  The same test at the centre $p$, where the ear
determinant $d_0S$ is unchanged, the coefficient is at most $1$, the depth is
at least $\lambda/32$ and the opposite determinant at least $D_2/2$, gives
$G\geq\lambda S/128-d_0S$, so $d_0\geq\lambda/256$.  The case $D_2<D_1$ is
symmetric.  Inserting \eqref{eq:outer-tests} into the last test of
\eqref{eq:three-tests} and using $\omega-d_0=\eta$ gives the middle
expression; the last bound uses $R_0\leq2r$.
\end{proof}

\begin{lemma}[Block deletion]
\label{lem:block}
Under the hypotheses of \Cref{lem:smaller-sector}, one can delete either
$A$ alone or a consecutive block of tips of $\widehat C_0$ ending at $X$ and
not containing $A$, so that afterwards $A$ has a certificate at centre $p_0$
and ratio $R_0$; the sum of the determinants at $p_0$ of the sectors touched
is at most $B_7\min(D_1,D_2)/H$.
\end{lemma}

\begin{proof}
A reflection in a line through $p_0$, together with an exchange of the names
$X$ and $B$, preserves the hypotheses, the wall, the certificates, the centre
$p_0$ and the ratio $R_0$, and exchanges $D_1$ and $D_2$.  Here and in the
statement we use the names and the orientation for which $D_1\leq D_2$, so
that the block lies on the side of the smaller sector at $A$.  If
$\min(D_1,D_2)\geq S/B_5$, delete $A$; its price $S$ is at most
$10B_5\min(D_1,D_2)/H$, as $H\leq10$, and $A$, being no longer a tip, needs no
certificate.  Otherwise $\theta=D_1/S<B_5^{-1}$, and write, about $p_0$,
\[
  X=mA-\epsilon B,\qquad m=\frac\tau{1-\theta}>R_0,\qquad
  \epsilon=\frac{D_1}{D_2},\qquad1-m=\frac{d_0-\theta}{1-\theta}\geq
  (2B_4)^{-1}.
\]
For a point $v$ let $s_v=\dt vB$ and $t_v=\dt vA$.  The supporting line of
the edge $XA$ reads
\begin{equation}
  (1-m)t_v+\epsilon s_v\leq D_1 .
  \label{eq:XA-line}
\end{equation}
Moving backwards from $X$ along the tips of $\widehat C_0$, delete the
maximal block on which $s_v>R_0D_2$, stopping at $p_0$ if it is a tip.  The
block contains $X$, since $s_X=\tau S>R_0D_2$, and stops before $B$.  Its tips
lie before $A$ in the half-plane preceding $B$, so $v=\alpha A-\nu B$ with
$\alpha=s_v/D_2>R_0$ and $\nu=t_v/D_2\geq0$, and by \eqref{eq:XA-line}
$\alpha\leq1$ and $\nu\leq\epsilon(1-\alpha)/(1-m)$.  The triangles from
$p_0$ to consecutive tips from the first deleted tip $y$ up to $A$ lie in the
parallelogram $\{\alpha A-\nu B:0\leq\alpha\leq1,\ 0\leq\nu\leq\epsilon/(1-m)\}$
of area $D_1/(1-m)$, so their determinants sum to at most $2D_1/(1-m)$.  For
the predecessor $z$ of $y$, \eqref{eq:XA-line} gives
\[
  \dt zy=\alpha t_z-\nu s_z\leq\frac{D_1+\epsilon(-s_z)_+}{1-m},
\]
using $\alpha\epsilon/(1-m)+\nu\leq\epsilon/(1-m)$.  The angle of
$\widehat C_0$ at $A$ contains the disk at $o$, so
$\lvert A-X\rvert+\lvert B-A\rvert\leq10^8l$; from $d_0A=A-(1-\theta)X-\theta
B$ and $d_0\geq B_4^{-1}$, $\lvert A\rvert+\lvert X\rvert+\lvert B\rvert\leq
B_5l$, so $\lvert B-y\rvert\leq B_6l$, and $\dt zy\geq0$ gives
$(-s_z)_+\leq\lvert z\rvert\lvert B-y\rvert\leq10B_6l$.  With $D_2\geq S/2$
and $l=S/H$ the price is at most $B_7D_1/H$.

If $z\notin\{p_0,B\}$ and $t_z\geq0$, then
$\dt zB\leq R_0D_2\leq R_0(\dt zA+\dt AB)$ is the wall at $A$ with
neighbours $z,B$, so the normal of the chord $zB$ is a certificate.  If
$t_z<0$, all remaining tips $v$ have $\dt Av\geq0$, and the line through
$p_0$ and $A$ gives a certificate; the same holds if $z=p_0$ or if only
$A,B,p_0$ remain.
\end{proof}

\begin{lemma}[Opposite legs]
\label{lem:opposite-legs}
Let $A$ be as in \Cref{lem:smaller-sector}, with
\[
  H>B_{34}b,\qquad D_{\min}\defeq\min(D_1,D_2)>B_{34}rHl,\qquad
  rG/D_{\min}<T/H .
\]
Then $S\leq B_{32}\,l\,(G+T+rl)$.
\end{lemma}

\begin{proof}
By the proof of \Cref{lem:block} the radii about $p_0$ sum to at most $B_5l$,
and $\lvert p_0-p\rvert\leq B_{26}T\leq l$, because $H\leq\lvert
A-p_0\rvert\leq B_5l$ and $H>B_{34}b\geq B_{34}T$; so the radii about $p$ are at
most $B_6l$, and $Tl/D_{\min}<B_{34}^{-2}$.  Let $q_1=\alpha^0X+\nu^0A$ about
$p_0$ be the notch of the lid $XA$.  About $p$,
$q_1-p=\alpha^0(X-p)+\nu^0(A-p)+H_1^0(p_0-p)$ with $H_1^0\leq2$, and
determinants with $A-p$ and $X-p$ give
$\lvert\alpha^p-\alpha^0\rvert\leq4B_{26}T\lvert A-p\rvert/D_1$ and
$\lvert\nu^p-\nu^0\rvert\leq4B_{26}T\lvert X-p\rvert/D_1<10^{-3}$.  The
second equation \eqref{eq:support-eq} of this lid at $(p_0,R_0)$ reads
$D_1(\alpha^0-R_0(1-\nu^0))=R_0d+\xi\leq R_0G$.  Arguing in the same way for
the coefficient $\nu'$ of $B$ at the notch of $AB$,
\[
  \alpha^p,\ (\nu')^p\leq B_{28}\Bigl(r+\frac{rG}{D_{\min}}
  +\frac{T\lvert A-p\rvert}{D_{\min}}\Bigr).
\]
The coefficients $J_1=1-\nu^p$ and $L_2=1-(\alpha')^p$ are at least
$\lambda/32$ by \Cref{lem:surviving-depth}.  In coordinates at $p$ the
reflected legs at $X$ and at $B$ have vectors $J_1A-\alpha^pX$ and
$-L_2A+(\nu')^pB$, and their slack inequalities give, for every $v$ in
$B(o,10^{-5})\subseteq Y_2$,
\[
  J_1\bigl(\dt vA-\dt XA_p\bigr)-\alpha^p\dt vX\leq G,\qquad
  -L_2\bigl(\dt vA+\dt AB_p\bigr)+(\nu')^p\dt vB\leq G .
\]
They bound $\dt vA$ from both sides on the disk, where it ranges over an
interval of length $2\cdot10^{-5}\lvert A-p\rvert$.  With $\lvert
v-p\rvert\leq5$, $\dt\cdot\cdot_p\leq2\dt\cdot\cdot_{p_0}$ and
$1/\lambda\leq B_2$, this gives
$\lvert A-p\rvert\leq B_{30}(S+G+rl+(Tl/D_{\min})\lvert A-p\rvert)$.  Absorb
the last term; then $S=Hl\leq(\lvert A-p\rvert+B_{26}T)l$, and
$l\leq B_{33}^{-1}$ by \eqref{eq:illegal-margin}, \Cref{lem:smaller-sector}
and $G\leq B_9\sigma^2\leq B_9T$, which allows absorbing $S$.
\end{proof}

\begin{proof}[Proof of \Cref{prop:cap-estimates}\textup{(a)}]
For each illegal tip $A$ of $\widehat C_1$ choose one operation:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item delete $A$ if $\lvert A-p\rvert\leq B_{18}b$ or
        $S\leq B_{30}(G+TL_{\mathrm{leg}})$;
  \item otherwise, if $rG/D_{\min}\geq T/H$, apply \Cref{lem:block};
  \item otherwise \eqref{eq:illegal-margin} and \Cref{lem:smaller-sector}
        give $B_{42}T\leq B_8(G/l+T)$, so $l\leq B_{34}^{-1}G/T$; delete $A$
        if $H\leq B_{34}b$; apply \Cref{lem:block} if
        $D_{\min}\leq B_{34}rHl$; and delete $A$ in the remaining case, which
        is that of \Cref{lem:opposite-legs}.
\end{enumerate}
The prices at $p_0$ are summable: in (i), $S\leq Hl\leq(B_{18}b+B_{26}T)l$
or $S\leq B_{30}(G+TL_{\mathrm{leg}})$, with $\sum l\leq40$,
$\sum G\leq4g_2$ and $\sum L_{\mathrm{leg}}\leq8\cdot10^6$; in (ii) the price
is at most $B_7rG/T$ and $r\sigma^2/T\leq\sigma\leq b$; in (iii) the prices
are $Hl\leq B_{34}bl$, $B_7B_{34}rl$ with $r\sum l\leq
B_{34}^{-1}r\sum G/T$, and $B_{32}l(G+T+rl)$ with $\max l\leq10$.  So the
total determinant price at $p_0$ of all the operations, counted with
overlaps, is at most $B_{39}b$, and at $p_1$ at most twice that.

Take the union of all the deletions, keeping $p_1$; no slack is recomputed.
After any single operation the remaining hull with $p_0$ still contains $o$
in its interior, because it has lost less than half a disk of radius
$10^{-5}$.  A tip that was legal keeps its certificate.  A tip $A$ handled by
\Cref{lem:block} has a certificate $n$ at $(p_0,R_0)$ against the tips left
by its own operation; $A$ maximizes $n$ on that hull, so $\inner
n{A-o}>0$, and by \eqref{eq:outer-homothety}
$\inner n{p_1+R_1(A-p_1)}\geq\inner n{p_0+R_0(A-p_0)}$, so $n$ dominates every
surviving old tip at $(p_1,R_1)$.  If also $\inner nA\geq\inner n{p_1}$, $n$
is a certificate.  Otherwise let $n'$ expose $A$ strictly in the final hull and
move along $(1-s)n+sn'$ to the first $s$ with equal values at $A$ and $p_1$;
there $A$ still dominates the other surviving tips, so this functional is a
certificate, and it is nonzero because $n'$ is not a negative multiple of a
functional maximized at $A$.  Tips that are no longer extreme need no test.
By \Cref{lem:certificates}(b) the fan $E$ with centre $p_1$ and ratio $R_1$
on the final hull is an equality polygon.

For its cost, \Cref{lem:fan-compare}(a),(b) at $(p_1,R_1)$ give, with the
support error at most $B_{16}T+10^7(R_1-r)\leq B_{46}T$ by
\eqref{eq:outer-homothety} and $\operatorname{perim}(U_2)\leq4\cdot10^6$,
a cost at most $R_1g_2+2\cdot10^6B_{46}T+R_1\lvert
p_1-p\rvert\operatorname{perim}(C_2)\leq B_{49}T$ from $U_2$ to the fan on
$\widehat C_1$.  \Cref{lem:fan-compare}(c) bounds the deletions by
$4R_1B_{39}b\leq B_{40}T$.  With $\area{U\triangle U_2}\leq B_7r\sigma^2$,
$\area{U\triangle E}\leq B_{100}T$.
\end{proof}

\subsection{The corner band}
\label{sec:corner}

In this subsection $\lambda<B_2^{-1}$, so $r\geq\frac12$, $T=\sigma$ and
$b\leq2\sigma$.  Recall $q=\max\{\sqrt\lambda,(\sigma/\lambda)^{1/3}\}$,
$d_0'=\sigma/q\geq\sigma$ and $t=d_0'/\lambda$.  The prepared datum of
\Cref{sec:prepared} is used with these values; in particular
$\lVert h_K-h_{p+r(Y_2-p)}\rVert_\infty\leq B_{16}\sigma$ and
$4g_2\leq B_9\sigma^2$.

\emph{The centre.}  If $\operatorname{dist}(p,\partial C_2)\geq B_{40}t$ we use
the centre $p$ (the \emph{interior case}).  Otherwise let $z_0$ be the point
where the ray from $o$ through $p$ leaves $C_2$; since $C_2\supseteq
B(o,10^{-5})$ and $\operatorname{diam}C_2\leq5$, $\lvert z_0-p\rvert\leq
B_{41}t$.  Write $z_0-p=\mu(p-o)$ with $\mu\geq0$.

\begin{lemma}[One-sided support error]
\label{lem:one-sided}
For every unit vector $n$,
\[
  h_{K-z_0}(n)-rh_{Y_2-z_0}(n)\leq B_{16}\sigma+B_{43}d_0'\,h_{Y_2-z_0}(n),
  \qquad
  \bigl\lvert h_{K-z_0}(n)-rh_{Y_2-z_0}(n)\bigr\rvert\leq B_{42}d_0' ;
\]
at the centre $p$ the term with $d_0'$ in the first bound may be omitted.
\end{lemma}

\begin{proof}
$h_{K-z_0}-rh_{Y_2-z_0}=(h_{K-p}-rh_{Y_2-p})-\lambda\mu\inner n{p-o}$, and
$\lambda\lvert z_0-p\rvert\leq B_{41}d_0'$.  If $\inner n{p-o}\geq0$ the
second term is not positive.  Otherwise $\inner n{z_0}<\inner no$, so
$h_{Y_2-z_0}(n)\geq10^{-5}$ by the disk at $o$.
\end{proof}

For a tip $A$ of $C_2$ with neighbours $X,B$, in coordinates at the centre
$z_0$ (or $p$), put
\[
  D_1=\dt XA,\quad D_2=\dt AB,\quad S=D_1+D_2,\quad l=\lvert B-X\rvert,\quad
  H=S/l,\quad\tau=\dt XB/S,\quad d_A=1-\tau,
\]
so that $H$ is the support of $C_2$ in the normal of the chord $XB$.

\begin{lemma}[Physical wall estimate]
\label{lem:physical-wall}
Suppose both lids at $A$ have height at least $10^{-6}B_{60}t$ above $z_0$
\textup{(}at least $B_{35}t$ above $p$ in the interior case\textup{)}.  If
$\tau>r$, then
\[
  d_A\geq0.9\lambda,\qquad(\tau-r)H\leq B_{30}\sigma+B_{49}d_0'H,
\]
and the term $B_{49}d_0'H$ may be omitted at the centre $p$.
\end{lemma}

\begin{proof}
Both lids are edges of $\widehat C_0$ not incident to $p_0$
(\Cref{lem:surviving-depth}), so their relative depths at $p$ are at least
$\lambda/32$, and at $z_0$, where the determinants are at most twice as
large, at least $\lambda/64$.  By \Cref{lem:slopes} with $h\leq4$ and
$r\geq\frac12$, the legs of each pocket have total length at most $10^{13}$
times its lid length; as the legs are at least twice the depth of the notch
below the lid, $D_i\geq10^{-15}\lambda h_i^2$.  In \eqref{eq:support-eq} at
the centre $z_0$ and ratio $r$, the support term divided by $\lambda D_i$ is
at most $10^{13}B_{42}d_0'/(\lambda h_i)\leq10^{19}B_{42}/B_{60}$ and the
slack term at most $10^{15}B_9\sigma^2/(\lambda^2h_i^2)\leq10^{27}B_9/B_{60}^2$,
both less than $10^{-5}$.  So the coefficients $L,J$ of both pockets lie
within $10^{-3}$ of $1/(1+r)$, and the divided depths $a_1=H_1/L$,
$a_2=H_2/J$ lie within $10^{-4}\lambda$ of $\lambda$; here, as in
\Cref{lem:smaller-sector}, $P'=L(X-A)+H_1A$ and $Q'=J(B-A)+H_2A$ are the
vectors from $A$ to the two reflected notches.  The tests
\eqref{eq:three-tests} hold with these quantities and $d_A$ in place of
$d_0$; the third gives $d_A\geq(D_2a_1+D_1a_2)/S-5G/S\geq0.9\lambda$.

Reverse if necessary so that $\theta=D_1/S\leq\frac12$, and let $a_*=\lvert
A\rvert$.  The angle of $C_2$ at $A$ contains the disk at $o$, so $\lvert
A-X\rvert+\lvert B-A\rvert\leq10^8l$; from $\tau A=(1-\theta)X+\theta B$ we
get $A-X=d_AA+\theta(B-X)$, hence $\lambda a_*\leq10^9l$, and
\begin{equation}
  D_1\geq10^{-2}\lambda\min(h_1,h_2)\,a_* :
  \label{eq:D1-lower}
\end{equation}
if $\theta l\geq d_Aa_*/2$ use $D_1=\theta Hl$ and $H\geq\min h_i$, and
otherwise use $\lvert A-X\rvert\geq d_Aa_*/2$.  The vector $v=-P'/L$ equals
$\theta(B-X)+(d_A-a_1)A$.  The first test gives $(a_1-d_A)_+\leq
5(\lambda\theta+G/S)$, and $d_A<\lambda$, so
$\lvert v\rvert\leq10^{11}\theta l+(\lambda-a_1)_+a_*+5Ga_*/S$.  The edge of
$\partial U_2$ parallel to $-P'$ supports $K$, and
$\lvert P'\rvert h_{Y_2}(n_{-P'})=LD_1+d_P$ in coordinates at $z_0$; with
\Cref{lem:one-sided} this gives
\[
  D_1(\lambda-a_1)\leq10G+B_{17}\sigma\lvert v\rvert+B_{44}d_0'D_1 .
\]
By \eqref{eq:D1-lower} and the height threshold,
$B_{17}\sigma a_*/D_1\leq10^8B_{17}q/B_{60}<\frac12$, so the term
$B_{17}\sigma a_*(\lambda-a_1)_+$ is absorbed, and
$(\lambda-a_1)_+\leq B_{20}(\sigma/H+G/D_1)+B_{45}d_0'$.  For the larger
sector, $\lvert Q'/J\rvert\leq10^{12}l$ and $D_2\geq S/2$ give
$(\lambda-a_2)_+\leq20G/S+2\cdot10^{12}B_{17}\sigma/H+B_{44}d_0'$.  The third
test gives $(\tau-r)\leq(\lambda-a_1)_++\theta(\lambda-a_2)_++5G/S$.  Multiply
by $H$ and use $GH/D_1\leq100B_9\sigma^2/(\lambda\min h_i)\leq\sigma$, which
follows from \eqref{eq:D1-lower} and $H\leq a_*$.  At the centre $p$ the terms
with $d_0'$ do not arise.
\end{proof}

\emph{The interior case.}  Suppose $\operatorname{dist}(p,\partial
C_2)\geq B_{40}t$.  Put $\Delta=B_{33}\sigma$, $R'=r+\Delta$ and
$p'=p+\Delta(p-o)/(\lambda-\Delta)$, an interior point.  For every tip $A$,
$p'+R'(A-p')=p+r(A-p)+\Delta(A-o)$.  Let $n$ be the outer normal of the chord
$XB$ of the neighbours of $A$.  In coordinates at $p$,
$\inner n{p+r(A-p)}-\inner nX=-(\tau-r)H$, and $\inner n{A-o}\geq10^{-5}$; by
\Cref{lem:physical-wall} (all lids are at height at least $B_{40}t$ above
$p$), $\inner n{p'+R'(A-p')}\geq\inner nX$, and $\inner nA\geq\inner n{p'}$.
So $n$ is a certificate and, by \Cref{lem:certificates}, the fan $E$ with
centre $p'$ and ratio $R'$ on $C_2$ is an equality polygon.  Its support error
is $h_{K-p}-rh_{Y_2-p}-\Delta h_{Y_2-o}$, at most $B_{34}\sigma$ because
$0\leq h_{Y_2-o}\leq10^7$, so by \Cref{lem:fan-compare}(a) and
\Cref{lem:compression},
$\area{U\triangle E}\leq B_7r\sigma^2+R'g_2+2\cdot10^6B_{34}\sigma
\leq B_{35}\sigma\leq B_{100}d_0'$.  This proves
\Cref{prop:cap-estimates}(b) in the interior case.

\emph{The boundary case.}  From now on $\operatorname{dist}(p,\partial
C_2)<B_{40}t$, the centre is $z_0\in\partial C_2$, the ratio is
\[
  R=r+B_{70}d_0',
\]
and $0.9\lambda\leq1-R\leq\lambda$, since $d_0'\leq\lambda q^2$.  We use
coordinates with origin $z_0$, called the \emph{pin}.  By
\Cref{lem:fan-compare}(a) and \Cref{lem:one-sided}, the fan on $C_2$ with
centre $z_0$ and ratio $R$, legal or not, is within $B_{72}d_0'$ of $U_2$;
its sectors are nonnegative.  It remains to make it legal at cost
$O(d_0')$.  Traverse $\partial C_2$ as an open chain from the pin back to the
pin; a tip at which the line of an incident hull edge contains $z_0$ is legal
(\Cref{lem:certificates}), and remains so when the tips beyond it are
removed.

\emph{Small heights.}  As long as the hull contains a disk
$B(o,10^{-8})$ and has diameter at most $10^3$, every unit normal $n$ with
$h(n)\leq10^{-9}$, where $h$ is the support function of the hull about the pin,
satisfies $\inner n{-o/\lvert o\rvert}\geq10^{-12}$, since
$h(n)\geq\inner no+10^{-8}$.  Such normals lie in a cone of width at most
$\pi-10^{-13}$.  A unit vector between two of them is a nonnegative
combination of the two with coefficient sum at most $10^{16}$, so by
sublinearity its support is at most $10^{16}$ times the larger of their
supports.  In particular, if all edges of a consecutive arc have heights at
most $w\leq10^{-25}$, every chord of the arc has height at most
$10^{16}w$, because its normal lies between the end normals of the arc.  The
operations below remove less area than a half disk of radius $10^{-8}$ at each
step, so the hull keeps such a disk throughout.

\emph{Low and high lids.}  Let $L_1\in[B_{60},2B_{60}]$ and
$p_L=z_0+L_1t(z_0-o)$, on no lid line.  The lids visible from $p_L$ are
\emph{low}; they have heights at most $20B_{60}t$ above $z_0$ and include the
lids through $z_0$.  The others are \emph{high}, with heights at least
$10^{-6}B_{60}t$.  The low lids form two \emph{low sides} at the two ends of
the open chain, with the high chain between them; the end tips of the high
chain are the two \emph{connections}.  A low side has total determinant at
most $400B_{60}t$, and all its chords have heights at most $B_{61}t$.

\emph{Saturated chords.}  On a low side, start at the connection and advance
along the arc until the chord from the starting point first has relative
deficit
\[
  1-\frac{\text{height of the chord}}{\text{support of the hull in the chord
  normal}}=2\lambda ;
\]
take that point (possibly inside an edge) as a breakpoint and restart there.
If the rest of the arc does not reach $2\lambda$, end at the pin-side
endpoint.  The test is continuous in the moving endpoint and starts at $0$,
and each saturated interval contains a vertex in its interior, so the
procedure stops.  Keep the breakpoints and, in each saturated interval, one
vertex maximizing the support in the chord normal.  The chord normal is a
certificate for that maximizer at every ratio at least $1-2\lambda$, against
all kept points outside the interval, which lie inside the chord.  In the
angular triangle of a chord the contraction by $1-2\lambda$ of the old arc
lies inside the chord, so the hull loses at most $4\lambda$ times the sector
area.  Then remove the breakpoints failing the wall at ratio $1-2\lambda$;
they are pairwise nonadjacent, because maximizers separate them.  All the
kept low vertices other than the connections now satisfy the wall at ratio
$1-2\lambda$.  By \Cref{lem:fan-compare}(c), with $1-R\leq\lambda$, the cost
is at most a constant times $\lambda$ times the low determinant sum, that is
at most $B_{62}d_0'$; the new low chords have heights at most $B_{63}t$.

\emph{The connection rule.}  Let $\mu\leq\lambda$ be a required ear
fraction ($\mu=\lambda/4$ now, $\mu=1-R$ at the end).  Let $A$ be a
connection with preceding low tip $V$ and following high tip $B$, let all low
chords up to $A$ have heights at most $w\leq B_{66}t$, write
$u=\lvert A\rvert$, $D_1=\dt VA$, $D_2=\dt AB$ and $h_2=D_2/\lvert B-A\rvert$,
and suppose the wall at ratio $1-\mu$ fails at $A$, that is
$\dt{A-V}{B-A}<\mu(D_1+D_2)$.
\begin{itemize}
  \item If $h_2\leq100w$, remove $A$; by \Cref{lem:fan-compare}(c) this costs
        at most $10^6\lambda w$, and the new low chord has height at most
        $10^{18}w$.
  \item If $h_2>100w$, then $u>100w$; the component of $A-V$ orthogonal to $A$
        is at most $w\lvert A-V\rvert/u$, and its component along $A$ is
        positive, for otherwise $\dt{A-V}{B-A}<0$.  Hence
        $\dt{A-V}{B-A}\geq0.9\lvert A-V\rvert D_2/u$, and failure gives
        \begin{equation}
          \lvert A-V\rvert\leq4\lambda u\qquad\text{or}\qquad
          D_2\leq4\lambda wu .
          \label{eq:connection-rule}
        \end{equation}
        While the first alternative holds and the wall fails, remove $V$ and
        retest with the previous low tip; if the pin endpoint is removed, keep
        the pin, and $A$ is legal.  If the second alternative holds with
        $\lvert A-V\rvert>4\lambda u$, then $\lvert B-A\rvert\leq0.04\lambda
        u$; remove $A$, and the new chord $VB$ has height at most
        $(D_1+D_2)/(0.99\lvert A-V\rvert)\leq3w$.
\end{itemize}
The removed low tips lie within $4\lambda u$ of $A$ along $A$ and within
$4\lambda w$ across it, so for the retained predecessor $U$ the triangle
determinant $\dt{V-A}{U-A}$ is at most $4\lambda\lvert\dt AU\rvert+4\lambda
w\lvert U-A\rvert\leq10^5\lambda w$; the old and the new sectors there have
determinant sums at most $10^5w$, and \Cref{lem:fan-compare}(c) bounds the
cost of the whole step by $10^8\lambda w$.  Apply the rule at both connections
with $\mu=\lambda/4$.  A tip that becomes a connection was an interior high
tip; by \Cref{lem:physical-wall} (or directly if $\tau\leq r$) its ear
fraction was at least $0.9\lambda$, so it had a certificate at ratio
$1-0.9\lambda$, which survives the removals and gives the fraction $\lambda/4$.
If the only high sector would be lost, the remaining hull would have area
less than the disk at $o$; this does not happen.

After this, the open chain has two fixed connections, its low vertices other
than the connections satisfy the wall at ratio $1-2\lambda$, and its interior
high vertices $v_i$ have their original neighbours.  For these put
\[
  e_i=(\tau_i-R)_+,\qquad H_i=\frac{S_i}{\lvert v_{i+1}-v_{i-1}\rvert} .
\]
By \Cref{lem:physical-wall}, with $B_{70}\gg B_{49}$ and $H_i\geq
10^{-6}B_{60}t$,
\begin{equation}
  1-\tau_i\geq0.9\lambda,\qquad e_i\leq\frac{B_{30}\sigma}{H_i},\qquad
  e_i>0\ \Longrightarrow\ H_i\leq q,\qquad e_i\leq B_5^{-1}\lambda .
  \label{eq:errors}
\end{equation}

\emph{Orientations.}  Fix an outer normal $n_0$ of the hull at the pin, so
$h(n_0)=0$.  For an index with $e_i>0$, the chord normal $n_i$ of
$v_{i-1}v_{i+1}$ has support $h(n_i)=H_i\leq q\leq10^{-25}$, so it lies in the
small-height cone; assign $i$ to the side of the pin from which $n_i$ is
reached from $n_0$ inside that cone, and order each side starting from the pin.
If $j$ precedes $i$ on its side, the chord normal $n_j$ lies between $n_0$ and
$n_i$ in the turning order, so
\begin{equation}
  H_j\leq10^{16}H_i .
  \label{eq:height-order}
\end{equation}
Likewise the boundary arc from the pin to $v_i$ has length at most
$10^{16}\lvert v_i\rvert$.  Indeed, the outer normals of its edges lie, in the
turning order, between $n_0$ and the normal of the incoming edge at $v_i$, hence
between $n_0$ and $n_i$, in an angular interval of width at most
$\pi-10^{-13}$.  Let $m$ be the unit vector bisecting this interval and $T$ the
image of $m$ under the rotation by a right angle that takes each outer normal of
the arc to the direction of its edge, the arc being traversed from the pin to
$v_i$.  Every normal of the arc makes an angle at most $\frac\pi2-5\cdot10^{-14}$
with $m$, so every edge $e$ of the arc satisfies
$\inner eT\geq\lvert e\rvert\sin(5\cdot10^{-14})\geq4\cdot10^{-14}\lvert e\rvert$.
Summing over the arc, whose edge vectors add up to $v_i$ (the pin is the
origin), $4\cdot10^{-14}$ times its length is at most
$\inner{v_i}T\leq\lvert v_i\rvert$.  Let $s_i\leq10^4$ be the arclength
from the pin through the outgoing edge at $v_i$, $l_i^{\mathrm{loc}}$ the sum
of the two edge lengths at $v_i$, and $l_i^*=\lvert v_{i+1}-v_{i-1}\rvert$, so
that $S_i=H_il_i^*$ and $l_i^{\mathrm{loc}}\leq10^{12}l_i^*$.

A \emph{barrier} is an interior high index that carries no constraint and may
be removed at the end.  A \emph{reset} is a barrier or a connection.  Given
the barriers, the \emph{budget} $m_j$ of an index $j$ (interior, barrier or
connection) is the sum of the errors $e_i$, over both orientations, such that
$j$ lies between $i$ and the first reset preceding $i$ on its side, that reset
included.

\begin{lemma}[Budgets]
\label{lem:budgets}
There are independent barriers, none adjacent to a connection, with
\[
  \sum_jS_jm_j\leq B_{36}d_0',\qquad
  \lambda\sum_{\textup{barriers}}S_j\leq B_{36}d_0',\qquad
  \max_jm_j\leq2\cdot10^{-40}\lambda .
\]
\end{lemma}

\begin{proof}
\emph{Counting when $q=\sqrt\lambda$.}  We show that on each side at most
$10^{40}/\sqrt\lambda$ positive-error indices have $h\leq H_i<2h$ and $s\leq
s_i<2s$.  Since $d_i=1-\tau_i\geq0.9\lambda$, the ear of $v_i$ satisfies
$0.9\lambda H_il_i^*\leq\dt{v_i-v_{i-1}}{v_{i+1}-v_i}\leq(l_i^{\mathrm{loc}})^2
\omega_i$, where $\omega_i$ is the exterior turn at $v_i$; hence $\lambda h\leq
10^{13}l_i^{\mathrm{loc}}\omega_i$.  The local lengths in the bin sum to at
most $4s$; omit the at most eight indices with $l_i^{\mathrm{loc}}\geq s/2$.
For the others the arc to the pin has length at least $s/2$, so $\lvert
v_i\rvert\geq10^{-17}s$.  If $h/s\geq10^{-34}$ put $\Omega=10^{36}h/s\geq\pi$.
Otherwise, at the first remaining index write $v_i=H_in_i+yT_i$ with $T_i$ the
unit tangent in the direction of increasing normal; $\inner{n_0}{v_i}\leq0$
gives $y\geq H_i\cot\psi\geq-2\cdot10^{13}h$, where $\psi\leq\pi-10^{-13}$ is
the angle from $n_0$ to $n_i$, so $y\geq10^{-18}s$.  Testing the last
remaining normal on $v_i$ gives $y\sin\omega\leq4h$, where $\omega$ is the
angle spanned; as $\sin\omega/\omega\geq10^{-14}$ on $[0,\pi-10^{-13}]$,
$\omega\leq\Omega\defeq10^{36}h/s$.  The turns at the remaining indices other
than the first and the last sum to at most $\omega$.  By Cauchy--Schwarz,
\[
  N\sqrt{\lambda h}\leq10^{7}\sum\sqrt{l_i^{\mathrm{loc}}\omega_i}
  \leq10^7\sqrt{4s\cdot10^{36}h/s},
\]
which gives the count.

\emph{The budgets when $q=\sqrt\lambda$.}  Take no barriers yet.  By
\eqref{eq:errors} and \eqref{eq:height-order}, the errors charged to $j$ come
from indices with $H_i\geq10^{-16}H_j$; summing over dyadic height bins, a
geometric series, and over the at most $2+\log_2(10^4/s_j)$ arclength bins at
or beyond $s_j$,
\[
  m_j\leq B_{32}\frac{\sigma}{\sqrt\lambda\,H_j}
  \Bigl(2+\log_2\frac{10^4}{s_j}\Bigr).
\]
Since $S_j/H_j=l_j^*$, and each edge occurs in at most two $l_j^*$ with the
decreasing weight evaluated no earlier than its endpoint,
$\sum_jS_jm_j\leq2B_{32}(\sigma/\sqrt\lambda)\int_0^{10^4}(2+\log_2(10^4/s))\,ds
\leq B_{33}d_0'$, as $d_0'=\sigma/\sqrt\lambda$ here.

\emph{The budgets when $q>\sqrt\lambda$.}  Remove the neighbours of the
connections from the list of positive-error indices, and take as barriers
every $\lceil1/q\rceil$-th element of the list, choosing the residue class
with the least sum of $S_i$.  The barriers are independent, and
\[
  \lambda\sum_{\text{barriers}}S_i\leq\lambda q\sum_{e_i>0}H_il_i^*
  \leq10^5\lambda q^2=10^5d_0' .
\]
Between resets there are at most $\lceil1/q\rceil+2$ positive errors, each at
most $10^{16}B_{30}\sigma/H_j$ for the indices $j$ they are charged to, so
$m_j\leq B_{31}\sigma/(qH_j)$ and $\sum S_jm_j\leq B_{32}d_0'$; this includes
the budgets of the resets themselves.

\emph{Capping.}  In both cases add barriers so that every budget is at most
$2\cdot10^{-40}\lambda$.  In each component, scan from the end away from the
pin towards the pin, accumulating errors until the sum would exceed
$10^{-42}\lambda$, and make the next available positive-error index a barrier,
skipping resets, their neighbours and the neighbours of the connections.
Since $e_i\leq B_5^{-1}\lambda$, the overshoot is less than $10^{-41}\lambda$.
The old budget at each new barrier was at least $10^{-42}\lambda$, so its price
$\lambda S_j$ is at most $10^{42}S_jm_j$ with the old budgets, and the total
added price is at most $10^{42}B_{33}d_0'$.  Recomputing, budgets only
decrease, and counting both orientations at a boundary gives the factor $2$.
\end{proof}

For the open chain about the pin write $D_i=\dt{v_i}{v_{i+1}}$,
$S_i=D_{i-1}+D_i$, $L_i=v_{i+1}-v_{i-1}$, $\tau_i=\dt{v_{i-1}}{v_{i+1}}/S_i$ and
$d_i'=\min(D_{i-1},D_i)$.  The three-vector identity gives $\tau_iv_i=(D_i
v_{i-1}+D_{i-1}v_{i+1})/S_i$, hence
$\tau_iv_i-v_{i+1}=-D_iL_i/S_i$, $\tau_iv_i-v_{i-1}=D_{i-1}L_i/S_i$, and
\begin{equation}
  \dt{L_i}{L_{i+1}}=\frac{(1-\tau_i\tau_{i+1})S_iS_{i+1}}{D_i} .
  \label{eq:LL}
\end{equation}
For velocities $\dot v_j=z_jv_j+t_jL_j$, differentiating
$S_i\tau_i=\dt{v_{i-1}}{v_{i+1}}$ and using these identities gives
\begin{equation}
  \frac{-S_i\dot\tau_i}{\tau_iD_{i-1}D_i}
  =\frac{z_i-z_{i-1}}{D_{i-1}}+\frac{z_i-z_{i+1}}{D_i}
  -\frac{(1-\tau_{i-1}\tau_i)S_{i-1}}{\tau_iD_{i-1}^2}t_{i-1}
  +\frac{(1-\tau_i\tau_{i+1})S_{i+1}}{\tau_iD_i^2}t_{i+1} ;
  \label{eq:wall-derivative}
\end{equation}
the coefficient of $t_i$ vanishes because $\dt{L_i}{L_i}=0$.

\begin{lemma}[Linear wall repair]
\label{lem:linear-repair}
Suppose a set of interior indices, the \emph{active} ones, have
$1-2\lambda\leq\tau_i\leq1-\lambda/2$, and let rates $e_i\geq0$ on the active
indices have budgets $m_j$ as above.  Then there are velocities
$\dot v_j=z_jv_j+t_jL_j$, with radial components at all indices (connections
and barriers included) and tangential components only at active indices,
such that $-\dot\tau_i\geq e_i$ at every active index and
\[
  \lvert z_j\rvert\leq10^5m_j,\qquad
  \lvert t_j\rvert\leq10^5\frac{m_j}\lambda\,\frac{d_j'}{S_j} .
\]
\end{lemma}

\begin{proof}
Treat the errors of one orientation; for the other reverse the list, and add
the two solutions, each of which keeps $-\dot\tau_i\geq0$ at all active
indices.  By \eqref{eq:wall-derivative} the requirement is
$\mathrm{row}_i(z,t)\geq\tilde e_i$ with $\tilde e_i=e_iS_i/(\tau_iD_{i-1}D_i)
\leq3e_i/d_i'$.  By finite-dimensional linear duality it suffices that for
all multipliers $a_i\geq0$ on the active rows
\[
  \sum_ia_i\tilde e_i\leq10^5\sum_jm_j\Bigl(\lvert g_j\rvert+v_j\Bigr),\qquad
  v_j=\frac{d_j'\lvert h_j\rvert}{\lambda S_j},
\]
where $g_j$ and $h_j$ are the coefficients of $z_j$ and $t_j$ in
$\sum_ia_i\,\mathrm{row}_i$:
\[
  g_j=a_j\Bigl(\frac1{D_{j-1}}+\frac1{D_j}\Bigr)-\frac{a_{j-1}}{D_{j-1}}
  -\frac{a_{j+1}}{D_j},\qquad
  h_j=S_j\Bigl(\frac{(1-\tau_{j-1}\tau_j)a_{j-1}}{\tau_{j-1}D_{j-1}^2}
  -\frac{(1-\tau_j\tau_{j+1})a_{j+1}}{\tau_{j+1}D_j^2}\Bigr),
\]
with $a=0$ off the active set and $v_j=0$ at inactive indices.  Put
$P_j=a_ja_{j+1}(1-\tau_j\tau_{j+1})/(\lambda\tau_j\tau_{j+1}D_j^2)$.  Then
$a_jh_j=\lambda\tau_jS_j(P_{j-1}-P_j)$, and on the threshold interval
$\frac12a_ja_{j+1}/D_j^2\leq P_j\leq10a_ja_{j+1}/D_j^2$.

Fix an active $i$ and let $j_0$ be the inactive index (or reset) preceding
its active component.  Since $a_{j_0}=0$, both contributions to $g_{j_0}$
from neighbouring multipliers are nonpositive, so $a_{j_0+1}/D_{j_0}\leq\lvert
g_{j_0}\rvert$.  The slopes $b_j=(a_{j+1}-a_j)/D_j$ satisfy
$b_j-b_{j-1}=-g_j$, so $\lvert b_j\rvert\leq G_i\defeq\sum_{j_0\leq k\leq
i}\lvert g_k\rvert$ for $j_0\leq j\leq i$.  For $j_0<j\leq i$ the larger of two
neighbouring multipliers divided by their common determinant is at most the
slope plus $\sqrt{a_ja_{j\pm1}}$ divided by that determinant, so
$a_j/d_j'\leq G_i+2\sqrt{P_*}$ with $P_*=\max_{j_0\leq k\leq i}P_k$.  Starting
from $P_{j_0}=0$, the pressure identity gives $P_*\leq2(G_i+2\sqrt{P_*})V$,
$V=\sum_{j_0<j\leq i}v_j$, and the quadratic bound gives
\[
  a_i/d_i'\leq20\Bigl(\sum_{j_0\leq j\leq i}\lvert g_j\rvert
  +\sum_{j_0<j\leq i}v_j\Bigr).
\]
Multiplying by $3e_i$ and summing over $i$, each $\lvert g_j\rvert+v_j$
collects the errors $e_i$ charged to $j$, which is the budget definition.  No
bound on the ratios of adjacent determinants is used.
\end{proof}

\begin{lemma}[Radial Dirichlet problem]
\label{lem:radial-dirichlet}
Let $I=\{\alpha,\alpha+1,\dots,\beta\}$ be a set of consecutive indices of the
open chain with $D_j>0$ for $\alpha-1\leq j\leq\beta$, and for $\zeta\in\R^I$ put
$\zeta_{\alpha-1}=\zeta_{\beta+1}=0$ and
\[
  (A_I\zeta)_i=\frac{\zeta_i-\zeta_{i-1}}{D_{i-1}}+\frac{\zeta_i-\zeta_{i+1}}{D_i},
  \qquad i\in I .
\]
Then
\begin{equation}
  \zeta^{\mathsf T}A_I\zeta=\sum_{j=\alpha-1}^{\beta}\frac{(\zeta_{j+1}-\zeta_j)^2}{D_j}
  =\frac{\zeta_\alpha^2}{D_{\alpha-1}}
   +\sum_{j=\alpha}^{\beta-1}\frac{(\zeta_{j+1}-\zeta_j)^2}{D_j}
   +\frac{\zeta_\beta^2}{D_\beta},
  \label{eq:edge-square}
\end{equation}
so the symmetric matrix $A_I$ is positive definite, and the unique solution of
$A_I\zeta=(1,\dots,1)$ has $\zeta_i>0$ for every $i\in I$.
\end{lemma}

\begin{proof}
The entries of $A_I$ are $1/D_{i-1}+1/D_i$ on the diagonal and $-1/D_i$ in the
positions $(i,i+1)$ and $(i+1,i)$, so $A_I$ is symmetric.  In
$\zeta^{\mathsf T}A_I\zeta=\sum_{i\in I}\zeta_i(A_I\zeta)_i$, collect the terms
with the denominator $D_j$.  For $\alpha\leq j<\beta$ they come from the rows $j$
and $j+1$ and add up to
$\bigl(\zeta_j(\zeta_j-\zeta_{j+1})+\zeta_{j+1}(\zeta_{j+1}-\zeta_j)\bigr)/D_j
=(\zeta_{j+1}-\zeta_j)^2/D_j$; for $j=\alpha-1$ and $j=\beta$ only the rows
$\alpha$ and $\beta$ contribute, $\zeta_\alpha^2/D_{\alpha-1}$ and
$\zeta_\beta^2/D_\beta$.  This is \eqref{eq:edge-square}.  Every term is
nonnegative, since all $D_j>0$, and the sum vanishes only if $\zeta_\alpha=0$ and
all consecutive differences vanish, that is $\zeta=0$; so $A_I$ is positive
definite and invertible.  Let $\zeta=A_I^{-1}(1,\dots,1)$ and let $i\in I$ be an
index where $\zeta$ is smallest, and suppose $\zeta_i\leq0$.  Then
$\zeta_i\leq\zeta_{i\pm1}$: for a neighbour in $I$ by the choice of $i$, and for
$\alpha-1$ or $\beta+1$ because the value there is $0$.  Hence
$(A_I\zeta)_i\leq0<1$, a contradiction.  So $\zeta_i>0$ for all $i\in I$.
\end{proof}

\emph{Nonlinear continuation.}  Impose on every interior high index other
than the barriers the constraints
\begin{equation}
  \tau_i(s)\leq R+(1-s)e_i,\qquad0\leq s\leq1 ,
  \label{eq:homotopy}
\end{equation}
which hold at $s=0$; at $s=1$ they are the walls at ratio $R$.  Keep the
budgets of \Cref{lem:budgets}, computed on the initial chain; when a
constraint becomes inactive it only creates a new reset, whose budget is a
part of the old one.  Allow an additive $\varepsilon_0\in(0,10^{-42}\lambda)$
in the budgets and use the enlarged box $10^6(m_j+\varepsilon_0)$ for radial
and $10^6(m_j+\varepsilon_0)d_j'/(\lambda S_j)$ for active tangential
velocities.  At a time where some constraints are active, let $(z,t)$ be the velocities of
\Cref{lem:linear-repair} for the active set and the rates $e_i$, with the budgets
$m_j+\eps_0$, so that $-\dot\tau_i\geq e_i$ at every active index,
$\lvert z_j\rvert\leq10^5(m_j+\eps_0)$ and the tangential components satisfy the
bound of that lemma.  At an active index $i$, $D_{i-1},D_i>0$: on the initial chain because
the two lids at an interior high index have heights at least
$10^{-6}B_{60}t>0$ above the pin, and the height of the lid $[v_j,v_{j+1}]$ is
$D_j/\lvert v_{j+1}-v_j\rvert$; at later times by the integrated form of
\eqref{eq:slow}.  Also $S_i>0$ and $\tau_i\geq R\geq1-\lambda>0$.  Let $I$ be an
active component, a maximal set of consecutive active indices; its edges
$j=\alpha-1,\dots,\beta$ are incident to active indices, so
\Cref{lem:radial-dirichlet} applies and gives $\zeta^{(I)}>0$ with
$A_I\zeta^{(I)}=(1,\dots,1)$.  By \eqref{eq:wall-derivative}, the quantity
$-S_i\dot\tau_i/(\tau_iD_{i-1}D_i)$ is linear in the velocities, and its radial
part is $(z_i-z_{i-1})/D_{i-1}+(z_i-z_{i+1})/D_i$.  Add $\delta\zeta^{(I)}_j$ to
$z_j$ for $j\in I$, for every active component $I$, and nothing at any other
index; in particular nothing is added at the inactive indices, resets and
connections that bound the components.  For $i\in I$ the neighbours $i\pm1$ lie
in $I$ or receive nothing, so the radial part changes by
$\delta(A_I\zeta^{(I)})_i=\delta$, and
\[
  -\dot\tau_i\geq e_i+\delta\,\frac{\tau_iD_{i-1}D_i}{S_i}>e_i
  \qquad\text{at every active index }i .
\]
Choose $\delta>0$ with $\delta\max_{I,j}\zeta^{(I)}_j\leq\eps_0$.  Then every
radial velocity satisfies
$\lvert z_j\rvert\leq10^5(m_j+\eps_0)+\eps_0<10^6(m_j+\eps_0)$, the tangential
velocities are unchanged, and the velocity lies strictly inside the enlarged
box.  For the constraint functions
$\kappa_i(s)=\tau_i(s)-R-(1-s)e_i$ of \eqref{eq:homotopy}, the straight motion
with this velocity gives $\kappa_i'=\dot\tau_i+e_i<0$ at every active index,
where $\kappa_i=0$, while $\kappa_i<0$ at the inactive ones; since the $\tau_i$
are smooth functions of the vertices wherever all $S_i>0$, all constraints
\eqref{eq:homotopy} hold on a short time interval beyond the current one.  Along such a short
straight motion the box persists, because the bases $v_j,L_j$ vary
continuously ($\dt{v_j}{L_j}=S_j>0$), and radial velocities stay radial.  While
the box holds, differentiation gives
\begin{equation}
  \lvert\dot D_i\rvert\leq10^{-30}D_i,\qquad
  \lvert\dot\tau_i\rvert\leq10^{-28}(\lambda+1-\tau_i) :
  \label{eq:slow}
\end{equation}
the coefficients of $t_i,t_{i+1}$ in $\dot D_i$ are $-\tau_iS_i$ and
$\tau_{i+1}S_{i+1}$, and the factor $d'/S$ in the box cancels them; in
$\dot\tau_i$ the radial part is at most four times the largest radial rate,
the neighbouring tangential coefficients are
$(1-\tau_i\tau_{i\mp1})S_{i\mp1}D_{i\text{ or }i-1}/(D_{i-1\text{ or }i}S_i)$,
the box cancels the determinant ratio, and $1-\tau_i\tau_j\leq1-\tau_i+3\lambda$
when $j$ moves tangentially.  Hence ears stay at least $\lambda/5$, the pin
rays stay fixed, the disk about $o$ keeps radius $10^{-8}$, and the low walls
keep a margin, because only a connection's radial motion, of relative size
less than $10^{-28}\lambda$, affects them.  The fan's edges at a moving vertex
have directions proportional to $Rv_{i+1}-v_i$ and $v_{i+1}-Rv_i$ (and the
shared notch moves by $R/(1+R)$ times the sum of the tip velocities), and their
determinants with $L_i$ are $S_i(1-R\tau_i)$ and $S_i(\tau_i-R)$ up to sign,
at most $4\lambda S_i$; so the fan's area changes at rate at most
\begin{equation}
  10^{10}\sum_jS_j(0)(m_j+\varepsilon_0) .
  \label{eq:area-rate}
\end{equation}
Call a chain \emph{admissible at time $s$} if it agrees with the initial chain
outside the high chain, every connection and barrier $v_j$ lies on its initial
ray from the pin with
$\bigl\lvert\log(\lvert v_j(s)\rvert/\lvert v_j(0)\rvert)\bigr\rvert\leq10^{-33}\lambda s$,
every vertex satisfies $\lvert v_j(s)-v_j(0)\rvert\leq10^{-29}s$, and it satisfies
\eqref{eq:homotopy} at time $s$ and the integrated forms of \eqref{eq:slow} and
\eqref{eq:area-rate} from time $0$ to time $s$:
$e^{-10^{-30}s}\leq D_i(s)/D_i(0)\leq e^{10^{-30}s}$,
$e^{-10^{-28}s}\leq(\lambda+1-\tau_i(s))/(\lambda+1-\tau_i(0))\leq e^{10^{-28}s}$,
and the fans at times $0$ and $s$ differ in area by at most
$10^{10}s\sum_jS_j(0)(m_j+\varepsilon_0)$.  The initial chain is admissible at
time $0$.  The first three conditions hold along the local construction and add
up under concatenation: connections and barriers move only radially, with
$\lvert z_j\rvert\leq10^6(m_j+\varepsilon_0)<3\cdot10^{-34}\lambda$ by
\Cref{lem:budgets} and $\varepsilon_0<10^{-42}\lambda$, and every vertex has
$\lvert\dot v_j\rvert\leq10^6(m_j+\varepsilon_0)\bigl(\lvert v_j\rvert
+\lvert L_j\rvert/(2\lambda)\bigr)\leq10^{-33}(\lvert v_j\rvert+\lvert L_j\rvert)
<5\cdot10^{-30}$, since $d_j'\leq S_j/2$, and
$\lvert v_j\rvert,\lvert L_j\rvert\leq2\cdot10^3+1$ while the displacement
condition holds.  Let $s^*$ be the supremum of the times $s\in[0,1]$ at which an
admissible chain exists, and take such times $s_k\uparrow s^*$ with admissible
chains.  The chains have a fixed finite number of vertices and, by the
displacement condition, lie in a bounded set, so along a subsequence they converge.
All the conditions are closed, and the bound on $D_i$ keeps every determinant
away from zero, so the angular order, the ears of at least $\lambda/5$ and the
disk about $o$ persist; the limit is a chain admissible at time $s^*$.  If
$s^*<1$, the local construction above applies to it: the constraints active at
$s^*$ are in the interval of \Cref{lem:linear-repair}, the inactive ones are
strict, and a short straight motion keeps \eqref{eq:homotopy} on some
$[s^*,s^*+h]$, with \eqref{eq:slow} and \eqref{eq:area-rate} along it.
Composing the integrated bounds on $[0,s^*]$ and on $[s^*,s^*+h]$, the moved
chain is admissible at time $s^*+h$, which contradicts the definition of
$s^*$.  So $s^*=1$, and there is a chain admissible at time $1$.  Letting
$\varepsilon_0\downarrow0$ along a subsequence, we obtain at $s=1$ a chain on
which every constrained interior high index satisfies the wall at ratio $R$,
at total area cost at most $2\cdot10^{10}\sum S_jm_j\leq B_{37}d_0'$.

\begin{proof}[Proof of \Cref{prop:cap-estimates}\textup{(b)}]
The interior case was treated above.  In the boundary case, after the
continuation remove the barriers that fail the wall; they are independent,
and each costs at most $3\lambda S_j(1)\leq6\lambda S_j(0)$ by
\Cref{lem:fan-compare}(c), in total at most $6B_{36}d_0'$.  The protected
neighbours of the connections were not removed.  Finally apply the connection
rule at the two connections with $\mu=1-R$, accounting for their radial
motion.  If the initial $S_A$ of a connection $A$ was at most $10^{20}w$,
remove $A$ if it fails; by \eqref{eq:slow} this costs $O(\lambda w)$.
Otherwise its outgoing determinant exceeds $10^{19}w$, so $h_2>10^{15}w$
throughout.  For every earlier low tip $V$, the certificate of $A$ at ratio
$1-\lambda/4$ gives $\dt{A-V}{B-A}\geq(\lambda/4)(\dt VA+D_2)$, while the
component bound gives $\dt{A-V}{B-A}\leq(1+w/h_2)\lvert A-V\rvert D_2/\lvert
A\rvert$; hence $\lvert A-V\rvert\geq\lambda\lvert A\rvert/5$.  The radial
change of $A$, less than $10^{-28}\lambda$ in relative size, changes these chord
heights by a factor less than $2$, and the rule applies with $2w$.  Removing a
connection leaves its protected neighbour legal, since certificates survive
removals.  Every remaining tip now has a certificate at ratio $R$ about the pin,
so by \Cref{lem:certificates} the fan is an equality polygon $E$.  Adding the
costs, $\area{U\triangle E}\leq B_7r\sigma^2+B_{72}d_0'+B_{62}d_0'
+B_{37}d_0'+6B_{36}d_0'+O(\lambda B_{66}t)\leq B_{100}d_0'$.
\end{proof}

This completes the proof of \Cref{prop:cap-estimates}, and with it the proof of
\Cref{thm:stab}(i).

\subsection{Lower bounds: reductions and localization}
\label{sec:lower}

We now prove \Cref{thm:stab}(ii).  Both $d^*$ and $\Phi$ scale like area
under dilations, so we may fix one area at will.  If $c=f$ or $D=0$, then
$\Phi=0$, and \Cref{prop:fibres}(a) supplies a polygon with the given areas.
So let $c>f$ and $D>0$.  We treat three ranges of $z=f/(2c-f)$: the
\emph{corner} $a\leq B_{40}^{-2}$, the \emph{thin} range $z\leq B_{18}^{-1}$,
and the \emph{intermediate} range between them.  In each, we construct a
polygon $G$ with the prescribed $f$ and $c$, a kernel area larger than the
prescribed $k$, and a lower bound $\area{G\triangle E}\geq\ell_G$ for every
equality polygon $E$; then \Cref{lem:kernel-cut} gives $F$ with exactly the
prescribed areas and $\area{F\triangle G}<\ell_G/2$, so that
$\area{F\triangle E}\geq\ell_G/2$ for every $E$.  The polygons $G$ below are
nonconvex, with a hull vertex outside the kernel and an edge portion strictly
inside the hull, as \Cref{lem:kernel-cut} requires.

We use the following facts about an arbitrary nonconvex equality polygon $E$,
with centre $P$, ratio $R'$ and hull $C'$ (\Cref{thm:fan-intro}): its notches
are $P+\frac{R'}{1+R'}(A+B-2P)$ on the lids $AB$; in the sector of a lid it is
the union of the two triangles from $P$ to the legs, of equal areas
$\frac{R'}{2(1+R')}\dt AB_P$; its walls hold, so every tip other than $P$ has a
certificate (\Cref{lem:certificates}); and
\begin{equation}
  \area E=\frac{2R'}{1+R'}\area{C'},\qquad P+R'(C'-P)\subseteq K(E),
  \label{eq:fan-facts}
\end{equation}
the inclusion because $K(E)=P+R'(D-P)$ with $D\supseteq C'$.

\begin{lemma}[No escape]
\label{lem:no-escape}
\begin{enumerate}[label=\textup{(\alph*)}]
  \item In a convex body of area $c'$ and width $W$ in a direction $u$, a strip
        perpendicular to $u$ of width $\ell$ contains area at most $2c'\ell/W$.
  \item Let $F$ lie in a disk $B$ of radius $5$, and let $E$ be an equality
        polygon with $\area{F\triangle E}\leq f/100$.  Then
        $\operatorname{diam}C(E)\leq10^5$.
  \item If moreover $1\leq f\leq10$ and $F$ contains a disk of radius $1/4$
        in its kernel, then, with $\Delta=\area{F\triangle E}$,
        \[
          \dH(F,E)+\dH(C(F),C(E))\leq10^{40}\sqrt\Delta .
        \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Join a section of length $s$ perpendicular to $u$ to a point on each of
the two extreme supporting lines; the two triangles have disjoint interiors
and total area $Ws/2\leq c'$.

(b) Let $W$ be the diameter of $C'=C(E)$, taken as a width.  If $E$ is
convex, (a) bounds the fraction of $E$ in $B$ by $40/W$.  Otherwise let
$0<s<W$.  The sectors whose two tips project within $s$ of $P$ lie in a strip of
width $2s$, so they carry at most a fraction $\nu\leq4s/W$ of $\area E$, since
every sector carries the same fraction $\frac{2R'}{1+R'}$ of its hull area.  In
every other sector one of the two equal fan triangles has $P$ and a tip at
projected distance at least $s$, so by (a) at most a fraction $20/s$ of it
lies in $B$.  Hence $\area{E\cap B}/\area E\leq\nu+(1-\nu)(\frac12+10/s)\leq
\frac12+\frac{2s}W+\frac{10}s$.  But $\area{E\setminus B}\leq\area{E\setminus
F}\leq f/100$ and $\area E\geq0.99f$, so the fraction is at least $0.98$.  With
$s=W/16$ this forces $W\leq10^5$.

(c) By (b) and \eqref{eq:fan-facts}, $\area{C(E)}\leq10^{10}$ and $\area
E\geq0.99$, so $k_E=\area E^2/(2\area{C(E)}-\area E)\geq10^{-11}$; a
triangle of maximal area in $K(E)$ has area at least $k_E/8$ and perimeter at
most $3\cdot10^5$, so $K(E)$ contains a disk of radius $10^{-20}$.  Let
$S,T$ be $F,E$ in either order, $D_0=10^5$, $r_0=10^{-20}$, and $B(P_0,r_0)$ a
disk in $K(S)$.  Let $x\in S$ have distance $d>0$ from $T$, and
$L=\lvert x-P_0\rvert$.  If $L\geq d/2$, the triangle from $x$ to the diameter
of $B(P_0,\min(r_0,L))$ perpendicular to $x-P_0$, contracted towards $x$ by
$d/(4L)$, lies in $S$ within $d/2$ of $x$ and has area at least
$d^2\min(1,r_0/L)/16\geq10^{-27}d^2$.  If $L<d/2$, the contraction of $S$
towards $P_0$ by $d/(4D_0)$ lies in $S$, within $3d/4$ of $x$, and has area at
least $d^2/(32D_0^2)$.  So $\Delta\geq10^{-30}d^2$ in both cases; taking convex
hulls does not increase Hausdorff distance.
\end{proof}

\subsection{The corner targets}
\label{sec:corner-targets}

Fix
\begin{equation}
  N\geq B_{35},\quad H=1/N,\quad0<\theta\leq\frac1{5N},\quad R=\cos\theta,\quad
  \lambda=1-R,\quad0<b\leq B_{30}^{-1}H^3,\quad t=\lambda b ;
  \label{eq:arc-parameters}
\end{equation}
then $\lambda\leq H^2/50$.  The right arc is
\[
  A_j=\Bigl(H\cos(j\theta)+\frac{\sin(j\theta)}{N\theta},\
  \frac{\sin(j\theta)}{N\theta}-b\bigl(1-\cos(j\theta)\bigr)\Bigr),
  \qquad0\leq j\leq N,
\]
from $A_0=(H,0)$ to $A_N=(X,Y)$, with $0.99<X<1.001$ and $0.99<Y\leq1$.  Let
$C_{N,b,\theta}$ be the convex hull of the right arc, its reflection in the
$y$-axis, and the points $(\pm X,3)$.  Its lids are the arc lids, the bottom
lid from $(-H,0)$ to $(H,0)$, the two vertical lids from $(\pm X,Y)$ to
$(\pm X,3)$, and the top lid.  Put $P_b=(0,-b)$.  The \emph{corner target}
$G=G_{N,b,\theta}$ is the region bounded by the path through the tips with
notch $P_b+\frac R{1+R}(A+B-2P_b)$ on each arc lid, notch $\frac R{1+R}(A+B)$
on the vertical and top lids, and the bottom lid kept straight.  Let
$O=(0,2)$.

\begin{lemma}[Corner targets]
\label{lem:corner-target}
$G$ is a simple polygonal region with hull $C_{N,b,\theta}$, its arc walls
about $P_b$ are tight,
\[
  A_{j-1}+A_{j+1}=2RA_j+2\lambda P_b\qquad(0<j<N),
\]
and with $f=\area G$, $c=\area{C_{N,b,\theta}}$, $k=\area{K(G)}$,
\[
  1<f\leq c<10,\qquad\frac fc=\frac{2R+t(X-H)/c}{1+R},\qquad
  0\leq D(G)\leq10^7t^2 .
\]
Moreover $K(G)\supseteq B(O,1/4)$, and in the box
$\mathcal B=\{\lvert X-x\rvert\leq0.4,\ \lvert3-y\rvert\leq0.4\}$,
\begin{equation}
  G\cap\mathcal B=\mathcal B\cap\{X-x\geq m_x(3-y),\ 3-y\geq m_y(X-x)\},\qquad
  m_x=\frac{\lambda X}{3-RY},\quad m_y=\frac{3\lambda}{(1+R)X},
  \label{eq:corner-box}
\end{equation}
with $0<m_x\leq0.501\lambda$ and $0<m_y\leq1.52\lambda$; likewise at the
upper left corner.
\end{lemma}

\begin{proof}
Write $A_j=(x_j,y_j)$, and put
\[
  a_j=A_j-P_b,\qquad e_1=(H,b),\qquad e_2=\frac1{N\theta}(1,1).
\]
Thus $a_j=e_1\cos(j\theta)+e_2\sin(j\theta)$.  In this proof we use
$H<10^{-100}$, $b\leq H^3$, $\lambda\leq H^2/50$ and $R>0.999$, all
consequences of \eqref{eq:arc-parameters}.  The trigonometric recursion gives
\[
  a_{j-1}+a_{j+1}=2Ra_j,\qquad A_{j-1}+A_{j+1}=2RA_j+2\lambda P_b .
\]
The consecutive determinants about $P_b$ have the common value
\[
  D_b=\dt{a_j}{a_{j+1}}=(H-b)\frac{\sin\theta}{N\theta}\in[0.9H^2,1.1H^2].
\]
In fact, putting $\xi=(j+\frac12)\theta$, the coordinate increments of the
arc are the two entries of
\[
  H\,\frac{2\sin(\theta/2)}{\theta}
  \Bigl(\cos\xi-\theta\sin\xi,\ \cos\xi-\frac bH\theta\sin\xi\Bigr).
\]
Since $0\leq\xi\leq1/5$, both entries are in $[0.9H,1.1H]$.  The recursion
gives
\[
  \dt{a_{j-1}}{a_{j+1}}=2RD_b,\qquad
  \dt{A_j-A_{j-1}}{A_{j+1}-A_j}=2\lambda D_b>0 .
\]
Since both sector determinants about $P_b$ at $A_j$ equal $D_b$, the first
identity says that the wall \eqref{eq:wall} about $P_b$ with ratio $R$ holds
with equality at every interior arc tip: the arc walls are tight.  In
particular the lower chain of tips is strictly convex, including its turn
from the horizontal bottom lid, and its end turns strictly into the vertical
lid.  Its reflection, traversed in reverse order, has the same properties.
The increasing abscissae on the lower boundary, the two vertical sides and
the top side therefore give the asserted hull.  Since $X=H\cos(N\theta)+\sin(N\theta)/(N\theta)$,
$1-u^2/6\leq\sin u/u\leq1$ for $0<u\leq1/5$ and $H\leq B_{35}^{-1}<10^{-100}$ give
$0.99<X\leq H+1<1.001$ and $0.99<Y\leq1$.

We check simplicity using one common centre for the angular sectors, namely
the origin.  On either oriented arc let $A,B$ be consecutive tips in the
positive boundary order, and write $d=\dt AB_0$.  The abscissa increment
$l=x_B-x_A$ is positive on both arcs, and
\[
  d=D_b+bl,\qquad Q=\frac{R(A+B)+(0,-t)}{1+R}.
\]
In $Q=\alpha A+\nu B$ the coefficients are
\[
  \alpha=\frac R{1+R}+\frac{t\,x_B}{(1+R)d},\qquad
  \nu=\frac R{1+R}-\frac{t\,x_A}{(1+R)d}.
\]
Each perturbation from $R/(1+R)$ has absolute value at most $2t/H^2$, so
both coefficients are positive.  Moreover
\[
  1-\alpha-\nu=\frac{\lambda D_b}{(1+R)d}>0 .
\]
On a large lid the coefficients are both $R/(1+R)$, also positive with sum
less than one.  Thus every nonstraight notch is strictly inside the
corresponding angular triangle from the origin.  These triangles have
disjoint interiors and the incident legs meet the end rays only at their
prescribed tips.  The bottom lid is the straight segment through the origin.
This proves that the path is simple, positively oriented, and has the stated
convex hull.

For a notch made with centre $z$, the missing triangle has area
$\lambda\dt AB_z/(2(1+R))$.  On an arc $\dt AB_{P_b}=\dt AB_0-b(x_B-x_A)$;
the abscissa increments sum to $X-H$ on each arc.  Since $\sum\dt AB_0=2c$
over the whole hull, with zero contribution from the bottom lid, we obtain
\[
  c-f=\frac\lambda{1+R}\bigl(c-b(X-H)\bigr).
\]
This proves the formula for $f/c$.  The hull contains
$[-0.99,0.99]\times[1,3]$ and lies in $[-1.1,1.1]\times[0,3]$.  Hence
$3.96\leq c\leq6.6$, and $1<f\leq c<10$ by the formula just proved.

Let $W=A+B-Q$ on each nonstraight lid, and keep the bottom edge straight.  In
the common angular coordinates the reflected apex is $(1-\alpha)A+(1-\nu)B$.
It is in the angular wedge and across the lid from the origin.  The reflected
triangles have disjoint interiors and lie outside their respective lids.
Thus the reflected walk is simple, contains the hull, and has area $2c-f$.

We next verify its convexity, and the lengths and directions at the changes
of translation.  On the right arc set
\[
  v_j=\frac{\sin\theta}{1+R}\bigl(-e_1\sin(j\theta)+e_2\cos(j\theta)\bigr)
  \qquad(0\leq j\leq N).
\]
On the lid $A_jA_{j+1}$ with notch $Q_j$ the two directed reflected edges are
\[
  W_j-A_j=A_{j+1}-Q_j=v_j,\qquad A_{j+1}-W_j=Q_j-A_j=v_{j+1}.
\]
Indeed $a_{j+1}-Ra_j$ and $Ra_{j+1}-a_j$ are $\sin\theta$ times the
derivative-orbit vectors at $j\theta$ and $(j+1)\theta$, respectively.  Both
coordinates of $v_j$ are in $[0.48H,0.51H]$: use
\[
  v_j=\frac{H\sin\theta}{(1+R)\theta}
  \Bigl(\cos(j\theta)-\theta\sin(j\theta),\
  \cos(j\theta)-\frac bH\theta\sin(j\theta)\Bigr)
\]
and $\frac12\leq\sin\theta/((1+R)\theta)\leq0.51$.  The turns at interior
arc tips vanish, and those at reflected arc apices are positive, since
\[
  \dt{v_j}{v_{j+1}}=\frac\lambda{1+R}D_b>0 .
\]
The reflected right vertical lid has successive edge vectors
\[
  d_1=\frac{(\lambda X,\,3-RY)}{1+R},\qquad
  d_2=\frac{(-\lambda X,\,3R-Y)}{1+R}.
\]
The top lid has successive edge vectors $(-X,3\lambda/(1+R))$ and
$(-X,-3\lambda/(1+R))$.  The left-hand vectors are obtained by reflecting and
reversing.  These formulas show positive turns at the vertical and top
reflected apices and at the upper corners; for example the determinant at
the upper right corner is
\[
  \frac{X(3R-Y)}{1+R}-\frac{3\lambda^2X}{(1+R)^2}>0 .
\]
At $A_0$ the incoming vector is $(2H,0)$ and the outgoing one is $v_0$, of
slope one.  At $A_N$ the incoming vector is $v_N$, of slope $m\in[0.8,1.2]$,
and the outgoing vector is $d_1$, of horizontal-over-vertical slope
$m_x=\lambda X/(3-RY)$.  The sine of this last turn is
\[
  \frac{1-mm_x}{\sqrt{1+m^2}\sqrt{1+m_x^2}}>\frac14,
\]
since $0<m_x\leq0.501\lambda$.  At $A_0$ the sine is $1/\sqrt2$.  The same two
bounds hold at the reflected left-hand junctions.  All turns of the reflected
walk are now nonnegative; being a simple closed walk with all turns
nonnegative, it is the boundary of a convex polygon $Y_G$.  We
have shown, in particular, that
\[
  C_{N,b,\theta}\subseteq Y_G,\qquad\area{Y_G}=2c-f,
\]
and that every edge of the displayed reflected list has length at least
$0.4H$, including the unbroken bottom edge.  The collinear arc subdivisions
may be retained in this list.

The original and reflected edge lists have the same directed vectors, with
the two on each nonstraight lid exchanged.  For each pair of such
corresponding edges, $Q$ is on the original line, $W$ is on the reflected
line, and
\[
  Q-RW=(0,-t)\quad\text{on the arcs},\qquad
  Q-RW=0\quad\text{on the large lids}.
\]
The bottom line is unchanged by the homothety.  Consequently the oriented
half-planes defining $K(G)$ are the corresponding supporting half-planes of
$RY_G+(0,-t)$ on the arcs and of $RY_G$ on the remaining edges.  In
particular each contains $B(O,1/4)$: indeed $Y_G\supseteq B(O,0.99)$, and for
either translation $d\in\{0,(0,-t)\}$,
\[
  \lvert RO+d-O\rvert\leq2\lambda+t,\qquad 0.99R-(2\lambda+t)>\frac14 .
\]
Apply \Cref{lem:kernel-halfplanes}.

We verify that all the prescribed lines are attained by their intersection.
List the vertices of $Y_G$ as $w_i$ in positive order, retaining the
collinear subdivisions, and put $e_i=w_{i+1}-w_i$.  Let $n_i$ be the right
unit normal to $e_i$, and let $s_i$ be $(0,-t)$ or $0$ according to the
translation of that edge.  Where $s_{i-1}=s_i$ set $d_i=s_i$.  Where the
translations differ, define $d_i$ by
\[
  \inner{n_{i-1}}{d_i}=\inner{n_{i-1}}{s_{i-1}},\qquad
  \inner{n_i}{d_i}=\inner{n_i}{s_i}.
\]
The only such indices are the two ends of each of the two arcs.  The sine
bounds just proved give a unique solution with $\lvert d_i\rvert\leq4t$,
since one right side is zero and the other has absolute value at most $t$.
More explicitly, at the lower right junction $A_0$ the new intersection is
$(RH+t,0)$, and at $A_N$ the displacement satisfies $(d_i)_x=m_x(d_i)_y$ and
$(d_i)_y=m(d_i)_x-t$, that is,
\[
  d_i=-\frac t{1-mm_x}(m_x,1).
\]
The left junctions give the reflected displacements.

The points $k_i=Rw_i+d_i$ satisfy
\[
  k_{i+1}-k_i=Re_i+d_{i+1}-d_i,\qquad \inner{n_i}{d_{i+1}-d_i}=0 .
\]
Thus the new edge vectors are parallel to the old ones, and have the same
direction because $R\lvert e_i\rvert\geq0.4RH>8t\geq\lvert d_{i+1}-d_i\rvert$.
They form a closed walk with its directions in the same once-cyclic order as
the convex polygon $Y_G$.  To see explicitly that this walk is convex, fix
one edge and sum the determinants of its vector with the following edge
vectors in cyclic order.  The summands are first nonnegative and then
nonpositive, and sum to zero.  The partial sums are therefore nonnegative:
every vertex is on the inner side of each directed edge line.  The cyclic
order, with nonzero edges and one turn of the directions, gives a convex
boundary, allowing collinear subdivisions.  Its defining lines are exactly
the prescribed half-plane lines.  Thus, by \Cref{lem:kernel-halfplanes}, it
bounds $K(G)$, not just a polygon contained in $K(G)$.

Only the two edges incident to each of the four changes of translation can
have nonzero $d_{i+1}-d_i$.  It follows that
\[
  \max_i\lvert d_i\rvert\leq10t,\qquad
  \sum_i\lvert d_{i+1}-d_i\rvert\leq200t .
\]
There is no factor $N$ in either bound.

Put $h=\area{Y_G}$ and $L=f-Rh$.  The original edge paired with $e_i$ lies
on the line through $k_i$ in direction $e_i$, so the signed area formula and
the support identities give
\[
  2f=H_{K(G)}(\partial G)=\sum_i\dt{k_i}{e_i},\qquad
  2L=\sum_i\dt{d_i}{e_i}.
\]
Since $\inner{n_i}{d_i}=\inner{n_i}{s_i}$, we have
$\lvert\dt{d_i}{e_i}\rvert\leq t\lvert e_i\rvert$.  The convex polygon $Y_G$
lies in $[-7,7]^2$ by its displayed vertex formulas; the sum of the absolute
variations of its coordinates bounds its perimeter by $56$.  Thus
$\lvert L\rvert\leq100t$.

For the mixed term in the expansion of the kernel area, use
$\dt{e_i}{d_{i+1}-d_i}=0$ to obtain
\[
  \sum_i\dt{w_i}{d_{i+1}-d_i}=\sum_i\dt{d_{i+1}}{e_i}=\sum_i\dt{d_i}{e_i}.
\]
Expansion of $\frac12\sum_i\dt{k_i}{k_{i+1}}$ now yields
\[
  k=R^2h+2RL+\frac12\sum_i\dt{d_i}{d_{i+1}}.
\]
The last sum divided by $2$ is bounded in absolute value by
$\frac12(10t)(200t)=1000t^2$.  Since $h=2c-f<20$,
\[
  0\leq D(G)=f^2-kh=L^2-\frac h2\sum_i\dt{d_i}{d_{i+1}}
  \leq(10^4+20\cdot1000)t^2<10^7t^2,
\]
where nonnegativity is \eqref{eq:C1}.

Finally the right vertical notch has ordinate $R(Y+3)/(1+R)\leq2$ and the
top notch has abscissa zero.  All arc edges have ordinate at most $1$, and
the other upper corner is at horizontal distance $2X>1.98$ from $(X,3)$.
Thus only the two incident legs at $(X,3)$ meet the box $\mathcal B$.  Their
line equations in the coordinates $X-x,3-y$ give
\[
  m_x=\frac{\lambda X}{3-RY},\qquad m_y=\frac{3\lambda}{(1+R)X}.
\]
The bounds on $X,Y,R$ imply $0<m_x\leq0.501\lambda$ and
$0<m_y\leq1.52\lambda$.  The interior of the polygon is locally the interior
wedge at this strict convex corner.  Intersecting the two inner half-planes
with the box proves \eqref{eq:corner-box}.  The reflected assertion follows
by symmetry.
\end{proof}

\begin{theorem}[Uniform obstruction]
\label{thm:obstruction}
Under \eqref{eq:arc-parameters}, every equality polygon $E$ satisfies
\[
  \area{G_{N,b,\theta}\triangle E}\geq B_{25}^{-1}Nt .
\]
\end{theorem}

The proof occupies the rest of this subsection and
\Cref{sec:linear-accuracy,sec:arc-tips}, and is assembled at the end of
\Cref{sec:arc-tips}.  Let $E$ be an arbitrary
equality polygon, let $C'=C(E)$ and write
$\Delta=\area{G\triangle E}$, $C=C_{N,b,\theta}$.  If $\Delta>Nt$ there is
nothing to prove, so we assume
\begin{equation}
  \Delta\leq Nt\leq B_{30}^{-1}\lambda H^2,\qquad\rho\defeq10^{40}\sqrt\Delta .
  \label{eq:Delta-small}
\end{equation}
In particular
\[
  \rho,\lambda<10^{-100},\qquad\Delta/\lambda\leq B_{30}^{-1}H^2<10^{-100}.
\]
For now set $R'=\area E/(2\area{C'}-\area E)$ and $\lambda'=1-R'$.  If $E$ is
nonconvex let $P$ be its centre as in \Cref{thm:fan-intro}.  If $E$ is convex
take any $P\in C'$, so that $R'=1$ and \eqref{eq:fan-facts} holds in this case
too.  We shall exclude the convex case by the large-lid comparison.

By \Cref{lem:no-escape},
\[
  \dH(G,E)+\dH(C,C')\leq\rho .
\]
Since $B(O,0.99)\subseteq C$, the support inequalities give
\[
  O+(1-4\rho)(C-O)\subseteq C'\subseteq O+(1+4\rho)(C-O).
\]
Thus $\lvert\area{C'}-c\rvert\leq120\rho$.  The target hull lies in $B(O,3)$,
so $C'\subseteq B(O,4)$ and $\operatorname{diam}C'\leq8$.  As
$c-f\leq10\lambda$ and $\lvert\area E-f\rvert\leq\Delta$, we obtain
\[
  \lambda'=\frac{2(\area{C'}-\area E)}{2\area{C'}-\area E}\leq10^8(\lambda+\rho).
\]
Here the denominator is at least $\area E\geq1/2$.  In particular $R'>0.99$.
The hull $C'$ contains $B(O,0.9)$; for every unit normal $n$ the support of
$P+R'(C'-P)$ is at least $h_{C'}(n)-\lambda'\operatorname{diam}C'$.  By
\eqref{eq:fan-facts} this gives
\[
  B(O,1/10)\subseteq K(E).
\]

\emph{Charts and their estimates.}  On a large lid with ordered endpoints
$A,B$ use the oriented orthogonal frame $(\ell,w)$ based at $O$ given by
\[
  (x,y-2)\quad\text{on the right},\qquad
  (y-2,-x)\quad\text{on the top},\qquad
  (-x,2-y)\quad\text{on the left}.
\]
The lid is $\ell=L$ with $w(A)<w(B)$.  Put
\[
  d_w=w(B)-w(A),\quad\alpha=L/d_w,\quad\beta=-w(A)/d_w,\qquad
  U=\alpha w/\ell+\beta,\quad V=1/\ell .
\]
Thus $U(A)=0$, $U(B)=1$; in particular the top chart is
$U=\frac12-x/(2X(y-2))$.  We have
\[
  0.99<L<1.01,\quad 1.98<d_w<2.02,\quad 0.48<\alpha,\beta<0.52 .
\]
We use the charts on $-0.1\leq U\leq1.1$, so that $\lvert w/\ell\rvert\leq2$.

Write $G_F$ for the graph of the target $G$ in this chart and $G_E$ for that
of the comparator, and write $h_F,h_E$ for their respective hull graphs.  The
disk of radius $1/10$ about $O$ is a guard disk of both regions.  Thus each
ray from $O$ meets either region in the entire interval from $O$ to its outer
boundary value.  A point strictly inside such an interval is an interior
point of the region, by the corresponding contraction of the guard disk.
Hence each boundary is a single graph, and the filled region is on the side
$V\geq G_F(U)$ or $V\geq G_E(U)$, as appropriate.  On the rays used, the outer
values have $1/100<\ell<10$, by the disk and the radius-$4$ bound.

The absolute Jacobian of $(\ell,w)\mapsto(U,V)$ is $\alpha/\ell^3$.
Integrating between the two graphs, on any subinterval of the chart interval
used, therefore gives
\begin{equation}
  \int\lvert G_E-G_F\rvert\,dU\leq10^8\Delta .
  \label{eq:chart-L1}
\end{equation}
Every directed boundary line of either polygon has inner-side support
distance at least $1/10$ from $O$.  A line $n_\ell\ell+n_ww=h$ with $n$ a unit
vector and $h\geq1/10$ becomes
\[
  V=\frac{n_\ell+n_w(U-\beta)/\alpha}{h}.
\]
The graph slopes are thus bounded by $25$ in absolute value.  The hull graph
is the maximum over unit $n$ of this expression with $h=h_{C-O}(n)$ or
$h=h_{C'-O}(n)$, respectively.  It is convex, and since the two support
functions differ by at most $\rho$, their values are at least $1/10$ and the
numerator has absolute value at most $3$, we have
\[
  h_E\leq G_E,\quad h_F\leq G_F,\qquad\lvert h_E-h_F\rvert\leq300\rho .
\]
The positive boundary order agrees with increasing $U$ wherever these charts
are used.  In a gap between successive hull tips the comparator graph
consists of at most two affine pieces, concave across their possible common
notch, by \Cref{thm:fan-intro}.  A straight gap is allowed.

\emph{The target tent.}  Put $V_0=1/L$ and
\[
  \gamma=\frac\lambda{1+R}\bigl(L-\ell(0)\bigr),\qquad
  b_m=\frac\gamma{L(L-\gamma)} .
\]
Here $\ell(0)$ is evaluated at the origin, so it equals $0$ on the two
vertical lids and $-2$ on the top lid.  We have $\lambda/3\leq\gamma\leq2\lambda$
and $\lambda/10\leq b_m\leq10\lambda$.  The target notch has
\[
  \ell(Q)=L-\gamma,\qquad w(Q)=\frac{R(w(A)+w(B))+\lambda w(0)}{1+R}.
\]
Its $w$-coordinate differs from $(w(A)+w(B))/2$ by at most $4\lambda$.  Since
$L-\gamma>0.98$, substitution in the abscissa formula gives
$\lvert\xi-\frac12\rvert\leq10\lambda$ for $\xi=U(Q)$, including on the top lid
with its actual width $2X$.  On $[0,1]$ we therefore have
\[
  h_F=V_0,\qquad
  G_F=V_0+\begin{cases}
    b_mU/\xi, & 0\leq U\leq\xi,\\
    b_m(1-U)/(1-\xi), & \xi\leq U\leq1 .
  \end{cases}
\]
In particular $G_F-V_0\geq0.19b_m$ on $[0.1,0.9]$, and the drop of its slope at
$\xi$ is at least $4b_m$.

Choose one sample point in each of $[0.0001,0.0002]$ and $[0.9998,0.9999]$ at
which the absolute graph error is at most $10^{12}\Delta$, by
\eqref{eq:chart-L1}.  At these points $G_F-V_0\leq0.00041b_m$, and
$10^{12}\Delta<0.0001b_m$ by \eqref{eq:Delta-small}.  Convex interpolation of
$h_E$ between the two samples proves
\begin{equation}
  h_E-V_0\leq0.001b_m\qquad(0.01\leq U\leq0.99).
  \label{eq:lid-upper}
\end{equation}
Only this upper estimate is needed at this stage.  It already excludes a
convex $E$: in that case $G_E=h_E$, so the error on $[0.1,0.9]$ alone is at
least $0.8\cdot0.18b_m$, contradicting \eqref{eq:chart-L1} and
\eqref{eq:Delta-small}.

\emph{Vertices near the ends of the large lid.}  At the target corner $A$ let
$n_1,n_2$ be the two outward unit hull normals.  At an upper corner their
determinant has absolute value one; at a lower vertical corner its absolute
value exceeds $1/4$ by the arc increment bounds.  Choose an extreme vertex
$W_A$ of $C'$ maximizing $\inner{n_1+n_2}{\cdot}$.  Each of the numbers
$\inner{n_j}{A-W_A}$ is at least $-\rho$, and their sum is at most $2\rho$, so
both have absolute value at most $3\rho$.  Inverting the two-normal system
gives $\lvert W_A-A\rvert\leq24\rho$.  The same holds for $W_B$ at $B$.  The
chart formula, with $\ell(A)=\ell(B)=L>0.99$, now gives
\[
  \lvert U(W_A)\rvert,\ \lvert U(W_B)-1\rvert\leq100\rho .
\]
On $[-100\rho,1+100\rho]$ the target hull graph is constant on $[0,1]$ and has
slope bounded by $25$ on the overhangs.  Hence
\begin{equation}
  \lvert h_E-V_0\rvert\leq3000\rho,\qquad
  \lvert\ell(Z)-L\rvert\leq2\cdot10^4\rho
  \label{eq:lid-ends}
\end{equation}
at all comparator hull points $Z$ of this interval; for the first,
$300\rho+25\cdot100\rho=2800\rho$.  For the second bound use
$\lvert\ell(Z)-L\rvert=\ell(Z)L\,\lvert h_E(U(Z))-1/L\rvert$ and $\ell(Z)\leq4$.

\emph{The middle of the lid contains no comparator hull tip.}  Let
$J=[0.1,0.9]$.  At any comparator hull vertex in $J$ we have
$G_E-G_F\leq-0.18b_m$ by \eqref{eq:lid-upper}.  On an affine comparator piece
in $J$ the difference $g=G_E-G_F$ is convex.  If an endpoint of the piece is
such a hull vertex, then
\begin{equation}
  \int_{\text{piece}}\lvert g\rvert\geq0.001b_ml,
  \label{eq:piece-cost}
\end{equation}
where $l$ is its length in the chart.  Indeed, orient the interval from the
specified endpoint.  If the integral were smaller, some point in its middle
third would have $\lvert g\rvert\leq0.003b_m$.  By convexity, on the first half
of the segment to that point one would have $g\leq-0.08b_m$.  This
subinterval has length at least $l/6$, a contradiction.  The same reasoning
with the orientation reversed handles the other endpoint.

For any two consecutive hull vertices in $J$, divide their gap at its notch,
if present.  Each of the resulting affine pieces has one of these hull
vertices as an end and satisfies \eqref{eq:piece-cost}.  The whole span of
the hull vertices in $J$ is consequently at most
\begin{equation}
  10^{11}\Delta/b_m\leq10^{12}\Delta/\lambda<0.001 .
  \label{eq:span}
\end{equation}
For a single vertex the span is zero.

Suppose a vertex lies in $[0.15,0.85]$ and let $W$ be the first vertex in
$J$.  By \eqref{eq:span} its abscissa lies in $[0.149,0.85]$.  Its immediate
predecessor $Z$ has abscissa less than $0.1$ and at least $-100\rho$, since
$W_A$ precedes it or equals it.  In particular $U(W)-U(Z)\geq0.049$.  The
incoming leg to $W$ has chart length at least $0.005$.  For a straight gap
this is immediate.  Otherwise, with $Q'$ its notch, the exact projected fan
formula is
\[
  U(Q')=\frac{R'\bigl(\ell(Z)U(Z)+\ell(W)U(W)\bigr)
              +\lambda'\bigl(\alpha w(P)+\beta\ell(P)\bigr)}
             {R'\bigl(\ell(Z)+\ell(W)\bigr)+\lambda'\ell(P)} .
\]
This uses affine coordinates of $P$ and does not require $\ell(P)>0$.  The
denominator is positive and at most $3$, by \eqref{eq:lid-ends},
$\lvert\ell(P)\rvert,\lvert w(P)\rvert\leq4$ (as $P\in C'$ by
\Cref{thm:fan-intro}) and
$\lambda'\leq10^8(\lambda+\rho)$.  Subtracting from $U(W)$ gives a numerator of
at least
\[
  R'\ell(Z)\bigl(U(W)-U(Z)\bigr)-10\lambda'\geq0.99\cdot0.98\cdot0.049
  -10\lambda'>0.04 .
\]
This proves the asserted length.  Apply \eqref{eq:piece-cost} on the last
$0.005$ of the incoming leg.  We obtain $10^8\Delta\geq5\cdot10^{-6}b_m$, again
impossible.  This excludes all hull vertices in $[0.15,0.85]$.

\emph{The central kink and the line fits.}  There is therefore one gap
between consecutive hull vertices $A',B'$ spanning at least $[0.15,0.85]$
($A'$ may lie in $[0.1,0.15)$).  The
vertices $W_A,W_B$ give
\begin{equation}
  -100\rho\leq U(A')<0.15,\qquad 0.85<U(B')\leq1+100\rho .
  \label{eq:central-gap}
\end{equation}
We use the following elementary integral test for a kink.  On an interval of
radius $l$ about a kink of slope jump of magnitude $J_0$ of a two-piece
affine function, its absolute integral difference from an affine function is
at least $J_0l^2/100$.  It has the same lower bound against a concave function
when the kink is convex, or against a convex function when the kink is
concave.  Indeed, on the interval of radius $l/8$ about the kink the absolute
value of its second difference with step $l/2$ is at least $3J_0l/8$, with the
appropriate sign.  For the function being compared the second difference is
zero or has the opposite sign.  Integrating and applying the triangle
inequality to the three translated errors gives an upper bound of four times
the absolute integral error.  This proves the claim, since $3/128>1/100$.

If the comparator has no kink in $[0.42,0.58]$, it is affine on the interval
of radius $0.06$ about $\xi$.  Applying this test with $J_0\geq4b_m$ gives an
error greater than $10^{-6}b_m$, contrary to \eqref{eq:chart-L1}.  Hence the
gap has a genuine notch $Q'$, with $U(Q')\in[0.42,0.58]$.

For an affine function $g$ on an interval of length $l$ with endpoint values
$p,q$ one has
\begin{equation}
  \int\lvert g\rvert\geq\frac l4\bigl(\lvert p\rvert+\lvert q\rvert\bigr).
  \label{eq:affine-l1}
\end{equation}
For like signs the integral is $l(\lvert p\rvert+\lvert q\rvert)/2$; for unlike
signs it is $l(p^2+q^2)/(2(\lvert p\rvert+\lvert q\rvert))$.  Thus the difference
of each pair of corresponding affine pieces of $G_E,G_F$ has endpoint values
at most $2\cdot10^9\Delta$ on its fit interval $[0.15,0.35]$ or $[0.65,0.85]$.
Its slope has absolute value at most $2\cdot10^{10}\Delta$, and extrapolation to
the entire interval $[-0.1,1.1]$ bounds the absolute line difference by
$10^{11}\Delta$.

A target chart line $V=mU+n$ becomes $1=m\alpha w+(m\beta+n)\ell$ in the
plane.  Each of the two target chart slopes has absolute value at most
$30\lambda$; the corresponding coefficient $m\beta+n$ is at least $0.9$, since
the line passes through $(0,V_0)$ or $(1,V_0)$.  Consequently, at a point on
the corresponding comparator line, the normal-coordinate error from the
extended target line is at most $4\cdot10^{11}\Delta/0.9<10^{12}\Delta$ on our
chart.  In particular, with $w$ increasing from $A$ to $B$, we have
\begin{equation}
  \begin{aligned}
    L-\ell(A')&=\gamma\frac{w(A')-w(A)}{w(Q)-w(A)}+e_1,\\
    L-\ell(B')&=\gamma\frac{w(B)-w(B')}{w(B)-w(Q)}+e_2,\\
    L-\ell(Q')&=\gamma+e_3,
  \end{aligned}
  \label{eq:lid-fits}
\end{equation}
with $\lvert e_i\rvert\leq10^{25}\Delta$.  For the third line note that $Q'$ lies
on both fitted comparator lines.  At $w(Q')$ the two target lines give
displacements $\gamma+c_1(w(Q')-w(Q))$ and $\gamma-c_2(w(Q')-w(Q))$ with
$c_1,c_2>0$.  Taking the convex combination with weights $c_2/(c_1+c_2)$ and
$c_1/(c_1+c_2)$ cancels the tangential displacement, and gives the asserted
normal error without an inverse-kink loss.

To bound the two fractions in \eqref{eq:lid-fits}, use
\[
  w(Z)=\frac{\ell(Z)}L\bigl(w(A)+d_wU(Z)\bigr)
\]
at a comparator hull vertex.  By \eqref{eq:lid-ends} and
\eqref{eq:central-gap}, each numerator is between $-10^6\rho$ and
$0.15d_w+10^6\rho$.  Each denominator is at least $0.49d_w$, because $w(Q)$ is
within $4\lambda$ of the midpoint.  The fractions are therefore in
$[-10^9\rho,0.35]$.

We may now also record the two-sided version of \eqref{eq:lid-upper}.  The
endpoint formulas just proved show
$L-\ell(A'),L-\ell(B')\geq-10^9\gamma\rho-10^{25}\Delta$.  Since
$\ell(A'),\ell(B')\geq0.98$, their hull graph ordinates are at least
$V_0-0.001b_m$ by \eqref{eq:Delta-small}.  The hull is affine on this gap, so
it has that lower bound on $[0.15,0.85]$, and \eqref{eq:lid-upper} gives the
upper bound there.  The slope of the hull line is thus at most
$0.002b_m/0.7$ in absolute value.  The convex hull graph lies above the
extension of this line.  Extrapolating it to $[0.01,0.99]$ gives
$h_E\geq V_0-0.01b_m$.  Together with \eqref{eq:lid-upper} this gives
$\lvert h_E-V_0\rvert\leq0.01b_m$ on that interval.

Finally let $r_A,r_B$ be the two fractions in \eqref{eq:lid-fits}.  The exact
affine fan equation gives
\[
  \frac{\lambda'}{1+R'}\bigl(L-\ell(P)\bigr)
  =\gamma\Bigl(1-\frac{R'}{1+R'}(r_A+r_B)\Bigr)
  +e_3-\frac{R'}{1+R'}(e_1+e_2).
\]
The absolute value of the last error is at most $2\cdot10^{25}\Delta<0.01\gamma$.
Since $R'/(1+R')\leq1/2$, the bounds on the two fractions imply
\begin{equation}
  \gamma/3\leq\frac{\lambda'}{1+R'}\bigl(L-\ell(P)\bigr)\leq2\gamma .
  \label{eq:height-bounds}
\end{equation}
Adding these inequalities on the two opposite vertical lids cancels $P_x$ and
gives
\[
  \frac\lambda{3(1+R)}\leq\frac{\lambda'}{1+R'}\leq\frac{2\lambda}{1+R}.
\]
In particular $\lambda/100\leq\lambda'\leq100\lambda$, and on each of the three
lids $L-\ell(P)\geq(\lambda/9)/(100\lambda)>10^{-5}$.  None of these conclusions
uses the linear accuracy estimate on the centre and the ratio.

\subsection{Linear accuracy of the comparator's centre and ratio}
\label{sec:linear-accuracy}

\begin{lemma}[Linear accuracy]
\label{lem:linear-accuracy}
Under \eqref{eq:Delta-small}, $\lvert R'-R\rvert+\lambda\lvert P\rvert\leq
10^{192}\Delta<B_1\Delta$.
\end{lemma}

\begin{proof}
By \eqref{eq:lid-fits} and the notch equation, it suffices to bound the
normal errors $L-\ell$ of the six endpoints of the three long gaps by
$10^{184}\Delta$: then
$\bigl\lvert\frac{\lambda'}{1+R'}(L-\ell(P))-\frac\lambda{1+R}(L-\ell(0))\bigr\rvert
\leq10^{186}\Delta$ on each lid; adding the two vertical equations and using
$\frac{\lambda'}{1+R'}-\frac\lambda{1+R}=\frac{2(\lambda'-\lambda)}{(1+R')(1+R)}$
controls $R'-R$, subtracting them controls $P_x$, and the top equation controls
$P_y$.  By \eqref{eq:lid-fits}, each endpoint normal error is at most
$2\gamma$ times the corresponding absolute tangential displacement plus
$10^{25}\Delta$, since both denominators exceed $0.49d_w>1/2$.  It therefore
suffices to prove $\lambda\lvert w(A')-w(A)\rvert\leq10^{180}\Delta$ and the
corresponding inequality at the other endpoints.  We distinguish two bands of
$\rho$.

\emph{The band $\rho\geq10^{-20}\lambda$.}  Here
\begin{equation}
  \lambda\leq10^{20}\rho,\qquad\lambda\rho\leq10^{20}\rho^2=10^{100}\Delta,\qquad
  (\lambda+\rho)^2\leq4\cdot10^{120}\Delta .
  \label{eq:band-arithmetic}
\end{equation}
Consider the endpoint $A'$ at the lower end of the right lid.  Maximizing on
$C'$ the sum of the two exterior unit normals of the target corner $A$, whose
determinant exceeds $\frac14$, gives a hull vertex $W_0$ of $E$ within
$10^5\rho$ of $A$, at chart abscissa within $10^7\rho$ of $0$; it precedes or
equals $A'$.  Let $L_F$ be the extension of the target's first affine piece.
The overhang past the target corner has length $O(\rho)$, so
$\int_{U(W_0)}^{U(A')}\lvert G_E-L_F\rvert\leq10^{23}(\Delta+\rho^2)$.  Indeed
$G_F$ and its first affine extension $L_F$ agree at $U=0$ and both have slopes
bounded by $25$ on the relevant pieces; on the negative overhang, of length at
most $10^7\rho$, their absolute integral difference is at most
$25(10^7\rho)^2$, on the nonnegative part up to $U(A')$ they agree, and adding
\eqref{eq:chart-L1} gives the bound.  The
hull graphs differ by at most $10^6\rho$, so the residuals
$r_j=h_E(U_j)-L_F(U_j)$ at the hull vertices of this chain are at most
$10^{15}(\rho+\lambda)$, and, $h_E-L_F$ being convex, their total variation is
at most $4\cdot10^{15}(\rho+\lambda)$.  At these vertices also
$\lvert\ell-L\rvert=\ell L\lvert h_E-V_0\rvert\leq10^{14}\rho$, by
$\lvert h_E-h_F\rvert\leq300\rho$ and the slope bound $25$ for $h_F$ on the
overhang.

On a gap from the hull vertex $v_j$ to $v_{j+1}$ of this chain, of chart length
$l_j=U_{j+1}-U_j$, let the comparator notch $Q'$ have chart abscissa
$U_Q=U_j+\vartheta_jl_j$, and put $r_Q=G_E(U_Q)-L_F(U_Q)$.  On the gap
$G_E-L_F$ is affine on $[U_j,U_Q]$ and on $[U_Q,U_{j+1}]$, with endpoint values
$r_j,r_Q$ and $r_Q,r_{j+1}$, since $G_E=h_E$ at hull vertices.  By
\eqref{eq:affine-l1} on the two pieces,
\[
  l_j\bigl(\vartheta_j\lvert r_j\rvert+(1-\vartheta_j)\lvert r_{j+1}\rvert
  +\lvert r_Q\rvert\bigr)\leq4\int_{\text{gap}}\lvert G_E-L_F\rvert .
\]
The chart double area of the tent with vertices at $U_j,U_Q,U_{j+1}$ is $l_j$
times the vertical distance at $U_Q$ from the notch to the chord; as $L_F$ is
affine, $J_j=l_j\lvert r_Q-(1-\vartheta_j)r_j-\vartheta_jr_{j+1}\rvert$.  The
chord uses the interchanged weights, and
$(1-\vartheta)\lvert r_j\rvert+\vartheta\lvert r_{j+1}\rvert
=\vartheta\lvert r_j\rvert+(1-\vartheta)\lvert r_{j+1}\rvert
+(1-2\vartheta)(\lvert r_j\rvert-\lvert r_{j+1}\rvert)$, with
$\bigl\lvert\lvert r_j\rvert-\lvert r_{j+1}\rvert\bigr\rvert\leq\lvert r_j-r_{j+1}\rvert$;
hence
\[
  J_j\leq4\int_{\text{gap}}\lvert G_E-L_F\rvert+l_j\lvert1-2\vartheta_j\rvert
  \,\lvert r_j-r_{j+1}\rvert .
\]
A straight gap has $J_j=0$.  To bound $l_j\lvert1-2\vartheta_j\rvert$, write
$\ell_j=\ell(v_j)$.  The exact projected fan formula used in the localization
above gives
\[
  U(Q')=\frac{R'(\ell_jU_j+\ell_{j+1}U_{j+1})+\lambda'(\alpha w(P)+\beta\ell(P))}
  {(1+R')\ell(Q')},\qquad(1+R')\ell(Q')=R'(\ell_j+\ell_{j+1})+\lambda'\ell(P),
\]
and $U_j+U_{j+1}-2U(Q')=l_j(1-2\vartheta_j)$.  Multiplying by $(1+R')\ell(Q')$,
\[
  (1+R')\ell(Q')\,l_j(1-2\vartheta_j)
  =R'(\ell_j-\ell_{j+1})(U_{j+1}-U_j)
  +\lambda'\bigl((U_j+U_{j+1})\ell(P)-2\alpha w(P)-2\beta\ell(P)\bigr).
\]
The first term is at most $2\cdot10^{14}\rho\cdot1.2$ in absolute value, and
the second at most $100\lambda\cdot18$, since $\lambda'\leq100\lambda$,
$\lvert\ell(P)\rvert,\lvert w(P)\rvert\leq4$, $\lvert U\rvert\leq1.1$ and
$\alpha,\beta<0.52$; and $(1+R')\ell(Q')\geq\ell(Q')>1/100$, as $Q'$ is a
boundary point of $E$ in the chart.  So
$l_j\lvert1-2\vartheta_j\rvert\leq10^{21}(\rho+\lambda)$.
This factor multiplies the total variation, not the number of gaps, so
$\sum J_j\leq10^{38}(\Delta+(\lambda+\rho)^2)$.  The chart determinant is the
physical one times $\alpha/(\ell_1\ell_2\ell_3)$, and the physical tent
determinant is $\frac{\lambda'}{1+R'}\dt{v_j}{v_{j+1}}_P$; by
\eqref{eq:height-bounds},
$\lambda\sum_j\dt{v_j}{v_{j+1}}_P\leq10^{46}(\Delta+(\lambda+\rho)^2)$.  The
sector sum on this convex arc is at least $\dt{W_0}{A'}_P$, and
\[
  \dt{W_0}{A'}_P=(L-\ell(P))(w(A')-w(W_0))+(\ell(W_0)-L)(w(A')-w(P))
  -(\ell(A')-L)(w(W_0)-w(P)),
\]
where the last two terms are at most $10^{18}\rho$.  With $L-\ell(P)\geq
10^{-5}$, $\lvert w(W_0)-w(A)\rvert\leq10^5\rho$ and
$w(A')-w(W_0)\geq-4\cdot10^{14}\rho$ (as $U(W_0)\leq U(A')$,
$\lvert w/\ell\rvert\leq2$ and $\lvert\ell-L\rvert\leq10^{14}\rho$ at both), we get
$\lambda\lvert w(A')-w(A)\rvert\leq10^{53}(\Delta+(\lambda+\rho)^2+\lambda\rho)
\leq10^{180}\Delta$ by \eqref{eq:band-arithmetic}.

The other five endpoints are treated in the same way.  The lower endpoint of
the left lid is the mirror image under the reflection in the vertical axis.
The other four lie at the upper corners $(\pm X,3)$.  For the upper endpoint
$B'$ of the right lid, the chain runs from $B'$ to a hull vertex $W_0$ of $E$
within $24\rho$ of the corner $(X,3)$, found as in the localization above from
the two outward unit normals there, whose determinant has absolute value one;
the overhang lies past $U=1$, $L_F$ is the extension of the target's last affine
piece on the lid, and the argument applies verbatim with $U$ replaced by
$1-U$ and $w$ by $-w$.  The endpoints of the top lid and the upper endpoint of
the left lid are treated in the same way in their charts.  This gives the six
endpoint bounds in this band.

\emph{The band $\rho<10^{-20}\lambda$.}  We first bound the chain of hull
edges of $E$ between the two long gaps at an upper corner.

\begin{lemma}[Local tent price]
\label{lem:tent-price}
Let $AB$ be a lid of $C'$ with $\dt AB_P>0$, $\gamma'=\lambda'/(1+R')$,
$\beta'=R'/(1+R')$ and notch $Q'=\gamma'P+\beta'(A+B)$, and let
$\mathcal T_{AB}=\{(1-s)Z+sP:Z\in[A,B],\ 0\leq s\leq\gamma'\}$.  If every
segment of $\mathcal T_{AB}$ parallel to $AB$ meets $G$ in an interval, then
\[
  \area{(G\triangle E)\cap\mathcal T_{AB}}\geq\frac{R'}{1+2R'}
  \area{\conv\{A,Q',B\}} .
\]
The layers of distinct lids have disjoint interiors.
\end{lemma}

\begin{proof}
In the coordinates $Z=P+\alpha(A-P)+\nu(B-P)$, of Jacobian $\dt AB_P$, the tips
are $(1,0),(0,1)$ and the notch is $(\beta',\beta')$.  In the sector, $E$ is the
union of its two triangles from $P$, so on the section $\alpha+\nu=1-s$,
$0<s<\gamma'$, it is $[0,L_s]\cup[1-s-L_s,1-s]$ in the variable $\alpha$, with
$L_s=\beta's/\gamma'$ and gap $G_s=1-s/\gamma'$.  An interval misses one of
the two end intervals or contains the gap, so its symmetric difference with
$E$'s section is at least $\min(L_s,G_s)$.  Integrating,
$\dt AB_P\gamma'\int_0^1\min(\beta'u,1-u)\,du=\dt AB_P\gamma'\frac{\beta'}{2(1+\beta')}$,
and $\frac{\beta'}{1+\beta'}=\frac{R'}{1+2R'}$, while the missing triangle has
area $\frac12\gamma'\dt AB_P$.
\end{proof}

Let $B'$ be the last hull vertex of the long gap on the right lid and $A''$
the first hull vertex of the long gap on the top lid, and let $\mathcal C$ be
the chain of hull edges of $E$ from $B'$ to $A''$.  Write $d_x=X-x$,
$d_y=3-y$ and $V=(X,3)$.

\emph{Every point of $\mathcal C$ satisfies $-\rho\leq d_x,d_y\leq0.31$.}  A
maximizer $W$ of $x+y$ over the hull vertices of $E$ has both deficits at most
$3\rho$.  In the charts of the right and top lids, both increasing with the
angular order about $O$, $W$ lies on or after $B'$ and on or before $A''$,
since the long gaps have no internal hull vertex.  The radial hull graph in a
chart is the maximum over unit normals $n$ of $(n_\ell+n_w(U-\beta)/\alpha)/
h_{C'-O}(n)$, so the hull graphs of $E$ and $G$ differ by at most $10^6\rho$
there, which gives $\lvert x(v)-X\rvert\leq10^{14}\rho$ from $B'$ to $W$ and
$\lvert y(v)-3\rvert\leq10^{14}\rho$ from $W$ to $A''$; the chart abscissae
($\geq0.85$, resp.\ $\leq0.15$) then give $d_y\leq0.15(3-Y)+10^{16}\rho$ and
$d_x\leq0.3X+10^{16}\rho$.

\emph{Every edge $AB$ of $\mathcal C$ has notch altitude
$\gamma'(h_{C'}(n)-\inner nP)\geq\lambda/10$}, $n$ its outer normal.  Indeed,
\eqref{eq:lid-fits} and \eqref{eq:height-bounds} give
$0.165\lambda\leq\gamma'(X-P_x)\leq1.01\lambda$ and
$0.5\lambda\leq\gamma'(3-P_y)\leq3.01\lambda$.  With $M=n_x^-+n_y^-$, the
square $V+[-1,0]^2\subseteq C$ gives $h_{C'}(n)\geq\inner nV+M-\rho$, while
$h_{C'}(n)=\inner nA\leq\inner nV+0.31M+\sqrt2\rho$; so $M\leq4\rho$, and
$\gamma'\inner n{V-P}\geq0.165\lambda(1-M)-3.01\lambda M$, while
$\gamma'(h_{C'}(n)-\inner nV)\geq-\gamma'\rho$.

The layers of the edges of $\mathcal C$ extend at most
$\gamma'\operatorname{diam}C'\leq1000\lambda$ from them, so they lie in
$\mathcal B$, where $G$ is convex by \eqref{eq:corner-box}.  As $R'\geq\frac12$,
\Cref{lem:tent-price} gives
\begin{equation}
  \Delta\geq\frac\lambda{80}\operatorname{length}(\mathcal C).
  \label{eq:needle-chain}
\end{equation}
The lid fits \eqref{eq:lid-fits} on the right and top lids read
$\lvert d_x(B')-m_xd_y(B')\rvert\leq10^{25}\Delta$ and $\lvert
d_y(A'')-m_yd_x(A'')\rvert\leq10^{25}\Delta$.  With
$M'=\max(\lvert d_y(B')\rvert,\lvert d_x(A'')\rvert)$, the coordinate
separations of $B'$ and $A''$ are at most $\operatorname{length}(\mathcal C)$,
so $M'\leq\operatorname{length}(\mathcal C)+2\lambda M'+10^{25}\Delta$, hence
$M'\leq10^{27}\Delta/\lambda$ by \eqref{eq:needle-chain}, and
$\lvert d_x(B')\rvert+\lvert d_y(A'')\rvert\leq10^{28}\Delta$.  The upper left
corner is symmetric.

At the lower right corner $A=(X,Y)$, let $W_A$ be a hull vertex of $E$ within
$10^5\rho$ of $A$, and $A'$ the first vertex of the long right gap.  The
vertices from $W_A$ to $A'$ lie in the strip $\lvert x-X\rvert\leq10^{14}\rho$.
If $A'\neq W_A$, let $Z$ be the predecessor of $A'$; its other neighbour $B'$ is
in the strip as well and $y(B')-y(Z)>\frac12$.  The wall at $A'$ with these
neighbours reads $\inner n{A'-Z}\geq\lambda'\inner n{A'-P}$ for
$n=(1,-s_c)$, $s_c=(x(B')-x(Z))/(y(B')-y(Z))$, $\lvert s_c\rvert\leq
4\cdot10^{14}\rho$; the left side is at most $10^{16}\rho$ and the right side at
least $0.165\lambda-10^{16}\rho$, which is impossible.  So $A'=W_A$.  For an
arbitrary preceding hull vertex $W$, the incoming notch $Q'$ satisfies
\[
  x(A')-x(Q')=\frac{\lambda'}{1+R'}(x(A')-P_x)+\frac{R'}{1+R'}(x(A')-x(W))
  \geq\lambda/20 .
\]
In the chart $U=x/(2-y)$ the first $\lambda/40$ of this leg has projected
length at least $\lambda/2000$, by the disk $B(O,1/10)$, and it shares with the
target's last arc panel a fit interval of length $\lambda/10^4$.  The fits give
$\lvert y(A')-Y-m_{\rm in}(x(A')-X)\rvert\leq10^{25}\Delta/\lambda$ with
$\lvert m_{\rm in}\rvert\leq2$, and \eqref{eq:lid-fits} gives $\lvert
x(A')-X\rvert\leq10\lambda\lvert y(A')-Y\rvert+10^{25}\Delta$; hence $\lvert
x(A')-X\rvert\leq10^{28}\Delta$.  The lower left corner is symmetric.  So in
this band all six normal errors are at most $10^{28}\Delta$, and the argument
after the statement gives $\lvert R'-R\rvert+\lambda\lvert P\rvert\leq
10^{35}\Delta$.  This proves \Cref{lem:linear-accuracy}.
\end{proof}

\subsection{The arc tips and the multiplier test}
\label{sec:arc-tips}

\emph{Matching the arc tips.}  We work first on the right arc.  On the left
we reflect the entire configuration in the vertical axis and reverse its
boundary order; the same estimates then hold with the horizontal centre
coordinate replaced by $-P_x$.

Use the chart
\[
  U=x/(2-y),\qquad V=1/(2-y),\qquad s=\lambda H .
\]
Write $U_j=U(A_j)$, $V_j=V(A_j)$, and on the target put
\[
  l_j=x_{j+1}-x_j,\qquad u_j=(y_{j+1}-y_j)/l_j,\qquad
  D_b=(H-b)\sin\theta/(N\theta).
\]
The bounds on $D_b$ and $l_j$ were proved in \Cref{lem:corner-target}.  The
chart and integral arguments of \eqref{eq:chart-L1} apply with $\ell=2-y$,
$w=x$, $\alpha=1$, $\beta=0$, on $-0.1\leq U\leq1.1$.  Indeed the same guard
disk gives $1/100<\ell<10$ on the boundary graphs, and the Jacobian is
$\ell^{-3}$.  In particular the integral error on any subinterval is at most
$10^8\Delta$.  The graphs have slopes bounded by $25$, and the comparator hull
graph $h_E$ is convex.  By \Cref{lem:linear-accuracy} and
\eqref{eq:Delta-small},
\begin{equation}
  \lvert P\rvert\leq10^{192}\Delta/\lambda\leq H^2,\qquad
  \lambda/2\leq\lambda'\leq2\lambda .
  \label{eq:arc-prelim}
\end{equation}

\emph{Target leg lengths and slope jumps.}  On the target arc the two
coordinates of every directed leg increment are between $0.48H$ and $0.51H$,
by the vectors $v_j$ in the proof of \Cref{lem:corner-target}.  For an
increment $(d_x,d_y)$ from $(x,y)$ to $(x+d_x,y+d_y)$ the abscissa difference
is
\[
  \frac{d_x+U(x,y)\,d_y}{2-y-d_y}.
\]
Here $0\leq U(x,y)\leq1.01$ and $1\leq2-y-d_y\leq2$.  Consequently each target
leg has projected length in $[H/5,2H]$, and consecutive target tips have
abscissa difference in $[H/5,5H]$.

Write $Q_j$ for the target notch on $A_jA_{j+1}$.  The recursion gives, for
$1\leq i<N$,
\[
  \begin{split}
    Q_i-A_i&=-\lambda(A_i-P_b)+\frac R{2(1+R)}(A_{i+1}-A_{i-1}),\\
    Q_{i-1}-A_i&=-\lambda(A_i-P_b)-\frac R{2(1+R)}(A_{i+1}-A_{i-1}).
  \end{split}
\]
Hence the determinant in this displayed order is $2\lambda RD_b/(1+R)$; this is
also the determinant of the directed incoming and outgoing boundary edges at
$A_i$.  At a notch the directed determinant is $-\lambda D_b/(1+R)$.  In either
case the absolute value is in $[0.1\lambda H^2,10\lambda H^2]$.

For three points with positive $\ell$, the oriented triangle determinant in
this chart is the original one divided by the product of the three
$\ell$-coordinates.  This follows by multiplying the rows $(U,V,1)$ by $\ell$
and using $(\ell U,\ell V,\ell)=(x,1,2-y)$.  The change of the graph slope at
the middle point is that chart determinant divided by the product of the two
abscissa increments.  On the arc, $1\leq\ell\leq2$.  It follows that every tip
is a convex kink with slope jump at least
\[
  \frac{0.1\lambda H^2}{8(2H)^2}>10^{-6}\lambda ,
\]
and every change of slope, at a tip or at a notch, has absolute value at most
$10\lambda H^2/(H/5)^2\leq10^3\lambda$.

\emph{Reference lines and windows.}  Let $m_i$ be the slope of the line
$A_{i-1}A_{i+1}$, and let $d_i=m_ix_i-y_i$.  The line through $A_i$ in this
direction has equation $y=m_ix-d_i$; write
\[
  L_i(U)=\frac{1+m_iU}{2+d_i}
\]
for its image in the chart.  Taking the determinant of $A_i-P_b$ with
$A_{i+1}-A_{i-1}$ we obtain
\begin{equation}
  d_i=b+\frac{2D_b}{l_{i-1}+l_i},\qquad 0.8H\leq d_i\leq1.3H,\qquad
  0.8\leq m_i\leq1.3 .
  \label{eq:ref-line}
\end{equation}
The slopes of consecutive target lids differ by
$2\lambda D_b/(l_{i-1}l_i)\leq3\lambda$.  The slope of a leg differs from that
of its lid by at most $4\lambda$: divide the missing triangle determinant
$\lambda D_b/(1+R)$ by the horizontal increments of the leg and of the lid.
The neighbour-chord slope lies between the two incident lid slopes.  Thus the
slope of either incident leg at $A_i$ differs from $m_i$ by at most $7\lambda$.
The chart slope of a line of slope $m$ through $A_i$ is $m/(2-y_i+mx_i)$; its
derivative in $m$ has absolute value at most $2$ for the positive slopes
under consideration.  Hence each incident chart slope differs from that of
$L_i$ by at most $20\lambda$.

For interior indices we use the following windows, clipped at the ends of
the target arc:
\[
  \begin{split}
    I_i^0&=[U_i-100H,\,U_i+100H]\cap[U_0,\,U_N],\\
    I_i^1&=[U_i-40H,\,U_i+40H]\cap[U_0+0.04H,\,U_N-0.04H],\\
    I_i^2&=[U_i-20H,\,U_i+20H]\cap[U_0+0.08H,\,U_N-0.08H].
  \end{split}
\]
Each window has a margin of at least $0.04H$ on both sides inside the
preceding one.  They are nonempty, since $1\leq i<N$ and the tip abscissa
increments are at least $H/5$.  A one-sided interval of length $100H$ along
the target arc contains at most $501$ changes of graph slope, by the
leg-length bound.  Starting from the two incident slopes at $A_i$, the
difference from the reference slope is therefore at most
$20\lambda+501\cdot10^3\lambda<10^6\lambda$ on $I_i^0$.  Integration from $U_i$,
where the reference line and the target agree, gives
\begin{equation}
  \lvert G_F-L_i\rvert\leq10^{13}s\qquad\text{on }I_i^0 .
  \label{eq:target-window}
\end{equation}

\emph{An envelope estimate at the notch scale.}  We claim
\begin{equation}
  \lvert h_E-L_i\rvert\leq B_4s\quad\text{on }I_i^1,\qquad
  \bigl\lvert\operatorname{slope}(h_E)-\operatorname{slope}(L_i)\bigr\rvert
  \leq B_5\lambda\quad\text{on }I_i^2 .
  \label{eq:envelope}
\end{equation}
For the upper bound take samples of $G_E$ in the two end intervals of length
$0.01H$ of $I_i^0$.  At each we can arrange
$\lvert G_E-G_F\rvert\leq10^{10}\Delta/H\leq10^{10}B_{30}^{-1}s$, by
\eqref{eq:chart-L1}.  Thus $h_E-L_i\leq2\cdot10^{13}s$ at these two points, and,
by convexity, on the whole interval between them, in particular on $I_i^1$.

Suppose next that $h_E(U_*)-L_i(U_*)<-B_4s$ at some $U_*\in I_i^1$.  The
right-hand upper sample just chosen is at least $0.03H$ to its right.  By
convexity, throughout $[U_*,U_*+0.01H]$,
\[
  h_E-L_i\leq-B_4s/2 ,
\]
since the interpolation fraction is at most $1/3$.  Let $\mathcal P$ be the
set in the plane whose image is the strip
\[
  U_*\leq U\leq U_*+0.01H,\qquad -B_4s/2\leq V-L_i(U)\leq-B_4s/3 .
\]
This strip lies above the hull graph in the chart, so
$\mathcal P\subseteq C'$.  It lies in $\frac14\leq V\leq2$, by
\eqref{eq:ref-line}, the window bounds, and $B_4s\leq B_4H^3/50<10^{-6}$.  On
this strip the inverse Jacobian is $1/V^3\geq1/8$, giving
\[
  \area{\mathcal P}\geq B_4Hs/4800 .
\]

For $Z=(x,y)\in\mathcal P$ let $Z'=P+R'(Z-P)$, which lies in $E$ by
\eqref{eq:fan-facts}.  Write $\ell=2-y$ and $\ell'=2-y'$.  Then
$\ell'=R'\ell+\lambda'(2-P_y)$, $\frac12\leq\ell\leq4$ and $\ell'\geq0.4$.  We
have
\[
  \lvert U(Z')-U(Z)\rvert
  =\lambda'\frac{\lvert P_x-U(Z)(2-P_y)\rvert}{\ell'}\leq100\lambda<0.01H .
\]
Thus $U(Z')$ remains in $I_i^0$.  The residual from the reference line has
the affine numerator
\[
  V(Z)-L_i(U(Z))=\frac{d_i+y-m_ix}{(2+d_i)(2-y)}.
\]
The numerator divided by $2+d_i$, evaluated at $P$, has absolute value at
most $2H$ by \eqref{eq:arc-prelim} and \eqref{eq:ref-line}.  Consequently
\[
  V(Z')-L_i(U(Z'))
  =\frac{R'\ell}{\ell'}\bigl(V(Z)-L_i(U(Z))\bigr)
  +\frac{\lambda'}{\ell'}\,\frac{d_i+P_y-m_iP_x}{2+d_i}.
\]
The first coefficient is at least $\frac12$ and the last term has absolute
value at most $20s$.  Hence the new residual is at most $-B_4s/8$, strictly
below the target graph by \eqref{eq:target-window}.  The contracted strip is
therefore contained in $E\setminus G$, of area at least
\[
  (R')^2\area{\mathcal P}\geq B_4Hs/19200>\Delta ,
\]
contrary to \eqref{eq:Delta-small}.  This proves the lower envelope bound.
Finally, on $I_i^2$ the two secants of $h_E-L_i$ to points at distance $0.04H$
on either side bound all its slopes between them, by convexity.  Their
absolute values are at most $2B_4s/(0.04H)\leq B_5\lambda$, which proves
\eqref{eq:envelope}.

\emph{Existence of matched tips.}  Set
\[
  \eta=B_8^{-1}H,\qquad g_0=B_7^{-1}H .
\]
The window of radius $\eta$ about $U_i$ lies inside the arc, since tip gaps
are at least $H/5>\eta$ (for $i=1$, $U_1-U_0\geq H/5$), and it contains no
target notch, by the lower bound on projected leg lengths.  It must contain a
hull vertex of $E$ in its interior.  Otherwise the comparator graph on this
interval is concave (a portion of one fan gap), whereas the target graph has
a convex kink of slope jump at least $10^{-6}\lambda$.  The second-difference
test gives
\[
  \int_{U_i-\eta}^{U_i+\eta}\lvert G_E-G_F\rvert\,dU\geq10^{-8}\lambda\eta^2
  >10^8\Delta ,
\]
since $B_{30}>10^{16}B_8^2$.  For this test one integrates the second
differences with step $\eta/2$ over the interval of radius $\eta/8$: the
target second difference is at least $3\cdot10^{-6}\lambda\eta/8$ there and the
comparator second difference is nonpositive.  The three error integrals are
bounded by four times the integral over the original window.  This gives the
contradiction, and the existence assertion for all $1\leq i<N$, before any
use of uniqueness.

\emph{Separation and uniqueness.}  Consider three consecutive comparator hull
vertices $Z_-,Z_*,Z_+$ in increasing chart abscissa, all lying over $I_i^2$.
Write the chart chord of $Z_-,Z_+$ as $V=p_cU+q_c$.  By \eqref{eq:envelope},
\[
  \Bigl\lvert p_c-\frac{m_i}{2+d_i}\Bigr\rvert\leq B_5\lambda,\qquad
  \Bigl\lvert q_c-\frac1{2+d_i}\Bigr\rvert\leq B_4s+2B_5\lambda\leq3B_5\lambda .
\]
In the plane the chord has equation $\inner nZ=1-2q_c$ with $n=(p_c,-q_c)$,
$0.3\leq\lvert n\rvert\leq2$.  Its outer side at $Z_*$ is the side of increasing
$\inner nZ$, since the convex hull graph lies below its chord.  Its height
above $P$ in this unnormalized functional is
\[
  (1-2q_c)-\inner nP\geq\frac{d_i}{2+d_i}-6B_5\lambda-2H^2\geq H/4 .
\]
Here $B_5\lambda\leq B_5H^2/50$ and $N\geq B_{35}$.  In particular the
unit-normal height is at least $H/8$.

By the wall of $E$ at $Z_*$,
\[
  \inner n{Z_*-Z_-}\geq\lambda'\inner n{Z_*-P}\geq\lambda H/8 .
\]
Writing $U_*=U(Z_*)$, this quantity is $(2-y_*)\bigl(p_cU_*+q_c-h_E(U_*)\bigr)$.
Since $2-y_*\leq4$, the chart ear height is at least $\lambda H/32$.  On the
other hand, by \eqref{eq:envelope}, it is at most
\[
  2B_5\lambda\min\bigl\{U_*-U(Z_-),\,U(Z_+)-U_*\bigr\}.
\]
Thus each of these two abscissa gaps is at least $H/(64B_5)>g_0$.

We now apply this estimate, with care at the end indices.  At the tip under
consideration select $j=i+1$ if $i\leq N-2$, and $j=i-1$ if $i=N-1$.  The
window of radius $\eta$ about $U_j$ is inside $I_i^2$, since the target tip
gaps lie between $H/5$ and $5H$ (so that $U_{i+1}+\eta\leq U_i+20H$, and
symmetrically) and by the clipping margins; its distance from $U_i$ is greater
than $H/10$.  Suppose two comparator hull vertices have abscissae within
$2g_0$ of $U_i$ and distance less than $g_0$ from one another.  Take a
consecutive such pair between them.  If $j=i+1$, the right member has a
successor at or before a hull vertex already found in the window about
$U_j$.  The pair and this successor are all in $I_i^2$, and the ear bound at
the right member contradicts the short gap.  If $j=i-1$, use the left member
and its predecessor in the same way.  Thus the hull vertex in the window of
radius $\eta$ about $U_i$ is unique; we denote it by $A_i'=(x_i',y_i')$ and call
it the \emph{matched} tip.  There is no other comparator hull vertex at chart
abscissa distance less than $g_0$ from it.

Both incident hull edges at $A_i'$ have length at least $g_0/100$.  Indeed a
point within that distance of $A_i'$ still lies in the chart with $\ell>0.4$,
by \eqref{eq:envelope} and \eqref{eq:ref-line}, and its chart abscissa differs
by less than $g_0$, by the formula for $x/(2-y)$; a closer hull neighbour
would contradict the separation just proved.  The notch of $E$ on an
incident lid from $A_i'$ to another tip $W$ satisfies
\[
  Q'-A_i'=\frac{R'}{1+R'}(W-A_i')+\frac{\lambda'}{1+R'}(P-A_i').
\]
Hence its incident leg has length at least
$0.4g_0/100-10\lambda'\geq g_0/1000$, by \eqref{eq:arc-prelim}.  The same
segment is available if a collinear subdivision is suppressed.  On the initial
length $g_0/1000$ of this leg we have $2-y\leq4$.  For a unit-speed
parametrization $Z$ of the leg,
\[
  \Bigl\lvert\frac{dU}{ds_{\rm arc}}\Bigr\rvert
  =\frac{\lvert\dt{Z-O}{\dot Z}\rvert}{(2-y)^2}\geq\frac1{160},
\]
because the line supports the guard disk $B(O,1/10)$ on its inner side.  Thus
both incident projected legs extend by at least $g_0/160000>5\eta$.  This
argument covers the first and last interior target tips as well; it does not
require the comparator's next vertex beyond an end of the arc to lie on that
arc.

\emph{The two displacement estimates.}  Let $\Delta_i$ be the absolute
integral graph error on $[U_i-4\eta,U_i+4\eta]$, and let
$M_i=\Delta_i/(\lambda H^2)$.  These intervals are disjoint within each arc, by
the lower bound on tip gaps.  Applying \eqref{eq:chart-L1} to each chart gives,
over both arcs,
\[
  \sum_iM_i\leq\frac{2\cdot10^8\Delta}{\lambda H^2}\leq\frac{10^9\Delta}{\lambda H^2}.
\]
The two intervals $[U_i-3\eta,U_i-2\eta]$ and $[U_i+2\eta,U_i+3\eta]$ are fit
intervals for the two corresponding legs of $E$ and $G$: the matched vertex
has abscissa $U_i'$ within $\eta$ of $U_i$, and the two projected comparator
legs have the lengths just proved.  By \eqref{eq:affine-l1}, an affine
difference on either interval has endpoint values bounded by $4\Delta_i/\eta$ and slope bounded in absolute
value by $8\Delta_i/\eta^2$.  Extrapolating to $U_i'$ costs at most
$40\Delta_i/\eta$ in ordinate for each line.

At $U_i'$ the two fitted comparator lines agree, whereas the two target lines
have slope separation at least $10^{-6}\lambda$ and intersect at $U_i$.
Consequently
\[
  \lvert U_i'-U_i\rvert\leq\frac{10^8\Delta_i}{\eta\lambda},\qquad
  \lvert V_i'-V_i\rvert\leq\frac{3\cdot10^9\Delta_i}{\eta\lambda},
\]
the second estimate using the target slope bound $25$.  As $x=U/V$,
$V_i,V_i'\geq\frac14$ and $\lvert U_i\rvert\leq1.1$, this gives
\[
  \lvert x_i'-x_i\rvert\leq\frac{10^{11}\Delta_i}{\eta\lambda}.
\]
For the normal estimate let $m$ be the slope of the outgoing target leg and
$d=mx_i-y_i$.  The residual from its projected line is
$(d+y-mx)/((2+d)(2-y))$.  At $A_i'$ this residual has absolute value at most
$40\Delta_i/\eta$, by the fit.  Since $2+d\leq5$ and $2-y_i'\leq4$, it follows
that
\[
  \bigl\lvert(y_i'-y_i)-m(x_i'-x_i)\bigr\rvert\leq800\Delta_i/\eta .
\]
We have $\lvert m-u_i\rvert\leq4\lambda$.  Combining these estimates and
substituting $\eta=H/B_8$ proves, for the displacement
$(\delta x_i,\delta y_i)=(x_i'-x_i,y_i'-y_i)$,
\begin{equation}
  \lvert\delta x_i\rvert\leq B_{11}HM_i,\qquad
  \lvert\delta y_i-u_i\delta x_i\rvert\leq B_{11}\lambda HM_i,\qquad
  u_i=\frac{y_{i+1}-y_i}{x_{i+1}-x_i} ;
  \label{eq:tip-errors}
\end{equation}
indeed the coefficients obtained are at most $10^{11}B_8$ and $10^{12}B_8$,
respectively.

Further comparator hull vertices between the matched tips are permitted.  We
keep the centre and the matched tips.  Each retained tip's certificate is an
inequality against all other tips and the centre, so it still holds after the
other tips are removed (\Cref{lem:certificates}(a)).  For the triples used
below, the determinants of the two consecutive sectors about $P$ are positive,
as also follows from the length and height estimates below.  If such a triple
violated the wall, the contracted middle tip would be a strict convex
combination of its two matched neighbours and $P$, contrary to its
certificate.  Thus the wall inequalities hold for the matched triples,
without requiring the comparator to have exactly the matched list of
vertices.

\emph{The bottom pin.}  We first prove
\begin{equation}
  P_y\geq-10^4\Delta/H .
  \label{eq:pin}
\end{equation}
The two rectangles of height $H/10$ and width $H/4$ about the abscissae
$\pm H/2$, immediately above the bottom lid, are in $G$.  Indeed they are
contained in the triangle of that lid with $O=(0,2)$, since $O$ is a guard.
By \eqref{eq:Delta-small}, $8\Delta/H<H/10$.  There are points $Z^-,Z^+$ of $E$ in
those rectangles at heights at most $8\Delta/H$: otherwise a rectangle of area
$2\Delta$ would be missed.  If $\Delta=0$ one can instead take points on the
lid, since two closed polygonal regions at area distance zero, both closures
of their interiors, agree as sets.

By \Cref{lem:linear-accuracy} we have $\lvert P\rvert\leq10^{192}\Delta/\lambda\leq
H^2$, so the abscissae of $Z^-,Z^+$ straddle $P_x$.  If $-P_y>32\Delta/H$, the
two points $P+(R'/2)(Z^\pm-P)$ have negative ordinate, since $R'\leq1$.  The
triangle on these two points and $P$ lies in $E$, by the contraction
inclusion \eqref{eq:fan-facts}.  It lies below the bottom line, and its area is
at least
\[
  \frac{(R'/2)^2}2\Bigl(\bigl(x(Z^+)-P_x\bigr)\bigl(y(Z^-)-P_y\bigr)
  +\bigl(P_x-x(Z^-)\bigr)\bigl(y(Z^+)-P_y\bigr)\Bigr)\geq\frac{H(-P_y)}{1000}.
\]
Here $R'\geq1/2$, the two sample heights are nonnegative, and
$x(Z^+)-x(Z^-)\geq3H/4$.  This area is at most $\Delta$.  Together with the
other case $-P_y\leq32\Delta/H$ this proves \eqref{eq:pin}.

\emph{The multiplier test.}  Index the left arc after reflecting in the
vertical axis, so that its unprimed coordinates are the same as on the right.
Write $\epsilon=1$ on the right and $\epsilon=-1$ on the reflected left; the
comparator centre in these coordinates is $(\epsilon P_x,P_y)$.  We suppress
the side index on the primed coordinates and on $M_i$.  Sums indicated over
both sides include each of these two sets of indices.

On either target arc put
\[
  l_i=x_{i+1}-x_i,\qquad u_i=\frac{y_{i+1}-y_i}{l_i},\qquad h_i=x_iu_i-y_i-b .
\]
Then $\dt{A_i}{A_{i+1}}_{P_b}=l_ih_i=D_b$.  The increment and determinant
estimates of \Cref{lem:corner-target} imply $H/2\leq l_i,h_i\leq2H$ and
$\lvert u_i\rvert\leq2$.  The first-coordinate recursion gives
\[
  l_i-l_{i-1}=-2\lambda x_i,\qquad\lvert l_i-l_{i-1}\rvert\leq3\lambda .
\]
Using $h_i=D_b/l_i$, $l_i\geq0.9H$ and $D_b\leq1.1H^2$ we get
$\lvert h_i-h_{i-1}\rvert\leq5\lambda$.  The ear double area at $A_i$ is
$l_{i-1}l_i(u_i-u_{i-1})$, and the tight wall gives it the value
$\lambda(l_{i-1}h_{i-1}+l_ih_i)$, by \Cref{lem:turns}(b) with $E_i=0$.  Thus
\begin{equation}
  \begin{gathered}
    \tfrac H2\leq l_i,h_i\leq2H,\qquad
    \lvert l_{i+1}-l_i\rvert+\lvert h_{i+1}-h_i\rvert\leq100H^2,\\
    u_i-u_{i-1}=\lambda\Bigl(\frac{h_{i-1}}{l_i}+\frac{h_i}{l_{i-1}}\Bigr).
  \end{gathered}
  \label{eq:tight-wall}
\end{equation}
In particular $\lvert u_{i+1}-u_i\rvert\leq8\lambda$ whenever the indicated
indices occur.

On the matched tips put
\[
  l_i'=x_{i+1}'-x_i',\qquad u_i'=\frac{y_{i+1}'-y_i'}{l_i'},\qquad
  h_i'=(x_i'-\epsilon P_x)u_i'-y_i'+P_y .
\]
Write $\delta l_i=l_i'-l_i$, $\delta u_i=u_i'-u_i$, and put $T_i=M_i+M_{i+1}$.  Let
$M$ be the sum of the $M_i$ over both arcs.  We shall use
\begin{equation}
  M\leq\frac{10^9\Delta}{\lambda H^2}\leq\frac{10^9}{B_{30}},\qquad
  \sum_{\text{both arcs},\,i}T_i\leq2M,\qquad
  \lvert R'-R\rvert+\lambda\lvert P\rvert\leq10^{192}\Delta ;
  \label{eq:mult-prelim}
\end{equation}
the middle bound holds because each $M_i$ appears in two of the $T$'s.  The
last bound gives $\lambda/2\leq\lambda'\leq2\lambda$, and $\lvert P\rvert\leq H^2$ by
\eqref{eq:Delta-small}.  All the sums below use only the middle part of each
arc: the nonzero weights, and every index within distance three of their
support, lie between $N/5$ and $4N/5$, where the matched tips exist.

First,
\[
  \lvert\delta l_i\rvert\leq B_{11}HT_i\leq B_{12}HT_i,\qquad H/3\leq l_i'\leq3H,
\]
the latter because $B_{12}10^9/B_{30}<1/10$.  The slope error satisfies the
exact identity
\[
  l_i'\,\delta u_i=(\delta y_{i+1}-u_i\delta x_{i+1})-(\delta y_i-u_i\delta x_i).
\]
Replace $u_i$ in the first parenthesis by $u_{i+1}$, and use
\eqref{eq:tip-errors} and $\lvert u_{i+1}-u_i\rvert\leq8\lambda$.  The resulting
right side has absolute value at most $9B_{11}\lambda HT_i$.  Consequently
\[
  \lvert\delta u_i\rvert\leq B_{12}\lambda T_i .
\]
Finally expand
\begin{equation}
  \begin{split}
    h_i'&=h_i+c_i^\epsilon+\zeta_i,\qquad c_i^\epsilon=b+P_y-\epsilon P_xu_i,\\
    \zeta_i&=u_i\delta x_i-\delta y_i+(x_i'-\epsilon P_x)\,\delta u_i .
  \end{split}
  \label{eq:height-expansion}
\end{equation}
Since $\lvert x_i'-\epsilon P_x\rvert\leq3$,
\[
  \lvert\zeta_i\rvert\leq B_{13}\lambda T_i .
\]
These estimates also give $h_i'\geq H/3$: the centre contribution has
magnitude at most $b+3H^2$, and the last error is at most
$10^9B_{13}\lambda/B_{30}$.  Thus the matched sector determinants $l_i'h_i'$ are
positive.  As explained after \eqref{eq:tip-errors}, the certificates at the
matched tips imply their wall inequalities, even if intervening comparator
tips were omitted.  The ear double area is $l_{i-1}'l_i'(u_i'-u_{i-1}')$, so the
wall is
\begin{equation}
  u_i'-u_{i-1}'\geq\lambda'\Bigl(\frac{h_{i-1}'}{l_i'}+\frac{h_i'}{l_{i-1}'}\Bigr).
  \label{eq:comparator-wall}
\end{equation}

Let $\varphi_i=\varphi(i/N)$, with $\varphi(s)=4096(s-\frac14)^3(\frac34-s)^3$ on
$[\frac14,\frac34]$ and $\varphi=0$ elsewhere.  On this interval
$\varphi=(16(s-\frac14)(\frac34-s))^3$, so $0\leq\varphi\leq1$ and
$\lvert\varphi'\rvert\leq24$, including the one-sided derivatives at the
endpoints.  On $[\frac38,\frac58]$ we have $\varphi\geq27/64$, whence
\begin{equation}
  N/200\leq\sum_i\varphi_i\leq N,\qquad\lvert\varphi_{i+1}-\varphi_i\rvert\leq10^5H .
  \label{eq:weights}
\end{equation}
Extend the list of weights by zero.  The sums involving weight differences
below have no boundary terms, because of the support of this list.

\emph{First summation by parts.}  Subtract the weighted sum of
\eqref{eq:tight-wall} from the weighted sum of \eqref{eq:comparator-wall}, and
sum the resulting inequality over the two sides.  On the left let
\[
  \mathcal L=\sum_{\epsilon,i}\varphi_i(\delta u_i-\delta u_{i-1}).
\]
Then
\begin{equation}
  \lvert\mathcal L\rvert
  =\Bigl\lvert\sum_{\epsilon,i}(\varphi_i-\varphi_{i+1})\,\delta u_i\Bigr\rvert
  \leq10^5HB_{12}\lambda\sum_{\epsilon,i}T_i
  \leq2\cdot10^5B_{12}\lambda HM\leq B_{14}\lambda HM .
  \label{eq:sbp-first}
\end{equation}

\emph{Splitting the right side.}  Use \eqref{eq:height-expansion}, and first
replace the coefficient $\lambda'$ by $\lambda$ in the terms containing the old
heights $h_i$ only.  The absolute error is bounded by
\begin{equation}
  \lvert\lambda'-\lambda\rvert\sum_{\epsilon,i}\varphi_i
  \Bigl(\frac{h_{i-1}}{l_i'}+\frac{h_i}{l_{i-1}'}\Bigr)
  \leq24\cdot10^{192}\Delta/H\leq B_{14}\Delta/H .
  \label{eq:lambda-swap}
\end{equation}
Here each ratio is at most $6$ and the weight sum is at most $N$ per side.
The terms involving $\zeta_i$ have absolute sum at most
\begin{equation}
  \lambda'\,\frac3H\,B_{13}\lambda\sum_{\epsilon,i}\varphi_i(T_{i-1}+T_i)
  \leq24B_{13}\lambda^2M/H\leq B_{14}\lambda^2M/H .
  \label{eq:zeta-terms}
\end{equation}
For the centre terms, keep the coefficient $\lambda'$ but replace each primed
denominator by the old denominator.  We have
\[
  \lambda'\lvert c_i^\epsilon\rvert\leq2t+6\cdot10^{192}\Delta,\qquad
  \Bigl\lvert\frac1{l_i'}-\frac1{l_i}\Bigr\rvert\leq\frac{6B_{12}}HT_i .
\]
The replacement therefore costs at most
\begin{equation}
  \frac{24B_{12}}H\bigl(2t+6\cdot10^{192}\Delta\bigr)M\leq B_{15}(t+\Delta)M/H .
  \label{eq:denominator-swap}
\end{equation}
Both \eqref{eq:zeta-terms} and \eqref{eq:denominator-swap} are bounded by
$B_{16}\lambda HM$: use $\lambda\leq H^2/50$ for the former, and
$t+\Delta\leq2B_{30}^{-1}\lambda H^2$ for the latter, by \eqref{eq:arc-parameters}
and \eqref{eq:Delta-small}.

\emph{Second summation by parts.}  It remains to bound from below the
contribution of the old heights and the change of the abscissa gaps:
\[
  \mathcal U=\lambda\sum_{\epsilon,i}\varphi_i\Bigl[
  h_{i-1}\Bigl(\frac1{l_i'}-\frac1{l_i}\Bigr)
  +h_i\Bigl(\frac1{l_{i-1}'}-\frac1{l_{i-1}}\Bigr)\Bigr].
\]
For positive $l,l'$,
\[
  \frac1{l'}-\frac1l+\frac{l'-l}{l^2}=\frac{(l'-l)^2}{l^2l'}\geq0 .
\]
The old heights and the weights are nonnegative, so this one-sided estimate
gives
\begin{equation}
  \mathcal U\geq-\lambda\sum_{\epsilon,i}a_i(\delta x_{i+1}-\delta x_i),\qquad
  a_i=\frac{\varphi_ih_{i-1}+\varphi_{i+1}h_{i+1}}{l_i^2}.
  \label{eq:one-sided}
\end{equation}
Put $a_i=0$ when the two weights in its numerator vanish.  All terms with
nonzero $a_i$ or nonzero adjacent differences are supported strictly inside
the matched range.

Write $n_i=\varphi_ih_{i-1}+\varphi_{i+1}h_{i+1}$.  By \eqref{eq:tight-wall} and
\eqref{eq:weights},
\[
  \lvert n_i\rvert\leq4H,\qquad
  \lvert n_i-n_{i-1}\rvert\leq2\bigl(2H\cdot10^5H+100H^2\bigr)\leq5\cdot10^5H^2 .
\]
Moreover
\[
  \Bigl\lvert\frac1{l_i^2}-\frac1{l_{i-1}^2}\Bigr\rvert
  =\frac{\lvert l_i-l_{i-1}\rvert(l_i+l_{i-1})}{l_i^2l_{i-1}^2}
  \leq\frac{100H^2\cdot4H\cdot16}{H^4}=\frac{6400}H .
\]
Thus
\[
  \lvert a_i-a_{i-1}\rvert\leq2\cdot10^6+4\cdot6400<10^9 .
\]
Summing \eqref{eq:one-sided} by parts therefore gives
\begin{equation}
  \mathcal U\geq-\lambda\Bigl\lvert\sum_{\epsilon,i}(a_{i-1}-a_i)\,\delta x_i\Bigr\rvert
  \geq-10^9B_{11}\lambda HM\geq-B_{14}\lambda HM .
  \label{eq:sbp-second}
\end{equation}
This is where the positivity of the old heights is essential.

\emph{The common centre and the pin.}  After the replacement
\eqref{eq:denominator-swap} the centre terms on the two reflected arcs are
\[
  \lambda'\sum_{\epsilon,i}\varphi_i
  \Bigl(\frac{c_{i-1}^\epsilon}{l_i}+\frac{c_i^\epsilon}{l_{i-1}}\Bigr).
\]
Since the unprimed lists are the same on both arcs and the signs $\epsilon$ are
opposite, the terms in $P_x$ cancel exactly.  Using
\eqref{eq:sbp-first}--\eqref{eq:sbp-second} in the weighted wall inequality
gives
\[
  2\lambda'(b+P_y)\,\mathcal W\leq B_{17}\Bigl(\frac\Delta H+\lambda HM\Bigr),
  \qquad
  \mathcal W=\sum_i\varphi_i\Bigl(\frac1{l_i}+\frac1{l_{i-1}}\Bigr).
\]
By \eqref{eq:tight-wall} and \eqref{eq:weights},
\[
  \frac1{200H^2}\leq\mathcal W\leq\frac{10}{H^2}.
\]
The contribution of a negative $P_y$ is bounded by \eqref{eq:pin}:
\[
  2\lambda'\mathcal W(-P_y)_+\leq4\cdot10^5\lambda\Delta/H^3\leq8000\Delta/H .
\]
Also $\lambda HM\leq10^9\Delta/H$, by \eqref{eq:mult-prelim}.  Since
$2\lambda'b\geq\lambda b=t$, we conclude
\[
  \frac t{200H^2}\leq\bigl((1+10^9)B_{17}+8000\bigr)\frac\Delta H .
\]
The constant on the right multiplied by $200$ is smaller than $B_{19}$.
Therefore $\Delta\geq B_{19}^{-1}Nt$, and in particular $\Delta\geq B_{25}^{-1}Nt$.
This proves \Cref{thm:obstruction}, including the case $\Delta>Nt$ which was
set aside at the beginning.

\begin{proof}[Proof of \Cref{thm:obstruction}]
Let $E$ be an equality polygon and $\Delta=\area{G\triangle E}$.  If
$\Delta>Nt$ the bound holds, as $B_{25}>1$.  Otherwise \eqref{eq:Delta-small}
holds.  The localization in \Cref{sec:corner-targets} excludes a convex $E$
and gives the line fits \eqref{eq:lid-fits} and the bounds
\eqref{eq:height-bounds}; \Cref{lem:linear-accuracy} bounds the centre and the
ratio of $E$; and the matching of the arc tips, the bottom pin and the
multiplier test in \Cref{sec:arc-tips} give
$\Delta\geq B_{19}^{-1}Nt\geq B_{25}^{-1}Nt$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:stab}(ii)}
\label{sec:proof-ii}

\begin{proof}[Proof of \Cref{thm:stab}\textup{(ii)}]

\emph{Corner fibres, $a\leq B_{40}^{-2}$.}  Let $e>0$ and put
\[
  q_0=B_{40}^{-1},\quad e_0=\min(e,q_0^3a),\quad
  q=\max\bigl(\sqrt a,(e_0/a)^{1/3}\bigr),\quad N=\lfloor1/(100q)\rfloor,\quad
  t=B_{35}^{-1}e_0 .
\]
Then $q\leq q_0$, $N\geq B_{35}$ and $100q\leq H\leq200q$.  For $R$ in
$[z-10t,z]$ put $\lambda=1-R$, $\theta=\arccos R$ and $b=t/\lambda$.  Then
$\lambda\in[a,2a]$, $\theta\leq3\sqrt a\leq1/(5N)$ and
$b\leq B_{35}^{-1}e_0/a\leq B_{35}^{-1}q^3\leq B_{30}^{-1}H^3$, so
\eqref{eq:arc-parameters} holds.  By \Cref{lem:corner-target}, $f/c$ exceeds
$2z/(1+z)$ at $R=z$ and is smaller at $R=z-10t$, because $2R/(1+R)$ has
derivative at least $\frac12$ and $t(X-H)/(c(1+R))\leq0.31t$; it is continuous
in $R$, so some $R$ gives $f/(2c-f)=z$ exactly, and a dilation gives the
prescribed $f$ and $c$.  The normalized deficit of the target is at most
$10^4t<e$, so its kernel area exceeds the prescribed $k$, and
\Cref{thm:obstruction} gives $d^*(G)/f\geq B_{36}^{-1}e_0/q$.  After the kernel
cut, $d^*(F)/f\geq B_{37}^{-1}e_0/q$.  If $e_0=e$, then $q=Q(a,e)$ and
$\Phi/f\leq(e+e^2/z)/Q\leq3e/q$, as $z\geq\frac12$.  If $e_0<e$, then $q=q_0$,
$e_0/q=q_0^2a$ and $\Phi/f\leq a$.  In both cases
$d^*(F)\geq B_{42}^{-1}\Phi$; this includes $k=0$, where $e=1$.

\emph{Thin fibres, $z\leq B_{18}^{-1}$.}  Take $c=2$ and $f=4z/(1+z)$, and
targets whose four hull tips are the axial points $a_0=(1,0)$, $a_1=(0,1)$,
$a_2=(-1,0)$, $a_3=(0,-1)$.

\begin{lemma}[Thin cross]
\label{lem:thin-cross}
Let $G$ be such a target whose notches have radius at most $10z$ and whose two
legs on each arm, in the arm's coordinates, are $y=s^\pm(1-x)$ with
$\lvert s^\pm\rvert\leq20z$ and slope separation at least $z/2$.  If $E$ is an
equality polygon with $\Delta=\area{G\triangle E}\leq B_{12}^{-1}f$, then $E$
has exactly four hull tips $a_i'$, and, with $Q_i,Q_i'$ the notches,
\[
  R'\leq100z,\qquad\lvert\inner{a_i'}{a_i}-1\rvert\leq B_6\Delta/z,\qquad
  \lvert\inner{a_i'}{a_{i+1}}\rvert\leq B_6\Delta,\qquad
  \lvert Q_i'-Q_i\rvert\leq B_7\Delta .
\]
\end{lemma}

\begin{proof}
Indices of the axial tips are taken modulo $4$.  The local coordinates on arm
$i$ are
\[
  X=\inner{a_i}Z,\qquad Y=\inner{a_{i+1}}Z ;
\]
they form a positive orthonormal frame.  We have $0<z\leq B_{18}^{-1}$,
$3z\leq f=4z/(1+z)\leq4z$ and $\Delta\leq B_{12}^{-1}f$.  Every boundary leg of
$G$ lies in one of the two coordinate strips $\lvert x\rvert\leq10z$ or
$\lvert y\rvert\leq10z$, since one endpoint is an axial tip and the other is a
notch of radius at most $10z$.  The complement of the union of these two
strips consists of four connected unbounded regions, disjoint from the
boundary, and none of them can contain a point of the filled bounded region.
Therefore $G$ is contained in the union of the two strips.

For $\frac14\leq X\leq0.9$ the only edges of $G$ meeting this section are the
two legs incident to $a_i$.  Indeed all the other tip abscissae are
nonpositive and every notch abscissa has absolute value at most $10z$.  The
section is the interval between the two lines of the arm; in particular its
length is at least $(z/2)(1-X)$.  Each of the four distal pieces
$0.8\leq X\leq0.9$ therefore has area at least
\[
  \int_{0.8}^{0.9}\frac z2(1-X)\,dX=\frac{3z}{400}>0.005z .
\]

\emph{Diameter and a disk of guards.}  The target lies in the disk of radius
$2$ about the origin.  By \Cref{lem:no-escape}(b), $\operatorname{diam}C'\leq10^5$,
where $C'=C(E)$.  Since the two regions intersect,
$C'\subseteq B(0,2\cdot10^5)$.  Each distal piece contains a point of $G\cap E$,
because $\Delta\leq4z/B_{12}<0.005z$.  For every unit vector $n$ there is an
$a_i$ with $\inner n{a_i}\geq1/\sqrt2$, and the point in the corresponding
distal piece has projection on $n$ at least $0.8/\sqrt2-10z>\frac12$.  The
support test for containment gives
\[
  B(0,\tfrac12)\subseteq C'.
\]
Thus $\pi/4\leq\area{C'}\leq10^{10}$, while $2z\leq\area E\leq5z$.  A convex $E$
is impossible.  By \eqref{eq:fan-facts},
\[
  10^{-10}z\leq R'=\frac{\area E}{2\area{C'}-\area E}\leq100z ;
\]
for the lower bound use $\area E\geq2z$ and $2\area{C'}\leq2\cdot10^{10}$, and for
the upper bound $2\area{C'}-\area E\geq\area{C'}\geq\pi/4$.  Put $M=(1-R')P$.  The
contraction inclusion of \eqref{eq:fan-facts} supplies
\begin{equation}
  B(M,10^{-14}z)\subseteq K(E).
  \label{eq:thin-disk}
\end{equation}
Here $\lvert M\rvert\leq2\cdot10^5$ initially.

\emph{Location of the disk centre.}  For any $Z\in E$, the cone from $Z$ over
the disk \eqref{eq:thin-disk} contains
\begin{equation}
  B\bigl((1-s)Z+sM,\ s\,10^{-14}z\bigr)\qquad(0\leq s\leq1).
  \label{eq:thin-cone}
\end{equation}
Suppose $\lvert M_y\rvert>10^{11}z$.  Choose a point $Z$ of $G\cap E$ in a distal
piece of a horizontal arm, on the side opposite to the sign of $M_x$ (either
side if $M_x=0$).  Then $0.8\leq\lvert x(Z)\rvert\leq0.9$, $\lvert y(Z)\rvert\leq10z$
and $\lvert M_x-x(Z)\rvert\geq0.8$.  For $10^{-8}\leq s\leq2\cdot10^{-8}$ the
centres in \eqref{eq:thin-cone} have coordinates of absolute values at least
\[
  0.8-2\cdot10^{-8}(2\cdot10^5+1)>0.79,\qquad 10^{-8}\cdot10^{11}z-10z=990z ,
\]
respectively.  All the disks in \eqref{eq:thin-cone} with $s$ in this interval
miss both coordinate strips containing $G$.  The abscissae of their centres
range monotonically over an interval of length at least $0.8\cdot10^{-8}$, and
at each such abscissa the vertical section contains a diameter of length at
least $2\cdot10^{-22}z$.  Integrating these diameters, without summing possibly
overlapping disk areas, gives
\[
  \area{E\setminus G}\geq(0.8\cdot10^{-8})(2\cdot10^{-22}z)>10^{-32}z>\Delta ,
\]
a contradiction.  If $\lvert M_x\rvert>10^{11}z$, use a point in a distal piece of
a vertical arm, with $y$-coordinate of sign opposite to that of $M_y$, and
integrate horizontal diameters instead.  Thus $\lvert M\rvert\leq10^{12}z$, and
since $R'\leq100z$ we get $\lvert P\rvert\leq10^{13}z$.

\emph{Excluding further hull tips.}  Every extreme vertex $W$ of $C'$ has
radius at least $\frac12$.  Suppose that both $\lvert x(W)\rvert$ and
$\lvert y(W)\rvert$ exceed $10^{15}z$.  For $\frac1{32}\leq s\leq\frac1{16}$ the
two absolute coordinates of $(1-s)W+sM$ are both at least
\[
  \tfrac{15}{16}10^{15}z-\tfrac1{16}10^{12}z>10^{14}z ,
\]
so the disks from $W$ in \eqref{eq:thin-cone} are again disjoint from the two
target strips in this range.  Choose a coordinate in which the absolute
coordinate of $W$ is at least $1/(2\sqrt2)$.  In this projection the interval
of disk centres has length at least $(1/(2\sqrt2)-10^{12}z)/32>0.005$.
Integrating the perpendicular diameters gives area at least
$0.005\cdot\frac2{32}\cdot10^{-14}z>10^{-32}z$, again impossible.

So every tip lies in one of the four arm bands: in its assigned coordinates,
\begin{equation}
  0.49\leq X\leq2\cdot10^5,\qquad\lvert Y\rvert\leq10^{15}z .
  \label{eq:arm-band}
\end{equation}
Indeed one absolute coordinate is at most $10^{15}z$ and the radius is at
least $\frac12$.  The assignment is unique.  The four distal points ensure that
the hull has support at least $0.8$ in each axial direction; hence every arm
has a tip.

Suppose there are two tips in the same band.  For the first take the unit
normal of its certificate from \Cref{lem:certificates}.  It is a supporting
functional of $C'$ at that tip, since its value at the contracted point
dominates its value at $P$ as well as its values at the other tips.  Its value
at the first tip is therefore at least $\frac12$.  By \eqref{eq:arm-band} its
longitudinal component is at least
\[
  \frac{1/2-10^{15}z}{2\cdot10^5}>10^{-6}.
\]
Its value at the second tip is at least $0.49\cdot10^{-6}-10^{15}z>10^{-7}$.  But
at the contracted first tip $M+R'W$ its value is at most
$10^{12}z+100z\cdot2\cdot10^5<10^{-8}$, a contradiction.  Thus there are exactly
four hull tips.  We label them by their arms, in their positive cyclic order.
Each has longitudinal coordinate at least $0.8$, since it is the only tip
that can attain the longitudinal support on that arm.

\emph{Linear fit of each arm.}  Every notch of $E$ satisfies
\[
  \lvert Q_i'\rvert=\Bigl\lvert\frac{R'(a_i'+a_{i+1}')+M}{1+R'}\Bigr\rvert
  \leq100z\cdot4\cdot10^5+10^{12}z<10^{16}z .
\]
At each abscissa $X\in[\frac14,\frac12]$ the section of $E$ is therefore also
the interval between precisely the two lines incident to the tip of that
arm: all the other tip abscissae are at most $10^{15}z$, all the notch
abscissae are at most $10^{16}z$, and the arm tip has abscissa at least $0.8$.
The positive order identifies the two corresponding lines: the outgoing leg
from the tip, with negative longitudinal increment, is the upper endpoint of
the interval, and the incoming leg is the lower endpoint.  This applies to
both polygons, irrespective of the signs of their transverse coordinates.

Write the two intervals as $[p,q]$ and $[p',q']$, and the length of their
symmetric difference as $d_X$.  If they overlap in positive length, then
$\lvert p-p'\rvert+\lvert q-q'\rvert=d_X$.  If they are disjoint or just touch,
then $d_X\geq q-p\geq z/4$, while $\lvert p\rvert,\lvert q\rvert\leq20z$ and
$\lvert p'\rvert,\lvert q'\rvert\leq10^{16}z$ by the endpoint bounds for the
segments; therefore
\[
  \lvert p-p'\rvert+\lvert q-q'\rvert\leq2(20+10^{16})z\leq10^{18}d_X .
\]
Integrating over the sections, each pair of corresponding lines has absolute
integral difference at most $10^{18}\Delta$ on $[\frac14,\frac12]$.

For an affine function on this interval of length $\frac14$, absolute integral
at most $\eta$ implies endpoint absolute values at most $16\eta$ and slope at
most $128\eta$ in absolute value, by integrating the linear interpolation.
Consequently it has absolute value at most
\[
  \bigl(16+128(2\cdot10^5+1)\bigr)\eta<3\cdot10^7\eta\qquad
  \text{on }[-2\cdot10^5,2\cdot10^5].
\]
With the integral bound just proved, the extended line errors are at most
$10^{27}\Delta$ throughout this interval.

Put $X_i'=\inner{a_i'}{a_i}$ and $Y_i'=\inner{a_i'}{a_{i+1}}$.  At $X_i'$ the two
comparator lines agree, while the difference of the two target lines there
has magnitude at least $(z/2)\lvert1-X_i'\rvert$.  Thus
\[
  \lvert X_i'-1\rvert\leq4\cdot10^{27}\Delta/z,\qquad
  \lvert Y_i'\rvert\leq10^{27}\Delta+20z\lvert1-X_i'\rvert\leq10^{29}\Delta .
\]
These imply the asserted tip estimates.

Finally, the two incident target lines at a notch, written in the coordinates
of the first arm, have the form
\[
  Y=s(1-X),\qquad -X=\widetilde s(1-Y),\qquad\lvert s\rvert,\lvert\widetilde s\rvert\leq20z ;
\]
the second equation uses the coordinates $(Y,-X)$ of the next arm.  At the
corresponding notch of $E$ both target equations hold up to a residual
$10^{27}\Delta$, by the same line fits.  Subtract their exact values at the
target notch.  If $m$ is the larger absolute coordinate displacement of the
notch, this gives
\[
  m\leq10^{27}\Delta+20z\,m .
\]
Since $20z<\frac12$, the Euclidean displacement is at most
$3\cdot10^{27}\Delta<B_7\Delta$.  This proves all the estimates, without any
prior bound on the number of tips of $E$.
\end{proof}

For the $e$ term, let
\[
  u=\frac{2z}{1+z},\qquad v=e/100,\qquad x=u(1+v)/2,\quad y=u(1-v)/2 .
\]
Let $G_1$ have the four axial tips and the notches $(\pm x,\pm y)$ in the four
quadrants.  Here $x+y=u<1$, so the notches are strictly inside their hull
sectors about the origin.  The part of the kernel in the first quadrant is the
quadrilateral with vertices
\[
  (0,0),\quad(x/(1-y),0),\quad(x,y),\quad(0,y/(1-x)),
\]
cut out by the two edge lines through $(x,y)$ and their reflections.
Consequently
\[
  f=2u,\qquad c=2,\qquad k=2xy\Bigl(\frac1{1-x}+\frac1{1-y}\Bigr),\qquad
  \frac D{f^2}=\frac{1-u}{1-u+xy}\,v^2<e^2 .
\]
For the last identity substitute $k=2xy(2-u)/(1-u+xy)$ in $D=f^2-k(2c-f)$ and
use
\[
  u^2(1-u+xy)-xy(2-u)^2=(1-u)(x-y)^2 .
\]
In the thin range $z/2\leq x,y\leq2z$.  The coefficients of the legs of the
horizontal arms are $\pm y/(1-x)$ and those of the vertical arms are
$\pm x/(1-y)$, up to the choice of sign of the transverse axis.  Thus the
notches have radius at most $10z$, the absolute coefficients are at most
$20z$, and the slope separations are at least $z/2$.

For an equality polygon $E$ with $\Delta=\area{G_1\triangle E}\leq B_{12}^{-1}f$,
\Cref{lem:thin-cross} applies.  The centre cancels in the opposite-notch
identity
\[
  Q_0'-Q_2'=\frac{R'}{1+R'}(a_0'+a_1'-a_2'-a_3').
\]
The left side is within $2B_7\Delta$ of $(2x,2y)$.  Since
$\lvert a_i'-a_i\rvert\leq2B_6\Delta/z$ and $R'\leq100z$, the right side differs
from the multiple $(R'/(1+R'))(2,2)$ by at most $800B_6\Delta\leq B_8\Delta$.
Applying the functional $(1,-1)$ to this identity gives
\[
  fv=2uv=2\lvert x-y\rvert\leq B_9\Delta .
\]
If $\Delta>B_{12}^{-1}f$, the desired lower bound holds directly, since $e\leq1$.
Thus $d^*(G_1)/f\geq B_{13}^{-1}e$.

For the $e^2/z$ term put
\[
  \tau=10^{-4}\min(e^2,z),\qquad P_\tau=\bigl(-(z+\tau)/(1-z),0\bigr).
\]
Take the fan with centre $P_\tau$ and ratio $z$ on the same four tips, legal
or not, and call the resulting region $G_2$.  Its notches are
$(-\tau,\pm z)/(1+z)$ on the two lids at $a_0$ and $(-(2z+\tau),\pm z)/(1+z)$ on
the two lids at $a_2$.  The centre is in the interior of the axial diamond,
and each notch has the positive barycentric coefficients of the fan
construction in its angular triangle about that centre.  Thus the polygon is
simple, of area $f=4z/(1+z)$ and hull area $c=2$; the use of sector areas here
does not require the walls.  The contracted positive horizontal tip
$(1-z)P_\tau+za_0=(-\tau,0)$ lies strictly on the wrong side of the chord
$a_1a_3$.

The hypotheses of \Cref{lem:thin-cross} hold for $G_2$ as well: the absolute
coefficients on the horizontal arms are $z/(1+z+\tau)$ at $a_0$ and
$z/(1-z-\tau)$ at $a_2$, with opposite signs on the two legs of either arm.  On
a vertical arm the absolute coefficients are $\tau$ and $2z+\tau$, and their
separation is $2z$.  The slope bounds, and the bound $10z$ on the notch radius,
follow since $\tau\leq10^{-4}z$.

We verify the deficit bound with the true kernel.  At $\tau=0$ all the walls
hold (the positive horizontal one is tight), so the starting polygon
$G_2^{(0)}$ is an equality polygon.  Its kernel $K_0$ contains the disk of
radius $z/2$ about $(-z,0)$, by \eqref{eq:fan-facts} and the inscribed disk of the
axial diamond.  Write $T_i=za_i+(1-z)P_\tau$ for the contracted tips.  On
either side of a notch the two identities
\[
  Q_i-T_i=z(a_{i+1}-Q_i),\qquad T_{i+1}-Q_i=z(Q_i-a_i)
\]
show that the directed lines of $T_i,Q_i,T_{i+1}$ are exactly the two original
edge lines, exchanged.  The true kernel is therefore the intersection of the
corresponding inner half-planes, whether or not the new contracted list is
convex.

Translate this list by $(\tau,0)$.  Each contracted tip is now at its old
position $T_i^{(0)}$, and each notch has moved by $(z\tau/(1+z),0)$ from its old
position.  Every old edge in this list has length at least $z/3$; for example
\[
  \lvert Q_i^{(0)}-T_i^{(0)}\rvert=\frac z{1+z}\lvert a_{i+1}-T_i^{(0)}\rvert
  \geq\frac z{1+z}(1-2z),
\]
and the other edge is treated at its other end.  Every old vertex of the list
has radius less than $2.5z$, so $\operatorname{diam}K_0\leq5z$.  For a directed
vector of length at least $z/3$, a perturbation of length at most
$z\tau/(1+z)$ changes the corresponding unit normal by at most $6\tau$, by
$\bigl\lvert v/\lvert v\rvert-w/\lvert w\rvert\bigr\rvert\leq2\lvert v-w\rvert/\lvert v\rvert$.
Each pair of old and translated new lines has the same contracted tip on
the line.  Thus at every point of $K_0$ the signed distance to the line
changes by at most $5z\cdot6\tau\leq60z\tau$.  This is a bound on signed
distances over the old kernel, not on the distance between the infinite
lines.

Contracting $K_0$ about $(-z,0)$ by the factor $1-200\tau$ gives clearance at
least $200\tau(z/2)=100z\tau$ from every old edge line.  The contracted body
lies in $K_0$, and therefore in all the translated new half-planes.  If $k$
denotes the kernel area of $G_2$ and $k_0=f^2/(2c-f)$, this proves
\[
  \frac D{f^2}=1-\frac k{k_0}\leq1-(1-200\tau)^2\leq400\tau<e^2 .
\]

Let now $\Delta=\area{G_2\triangle E}\leq B_{12}^{-1}f$ for an arbitrary
equality polygon $E$.  The same opposite-notch identity holds both for $E$
and for the target fan.  As above, \Cref{lem:thin-cross} gives
\[
  \Bigl\lvert\frac{R'}{1+R'}-\frac z{1+z}\Bigr\rvert\,\lvert(2,2)\rvert
  \leq(2B_7+800B_6)\Delta .
\]
Multiplication by $(1+R')(1+z)\leq4$ yields $\lvert R'-z\rvert\leq B_9\Delta$.  The
contracted point at $a_0'$ is $(1+R')Q_0'-R'a_1'$, whereas
$(1+z)Q_0-za_1=(-\tau,0)$.  Their distance is at most
\[
  2B_7\Delta+\lvert R'-z\rvert\bigl(\lvert Q_0\rvert+1\bigr)+100z\,(2B_6\Delta/z)
  \leq B_{10}\Delta .
\]
The two vertical tips have opposite ordinates of absolute value at least
$0.8$, and their abscissae are bounded by $B_6\Delta$.  The contracted point has
ordinate of absolute value at most $B_{10}\Delta<0.8$, and the chord through
the vertical tips has abscissa of absolute value at most $B_6\Delta$ at that
ordinate.  The wall at $a_0'$ places the contracted point on the outer side
of the chord, which gives $\tau\leq(B_{10}+B_6)\Delta\leq B_{11}\Delta$.  For
$\Delta>B_{12}^{-1}f$ use the trivial lower bound on $\Delta/f$.  Since $f\leq4z$,
the two cases give
\[
  \frac{d^*(G_2)}f\geq B_{14}^{-1}\min(1,e^2/z).
\]

Finally $Q(a,e)\geq1/\sqrt2$ in this range, so
\[
  \frac\Phi f\leq\sqrt2\min\{1,e+e^2/z\}\leq2\sqrt2\max\{e,\min(1,e^2/z)\}.
\]
Choose the better of $G_1,G_2$.  Both kernel areas are strictly larger than
the prescribed one, by their strict bounds on the normalized deficit.  Apply
\Cref{lem:kernel-cut}, spending less than half of the lower bound just
established.  The triangle inequality then proves $d^*(F)\geq B_{15}^{-1}\Phi$
on the exact fibre, including when the prescribed $k$ is zero.

\emph{Intermediate fibres, $B_{18}^{-1}<z<1-B_{40}^{-2}$.}  Normalize $c=2$, put
$u=2z/(1+z)$, and use the polygon $G_1$ of the preceding construction with
\[
  v=B_{80}^{-1}e,\qquad x=u(1+v)/2,\qquad y=u(1-v)/2 .
\]
Thus $f=2u$, and the kernel and deficit formulas for $G_1$ give
$D(G_1)/f^2<e^2$.  In this part put $\kappa=B_{42}^{-1}$.  Since $z,1-z\geq\kappa$
and $0<v<1/100$, we have
\begin{equation}
  2\kappa\leq f\leq2,\qquad\kappa/4\leq x,y\leq0.51,\qquad
  1-u=\frac{1-z}{1+z}\geq\kappa/2 .
  \label{eq:mid-ranges}
\end{equation}
In this part we write $(X,Y)$ for the Cartesian coordinates of the plane, and
$X_Z,Y_Z$ for the coordinates of a point $Z$; the letters $x,y$ keep their
meaning as the coordinates of the notch of $G_1$ in the first quadrant.  Write
$C=C(G_1)$, the axial diamond.  The four sign choices of each of the two types
of panel line are
\[
  \pm(1-y)X\pm xY=x,\qquad\pm yX\pm(1-x)Y=y .
\]
Their inner sides contain the origin, and the distances of the lines from the
origin are at least $\min(x,y)/\sqrt2$.  By \Cref{lem:kernel-halfplanes},
$B(0,\kappa/10)\subseteq K(G_1)$.

Let $E$ be any equality polygon with $\Delta=\area{G_1\triangle E}\leq
B_{70}^{-1}f$.  Throughout this argument write
\[
  \rho=B_{45}\sqrt\Delta .
\]
The reserves ensure
\begin{equation}
  \rho+v\leq B_{45}\sqrt{2/B_{70}}+B_{80}^{-1}\leq\kappa^{100}.
  \label{eq:mid-small}
\end{equation}
In particular every smallness assertion below is uniform in the given range
of $z$.

\emph{Hausdorff localization.}  By \Cref{lem:no-escape}(b) the hull
$C'=C(E)$ has diameter at most $10^5$, and $\area{C'}\leq10^{10}$.  We have
$\area E\geq0.99f\geq\kappa$, so the equality of the comparator gives
\[
  k_E=\frac{\area E^2}{2\area{C'}-\area E}\geq\frac{\kappa^2}{2\cdot10^{10}}.
\]
As in the proof of \Cref{lem:no-escape}(c), a triangle of maximal area in its
kernel has area at least $k_E/8$ and perimeter at most $3\cdot10^5$.  Its
inradius is at least $2k_E/(8\cdot3\cdot10^5)>10^{-20}\kappa^2$.  Thus both regions
have a guard disk of radius $r_0=10^{-20}\kappa^2$, area at least $\kappa$, and
diameter at most $D_0=10^5$.

We give the resulting distance estimate explicitly, since the lower area
bound here is $\kappa$ rather than an absolute constant.  For $S,T$ the two
regions in either order, a point of $S$ at distance $d>0$ from $T$ has
$d\leq D_0$, since the regions intersect.  Let $L$ be its distance from the
centre of the guard disk of $S$.  If $L\geq d/2$, the contracted triangle on
the perpendicular diameter used in the proof of \Cref{lem:no-escape}(c) gives
area at least
\[
  d^2\min(1,r_0/L)/16\geq10^{-27}\kappa^2d^2
\]
inside $S\setminus T$.  If $L<d/2$, contract all of $S$ towards that disk
centre by the factor $d/(4D_0)$.  The result lies in $S$, within $3d/4$ of the
chosen point, and has area at least $\kappa d^2/(16D_0^2)>10^{-27}\kappa^2d^2$.
It follows in both directions, using also that taking convex hulls does not
increase Hausdorff distance, that
\begin{equation}
  \dH(G_1,E)+\dH(C,C')\leq2\cdot10^{14}\kappa^{-1}\sqrt\Delta\leq B_{45}\sqrt\Delta=\rho .
  \label{eq:mid-hausdorff}
\end{equation}

The support function of the diamond $C$ is at least $1/\sqrt2$ in every unit
direction, so the hull support inequalities in \eqref{eq:mid-hausdorff} give
\[
  (1-2\rho)C\subseteq C'\subseteq(1+2\rho)C .
\]
In particular, writing $c'=\area{C'}$ and $f'=\area E$,
\[
  \lvert c'-2\rvert\leq12\rho,\qquad\lvert f'-f\rvert\leq\Delta\leq\rho .
\]
Allowing $R'=1$ temporarily for a convex comparator, the area identity gives
\begin{equation}
  \lvert R'-z\rvert=\Bigl\lvert\frac{f'}{2c'-f'}-\frac f{2c-f}\Bigr\rvert
  =\frac{2\lvert cf'-c'f\rvert}{(2c'-f')(2c-f)}\leq100\rho ,
  \label{eq:mid-ratio}
\end{equation}
since $c=2$, $f\leq2$, the first factor of the denominator is at least $1$
and the second at least $2$.  Hence $\kappa/2\leq R'\leq1-\kappa/2$ by
\eqref{eq:mid-small}.  In particular $E$ is nonconvex, and has a centre $P$ as
in \Cref{thm:fan-intro}.

\emph{Locating the centre without a common chart.}  For each target panel let
$Z_0$ be its midpoint.  The disk of radius $\kappa/100$ about $Z_0$ meets no
other target boundary edge, and within this disk $G_1$ lies on the inner side
of the panel line.  For example, for the panel from $(1,0)$ to $(x,y)$ the
midpoint has both coordinates at least $\kappa/8$, so all edges in the other
quadrants are at distance at least $\kappa/8$.  Its distance from the line of
the other panel in the same quadrant is
\[
  \frac{1-u}{2\lvert(0,1)-(x,y)\rvert}\geq\kappa/8 .
\]
The endpoints of the panel itself are more than $\kappa/8$ away, since its
length is at least $1-x\geq0.49$.  The panel at $(0,1)$ is treated with the
coordinates interchanged, and the other quadrants are reflections.

Choose $Z'\in E$ with $\lvert Z'-Z_0\rvert\leq\rho$, by \eqref{eq:mid-hausdorff}.  For
any guard $W\in K(E)$ put $\alpha_0=10^{-9}\kappa$ and
\[
  Z''=(1-\alpha_0)Z'+\alpha_0W .
\]
This point belongs to $E$.  Since $\lvert Z'-W\rvert\leq10^5$, we have
$\lvert Z''-Z_0\rvert\leq\rho+10^{-4}\kappa<\kappa/200$.  There is a point of $G_1$
within $\rho$ of $Z''$, and it lies in the disk of radius $\kappa/100$ just
described.  For the outward unit normal $n$ of the target panel this implies
\begin{equation}
  \inner n{Z''-Z_0}\leq\rho,\qquad
  \inner n{W-Z_0}\leq\frac{\rho+(1-\alpha_0)\rho}{\alpha_0}\leq2\cdot10^9\rho/\kappa .
  \label{eq:mid-guard}
\end{equation}
This holds for every guard and every panel.  It is an estimate from
visibility in the actual comparator region; no monotonicity of kernels under
inclusion of sets is used.

Apply \eqref{eq:mid-guard} to the four sign choices of the first type of panel
line, multiplying by the length of its unnormalized normal, which is at most
$\sqrt{1+0.51^2}<1.13$.  Choosing the signs to give absolute values, and
discarding the nonnegative second term, gives
\[
  (1-y)\lvert X_W\rvert\leq x+4\cdot10^9\rho/\kappa .
\]
The other type yields the analogous bound on $Y_W$.  Since $1-x,1-y\geq0.49$,
\[
  \lvert X_W\rvert\leq\frac x{1-y}+10^{11}\rho/\kappa,\qquad
  \lvert Y_W\rvert\leq\frac y{1-x}+10^{11}\rho/\kappa .
\]
The two fractions are $z(1+v)/(1+zv)$ and $z(1-v)/(1-zv)$; each differs from $z$
by at most $2v$.

The set $P+R'(C'-P)$ is contained in $K(E)$, by \eqref{eq:fan-facts}.  Test the
last guard bounds on its two opposite axial supports in each coordinate.
Since the supports of $C'$ in those directions are at least $1-\rho$, this
gives, for each of the two coordinates,
\[
  (1-R')\lvert X_P\rvert+R'(1-\rho)\leq z+2v+10^{11}\rho/\kappa ,
\]
and the same with $Y_P$.  Using \eqref{eq:mid-ratio} and $1-R'\geq\kappa/2$ we
conclude
\begin{equation}
  \lvert P\rvert\leq10^{13}\frac{v+\rho}{\kappa^2}\leq\kappa^{10}.
  \label{eq:mid-centre}
\end{equation}
In particular $(1-2\rho)C\subseteq C'$ gives $B(0,0.6)\subseteq C'$, and
\eqref{eq:mid-centre} and $R'\geq\kappa/2$ give
\begin{equation}
  B(0,\kappa/10)\subseteq K(E).
  \label{eq:mid-disk}
\end{equation}
The two polygons now have a common guard disk about the origin.

\emph{Exactly one tip near each axial tip.}  Let $W$ be any extreme vertex of
$C'$.  It is in $E$ and, by the inner hull inclusion, its diamond norm
satisfies $\lvert X_W\rvert+\lvert Y_W\rvert\geq1-2\rho$.  Take $Z\in G_1$ with
$\lvert W-Z\rvert\leq\rho$.  Then
\[
  0\leq1-\lvert X_Z\rvert-\lvert Y_Z\rvert\leq4\rho .
\]
In the quadrant containing $Z$, the target is the union of the two triangles
from the origin to its panels.  Thus in one of them
\[
  Z=\mu_0\cdot0+\mu_1a_i+\mu_2Q_j,\qquad\mu_0,\mu_1,\mu_2\geq0,\quad
  \mu_0+\mu_1+\mu_2=1,
\]
for an axial tip $a_i$ and the notch $Q_j$ of that quadrant.  On this quadrant
the diamond norm is linear, so
\[
  \mu_0+(1-u)\mu_2=1-\lvert X_Z\rvert-\lvert Y_Z\rvert\leq4\rho .
\]
It follows that $\mu_0+\mu_2\leq8\rho/\kappa$, and
\begin{equation}
  \lvert W-a_i\rvert\leq\rho+2(\mu_0+\mu_2)\leq20\rho/\kappa\leq B_{48}\sqrt\Delta .
  \label{eq:mid-cluster}
\end{equation}
The same argument works for points on the axes, using either neighbouring
quadrant.

The four clusters in \eqref{eq:mid-cluster} are disjoint.  Every cluster is
nonempty, since the corresponding axial support of $C'$ is at least $1-\rho$,
whereas a vertex in any of the other three clusters has projection at most
$20\rho/\kappa$ in that direction.  Suppose $W_1,W_2$ are two vertices in one
cluster.  A unit certificate normal $n$ at $W_1$ supports $C'$ at $W_1$; it
exists since $P$ is interior, by \eqref{eq:mid-centre}.  The disk
$B(0,0.6)\subseteq C'$ and \eqref{eq:mid-centre} imply $\inner n{W_1-P}\geq\frac12$.
The certificate against $W_2$ then gives
\[
  \inner n{W_1-W_2}\geq(1-R')\inner n{W_1-P}\geq\kappa/4 .
\]
But $\lvert W_1-W_2\rvert\leq40\rho/\kappa<\kappa/4$, by \eqref{eq:mid-small}.  So each
of the four clusters consists of a single vertex $a_i'$, and there are no
other extreme vertices.

\emph{From coarse localization to a linear area fit.}  The four tips are in
their original cyclic order.  Let $Q_i'$ be the notch of $E$ on $a_i'a_{i+1}'$.
For comparison, the unperturbed target notch at $v=0$ is $z(a_i+a_{i+1})/(1+z)$;
its distance from $Q_i$ is at most $2v$.  The actual notch of $E$ is
\[
  Q_i'=\frac{R'}{1+R'}(a_i'+a_{i+1}')+\frac{1-R'}{1+R'}P .
\]
By \eqref{eq:mid-ratio}, \eqref{eq:mid-centre}, \eqref{eq:mid-cluster} and
$\lvert R'/(1+R')-z/(1+z)\rvert\leq\lvert R'-z\rvert$, we have
\begin{equation}
  \lvert Q_i'-Q_i\rvert\leq\lvert P\rvert+20\rho/\kappa+200\rho+2v
  \leq10^{15}(v+\rho)/\kappa^2\leq\kappa^{10}.
  \label{eq:mid-notch}
\end{equation}
This is only a preliminary estimate, not the final linear fit.

In each quadrant use the fixed signed coordinates $X=\inner{a_i}Z$,
$Y=\inner{a_{i+1}}Z$, and the projective chart
\[
  U=Y/(X+Y),\qquad V=1/(X+Y).
\]
Here the coordinates keep their signs when a line is extended across an axis.
On the target arc from $a_i$ to $a_{i+1}$ the abscissae of the end tips are
$0$ and $1$, and that of the notch is $(1+v)/2$ or $(1-v)/2$.  At all three
target vertices $X+Y\geq\kappa$.  By \eqref{eq:mid-cluster} and
\eqref{eq:mid-notch} the corresponding vertices of $E$ have $X+Y\geq\kappa/2$:
the change of this coordinate sum is at most $\sqrt2\,\kappa^{10}$, and the tip
error is also at most $\kappa^{10}$, by \eqref{eq:mid-small}.  For a target point
with $0\leq Y\leq X+Y$, the change of abscissa under such a displacement is at
most
\[
  \frac{\lvert\delta Y\rvert+\lvert\delta X+\delta Y\rvert}{X'+Y'}\leq6\kappa^9<0.01 .
\]
Thus the first pair of corresponding legs overlaps on $[0.1,0.3]$, and the
second on $[0.7,0.9]$.  This use of corresponding legs comes after the proof
that each cluster contains exactly one tip of $E$.

On $0\leq U\leq1$ the common guard disk \eqref{eq:mid-disk} and its target
counterpart show that the outer radial values of $X+Y$ are at least
$\kappa/10$.  The absolute Jacobian of the chart is $1/(X+Y)^3$, and each region
lies above its outer boundary graph in the chart.  Consequently, on either
fit interval the absolute integral error of the two affine pieces is at most
$10^3\kappa^{-3}\Delta$.

For two affine lines with absolute integral difference $\eta$ on one of these
intervals of length $0.2$, the endpoint differences are at most $20\eta$ and
the slope difference at most $200\eta$.  After extrapolation to $[-0.01,1.01]$
the line differences are therefore at most $500\eta$; in the present case this
is at most $10^6\kappa^{-3}\Delta\leq B_{53}\Delta$.  The tips and notches of $E$
have abscissae in this enlarged interval, as just proved.

A target line $V=\alpha U+\beta$ becomes $1=\beta X+(\alpha+\beta)Y$ in these
signed coordinates.  Evaluating it at the corresponding vertex of $E$ on the
fitted line gives a residual of at most $3B_{53}\Delta$, since $0<X'+Y'\leq3$ at
those vertices.  Use both incident target equations at each tip and notch,
rotating the quadrant coordinates back to the common plane for equations
coming from different quadrants.  In the first quadrant the unnormalized
equations can be taken as
\[
  yX+(1-x)Y=y,\qquad(1-y)X+xY=x ,
\]
and in the other quadrants as their reflections.  Passing from the equations
with right side one to these unnormalized equations multiplies the residuals
by at most one.  Each normal has length at most $2$.  The absolute
determinants of the two-row systems are $2(1-x)y$ at a horizontal tip,
$2(1-y)x$ at a vertical tip, and $1-u$ at a notch, and each is at least
$\kappa^2/8$ by \eqref{eq:mid-ranges}.  By the formula for the inverse of a
$2\times2$ matrix, the operator norm of each inverse is at most $100/\kappa^2$
(the Frobenius norm of its adjugate is at most $2\sqrt2$).  We conclude
\begin{equation}
  \max_i\bigl\{\lvert a_i'-a_i\rvert,\ \lvert Q_i'-Q_i\rvert\bigr\}
  \leq\frac{100}{\kappa^2}\,3\sqrt2\,B_{53}\Delta\leq B_{55}\Delta .
  \label{eq:mid-fit}
\end{equation}

Finally use the opposite-notch identity
\[
  Q_0'-Q_2'=\frac{R'}{1+R'}(a_0'+a_1'-a_2'-a_3').
\]
By \eqref{eq:mid-fit} and $R'/(1+R')\leq\frac12$, the vector $(2x,2y)$ differs from
a multiple of $(2,2)$ by at most $4B_{55}\Delta$.  Subtracting its coordinates
gives
\[
  fv=2\lvert x-y\rvert\leq8B_{55}\Delta .
\]
Thus, for $\Delta\leq B_{70}^{-1}f$,
\[
  \frac\Delta f\geq\frac e{8B_{55}B_{80}}\geq B_{81}^{-1}e .
\]
If $\Delta>B_{70}^{-1}f$, the same conclusion holds since $e\leq1$.  This proves
$d^*(G_1)/f\geq B_{81}^{-1}e$ against every equality polygon.

On the intermediate range $z,1-z\geq\kappa$, hence
\[
  \frac\Phi f\leq\frac{e+e^2/z}{\sqrt{1-z}}\leq\frac{1+1/\kappa}{\sqrt\kappa}\,e
  \leq B_{44}e .
\]
The deficit bound for $G_1$ is strict, so its kernel area is strictly larger
than the prescribed one.  Apply \Cref{lem:kernel-cut} with area cost less than
$fe/(2B_{81})$.  It preserves the prescribed hull and polygon areas and gives
the prescribed kernel area exactly, and the triangle inequality gives
\[
  d^*(F)\geq\frac{fe}{2B_{81}}\geq\frac\Phi{2B_{44}B_{81}}\geq B_{82}^{-1}\Phi .
\]
As in the thin case, the common dilation from the normalization $c=2$ to the
prescribed hull area multiplies both sides by the same factor.  In all three
ranges the constructed polygon has $d^*(F)\geq B_{82}^{-1}\Phi\geq c_*\Phi$.  This
proves \Cref{thm:stab}(ii).  The assertions about $\mathcal M$ and $\mathcal L$
stated after \Cref{thm:stab-intro} follow from (i), (ii) and
\Cref{prop:fibres}(b).
\end{proof}

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, manuscript
organization, citation checking and language editing.  The author reviewed
and approved the final manuscript and accepts full responsibility for its
contents.

\end{document}